\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{Strongly Polynomial Maximum Flow in Almost-Linear Time}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song for very helpful discussions.} \and Song Yue}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\algdef{SE}[DATASTRUCTURE]{DataStructure}{EndDataStructure}[1]
    {\textbf{data structure} \textsc{#1}}{\textbf{end data structure}}
\algdef{SE}[MEMBERS]{Members}{EndMembers}
    {\textbf{members}}{\textbf{end members}}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\definecolor{RoyalBlue}{HTML}{4169E1}
\definecolor{Crimson}{HTML}{DC143C}
\definecolor{SlateGray}{HTML}{708090}
\definecolor{Navy}{HTML}{000080}
\definecolor{Maroon}{HTML}{800000}
\definecolor{DarkSlateGray}{HTML}{2F4F4F}
\definecolor{Silver}{HTML}{C0C0C0}
\definecolor{Teal}{HTML}{008080}

\tikzset{
  mf diagram/.style={x=1cm,y=1cm,line cap=round,line join=round,
    fill opacity=0.30,draw opacity=0.70,text=black,
    every node/.style={inner sep=1.3pt,outer sep=0pt,text opacity=1}},
  mf vertex/.style={circle,draw=SlateGray,fill=SlateGray,line width=.95pt,
    minimum size=6.7mm,inner sep=0pt,outer sep=.5pt},
  mf terminal/.style={mf vertex,draw=Teal,fill=Teal,minimum size=7.5mm},
  mf supply/.style={mf vertex,draw=RoyalBlue,fill=RoyalBlue,minimum size=8.6mm,text=Navy},
  mf sink/.style={mf vertex,draw=Crimson,fill=Crimson,minimum size=8.6mm,text=Maroon},
  mf edge/.style={line width=1.36pt,draw=RoyalBlue,
    -{Stealth[length=2.55mm,width=1.95mm]},shorten >=1pt,shorten <=.8pt},
  mf other/.style={mf edge,draw=Crimson,dash pattern=on 4.1pt off 2.5pt},
  mf guide/.style={draw=SlateGray,line width=.6pt,dash pattern=on 2pt off 2pt},
  mf guide arrow/.style={draw=SlateGray,line width=.75pt,dash pattern=on 2pt off 2.8pt,
    -{Stealth[length=1.95mm,width=1.5mm]},shorten >=2pt,shorten <=2pt},
  mf axis/.style={draw=DarkSlateGray,line width=.65pt,-{Stealth[length=1.85mm,width=1.45mm]}},
  mf rule/.style={draw=Silver,line width=.5pt},
  mf head/.style={font=\bfseries,text=black},
  mf tag/.style={font=\bfseries,text=DarkSlateGray},
  mf blue/.style={text=Navy},
  mf red/.style={text=Maroon}
}

\newcommand{\MFDiamond}[2]{
  \node[mf vertex] (a) at (-#1,0) {$a$};
  \node[mf vertex] (v) at (0,#2) {$v$};
  \node[mf vertex] (u) at (0,-#2) {$u$};
  \node[mf vertex] (w) at (#1,0) {$w$};
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{November 14, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
We study the maximum $s$-$t$ flow problem in directed graphs with $n$ vertices, $m$ arcs and nonnegative real capacities.
We give a strongly polynomial Las Vegas algorithm that computes an exact maximum flow and a minimum cut using $O(n)+m^{1+o(1)}$ expected arithmetic operations and comparisons. The best prior algorithm is due to Orlin \cite{o13}, which takes $O(mn)$ time.

\end{abstract}

\newpage

\section{Introduction}
\label{sec:flow_introduction}

Given a directed network $G=(V,E)$ with $n$ vertices, $m$ arcs and nonnegative real capacities, the maximum flow problem asks how much flow can be sent from a source $s$ to a sink $t$.
A flow $f$ satisfies $0\le f_e\le u_e$ on each arc $e$ of capacity $u_e$ and conserves flow at each vertex other than $s,t$.
Its value is the net flow out of $s$.
In the strongly polynomial setting, the number of arithmetic operations and comparisons must be bounded by a polynomial in $n$ and $m$ alone.
For rational inputs, all intermediate numbers must have encoding length polynomial in the input length.

An arc $e=(v,w)$ has residual capacity $u_e-f_e$ from $v$ to $w$ and $f_e$ from $w$ to $v$.
Sending flow in reverse cancels flow previously sent on $e$.
The smallest residual capacity on an $s$-$t$ path determines how much we can send along it in one augmentation.

Consider a scaled version of the example of Edmonds and Karp~\cite{ek72}.
For a positive integer $k$, let the arcs of $s\to v\to t$ and $s\to w\to t$ have capacity one and let $(v,w)$ have capacity $1/k$.
Starting from zero flow, alternate between the residual paths $s\to v\to w\to t$ and $s\to w\to v\to t$.
In each pair, the first augmentation saturates $(v,w)$ and the second cancels the flow on $(v,w)$.
After $i$ pairs, each of the two original paths carries $i/k$ units of flow.
Thus we obtain a maximum flow of value two after $2k$ augmentations, even though $n=4$ and $m=5$.
Choosing shortest augmenting paths gives the same flow in two augmentations.

Edmonds and Karp~\cite{ek72} used shortest augmenting paths.
Between two saturations of the same residual arc $(v,w)$, the distance from $s$ to $v$ increases by at least two.
Thus each arc is saturated $O(n)$ times, giving $O(nm)$ augmentations.
Dinitz~\cite{d70} introduced blocking flows in layered networks.
A blocking flow saturates at least one arc on each shortest residual $s$-$t$ path.
Since each new reverse arc goes back one layer, the residual distance from $s$ to $t$ strictly increases.
Thus at most $n-1$ blocking flows suffice.

Karzanov~\cite{k74} and Malhotra, Kumar and Maheshwari~\cite{mkm78} computed a blocking flow in $O(n^2)$ time, giving $O(n^3)$ time for maximum flow.
The quantities $n^3$ and $nm$ have the same order when $m=\Theta(n^2)$ but differ by a factor of $\Theta(n)$ when $m=\Theta(n)$.
Cherkassky~\cite{c77}, Shiloach~\cite{s78}, Galil and Naamad~\cite{gn80}, and Galil~\cite{g80} obtained sharper bounds for sparse graphs.
Sleator and Tarjan~\cite{st83} used dynamic trees to compute a blocking flow in $O(m\log n)$ time and a maximum flow in $O(nm\log n)$ time.

Goldberg and Tarjan~\cite{gt88} developed the push--relabel method.
They maintain a preflow, introduced by Karzanov~\cite{k74}, which allows excess inflow at vertices other than $s$.
A vertex $v\ne s,t$ with excess can push flow along a residual arc $(v,w)$ if the distance labels satisfy $d(v)=d(w)+1$.
If no such arc exists, the algorithm increases $d(v)$.

Cheriyan and Hagerup~\cite{ch89} obtained an expected running time of $O(nm+n^2\log^2 n)$, and Alon~\cite{a90} derandomized their approach for dense graphs.
For any fixed $\epsilon>0$, King, Rao and Tarjan~\cite{krt92,krt94} achieved $O(nm)$ time when $m\ge n^{1+\epsilon}$.
On dense graphs, Cheriyan, Hagerup and Mehlhorn~\cite{chm96} improved the cubic bound to $O(n^3/\log n)$.
Orlin~\cite{o13} settled the remaining sparse case, establishing the $O(nm)$ bound for all densities.
In particular, for $m=O(n)$ the running time is $O(n^2/\log n)$.
For integer capacities, Orlin and Gong~\cite{og19} later obtained $O(nm)$ time by excess scaling when $m\ge n^{1+\epsilon}$. 

How does the $O(nm)$ bound compare with the time needed to verify a solution?
By conservation, the value of a flow equals the net flow across any $s$-$t$ cut and hence cannot exceed the cut capacity.
Given a flow and a cut, we can check feasibility and compare the two values in $O(n+m)$ time.
Equality certifies that both are optimal.

{\centering
\textit{Can a strongly polynomial algorithm find such a pair in almost-linear time in $m$?}

}
In this work, we provide a positive answer.

\subsection{Our result}
\label{sec:flow_our_result}
We state our main result as follows.
\begin{theorem}[Informal version of Theorem~\ref{thm:flow_maximum_flow}]
\label{thm:informal_flow_maximum_flow}
For distinct $s,t$ in a directed graph with $n$ vertices, $m\ge 1$ arcs and nonnegative real capacities, a strongly polynomial Las Vegas algorithm finds an exact maximum $s$-$t$ flow and a minimum $s$-$t$ cut using $O(n)+m^{1+o(1)}$ expected operations.
\end{theorem}
The best previous work takes $O(mn)$ time, and we improve it to $m^{1+o(1)}$ time.

\begin{table}[!ht]
    \centering
    \caption{Strongly polynomial running times for maximum flow on directed networks with $n$ vertices, $m$ arcs and real capacities.
    All bounds are independent of the capacity magnitudes.
    In this table logarithms are truncated below at one. The 1994 bound is shown for $m\ge 2n\log n$.
    The constant $\epsilon>0$ is fixed. We ignore the big-Oh for simplicity.}
    \label{tab:flow_history}
    \begin{tabular}{|l|l|l|l|}
        \hline
        {\bf Year} & {\bf Reference} & {\bf Authors} & {\bf Running time} \\
        \hline
        1970 & \cite{d70} & Dinitz & $n^2 m$ \\[2pt]
        1972 & \cite{ek72} & Edmonds--Karp & $nm^2$ \\[2pt]
        1974 & \cite{k74} & Karzanov & $n^3$ \\[2pt]
        1977 & \cite{c77} & Cherkassky & $n^2\sqrt m$ \\[2pt]
        1978 & \cite{mkm78} & Malhotra--Kumar--Maheshwari & $n^3$ \\[2pt]
        1978/80 & \cite{s78,gn80} & Shiloach, Galil--Naamad & $nm\log^2 n$ \\[2pt]
        1980 & \cite{g80} & Galil & $n^{5/3}m^{2/3}$ \\[2pt]
        1983 & \cite{st83} & Sleator--Tarjan & $nm\log n$ \\[2pt]
        1988 & \cite{gt88} & Goldberg--Tarjan & $nm\log(n^2/m)$ \\[2pt]
        1989 & \cite{ch89} & Cheriyan--Hagerup & $nm+n^2\log^2 n$ \\[2pt]
        1990 & \cite{a90} & Alon & $nm+n^{8/3}\log n$ \\[2pt]
        1992 & \cite{krt92} & King--Rao--Tarjan & $nm+n^{2+\epsilon}$ \\[2pt]
        1994 & \cite{krt94} & King--Rao--Tarjan & $nm\log n/\log(m/(n\log n))$ \\[2pt]
        1996 & \cite{chm96} & Cheriyan--Hagerup--Mehlhorn & $n^3/\log n$ \\[2pt]
        2013 & \cite{o13} & Orlin & $nm$ \\[2pt]
        2019 & \cite{og19} & Orlin--Gong & $nm$ \\[2pt]
        2026 & Theorem~\ref{thm:informal_flow_maximum_flow} & This work & $n+m^{1+o(1)}$ \\
        \hline
    \end{tabular}
\end{table}

{\bf Organization of this paper.}
Section~\ref{sec:flow_previous_techniques} reviews the cost of expanding paths in Orlin's algorithm.
Section~\ref{sec:flow_our_techniques} explains how we update one coordinate using a single sampled edge.

In Section~\ref{sec:flow_shared} we define signed sampling and construct a linear routing map.
Section~\ref{sec:flow_covers} shows how to maintain neighborhood covers under deletions and vertex splits.
Section~\ref{sec:flow_parameters} uses these covers to maintain a smaller graph that approximately preserves distances between terminals.
We show how to lift samples to the original graph without expanding entire walks.

The data structure in Section~\ref{sec:flow_circulation} samples from a negative-cost circulation or certifies that every circulation has small absolute cost relative to its length.
If we obtain a certificate, we query the dynamic routing data structure in Section~\ref{sec:flow_dynamic_routing}.
It samples from a signed flow that meets the current demands and has total length within a subpolynomial factor of the minimum.

In Section~\ref{sec:flow_recover_support} we use these samples to identify the arcs carrying positive flow in a unique optimal transshipment.
Section~\ref{sec:upper_bound} reduces maximum flow to transshipment and perturbs the costs to isolate an optimum.
We reconstruct a flow from the candidate support, check feasibility and use a residual search to certify optimality and find a minimum cut. This proves Theorem~\ref{thm:flow_maximum_flow}.

\clearpage
\subsection{Previous Techniques}
\label{sec:flow_previous_techniques}

We first explain how Orlin~\cite{o13} obtained the $O(nm)$ bound for sparse graphs.
Suppose that we have a flow of value $F$ and an $s$-$t$ cut of capacity $F+\Delta$, where $\Delta>0$.
At most $\Delta$ more units of flow can be sent from $s$ to $t$.
The goal of one improvement phase is to find a flow and a cut with residual capacity $\Delta'\le\Delta/(4m)$.
Which arcs do we need to keep in this phase?

Call an arc $a$ \emph{abundant} if its residual capacity $r_a$ is at least $2\Delta$.
Orlin bounds the change of flow on each arc in the phase by $\Delta$.
Thus at the beginning of the next phase we have
\begin{align*}
    r'_a\ge r_a-\Delta\ge\Delta\ge 2\Delta'.
\end{align*}
In particular, an abundant arc remains abundant.
No abundant arc leaves the source side of a cut of residual capacity at most $\Delta$.
Hence all vertices on a directed cycle of abundant arcs lie on the same side of every such cut and can be contracted.

We can also eliminate vertices outside these cycles.
Suppose that the only arcs of positive residual capacity incident to an internal vertex $v$ are $(a,v),(b,v)$ and $(v,w)$, all abundant.
Delete $v$ and introduce two arcs $(a,w)$ and $(b,w)$ of capacity $2\Delta$ each.
Why can the two arcs share $(v,w)$?
Decompose an augmenting flow into simple $s$-$t$ paths after removing cycles.
Each path uses at most one of $(a,w)$ and $(b,w)$ since both enter $w$.
Thus their total flow is at most $\Delta$, and we can send both amounts through $v$.
In general, Orlin introduces a \emph{pseudo-arc} between two retained vertices whenever there is a directed path of abundant arcs from the first to the second.

Now consider a path on which each reverse arc is abundant.
Such a path can cross a cut of residual capacity at most $\Delta$ only from the source side to the sink side, and at most once.
Thus transferring $\alpha$ units of residual capacity from each arc of this path to a single arc joining its endpoints preserves the capacity of every such cut.
After these transfers Orlin discards arcs of small total residual capacity to eliminate more vertices.
Let $R$ and $R_c$ be the maximum flow values in the residual and compact networks, respectively.
Orlin proves that $0\le R-R_c\le\Delta/(8m)$.
Expanding a compact flow of value $F_c\ge R_c-\Delta/(8m)$ leaves a gap of
\begin{align*}
    R-F_c=(R-R_c)+(R_c-F_c)\le\Delta/(8m)+\Delta/(8m)=\Delta/(4m).
\end{align*}
By the max-flow min-cut theorem the new residual graph has a cut of capacity at most $\Delta/(4m)$.

Let $c_i$ count the \emph{critical} vertices, i.e., those retained in the $\Delta_i$-compact network.
The key bound is $\sum_i c_i=O(m)$~\cite[Theorem~2]{o13}.
To see why, consider an internal arc and its reverse.
The sum $U$ of their residual capacities is fixed, and the arc can be of medium capacity only if $\Delta_i/(64m^2)\le U<4\Delta_i$.
Since $\Delta_i$ decreases by a factor of at least $4m$, this happens in only $O(1)$ phases.
The remaining critical vertices have a large imbalance of residual capacities in the directions opposite to abundant arcs and are contracted within $O(1)$ phases.

For $m^{1/3}\le c_i\le m^{9/16}$, the flow computation on the compact network takes $O(c_i^{8/3}\log n)$ time.
Here $c_i^{8/3}=c_i\cdot c_i^{5/3}\le c_i m^{15/16}$.
For larger $c_i$ Orlin uses the residual network, and for smaller $c_i$ he combines several scales.
The latter case occurs $O(m^{2/3})$ times and uses $O(m^{1/3})$ vertices each time.
The flow computations take $O(m^{31/16}\log^2 n)$ time in total.

Where does the factor $n$ arise?
To find the pseudo-arcs, Orlin maintains the transitive closure of the graph of abundant arcs in $O(nm)$ time.
In a compact network on $q$ vertices, cancelling undirected cycles leaves at most $q$ abundant pseudo-arcs carrying flow.
Expanding each one may require tracing a path of $\Theta(n)$ arcs.
Summing over the $O(m)$ retained vertices gives $O(nm)$ time for these expansions.
For $m\le n^{1.06}$, we have $m^{31/16}\log^2 n=O(nm)$.
For larger $m$, the bound of King, Rao and Tarjan~\cite{krt94} gives $O(nm)$ time.

\newpage
\subsection{Our Techniques}
\label{sec:flow_our_techniques}

Consider again the path $a\to v\to w$ in Section~\ref{sec:flow_previous_techniques}.
Changing the flow on $(a,v)$ alone violates flow conservation at $v$.
On a path of $q$ arcs we may have to change all $q$ entries of the flow vector.
In Algorithm~\ref{alg:flow_recover_support} we update one coordinate of an auxiliary vector at a time.
We compute the flow values only after finding a candidate for the positive support.

\paragraph{Recovering the positive support.}
We reduce maximum flow to $\min\{c_0^\top x:Bx=b,\ x\ge0\}$ with incidence matrix $B$ (Lemma~\ref{lem:flow_encoding}).
Discard self-loops. For each remaining arc $a=(v,w)$, create a vertex $q_a$ and two arcs $(v,q_a),(w,q_a)$ carrying $u_a-f_a,f_a$, respectively.
Define $b_{q_a}:=-u_a$ and $b_v:=\sum_{a\text{ out of }v}u_a$ for each original vertex $v$.
Add an arc $(s,t)$ of cost $-1$ and give all other arcs cost zero.
Balance at the original vertices implies that the flow on $(s,t)$ equals the value of $f$.
Thus the capacities appear only in $b$.
Omit isolated vertices other than $s,t$. For the resulting graph $G'=(V',E')$, define $N:=64+|V'|+|E'|$. Then $N=O(m)$.

A simple residual cycle of negative $c_0$-cost has cost at most $-1$ per unit, however small its residual capacity.
We can therefore scale $c_0$ and add small random integer costs while preserving every strict improvement along a cycle.
By Lemma~\ref{lem:flow_isolate}, every optimum for the new costs $c$ is optimal for $c_0$, and with probability at least $15/16$ the new optimum $x^*$ is unique.
Assume uniqueness.
The positive support of $x^*$ is a forest, since on an undirected cycle of positive arcs we could change the flow in either direction.
At a leaf the demand determines the flow on the incident arc.
Given the support, we recover $x^*$ exactly by deleting leaves one by one.

Even on a single arc the positive flow can be arbitrarily small. The reduced costs admit a gap independent of the capacities.
For vertex potentials $y$, define the reduced costs $r:=c-B^\top y$. By Lemma~\ref{lem:flow_margin}, we can choose $y$ such that
\begin{align*}
    r_e=0\quad\text{if }x_e^*>0,\qquad 1/N\le r_e=O(N^3)\quad\text{if }x_e^*=0.
\end{align*}
In Figure~\ref{fig:flow_support_gap}, the reduced costs of $(a,u)$ and $(u,w)$ differ by one even as the flow on $(a,u)$ tends to zero.
We use $r$ only in the analysis.
Let $\widehat N$ and $L_{\mathrm{stop}}$ be the least powers of two at least $N$ and $16\lceil\log N\rceil$, respectively.
Define $\delta:=\widehat N^{-3}$. Initially $z_e=\delta$ for each arc. We do not require $Bz=b$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[mf diagram]
  \path[use as bounding box] (0,-1.70) rectangle (16.15,2.4);
  \node[mf head] at (2.36,2.15) {(a) Reduced costs};
  \node[mf head] at (8.07,2.15) {(b) Growth of $z_e$};
  \node[mf head] at (13.79,2.15) {(c) Recovered flow};

  \begin{scope}[shift={(2.36,0)}]
    \MFDiamond{1.91}{1.29}
    \draw[mf edge] (a) -- node[midway,above left=3pt,mf blue] {$0$} (v);
    \draw[mf edge] (v) -- node[midway,above right=3pt,mf blue] {$0$} (w);
    \draw[mf edge] (a) -- node[midway,below left=3pt,mf blue] {$0$} (u);
    \draw[mf other] (u) -- node[midway,below right=3pt,mf red] {$1$} (w);
  \end{scope}

  \begin{scope}[shift={(5.64,-1.16)},x=1.08cm]
    \coordinate (start) at (0,.23);
    \coordinate (hit) at (4.76,2.40);
    \draw[mf axis] (0,0) -- (0,2.83);
    \draw[mf axis] (0,0) -- (4.91,0);
    \node[below=2pt] at (2.45,0) {Updates};
    \draw[mf guide,line width=.85pt,dash pattern=on 4pt off 2.2pt]
      (0,2.40) -- (4.65,2.40);
    \draw[mf guide,dash pattern=on .6pt off 2.3pt] (0,1.33) -- (4.84,1.33);
    \node[left=3pt] at (0,2.40) {$M$};
    \node[left=3pt] at (0,1.33) {$1$};
    \node[left=3pt] at (start) {$\delta$};

    \draw[draw=Crimson,line width=1.36pt,dash pattern=on 3.6pt off 2.2pt]
      (start) -- (.39,.30) -- (.64,.52) -- (.94,.52) -- (1.33,.85)
      -- (1.51,.81) -- (1.90,1.13) -- (2.21,1.13) -- (2.54,1.36)
      -- (2.93,1.25) -- (3.29,1.38) -- (3.54,1.32) -- (3.82,1.32)
      -- (4.11,1.42) -- (4.42,1.30) -- (4.76,1.30);
    \draw[draw=RoyalBlue,line width=1.5pt]
      (start) -- (.36,.61) -- (.65,.61) -- (1.12,1.10)
      -- (1.32,1.04) -- (1.92,1.63) -- (2.22,1.63) -- (2.60,1.95)
      -- (2.86,1.86) -- (3.23,2.12) -- (3.65,2.12) -- (3.94,2.03) -- (4.16,2.03) -- (hit);
    \node[mf blue] at (1.05,1.89) {$z_{(a,u)}$};
    \node[mf red] at (3.55,.78) {$z_{(u,w)}$};
    \path[draw=DarkSlateGray,fill=SlateGray,line width=.9pt] (start) circle[radius=1.85pt];
    \path[draw=RoyalBlue,fill=RoyalBlue,line width=1.2pt] (hit) circle[radius=2.65pt];
    \node[mf blue,anchor=east] (record) at (4.42,2.72) {Record and contract $(a,u)$};
    \draw[draw=RoyalBlue,line width=.85pt] (record.east) -- (4.48,2.72) -- (4.69,2.49);
  \end{scope}

  \begin{scope}[shift={(13.79,0)}]
    \MFDiamond{1.91}{1.29}
    \draw[mf edge] (a) -- node[midway,above left=3pt,mf blue] {$1$} (v);
    \draw[mf edge] (v) -- node[midway,above right=3pt,mf blue] {$1$} (w);
    \draw[mf edge] (a) -- node[midway,below left=3pt,mf blue] {$\varepsilon$} (u);
    \draw[mf other,draw=SlateGray,line width=.84pt] (u) -- node[midway,below right=3pt,text=DarkSlateGray] {$0$} (w);
  \end{scope}
\end{tikzpicture}
\caption{Recovering the positive support.
The demands are $b_a=1+\varepsilon$, $b_v=0$, $b_u=-\varepsilon$ and $b_w=-1$ for any $\varepsilon>0$.
(a) With $y=0$, we have $r=c$.
(b) The curves sketch how two coordinates can change from their common starting value $\delta$.
For $z_e\ge\delta$, the term $r_e z_e-\ln z_e$ decreases with $z_e$ on $(a,u)$ and is minimized at $1$ on $(u,w)$.
We record and contract $e$ when $z_e\ge M$.
(c) Once we have recorded the three solid arcs, the demands give $x^*_{(a,u)}=\varepsilon$ and $x^*_{(u,w)}=0$.}
\label{fig:flow_support_gap}
\end{figure}

For $z_e\ge\delta$, the contribution of $e$ to our potential, up to an additive constant, is $r_e z_e-\ln(z_e/\delta)$.
Below $\delta$ we replace $-\ln(z_e/\delta)$ by $\delta/z_e-1$.
If $x_e^*>0$, the contribution decreases as $z_e$ increases.
If $x_e^*=0$, the minimum occurs at $1/r_e$ for $r_e\le 1/\delta$ and at $\sqrt{\delta/r_e}$ for $r_e>1/\delta$. In either case the minimizer is at most $N$.
Define $M:=\widehat N^2 L_{\mathrm{stop}}$. We record and contract $e$ when $z_e$ reaches $M$.
We add the demands of its endpoints and adjust the costs so that a correct contraction preserves all surviving reduced costs (Lemma~\ref{lem:flow_contract}).
Once every aggregate demand is zero, the remaining optimum is a circulation on a forest and hence zero.

\paragraph{Finding a direction.}
How can we decrease the potential without knowing $r$?
Assume all contractions so far are correct.
Let $x$ be the projection of $x^*$ on the current graph with incidence matrix $B'$, demand $b'\ne0$ and costs $c'$.
For $z_e\ge\delta$ we round $1/z_e$ to the nearest multiple of $\widehat N^{-3}$ to obtain $l_e$. Below $\delta$ we round $\delta/z_e^2$ on the same grid.
Up to rounding, the gradient of the potential is $r-l$ (Lemma~\ref{lem:flow_potential}).
Define $L(f):=\sum_e l_e|f_e|$ and $g:=c'-l$.
Since $c'-r$ is a difference of vertex potentials, every circulation $h$ satisfies $(r-l)^\top h=g^\top h$.

Let $A,K$ be the approximation factors for routing and circulation, respectively, and define $\tau:=2/A$.
In the ideal experiment, \textsc{DynamicCirculation} (Theorem~\ref{thm:flow_circulation}) either samples a circulation $h$ with positive mass $D\ge L(h)$ and $g^\top h\le-\tau D/K$ or certifies that $|g^\top h|\le\tau L(h)$ for every circulation $h$.
In the first case define $f:=h$.
In the second case we query \textsc{DynamicRouting} to sample a signed flow $p$ with $B'p=b'$ and $L(p)\le D\le(A/8)L(x)$ (Lemma~\ref{lem:flow_routing}).
Since $p-x$ is a circulation and $r^\top x=0$, the certificate gives
\begin{equation*}
    (r-l)^\top p=-L(x)+g^\top(p-x)\le-L(x)+\tau(L(p)+L(x))\le-4D/A.
\end{equation*}
Define $f:=p$ in this case. Either choice gives $(r-l)^\top f\le-2D/(AK)$ (Lemma~\ref{lem:flow_descent}).
Figure~\ref{fig:flow_descent_cases} illustrates both choices of $f$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[mf diagram]
  \path[use as bounding box] (0,-1.57) rectangle (16.15,2.5);
  \node[mf head] at (3.91,2.24) {(a) An improving circulation};
  \node[mf head] at (12.24,2.24) {(b) Routing after a certificate};
  \draw[mf rule] (8.075,2.38) -- (8.075,-1.50);

  \begin{scope}[shift={(3.91,.12)}]
    \MFDiamond{2.55}{1.29}
    \draw[mf edge] (a) -- node[midway,above left=3pt,mf blue] {$+1$} (v);
    \draw[mf edge] (v) -- node[midway,above right=3pt,mf blue] {$+1$} (w);
    \draw[mf other] (w) -- node[midway,below right=3pt,mf red] {$-1$} (u);
    \draw[mf other] (u) -- node[midway,below left=3pt,mf red] {$-1$} (a);
    \node at (0,0) {$B'h=0$};
  \end{scope}
  \begin{scope}[shift={(12.24,.12)}]
    \MFDiamond{2.55}{1.29}
    \draw[mf edge] (a) -- node[midway,above left=3pt,mf blue] {$x$} (v);
    \draw[mf edge] (v) -- node[midway,above right=3pt,mf blue] {$x$} (w);
    \draw[mf other] (a) -- node[midway,below left=3pt,mf red] {$p$} (u);
    \draw[mf other] (u) -- node[midway,below right=3pt,mf red] {$p$} (w);
    \node at (0,0) {$B'(p-x)=0$};
  \end{scope}
\end{tikzpicture}
\caption{Two ways to obtain a descent direction.
The panels use the graph of Figure~\ref{fig:flow_support_gap} with different arc lengths.
(a) We take $f=h$, where $g^\top h\le-\tau D/K$. The circulation $h$ follows the upper path from $a$ to $w$ and the lower path backward.
(b) We take $f=p$. The arrows show how $x$ and $p$ route one unit from $a$ to $w$. Both also send $\varepsilon$ units from $a$ to $u$.
In this example $p-x=-h$ is a circulation, so the certificate gives $|g^\top(p-x)|\le\tau L(p-x)$.
Both choices satisfy $(r-l)^\top f\le-2D/(AK)$.}
\label{fig:flow_descent_cases}
\end{figure}

\paragraph{Updating one coordinate.}
Suppose $f$ sends one unit along a directed path of $q$ arcs of length one.
Choosing one arc uniformly and adding $\eta$ to its coordinate changes $z$ by $\eta f/q$ in expectation.
In general, a sample $X$ of $f$ with mass $D$ satisfies $\Pr[X=(e,+1)]-\Pr[X=(e,-1)]=l_e f_e/D$.
On $(e,\sigma)$ we add $\sigma\eta/l_e$ to $z_e$, and on $\bot$ we do nothing.
Before rounding we have
\begin{align*}
    \mathbb E[\Delta z_e]=\frac{\eta}{l_e}(\Pr[X=(e,+1)]-\Pr[X=(e,-1)])=\frac{\eta f_e}{D}.
\end{align*}
Thus $(r-l)^\top\mathbb E[\Delta z]\le-2\eta/(AK)$.
For $\eta=1/(AK)$ the quadratic error is at most $(1+o(1))\eta^2$, so the potential decreases by $\Omega(1/(A^2K^2))$ in expectation even after rounding (Lemma~\ref{lem:flow_sample}).
The initial potential is at most $(5\ln 2+o(1))N\log N$.
Contracting an arc outside the support would require $r_e z_e\ge M/N\ge\widehat N L_{\mathrm{stop}}$.
Define the lower stopping threshold $z_{\min}:=\delta/(\widehat N L_{\mathrm{stop}})$. If $z_e\le z_{\min}$, the contribution of $e$ is at least $\widehat N L_{\mathrm{stop}}-1$.
Stopping at either event and summing the expected decreases shows that $J=O(NA^2K^2\log N)$ iterations suffice to recover the support with probability at least $3/4$ (Lemma~\ref{lem:flow_progress}).

\paragraph{Sampling without expanding a path.}
An edge $a$ of the terminal graph in Section~\ref{sec:flow_parameters} represents a walk of length at most $l_a$.
Given a sample of $a$, we return each traversal of an edge $e$ with probability $l_e/l_a$ and $\bot$ with the remaining probability.
If $a$ carries $p_a$ units of flow, a forward traversal contributes
\begin{align*}
    \frac{l_a p_a}{D}\cdot\frac{l_e}{l_a}=\frac{l_e p_a}{D}
\end{align*}
to the difference of probabilities above. A backward traversal gives the opposite sign.
Thus the sampling law is preserved even if several walks use $e$ in opposite directions.
We need only one traversal per level, which we sample using the decremental neighborhood covers of Section~\ref{sec:flow_covers}.
Figure~\ref{fig:flow_signed_walk} shows how the traversal direction determines the sign of the update.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[mf diagram]
  \path[use as bounding box] (0,-2.45) rectangle (16.15,1.94);
  \node[mf vertex] (s) at (3.0,0) {$s$};
  \node[mf vertex] (v) at (5.6,0) {$v$};
  \node[mf vertex] (w) at (10.8,0) {$w$};
  \node[mf vertex] (t) at (13.4,0) {$t$};
  \draw[draw=black,line width=1.05pt,-{Stealth[length=2.6mm,width=2mm]}]
    (s.north) .. controls (4.4,2.37) and (12.0,2.37) .. (t.north);

  \draw[mf edge] (s) -- node[midway,above=4pt,mf blue] {$(e_1,+1)$} (v);
  \draw[mf other] (w) -- node[midway,above=4pt,mf red] {$(e_2,-1)$} (v);
  \draw[mf edge] (w) -- node[midway,above=4pt,mf blue] {$(e_3,+1)$} (t);
  \node[text=DarkSlateGray] at (14.70,.31) {$\bot$};
  \node[anchor=west,mf tag] at (.10,.31) {Outcome};
  \foreach \x in {3,5.6,10.8,13.4,16} {
    \draw[mf guide] (\x,-.43) -- (\x,-.91);
  }
  \node[anchor=west,mf tag] at (.10,-.63) {Length};
  \node[anchor=west,mf tag] at (.10,-1.37) {Probability};
  \node[anchor=west,mf tag] at (.10,-2.16) {Update};
  \foreach \x/\val in {4.3/1,8.2/2,12.1/1}{
    \node at (\x,-.63) {$\val$};
  }
  \node[text=DarkSlateGray] at (14.7,-.63) {$1$ (unused)};
  \foreach \lo/\hi/\tone/\ink/\num in {
      3/5.6/RoyalBlue/Navy/1,5.6/10.8/Crimson/Maroon/2,
      10.8/13.4/RoyalBlue/Navy/1,13.4/16/SlateGray/DarkSlateGray/1}{
    \path[fill=\tone,draw=\tone,line width=.7pt]
      (\lo,-.94) rectangle (\hi,-1.80);
    \node[text=\ink] at ({(\lo+\hi)/2},-1.37) {$\num/5$};
  }
  \node[mf blue] at (4.3,-2.16) {$+\eta$};
  \node[mf red] at (8.2,-2.16) {$-\eta/2$};
  \node[mf blue] at (12.1,-2.16) {$+\eta$};
  \node[text=DarkSlateGray] at (14.7,-2.16) {$0$};
\end{tikzpicture}
\caption{Sampling one traversal of a walk.
The terminal edge $a$ (curved arrow) carries one unit of flow and represents the walk $s\to v\to w\to t$.
Here $l_a=D=5$.
The straight arrows give the reference orientations.
The walk traverses $e_2$ backward, so sampling $e_2$ decreases $z_{e_2}$ by $\eta/2$.
The unused unit of length gives $\Pr[X=\bot]=1/5$.
Before rounding, $\mathbb E[\Delta z]=\frac{\eta}{5}(1,-1,1)=\frac{\eta}{D}f$.}
\label{fig:flow_signed_walk}
\end{figure}

For routing, we maintain a partial routing $q$ and recurse on the residual demand $b'-B'q$ supported on the terminals (Lemma~\ref{lem:flow_stop}). Figure~\ref{fig:flow_terminal_residual} illustrates this step.
For circulation, we either find an improving circulation locally or recurse on a smaller graph with bounded cost error in projection and lifting (Lemmas~\ref{lem:flow_detect}, \ref{lem:flow_quiet} and~\ref{lem:circulation_lift}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[mf diagram]
  \path[use as bounding box] (0,-3.30) rectangle (16.15,1.90);
  \node[mf head] at (8.075,1.35) {(a) Partial routing $q$};
  \node[mf terminal] (s) at (3.50,0) {$s$};
  \node[mf vertex] (v) at (6.55,0) {$v$};
  \node[mf vertex] (w) at (9.60,0) {$w$};
  \node[mf terminal] (t) at (12.65,0) {$t$};
  \node[mf supply] (x) at (.78,1.30) {$+3$};
  \node[mf sink] (y) at (.78,-1.30) {$-2$};
  \node[mf supply] (z) at (15.37,1.30) {$+2$};
  \node[mf sink] (u) at (15.37,-1.30) {$-3$};
  \draw[mf edge] (x) -- node[above=4pt,text=Navy] {$3$} (s);
  \draw[mf edge,draw=Crimson] (s) -- node[below=4pt,text=Maroon] {$2$} (y);
  \draw[mf edge] (z) -- node[above=4pt,text=Navy] {$2$} (t);
  \draw[mf edge,draw=Crimson] (t) -- node[below=4pt,text=Maroon] {$3$} (u);
  \foreach \source/\dest in {s/v,v/w,w/t}{
    \draw[draw=SlateGray,line width=.95pt] (\source) -- node[above=3pt,text=DarkSlateGray] {$0$} (\dest);
  }
  \node[mf head] at (8.075,-1.40) {(b) Routing the residual demand};
  \node[mf terminal] (cs) at (3.50,-2.72) {$s$};
  \node[mf terminal] (ct) at (12.65,-2.72) {$t$};
  \draw[mf guide arrow] (s) -- (cs);
  \draw[mf guide arrow] (t) -- (ct);
  \node[left=5pt] at (cs.west) {$3-2=\textcolor{Navy}{+1}$};
  \node[right=5pt] at (ct.east) {$2-3=\textcolor{Maroon}{-1}$};
  \draw[mf edge,draw=Teal,line width=1.55pt] (cs) -- node[above=4pt,text=DarkSlateGray] {$p_a=1$} (ct);
\end{tikzpicture}
\caption{Routing through two terminals.
(a) Only the leaves have nonzero demand. After the partial routing $q$, $s$ has one unit left and $t$ needs one.
(b) The recursive call routes $b'-B'q=\mathbf e_s-\mathbf e_t$ on edge $a$ of Figure~\ref{fig:flow_signed_walk}.
Lifting this unit along $s\to v\to w\to t$ completes the routing.}
\label{fig:flow_terminal_residual}
\end{figure}

\paragraph{Running time.}
Define $k:=2^{L_3}$, where $L_3=\Theta(\sqrt{\log N\log\log N})$.
At size $s>k^2$ we rebuild after $\lceil s/k\rceil$ graph edits.
Each block creates one child of size at most $Ws/k$ for $W=(\log N)^{O(1)}$.
Over $u$ edits there are at most $1+ku/s$ blocks, so the sum of the child sizes is at most $(1+ku/s)Ws/k=W(s/k+u)$.
The children also receive only $O(W(s/k+u))$ edits in total (Lemma~\ref{lem:flow_instance}).
Since $W\le\sqrt{k}$ for large $N$, the depth is $O(\log N/\log k)$. The polylogarithmic factors over all levels give
\begin{align*}
    (\log N)^{O(\log N/\log k)}=2^{O(\log N\log\log N/L_3)}=2^{O(L_3)}.
\end{align*}
Hence $A,K\le 2^{O(L_3)}$ and $J\le N2^{O(L_3)}$ (Lemmas~\ref{lem:flow_losses} and~\ref{lem:flow_iteration_budget}).
Each iteration makes at most two queries and changes at most one length and one cost apart from contractions.
Moving the smaller side in each contraction at least doubles the component weight of every moved incidence, giving $O(N\log N)$ additional edits (Lemma~\ref{lem:flow_contraction_work}).
Thus we pay for one sample even when the path has $\Theta(n)$ arcs.
By Lemma~\ref{lem:flow_queries}, initialization costs $N2^{O(L_3)}$ in expectation and each edit or query costs $2^{O(L_3)}=N^{o(1)}$ in amortized expected time.

After leaf elimination, Algorithm~\ref{alg:flow_maximum_flow} verifies feasibility and checks that the vertices reachable from $s$ in the residual graph exclude $t$, giving a minimum cut.
Each trial succeeds with probability at least $1/2$ (Lemma~\ref{lem:flow_implementation}).
Including the vertex scan and restarts, the expected work is
\begin{align*}
    O(n)+(N+J+N\log N)2^{O(L_3)}=O(n)+m2^{O(\sqrt{\log m\log\log m})}=O(n)+m^{1+o(1)}.
\end{align*}

\newpage
\section{Preliminaries}
\label{sec:flow_shared}

Fix a reference orientation for each edge of $G=(V,E)$, using the given orientation if $G$ is directed.
Let $B\in\R^{V\times E}$ be the incidence matrix with $+1$ at the tail, $-1$ at the head and a zero column for each loop.
For $l\in\R_{>0}^E$ and $f\in\R^E$, define $L(f):=\sum_{e\in E}l_e|f_e|$.
We call $f$ a circulation if $Bf=0$.

Throughout the paper, $\log$ denotes the logarithm to base two.

Next, we define three scale parameters that we will use to bound the recursion depth and the work at each level.

\begin{definition}[Scale parameters]
\label{def:flow_scales}
For a size parameter $N\ge 2$, define
\begin{align*}
    L_1:=2\lceil\log N\rceil,\qquad
    L_2:=\lceil\log L_1\rceil,\qquad
    L_3:=\lceil\sqrt{L_1L_2}\rceil.
\end{align*}
We keep these parameters fixed throughout the recursion.
\end{definition}

We design several data structures and present them in the format used by Cohen, Lee, and Song~\cite{cls19} and Song~\cite{son19,s26a,s26b}.

\subsection{Tools from previous work}
\label{sec:tools_previous_work}

We first recall the definition of a weak neighborhood cover.
The distance bound within each cluster is measured in the full graph.

\begin{definition}[Weak neighborhood cover, Chuzhoy~\cite{c21}]
\label{def:decremental_cover}
Let $G$ be an undirected graph with positive edge lengths, let $S\subseteq V(G)$ and let $0\le R\le D$.
A weak $(R,D)$-neighborhood cover of $S$ is a family of induced subgraphs of $G$, called clusters, satisfying the following conditions.
\begin{enumerate}[label=(\alph*)]
    \item For each $v\in S$, some cluster contains every vertex at distance at most $R$ from $v$ in $G$.
    \item For each cluster $C$ and all $u,v\in S\cap V(C)$, we have $\operatorname{dist}_G(u,v)\le D$.
\end{enumerate}
\end{definition}

We next specify the updates under which we maintain the cover.
In addition to deletions, we allow vertices on one side of a bipartite graph to split.

\begin{definition}[Graph updates, Chuzhoy~\cite{c21}]
\label{def:cover_updates}
Let $G$ be a bipartite graph with positive integer edge lengths, regular vertices on one side and supernodes on the other.
An update deletes an edge, deletes an isolated vertex or splits a supernode.
To split a supernode $x$, choose a nonempty set of edges incident to $x$ and add a new supernode $y$.
For each chosen edge $(x,v)$, add an edge $(y,v)$ of the same length and retain $(x,v)$.
\end{definition}

\subsection{Length scales and signed sampling}
\label{sec:flow_sampling}

We first specify the range of edge lengths at each depth and bound the number of bits needed to store them.

\begin{lemma}
\label{lem:flow_scales}
Let $N$ be an upper bound on the total number of vertex slots and live edges at the root.
Define $\widehat N:=2^{\lceil\log N\rceil}$, $\Lambda:=\lceil L_1/L_3\rceil$ and $\overline d:=\Lambda$.
We plan for at most $\overline d$ reductions. Define $R_0:=\widehat N^{-3}$ and $U_i:=\widehat N^{6+2i}$ for $0\le i\le\overline d$. At depth $i$, use an undirected graph $G$ with a reference orientation and lengths satisfying
\begin{align*}
    R_0\le l_e\le U_i,\qquad
    \widehat N^3 l_e\in\mathbb Z.
\end{align*}
Then $U_i/R_0=N^{O(1+\Lambda)}$, the lengths have $O(L_1(1+\Lambda))$ bits, $L_3=\Theta(\sqrt{L_1L_2})$, $\Lambda L_2=O(L_3)$ and $\Lambda=o(L_3)$.
\end{lemma}
\begin{proof}
Since $N\le\widehat N<2N$ and $i\le\Lambda$, we have
\begin{equation*}
    \frac{U_i}{R_0}=\widehat N^{9+2i}=N^{O(1+\Lambda)}.
\end{equation*}
The common denominator $\widehat N^3$ uses $O(L_1)$ bits. The integer $\widehat N^3 l_e$ is at most $\widehat N^{9+2i}$, so it uses $O(L_1(1+i))$ bits.

The estimate for $L_3$ follows by rounding up $\sqrt{L_1L_2}$.
We have
\begin{equation*}
    \Lambda L_2\le L_1 L_2/L_3+L_2\le L_3+L_2=O(L_3),
\end{equation*}
where the first step follows from $\Lambda=\lceil L_1/L_3\rceil$, the second step follows from $L_1L_2\le L_3^2$, and the last step follows from $L_2\le L_3$.
Dividing by $L_2$ gives $\Lambda=o(L_3)$ since $L_2\to\infty$.
\end{proof}

We next define what it means to sample a flow and determine the minimum mass required for such a sample.

\begin{lemma}
\label{lem:flow_sampling}
Let $G=(V,E)$ have lengths $l\in\R_{>0}^E$ and let $f\in\R^E$.
A sample of $f$ with mass $D>0$ is a random variable $X$ with values in $(E\times\{-1,1\})\cup\{\bot\}$ such that, for every $e\in E$,
\begin{align}
    \label{eq:flow_sampling}
    \Pr[X=(e,+1)]-\Pr[X=(e,-1)]=\frac{l_e f_e}{D}.
\end{align}
Conditioned on the state just before the draw, the vector, the mass and the sampling law are fixed.
For $D>0$ such a law exists if and only if $L(f)\le D$.
Only for $f=0$ do we also allow mass zero, in which case the outcome is $\bot$.
\end{lemma}
\begin{proof}
Define $p_e^\pm:=\Pr[X=(e,\pm1)]$.
We have
\begin{equation*}
    \frac{L(f)}{D}=\sum_{e\in E}|p_e^+-p_e^-|
    \le\sum_{e\in E}(p_e^++p_e^-)=\Pr[X\ne\bot]\le1,
\end{equation*}
where the first step follows from summing the absolute values in Eq.~\eqref{eq:flow_sampling}, the second step follows from the triangle inequality, the third step follows from disjointness of the signed outcomes, and the last step follows from $\Pr[X=\bot]\ge0$.
Hence $L(f)\le D$.

Conversely, for each nonzero $f_e$, assign probability $l_e|f_e|/D$ to $(e,\operatorname{sign}(f_e))$ and the remaining probability to $\bot$.
This gives Eq.~\eqref{eq:flow_sampling} on every edge.
\end{proof}

We now show how to use fair bits to make the weighted binary choices needed for exact sampling.

\begin{lemma}
\label{lem:flow_bits}
Each binary choice with nonnegative real weights of positive sum can be sampled exactly with at most two expected fair bits and constant expected arithmetic work.
For rational weights each intermediate encoding length is polynomial in the encoding lengths of the weights.
\end{lemma}
\begin{proof}
Let the probability of the first outcome be $a/b$ with $0\le a\le b$ and $b>0$. Handle the two endpoints directly.
Define $d:={\mathbf 1}_{2a\ge b}$ and draw a fresh bit $X$.
Accept if $X<d$, reject if $X>d$, and otherwise replace $a$ by $2a-db$ and repeat.
The digit $d$ is the next binary digit of the threshold. Thus we compare a uniform binary expansion to $a/b$.
Conditional on every prefix of equal digits, the chance to continue is at most $1/2$.
Let $T$ be the number of bits drawn.
We have
\begin{equation*}
    \E[T]=\sum_{j\ge0}\Pr[T>j]\le\sum_{j\ge0}2^{-j}=2,
\end{equation*}
where the first step follows from the tail sum formula, the second step follows by multiplying the conditional continuation bounds for $j$ rounds, and the last step follows from the geometric series.

The remainder stays in $[0,b]$ on the original common denominator, and we keep neither the prefix nor a counter.
A balanced tree of weight sums therefore implements a draw among $q$ entries in $O(\log(q+1))$ expected work.
At each node use its left weight and total weight. Zero-weight subtrees are skipped.
\end{proof}

\subsection{Construction of the linear routing map}
\label{sec:flow_signed_routing}

To construct the routing map, we first show how to assign nearby vertices similar distributions over parts at a single scale.

\begin{lemma}
\label{lem:flow_covers}
At any radius $R>0$ on a fixed undirected graph with positive edge lengths and size $s\le N^{O(1)}$, one can
construct $O(\log N)$ partitions in expected $s\log^{O(1)}N$ work.
Every part has a rooted tree inside it of radius at most $C R\log N$.
Each vertex $v$ has a probability vector $a(v)$ supported on parts in which $v$ has distance greater than $R/2$ to the complement,
with
\begin{align*}
 \|a(v)-a(w)\|_1\le C(\log N)\operatorname{dist}(v,w)/R
\end{align*}
in each connected component, for a constant $C$ depending only on the fixed exponent in the size bound.
\end{lemma}
\begin{proof}
For a partition give each vertex an independent geometric integer $j$
with $\Pr[j=h]=2^{-h-1}$ for $h\ge0$. Assign $v$ to the center $u$
maximizing $j_uR-\operatorname{dist}(u,v)$, breaking ties by center index. Shortest
paths to the winning center stay in its part by the triangle inequality
and consistent ties. A simultaneous shortest path search from the centers constructs their trees, using initial distances $(\max j-j_u)R$ and ordering equal keys by center index.
A binary heap performs one extraction per vertex and at most two relaxations per edge in $O(s\log(s+1))$ time.

For fixed $v$, increasing only its winning center's integer by two is
an injection on configurations, since the winner is recoverable. Its
image has one fourth of the probability and has winning margin at least
$2R$. Hence with probability at least $1/4$ the distance from $v$ to the
outside of its part is at least $R$. Take a sufficiently large constant
times $\log N$ independent partitions. Reject the batch if any integer
exceeds $C\log N$ or some vertex lacks this protection. A union bound
gives constant success probability. Integers may be generated with early
rejection at the bound. Distances to the outside are obtained by shortest
path searches within parts initialized at boundary vertices with the
length of a shortest outgoing edge. For each part take the positive part of twice the distance to the complement minus $R$, clipped above at $R$ and zero outside.
Use $R$ for an infinite distance. Normalize the vector of these values at $v$ by their sum, which is at least $R$.
Write $d(v)$ for the vector before normalization and $t$ for the number of partitions.
We have
\begin{equation*}
    \|d(v)-d(w)\|_1\le 2t\cdot 2\operatorname{dist}(v,w)
    \le (C/2)(\log N)\operatorname{dist}(v,w),
\end{equation*}
where the first step follows because at most two entries per partition contribute and each is $2$-Lipschitz.
The second step follows from $t=O(\log N)$ by taking $C$ sufficiently large.

Define $s_v:=\|d(v)\|_1$ and $s_w:=\|d(w)\|_1$.
We have
\begin{equation*}
    \begin{aligned}
        \|a(v)-a(w)\|_1 &\le \frac{\|d(v)-d(w)\|_1+|s_v-s_w|}{s_v} \le \frac{2\|d(v)-d(w)\|_1}{s_v}\\
        &\le \frac{2\|d(v)-d(w)\|_1}{R} \le \frac{C\log N}{R}\operatorname{dist}(v,w),
    \end{aligned}
\end{equation*}
where the first step follows from the triangle inequality with intermediate vector $d(w)/s_v$.
The second step follows from the reverse triangle inequality, the third step follows from $s_v\ge R$, and the last step follows from the bound on $\|d(v)-d(w)\|_1$.
\end{proof}

We next show how to split a weight across scales so that each piece varies continuously with the weight and at most two pieces are positive.

\begin{lemma}
\label{lem:flow_shift}
Let $L_1,L_2$ be as in Definition~\ref{def:flow_scales}.
Define
\begin{align*}
    M:=2^{16L_2},\qquad D_*:=2^{30L_2},\qquad Q_0:=2^{200L_2}.
\end{align*}
Fix $2\le b\le L_1^3+1$.
There are random functions $f_a$ for $0\le a<b$ of $w\in[0,1]$ with the following properties.
\begin{enumerate}[label=(\alph*)]
    \item Each $f_a$ is nonnegative and $4M$-Lipschitz, and $\sum_{a=0}^{b-1} f_a(w)=w$.
    For every $a$ we have $f_a(w)\le 2D_* Q_0^{a+1-b}$.
    If $a\ge1$ and $f_a(w)>0$, then $w\ge D_* Q_0^{a-b}$.
    \item For any fixed $w$, at most two entries are positive. The probability that two are positive is at most $1/M$.
\end{enumerate}
One evaluation uses $L_1^{O(1)}$ arithmetic operations and fair bits, with piecewise affine functions whose coefficients are dyadic numbers of $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
{\bf Proof of Part (a).}
Define $F_0(w):=w$ and $F_b(w):=0$.
For $0<a<b$, define $t_a:=D_* Q_0^{a-b}$ and draw an integer $j_a$ uniformly from $\{M,\ldots,2M-1\}$.
The draws are independent.
Define $F_a(w):=0$ for $w\le j_a t_a/M$ and $F_a(w):=w$ for $w\ge(j_a+1)t_a/M$. Interpolate linearly on the remaining interval.
Its slope there is $j_a+1\le2M$.
The intervals $[t_a,2t_a]$ are disjoint and in increasing order.
Define $f_a:=F_a-F_{a+1}$. Since $F_a(w)\ge F_{a+1}(w)$, each $f_a$ is nonnegative.
Each $f_a$ is $4M$-Lipschitz since both terms are $2M$-Lipschitz.
We have
\begin{equation*}
    \sum_{a=0}^{b-1}f_a(w)=F_0(w)-F_b(w)=w,
\end{equation*}
where the first step follows by telescoping and the second step follows from the definitions of $F_0$ and $F_b$.

For $a<b-1$ a positive difference requires $w<2t_{a+1}$ and for $a=b-1$ the upper bound follows from $w\le1$.
The lower bound on $w$ follows from $F_a(w)>0$ for $a\ge1$.

{\bf Proof of Part (b).}
For any $w$ at most one $F_a(w)$ can be strictly between zero and $w$.
This happens only when $w$ lies in the interior of the selected subinterval of $[t_a,2t_a]$, which has probability at most $1/M$.
Only the two adjacent differences can then be positive.
The bounds on evaluation follow from the explicit slopes, $b\le L_1^3+1$ and $\log Q_0=200L_2$.
\end{proof}

We now use the splitting rule of Lemma~\ref{lem:flow_shift} to combine the partitions of Lemma~\ref{lem:flow_covers} into a forest.
The starting position of a route determines its entire path through the forest.

\begin{lemma}
\label{lem:flow_intervals}
Let $M,D_*,Q_0$ be defined in Lemma~\ref{lem:flow_shift}.
Let $\overline d,R_0,U_i$ be defined in Lemma~\ref{lem:flow_scales} and fix a depth $0\le i\le\overline d$.
Define $R_a:=R_0Q_0^a$ for $a\ge1$ up to the first index $h$ for which $R_h>NU_i$.
Define $R_{h+1}:=Q_0R_h$.
There is a forest of positions in layers $1,\ldots,h+1$ with one final root in layer $h+1$ per component.
Each other position is a part of a partition at its layer together with a particular parent position at a higher layer.
Identical parts with different parents give distinct positions.
Each vertex $v$ has a probability distribution on routes obtained by entering one position and then following parents.
Write $w_\sigma(v)$ for the probability of visiting position $\sigma$.
The following hold for sufficiently large $L_1$.
\begin{enumerate}[label=(\alph*)]
    \item Each part at layer $a$ has a tree of radius $CL_1R_a$ about its root.
    If a route from $v$ visits this part then the part contains $v$ and the root of the preceding position, if any.
    Before copying there are $O(L_1)$ trees per edge per layer.
    \item Each input has at most $L_1^{O(1)}$ routes.
    Each part has at most $L_1^{O(1)}$ positions over all inputs.
    \item For a position $\sigma$ at layer $a$ with parent at layer $b$ and vertices $v,x$ of the same component,
    \begin{align}
        \label{eq:flow_interval_tail}
        |w_\sigma(v)-w_\sigma(x)|\le L_1^{O(1)}\operatorname{dist}(v,x)/R_b .
    \end{align}
\end{enumerate}
The forest and the route probabilities can be constructed in $sL_1^{O(1)}$ expected work.
The probability coefficients have $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
We have
\begin{equation*}
    h\le 1+\frac{\log(NU_i/R_0)}{\log Q_0}
    =O(L_1(1+\Lambda)/L_2)\le L_1^3,
\end{equation*}
where the first step follows from $R_{h-1}\le NU_i$.
The second step follows from the ratio bound in Lemma~\ref{lem:flow_scales} with $\log Q_0=200L_2$, and the last step follows from $\Lambda\le L_1$ for sufficiently large $L_1$.

Fix the partitions of Lemma~\ref{lem:flow_covers} at every radius.
At a layer $a$ order the $k_a=O(L_1)$ partitions.
For each vertex $v$ divide $[0,1)$ into consecutive intervals with lengths given by the probabilities of its parts in these partitions, in order.
Parts of different partitions have distinct names, even when they are equal as sets.

For the analysis allow all possible finite sequences of parts in strictly increasing layers ending at the component root.
A position is such a sequence and its parent drops the first part.
Use the following construction from the component root downwards, beginning with mass one there for each input in its component.
At every position $\pi$ of layer $b$ use independent functions of Lemma~\ref{lem:flow_shift}, common to all inputs.
For $b=1$, define $f_0(w):=w$.
For an input $v$, define $w:=w_\pi(v)$.
The mass $f_0(w)$ selects the route beginning at $\pi$.
For every $1\le a<b$ select a uniform one of the $M$ equal subintervals of $[0,1)$, independently for each $\pi,a$ and independently of the functions.
For a part $A$ at layer $a$ write $c_{\pi,a,A}(v)$ for $M$ times the length of the intersection of this subinterval with the interval of $A$ at $v$, using zero when $v\notin A$.
For the child $\sigma$ obtained by prepending $A$, define its mass by
\begin{align}
    \label{eq:flow_child_mass}
    w_\sigma(v):=f_a(w_\pi(v))c_{\pi,a,A}(v).
\end{align}
Only positive masses need be stored.
For each $\pi,a,v$ these coefficients sum to one over $A$.
Consequently the total probability assigned to starting positions is one, and their routes have the indicated visit probabilities.

{\bf Proof of Part (a).}
Every part with positive mass contains the radius-$R_a/2$ ball about its input by Lemma~\ref{lem:flow_covers}.
An earlier selected root is at distance at most $CL_1R_{a-1}$ from the same input by the tree radius bound.
This is less than $R_a/2$ since $Q_0>2CL_1$.
At the final layer use one shortest path tree per component.
The trees in each partition are disjoint.

{\bf Proof of Part (b).}
For a fixed input process its positive positions from higher to lower layers, ordering positions of equal layer by their names.
Conditional on the previous expansions for this input, a position uses fresh random choices.
The probability of two positive scale masses is at most $1/M$.
For any one selected positive scale, the chance that its subinterval contains an interval boundary in its interior is at most $k_a/M$.
Thus the conditional probability of more than one continuation downwards, counting a route starting here as a leaf, is at most $L_1^{-13}$.
There are at most $C'L_1$ children including leaves and depth at most $L_1^3+2$.
If the first $L_1^{10}$ expanded positions exist, at least $L_1^5$ of them must branch for sufficiently large $L_1$.
Indeed with fewer branches the number of positions per layer is at most $1+C'L_1^6$, by following the live branches of this single input.
Let $\mathcal E$ be the event that this input reaches the cap.
We have
\begin{equation*}
    \Pr[\mathcal E]\le\binom{L_1^{10}}{L_1^5}L_1^{-13L_1^5}
    \le L_1^{10L_1^5}L_1^{-13L_1^5}=L_1^{-3L_1^5},
\end{equation*}
where the first step follows by a union bound over the branching indices. For each prescribed set of indices, condition successively on earlier expansions, counting a missing index as no branch.
The second step follows from $\binom{n}{r}\le n^r$ and the last step follows from simple algebra.

Take a union bound over the at most $2^{L_1}$ inputs and redraw the choices on reaching the cap for any input.
They can be generated on first use in a dictionary indexed by the position and layer.
The argument for each single input concerns its marginal in the full product of choices, so it does not require independence across inputs.

To bound the number of positions at a part we first prove a uniform continuity estimate, for every realization of the choices.
Define $d:=\operatorname{dist}(v,x)$. By Lemma~\ref{lem:flow_covers}, the interval endpoints at layer $a$ change by at most $CL_1 d/R_a$.
We have
\begin{equation*}
    |c_{\pi,a,A}(v)-c_{\pi,a,A}(x)|\le C_1ML_1 d/R_a,
\end{equation*}
since the intersection length changes by at most the sum of the two endpoint displacements, and $c_{\pi,a,A}$ scales this length by $M$.
If only one vertex belongs to $A$, use the bound on its probability in the coordinate of $A$ in Lemma~\ref{lem:flow_covers}.

We prove $|w_\sigma(v)-w_\sigma(x)|\le L_1^{21}d/R_a$ by downward induction on the layer $a$.
At the final root both masses are one.
For a parent $\pi$ at layer $b>a$, define $c_y:=c_{\pi,a,A}(y)$ and $f_y:=f_a(w_\pi(y))$ for $y\in\{v,x\}$.
We have
\begin{equation*}
    |w_\sigma(v)-w_\sigma(x)| =|f_vc_v-f_xc_x|\le |f_v-f_x|c_v+f_x|c_v-c_x| \le 4M|w_\pi(v)-w_\pi(x)|+f_x|c_v-c_x|,
\end{equation*}
where the first step follows from Eq.~\eqref{eq:flow_child_mass} and the second step follows from the triangle inequality with intermediate term $f_xc_v$.
The last step follows from the $4M$-Lipschitz bound in Lemma~\ref{lem:flow_shift}(a) since $c_v\le1$.

Using $f_x\le1$, we obtain
\begin{equation*}
    |w_\sigma(v)-w_\sigma(x)|\le \frac{4ML_1^{21}d}{R_b}+|c_v-c_x|\le \frac{4ML_1^{21}d}{R_b}+\frac{C_1ML_1d}{R_a}\le (\frac{4ML_1^{21}}{Q_0}+C_1ML_1)\frac{d}{R_a}\le \frac{L_1^{21}d}{R_a},
\end{equation*}
where the first step follows from the induction hypothesis at $\pi$, the second step follows from the bound on $|c_v-c_x|$, and the third step follows from $R_b/R_a\ge Q_0$.
The last step follows from $M=O(L_1^{16})$ and $Q_0\ge L_1^{200}$ for sufficiently large $L_1$.
This includes zero masses.

Fix a part $A$ at layer $a$ with root $x$.
Whenever some input $v$ uses a position with first part $A$ and parent $\pi$ at layer $b$, the parent mass at $v$ is at least $D_* R_a/R_b$ by Lemma~\ref{lem:flow_shift}.
We have
\begin{equation*}
    w_\pi(x)\ge w_\pi(v)-L_1^{21}d/R_b \ge D_*R_a/R_b-L_1^{21}d/R_b \ge (D_*-CL_1^{22})R_a/R_b>0,
\end{equation*}
where the first step follows from the continuity estimate at $\pi$ and the second step follows from the lower bound on $w_\pi(v)$.
The third step follows from $d\le CL_1R_a$ by Part (a), and the last step follows from $D_*\ge L_1^{30}$ for sufficiently large $L_1$.
Every possible parent therefore occurs among the positive positions of this one input $x$.
Each determines at most one position beginning at $A$, proving Part (b).

{\bf Proof of Part (c).}
Keep the factor $f_x$ in the estimate from Part (b).
We have
\begin{equation*}
    \begin{aligned}
        |w_\sigma(v)-w_\sigma(x)| &\le \frac{4ML_1^{21}d}{R_b}+\frac{f_x C_1ML_1d}{R_a}\le \frac{4ML_1^{21}d}{R_b}+\frac{2D_*Q_0R_a}{R_b}\,\frac{C_1ML_1d}{R_a}\\
        &=\frac{(4ML_1^{21}+2D_*Q_0C_1ML_1)d}{R_b}\le \frac{L_1^{O(1)}d}{R_b},
    \end{aligned}
\end{equation*}
where the first step follows from the two continuity bounds in Part (b) applied to Eq.~\eqref{eq:flow_child_mass}.
The second step follows from $f_x\le2D_*Q_0^{a+1-b}$ in Lemma~\ref{lem:flow_shift}(a) since $Q_0^{a-b}=R_a/R_b$.
The third step follows from simple algebra, and the last step follows because $M,D_*,Q_0$ are polynomial in $L_1$.
This proves Eq.~\eqref{eq:flow_interval_tail} even across arbitrarily many skipped layers.

The partitions and all interval endpoints have $L_1^{O(1)}$ bits by the distance grid in Lemma~\ref{lem:flow_scales}.
In a single descent each new probability is obtained by applying an affine map and multiplying by a fixed interval coefficient.
The sum of the bit lengths of these coefficients over the descent is $L_1^{O(1)}$, bounding the bit lengths of the resulting probabilities.
The cap, the expected constant number of trials and the explicit layer and list sizes give the work bound.
\end{proof}

We next turn the forest of Lemma~\ref{lem:flow_intervals} into a linear routing map.
When two routes meet, we add their signed demands and send only the net amount along their common path.

\begin{lemma}
\label{lem:flow_circuit}
A position is a vertex of a particular layer together with its location in the graph. Several positions may have the same location.
Each initial position receives the demand at its vertex.
A transfer sends a fixed fraction of the signed amount at its starting position along a tree path to a position in a strictly later layer.
We call an upper bound on the path length its budget.
The charge of a transfer is its budget times the absolute value of the amount sent.
At an intermediate position we sum all incoming signed amounts before distributing the sum.
A full route is a sequence of transfers with positive fractions from one initial position to the last layer.

Let $\overline d$ be defined in Lemma~\ref{lem:flow_scales}.
Consider a graph of size $s$ at depth $0\le i\le\overline d$.
There is a factor $F=L_1^{O(1)}$ and a layered linear routing construction of expected build cost $Fs$ with the following properties.
An input or intermediate position has at most $F$ reachable later positions, counting all outgoing transfers there.
Each transfer follows a tree path with a known budget. Each physical edge occurs in at most $F$ distinct trees.
For a unit transfer between the endpoints of an edge of length $d$, the sum of absolute transferred amounts times budgets is at most $Fd$.
The initial transfer fractions at each input form a probability distribution. Each route then follows unique parents to a single final position per component.
The transfer probabilities have $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
Let the positions and route probabilities be defined in Lemma~\ref{lem:flow_intervals}.
At the input $v$ distribute its demand according to its probabilities of starting at the different positions.
At every nonfinal position send the total incoming signed amount to its parent.
Use the tree of the destination position, and for a destination in layer $b$ use budget $CL_1R_b$ for a sufficiently large fixed integer $C$.
Use a separate copy of a part's tree per position beginning there.
All starts are in the indicated trees by Lemma~\ref{lem:flow_intervals}(a).
Its Part (b) bounds the multiplicities, the number of transfers reachable per input and the total construction time.
Each transfer needs just a pointer to its tree and a starting vertex.

For a unit pair at $v,x$ of edge length $d$, the signed amount on the transfer from $\sigma$ to its parent is $w_\sigma(v)-w_\sigma(x)$.
This follows by summing the starting masses below $\sigma$, including starts at $\sigma$.
By Eq.~\eqref{eq:flow_interval_tail} its budget times the absolute amount is at most $L_1^{O(1)}d$, since the denominator there uses the parent's radius.
For an initial transfer to layer $b>1$, the starting probability is $f_0(w)$ at the destination of mass $w$.
For its charge we have
\begin{equation*}
    CL_1R_b f_0(w)\le CL_1R_b\cdot 2D_*Q_0^{1-b} =2CL_1D_*Q_0R_0 \le 2CL_1D_*Q_0d\le L_1^{O(1)}d,
\end{equation*}
where the first step follows from Lemma~\ref{lem:flow_shift}(a) and the second step follows from $R_b=R_0Q_0^b$.
The third step follows from $R_0\le d$ in Lemma~\ref{lem:flow_scales}, and the last step follows from the polynomial bounds on $D_*$ and $Q_0$.

For $b=1$ use the budget $CL_1R_1$ itself.
There are only $L_1^{O(1)}$ nonzero transfers for the two inputs, proving the claim.
\end{proof}

Finally, we show that the new edge lengths computed from the transfer budgets satisfy the bounds of Lemma~\ref{lem:flow_scales} at the next depth.

\begin{lemma}
\label{lem:flow_precision}
Let $N,\widehat N,\overline d$ be defined in Lemma~\ref{lem:flow_scales} and assume that $N$ is sufficiently large.
Let $H_1\le\sqrt N$ be a positive integer.
For a pair $a$ of routes from the endpoints of an edge of length $d$, let $b_a$ be $d$ plus the sum of their transfer budgets up to their first common position.
The lengths $R_0,b_a,H_1D$ for a pair budget $b_a\in(D/2,D]$ with dyadic bucket top $D$ and the unchanged edge lengths at depth $i<\overline d$ satisfy the bounds at depth $i+1$.
The ratio of lengths is at most $N^{O(1+\Lambda)}$.
Let the routing factor $F$ be defined in Lemma~\ref{lem:flow_circuit}.
There are $O(L_1\Lambda/L_2)$ layers.
For a sufficiently large fixed integer $C_3$, both $1+F$ and the square of the number of routes from any vertex are at most $L_1^{C_3}$.
\end{lemma}
\begin{proof}
Fix a depth $i$. Each component has diameter at most $NU_i$.
Let $h$ and the radii $R_1,\ldots,R_{h+1}$ be defined in Lemma~\ref{lem:flow_intervals}.
The first radius $R_h$ exceeding $NU_i$ is at most $Q_0NU_i$.
Let $B_{\rm route}$ be the budget of one route.
We have
\begin{equation*}
    B_{\rm route}\le CL_1\sum_{a=1}^{h+1}R_a
    \le 2CL_1R_{h+1}\le C'L_1Q_0^2NU_i,
\end{equation*}
where the first step follows because a route visits each layer at most once and pays the budget of Lemma~\ref{lem:flow_circuit}.
The second step follows by summing the geometric series with ratio $1/Q_0\le1/2$.
Define $C':=2C$. The last step follows from $R_{h+1}=Q_0R_h\le Q_0^2NU_i$.

For a pair $a$ on an edge of length $d$, the two route budgets give
\begin{equation*}
    R_0\le d\le b_a\le d+2C'L_1Q_0^2NU_i\le (1+2C'L_1Q_0^2N)U_i.
\end{equation*}
The bucket condition $b_a\in(D/2,D]$ gives $b_a\le D<2b_a$. Since $1\le H_1\le\sqrt N$, we have
\begin{equation*}
    b_a\le H_1D<2H_1b_a\le 2\sqrt N(1+2C'L_1Q_0^2N)U_i=o(\widehat N^2U_i),
\end{equation*}
where the last step follows from $L_1Q_0^2=2^{O(L_2)}=(\log N)^{O(1)}$ and $N\le\widehat N$.
Thus $H_1D$ and $b_a$ lie in $[R_0,U_{i+1}]$ since $U_{i+1}=\widehat N^2U_i$. A direct edge retains its old length.

Both $R_0$ and $D$ are powers of two, so $D\ge R_0$ implies that $D$ is an integer multiple of $R_0$.
Each radius $R_a=Q_0^aR_0$ and each transfer budget $CL_1R_a$ is also an integer multiple of $R_0$.
Since $H_1$ is integral and all input lengths lie on the grid $R_0\mathbb Z$, so do $H_1D$, all path sums and all pair budgets.
These numbers and the distances used for the partitions have $O(L_1(1+\Lambda))$ bits by Lemma~\ref{lem:flow_scales}.

For $i\le\overline d$ we have $\log(NU_i/R_0)=O(L_1(1+\Lambda))$.
Dividing by $\log Q_0=200L_2$ gives $O(L_1\Lambda/L_2)$ layers.
By Lemma~\ref{lem:flow_intervals} the number of full choices per vertex and the number of tree copies per part are both polynomial in $L_1$.
After its initial choice a route follows unique parents.
By Lemma~\ref{lem:flow_circuit}, $F$ is polynomial in $L_1$. A sufficiently large fixed integer $C_3$ therefore gives a common bound $L_1^{C_3}$ on $1+F$ and the squared route count.
This argument uses only the numerical bound on $H_1$ and holds before any cover is constructed.
\end{proof}

\section{Decremental neighborhood cover data structure}
\label{sec:flow_covers}

Section~\ref{sec:cover_main} states the guarantees of \textsc{DecrementalCover} and describes the cover invariant maintained by Algorithm~\ref{alg:decremental_cover}.
In Section~\ref{sec:cover_init} we start with a single cluster and establish the invariant, and in Section~\ref{sec:cover_update} we restore it after deletions and supernode splits.
Section~\ref{sec:cover_query} explains how to return a connecting walk or sample one step of a short walk.
Section~\ref{sec:cover_membership} shows that splitting clusters preserves the cover and bounds the number of clusters each vertex enters over all updates.
To connect terminals, Section~\ref{sec:cover_paths} builds a hierarchy of short links from matchings and bounds how often each matching edge is used.
In Section~\ref{sec:cover_deletions} we either find a small separator in a large cluster or use these links and sampled walks to support both queries between active terminals as deletions occur.
Section~\ref{sec:cover_boundary} shows how removing the separator yields a split certificate and bounds the total number of requested deletions.
Finally, Section~\ref{sec:cover_guarantees} proves the time and space bounds and couples the implementation to the ideal experiment.

\subsection{Main result}
\label{sec:cover_main}

We first state the guarantees for maintaining a weak neighborhood cover under deletions and supernode splits.

\begin{theorem}[\textsc{DecrementalCover}]
\label{thm:decremental_cover}
Let $N$ be sufficiently large and let $G$ be a bipartite graph as in Definition~\ref{def:cover_updates} with unit edge lengths.
We call the supernodes special vertices and the edges incidences.
Let $s'\le N^{O(1)}$ be the input size and let $m_0\le 2^{L_1}$ be the initial number of regular vertices.
Assume that each regular vertex has $O(\log N)$ incidences over its lifetime, counting copies, and that $\log(R+2)=O(\Lambda)$, where $\Lambda$ is defined in Lemma~\ref{lem:flow_scales}.
There is a randomized data structure (\textnormal{\textsc{DecrementalCover}} in Algorithm~\ref{alg:decremental_cover}) that maintains a weak neighborhood cover of the regular vertices of $G$ of radius $R$.
It uses $s'2^{O(L_3)}$ words of $O(\log N)$ bits each and supports the following procedures in the ideal experiment of Definition~\ref{def:cover_experiment}.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,R,N)$.
    In $s'2^{O(L_3)}$ expected time it assigns each regular vertex $v$ a cluster containing every regular vertex at distance at most $R$ from $v$.
    \item \textnormal{\textsc{Update}}$(\Delta)$.
    It applies a nonempty batch $\Delta$ of deletions and splits as in Definition~\ref{def:cover_updates} and reports all membership and assignment changes.
    Define $P:=(2L_1+1)(L_1+1)$. Each regular vertex enters at most $P$ clusters cumulatively, counting its initial entry and entries into clusters later deleted.
    Initialization and adaptive updates together take $s'2^{O(L_3)}$ expected time.
    \item \textnormal{\textsc{Query}}$(C,u,v,\mathsf{mode})$.
    For regular vertices $u,v$ in a common cluster $C$, this procedure takes $2^{O(L_3)}$ expected time and leaves the state unchanged.
    In mode $\mathsf{walk}$ it returns a connecting walk of at most $Y$ incidences.
    In mode $\mathsf{step}$ it draws a walk of at most $X$ incidences from a distribution fixed by the state and the ordered pair in $C$.
    Conditional on the walk, it returns each occurrence of a step with probability $1/X$ and returns $\bot$ for the remaining probability.
    A step consists of two consecutive incidences through a special vertex.
    Only the step or $\bot$ is returned in this mode.
    Reversing the pair reverses the walk distribution. For $u=v$ we use the empty walk.
    The bounds satisfy
    \begin{align*}
        X\le (R+2)L_1^{O(1)},\qquad Y\le (R+2)2^{O(\Lambda)}.
    \end{align*}
\end{enumerate}
During \textnormal{\textsc{Init}} and \textnormal{\textsc{Update}} the data structure may request the deletion of a set of current regular vertices.
The caller deletes this set, possibly with further regular vertices, before the procedure resumes.
For a sufficiently large absolute integer $C_z$, define $K_{\rm c}:=2^{C_zL_3}$. The sum of the sizes of all requested sets is at most $2m_0P/K_{\rm c}^2$.
The guarantees apply and queries are allowed once all repairs are complete.
For the first $N^3$ elementary operations, the implementation can be coupled to this experiment with probability of a discrepancy at most $N^{-10}$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:cover_init} gives Part (a).
Lemmas~\ref{lem:cover_update} and~\ref{lem:cover_total} give Part (b), the request bound and the space bound.
Lemma~\ref{lem:cover_query} gives Part (c).
To obtain the cover in Definition~\ref{def:decremental_cover}, add all special vertices to each stored cluster.
Since $r\ge R$, the assignment in Definition~\ref{def:cover_state} gives Part (a) of Definition~\ref{def:decremental_cover}.
The explicit walk gives Part (b) with $D=Y$.
Lemma~\ref{lem:flow_coupling} gives the coupling guarantee.
\end{proof}

We next allow incidences at the same special vertex to have different lengths.

\begin{definition}[Weighted incidences]
\label{def:cover_incidences}
In Definition~\ref{def:cover_updates}, call supernodes special vertices and edges incidences.
We allow parallel incidences and different positive integer lengths at a special vertex.
A walk's length is the sum of its incidence lengths with multiplicity.
The restriction to a set of regular vertices keeps all their incidences and adjacent special vertices.
\end{definition}

We then specify which incidences an update may copy or delete.

\begin{definition}[Incidence updates]
\label{def:cover_incidence_updates}
In the graph of Definition~\ref{def:cover_incidences}, an update deletes an incidence, deletes a regular vertex with its incidences, or copies a nonempty sublist of the incidences of one special vertex to a new special vertex.
Each copy is at least as long as its original.
Each original is retained unchanged or deleted.
We omit isolated special vertices.
\end{definition}

To bound the total update time, we specify how to count edits.

\begin{definition}[Edit counts]
\label{def:cover_edit_counts}
Let $m$ be the initial number of regular vertices and let $\mu$ bound the number of incidences at each regular vertex over its lifetime, including initial incidences and copies.
Copies and deletions are listed explicitly.
Count one edit per incidence created or deleted and one additional edit per regular vertex deleted.
\end{definition}

We now fix the radii used to cover neighborhoods and to split clusters.

\begin{definition}[Cover parameters]
\label{def:cover_parameters}
Throughout this section we take $N$ sufficiently large as in Theorem~\ref{thm:decremental_cover}.
In particular, $L_1=2\lceil\log N\rceil\ge128$ at every depth since the scales in Definition~\ref{def:flow_scales} are fixed at the root.
Assume $m\le 2^{L_1}$.
For radius $R\ge0$, let $r$ be the least even integer at least $\max\{2,R\}$.
Define $a:=L_1^3$, $P:=(2L_1+1)(L_1+1)$ and $L:=2ar$.
All lengths, radii, indices and lifetime degrees have $O(L_1)$ bits in the applications below.
\end{definition}

We next state the invariant that relates each vertex to its assigned cluster after a repair.

\begin{definition}[State invariant]
\label{def:cover_state}
Let $r$ be defined in Definition~\ref{def:cover_parameters}.
Clusters are sets of regular vertices.
After initialization, clusters only shrink and new clusters are subsets of existing ones.
Each regular vertex $v$ is assigned a cluster containing all regular vertices on walks of length at most $r$ from $v$.
After \textnormal{\textsc{Repair}}, each nonempty cluster supports both queries on its restriction.
\end{definition}

To analyze sampling error, we now define an ideal experiment for the cover.

\begin{definition}[Ideal cover experiment]
\label{def:cover_experiment}
The ideal cover experiment rejects walk lists that fail the operator norm test in Definition~\ref{def:cover_walk_lists}, at no charge for this test.
It samples the exact step law and charges the work of the implemented draw.
The implementation omits the norm test and uses the approximate draw.
All other computations agree.
\end{definition}

We now choose the parameters that control link lengths and the number of links using each matching edge.

\begin{definition}[Link parameters]
\label{def:cover_links}
Let $L_1,L_2,L_3$ be defined in Definition~\ref{def:flow_scales} and let $\Lambda$ be defined in Lemma~\ref{lem:flow_scales}.
Define $L_\star:=2^{L_2}$, $h':=L_3$, $B':=2^{h'}$ and $g:=\lceil L_1/h'\rceil=\Lambda$. Define
\begin{equation*}
    \epsilon:=\frac{1}{B'L_\star},\qquad \alpha:=\frac{\epsilon}{8},\qquad \nu:=(B')^2L_\star^4.
\end{equation*}
Define the bounds on link length and edge multiplicity by $\gamma:=2^{O(g+L_2)}$ and $\Gamma:=2^{4h'+4L_2+O(gL_2)}$, respectively.
\end{definition}

We next fix the scale $K$ that determines when to treat a cluster as large.

\begin{definition}[Cover scales]
\label{def:cover_scales}
Let $\Lambda$ be defined in Lemma~\ref{lem:flow_scales} and let $h',g,\gamma,\Gamma$ be defined in Definition~\ref{def:cover_links}.
For a sufficiently large absolute integer $C_z$, define $z:=C_zL_3$ and $K:=K_{\rm c}:=2^z$ in the cover construction.
Assume $\log(R+2)=O(\Lambda)$, $\mu=O(L_1)$ and $m\le 2^{L_1}$.
\end{definition}

To account for repeated repairs, we divide the lifetime of each cluster into intervals according to its size.

\begin{definition}[Size intervals]
\label{def:cover_intervals}
Let $m_0$ be the initial number of regular vertices in a cover split as in Definition~\ref{def:cover_split}.
An interval starts at creation of a cluster identifier and restarts when the size falls to at most half its initial value in the interval.
Rebuilding within an interval changes neither the threshold nor memberships. Mark the interval at its first separator return.
\end{definition}

\begin{algorithm}[p]
    \caption{\textsc{DecrementalCover} data structure}
    \label{alg:decremental_cover}
    \label{alg:cover_init}
    \label{alg:cover_update}
    \label{alg:cover_query}
    \begin{algorithmic}[1]
        \DataStructure{DecrementalCover} \Comment{Theorem~\ref{thm:decremental_cover}}
            \Members
                \State $G=(V_{\mathrm{reg}}\sqcup V_{\mathrm{sp}},E)$ \Comment{Unit-length bipartite graph on regular and special vertices}
                \State $R\in\R_{\ge0},\ N\in\mathbb N_{\ge2}$ \Comment{Cover radius and size parameter}
                \State $X,Y\in\{2^j:j\in\mathbb Z_{\ge0}\}$ \Comment{Length bounds for sampled and explicit walks}
                \State $\mathcal C$: family of nonempty subsets of $V_{\mathrm{reg}}$ \Comment{Current clusters}
                \State $M(v)=\{C\in\mathcal C:v\in C\},\ A(v)\in M(v)$ \Comment{Memberships and assignment of $v\in V_{\mathrm{reg}}$}
                \State $w(v)\in\{2^j:j\in\mathbb Z_{\ge0}\}$ for $v\in V_{\mathrm{reg}}$ \Comment{Weight shared by all copies of $v$}
                \State $P_C$: local path structure for each $C\in\mathcal C$ \Comment{Lemma~\ref{lem:cover_local_queries}}
                \State $s_C\in[m_0],\ b_C\in\{0,1\}$ for $C\in\mathcal C$ \Comment{Initial size and mark of the current interval}
                \State $Q$: queue of distinct clusters in $\mathcal C$ \Comment{Clusters awaiting repair}
            \EndMembers
            \Procedure{Init}{$G\text{: unit-length bipartite graph}, R\in\R_{\ge0}, N\in\mathbb N_{\ge2}$} \Comment{Lemma~\ref{lem:cover_init}}
                \State Store $G,R,N$ and set $Q\gets()$. Set the scales by Definitions~\ref{def:cover_parameters} and~\ref{def:cover_scales}.
                \State Assign all regular vertices to one cluster and set $w(v)\gets1$ for each $v\in V_{\mathrm{reg}}$.
                \State Report initial memberships and assignments. Enqueue the cluster if nonempty.
                \State $\Call{Repair}{ }$ \Comment{Lemma~\ref{lem:cover_repair}}
            \EndProcedure
            \Statex
            \Procedure{Update}{$\Delta\text{: nonempty batch of deletions and splits}$} \Comment{Lemma~\ref{lem:cover_update}}
                \State Apply $\Delta$ to $G$ and affected restrictions. Remove deleted vertices from their clusters.
                \State Report the changes and enqueue the affected nonempty clusters.
                \State $\Call{Repair}{ }$ \Comment{Lemma~\ref{lem:cover_repair}}
            \EndProcedure
            \Statex
            \Procedure{Repair}{$ $} \Comment{Lemma~\ref{lem:cover_repair}}
                \While{$Q$ is nonempty}
                    \State Dequeue $C$ from $Q$. Apply Lemma~\ref{lem:cover_local_queries} to $C$.
                    \If{$C$ has a split certificate}
                        \State Split $C$ by Lemma~\ref{lem:cover_split}. Report the changes. Enqueue nonempty pieces.
                    \ElsIf{Lemma~\ref{lem:cover_alternative} supplies a separator $F$}
                        \State $b_C\gets1$ even if $F=\emptyset$. \Comment{Definition~\ref{def:cover_intervals}}
                        \State If $F\ne\emptyset$, request its deletion. Apply and report all deletions.
                        \State Requeue $C$ if it survives and enqueue other affected nonempty clusters.
                    \EndIf
                \EndWhile
            \EndProcedure
            \Statex
            \Procedure{Query}{$C\in\mathcal C, u,v\in C, \mathsf{mode}\in\{\mathsf{walk},\mathsf{step}\}$} \Comment{Lemma~\ref{lem:cover_query}}
                \State If $u=v$, \Return the empty walk in mode $\mathsf{walk}$ or $\bot$ in mode $\mathsf{step}$.
                \If{$\mathsf{mode}=\mathsf{walk}$}
                    \State \Return the explicit walk in $C$ from $u$ to $v$.
                \EndIf
                \State \Return the step draw for $(u,v)$ in $C$, allowing $\bot$.
            \EndProcedure
        \EndDataStructure
    \end{algorithmic}
\end{algorithm}

\subsection{Initialization}
\label{sec:cover_init}

We first show how to establish the cover invariant by repairing a single initial cluster.

\begin{lemma}
\label{lem:cover_init}
Procedure \textnormal{\textsc{Init}} in Algorithm~\ref{alg:cover_init} establishes the invariant in Definition~\ref{def:cover_state} in $s'2^{O(L_3)}$ expected time.
\end{lemma}
\begin{proof}
Store $G,R,N$ and set the parameters as in Definitions~\ref{def:cover_parameters} and~\ref{def:cover_scales}.
If there are no regular vertices, the cover is empty.
Otherwise make one cluster containing all regular vertices, give each vertex weight one and assign it to this cluster.
Every required walk is present in its restriction, even if $G$ is disconnected.
Enter the cluster in the queue and call \textsc{Repair}.
Lemma~\ref{lem:cover_repair} gives the invariant when the queue empties.
The time bound follows from Lemma~\ref{lem:cover_total} with no subsequent updates.
\end{proof}

\subsection{Updates}
\label{sec:cover_update}

We begin the update analysis by showing that the repair queue empties even when repairs trigger further deletions.

\begin{lemma}
\label{lem:cover_repair}
Assume the walk condition in Definition~\ref{def:cover_state} and both queries on nonempty clusters outside the queue.
\textnormal{\textsc{Repair}} empties the queue and restores the invariant, even with further deletions.
\end{lemma}
\begin{proof}
Both \textsc{Init} and \textsc{Update} enqueue a cluster when they create it or change its restriction.
The queue contains at most one entry per cluster. We discard empty clusters.
Take a cluster $C$ from the queue.
By Lemma~\ref{lem:cover_local_queries}, we can answer both queries in $C$, split $C$ or obtain a separator $F$ as in Lemma~\ref{lem:cover_alternative}.
In the first case no further work on $C$ is needed until its restriction changes.
In the second case Lemma~\ref{lem:cover_split} assigns each vertex previously assigned to $C$ to a piece containing all its required walks.
Enqueue the nonempty pieces.

In the last case mark the current size interval of $C$ even if $F=\emptyset$.
Complete all deletions in every affected restriction before resuming the search.
Delete the memberships and assignment of each removed vertex.
By Lemma~\ref{lem:cover_model}, every required walk of a surviving vertex maps to an earlier walk on the same regular vertices, so its assignment is still valid.
Requeue $C$ if it survives and enqueue every other affected nonempty cluster.

By Lemma~\ref{lem:cover_persist}, a marked identifier must split or end its size interval before another search on that identifier.
By Lemma~\ref{lem:cover_membership} there are finitely many entries, hence finitely many splits and size intervals.
Thus the queue empties after finitely many successful constructions.
Every remaining cluster then supports both queries.
\end{proof}

We now show how to process a batch of updates and report the resulting changes to the cover.

\begin{lemma}
\label{lem:cover_update}
\textnormal{\textsc{Update}} preserves Definition~\ref{def:cover_state} and lists all membership and assignment changes.
Each vertex enters at most $P$ clusters. All requested sets together have size at most $2m_0P/K_{\rm c}^2$.
\end{lemma}
\begin{proof}
Forward each incidence edit to all current copies of its regular endpoint.
For a split, group the copied incidences by restriction and process the copies before any deletions of the originals.
To delete a regular vertex first delete its incidences and then the isolated vertex.
By Lemma~\ref{lem:cover_model} the assignments of the surviving vertices still contain all required walks.
Only the affected restrictions need to be queued.
Lemma~\ref{lem:cover_repair} now gives the invariant.
Lemma~\ref{lem:cover_reporting} gives the procedure for reporting all assignment and membership changes.
By Lemma~\ref{lem:cover_membership}, each regular vertex enters at most $P=(2L_1+1)(L_1+1)$ clusters cumulatively.
By Lemma~\ref{lem:cover_requests}, over initialization and all updates the sum of the sizes of all requested sets is at most $2m_0P/K_{\rm c}^2$ on every history.
\end{proof}

\subsection{Queries}
\label{sec:cover_query}

To sample steps of different lengths, we first assign an index to each unit of length within a step.

\begin{definition}[Indexed step sampling]
\label{def:cover_indexed_step}
A step traverses two incidences through a special vertex.
Each occurrence of length $h$ has indices $1,\ldots,h$.
Fix $X>0$.
Given a walk of length at most $X$, draw at most one indexed occurrence, each with probability $1/X$. Return its oriented step and index, or $\bot$ if none is drawn.
Reversal sends index $i$ to $h+1-i$.
\end{definition}

We next show how to answer both types of queries when all incidences have unit length.

\begin{lemma}
\label{lem:cover_query}
Procedure \textnormal{\textsc{Query}} in Algorithm~\ref{alg:cover_query} satisfies Theorem~\ref{thm:decremental_cover}(c).
The short draw can be implemented within total variation $2^{-8L_1}$ at every accepted state.
\end{lemma}
\begin{proof}
Fix a nonempty cluster $C$ after all repairs and two regular vertices $u,v$ in $C$.
For $u=v$ return the empty walk in mode $\mathsf{walk}$ and $\bot$ in mode $\mathsf{step}$.
Otherwise use the two local procedures of Lemma~\ref{lem:cover_local_queries} on the restriction to $C$.
By Definition~\ref{def:cover_parameters}, $a=L_1^3$ and $r\le R+2$, so $L=2ar\le 2L_1^3(R+2)$.
Round each uniform walk bound up to a power of two and pad to that bound.
For the short walk we have
\begin{equation*}
    X\le LL_1^{O(1)}\le (R+2)L_1^{O(1)},
\end{equation*}
where the first step follows from Lemma~\ref{lem:cover_local_queries} and the second step follows from the bound on $L$.

For the explicit walk we have
\begin{equation*}
    Y\le L\gamma L_1^{O(1)}
    \le (R+2)\gamma L_1^{O(1)}
    \le (R+2)2^{O(\Lambda)},
\end{equation*}
where the first step follows from Lemma~\ref{lem:cover_local_queries} and the second step follows from the bound on $L$.
The last step follows from $\log\gamma=O(\Lambda)$ in Lemma~\ref{lem:cover_scales} since $L_2=O(\Lambda)$.

Fix an order on the endpoints before sampling.
For the opposite order, reverse the walk and its indices as in Definition~\ref{def:cover_indexed_step}.
Each step traverses two unit incidences, so each occurrence has two indices.
Conditional on the walk, each occurrence with index one has probability $1/X$.
For index one, return the oriented step without its index.
For index two or $\bot$, return $\bot$.
Thus each occurrence is returned with probability $1/X$, as required by Theorem~\ref{thm:decremental_cover}(c).
Independent thinning gives any larger bound.
By Lemma~\ref{lem:cover_local_queries}, the single local draw has total variation error at most $2^{-9L_1}$.
The index conversion and thinning cannot increase this error, which is at most $2^{-8L_1}$ since $L_1>0$.

Both queries only read the stored paths and sampling data.
By Lemma~\ref{lem:cover_local_queries} their expected running times are at most $L\gamma L_1^{O(1)}$ and $LL_1^{O(1)}$, respectively.
Both are at most $2^{O(L_3)}$ since $\log(R+2)=O(\Lambda)$ and $\Lambda=o(L_3)$.
\end{proof}

\subsection{Cluster memberships}
\label{sec:cover_membership}

We first show how to trace a walk in the updated graph back to a walk in the original graph.

\begin{lemma}[Walk preservation]
\label{lem:cover_model}
Let $G'$ result from $G$ by updates in Definition~\ref{def:cover_incidence_updates}.
Every walk in $G'$ maps to a walk in $G$ of no greater length with the same sequence of regular vertices.
\end{lemma}
\begin{proof}
For a single update, map the new special vertex, if any, to the special vertex from which its incidences were copied.
Map each copied incidence to its original and fix all surviving vertices and incidences.
This map preserves adjacency and fixes each regular vertex.
Since each original incidence is no longer than its copy, the length of the walk cannot increase.
Composing the maps in reverse order of the updates proves the claim.
\end{proof}

We next give two distance conditions under which we can split a cluster.

\begin{definition}[Split certificates]
\label{def:cover_certificate}
Let $L$ be defined in Definition~\ref{def:cover_parameters}.
For a nonempty cluster $C$ of regular vertices, let $d_C$ denote distance in its restriction and define $B_C(x,t):=\{v\in C:d_C(x,v)\le t\}$.
A split certificate for $C$ is either (a) $x,y\in C$ with $d_C(x,y)>2L$ or (b) $x\in C$ with $|B_C(x,L)|\le |C|/2$.
\end{definition}

To control repeated cluster entries, we now introduce two potentials that account for vertices shared by several clusters.

\begin{definition}[Cluster potentials]
\label{def:cover_potentials}
Each regular vertex $v$ has one weight $w(v)\ge1$ shared by all its copies in a cover.
Define $w(U):=\sum_{v\in U}w(v)$.
For each nonempty cluster $C$, define $c(C):=1+\lceil\log |C|\rceil$ and $\Phi_C:=c(C)|C|$.
Define $\Phi_\emptyset:=0$ and $\Psi:=\sum_{C\ne\emptyset}c(C)w(C)$ over the current clusters.
\end{definition}

We next specify how small the overlap must be, both in the number of vertices it contains and in their total weight.

\begin{definition}[Splitting layer]
\label{def:cover_layer}
Let $a,r$ be defined in Definition~\ref{def:cover_parameters}.
For a vertex $x$ of a certificate in Definition~\ref{def:cover_certificate}, define $U_i:=B_C(x,2ir)$ for $0\le i\le a$.
For $0\le i<a$, define $A:=U_i$ and $Z:=U_{i+1}\setminus U_i$. We call $(x,i)$ a splitting layer if
\begin{align*}
    |A\cup Z|\le \frac{|C|}{2},\qquad w(Z)\le \frac{w(A)}{L_1^2},\qquad |Z|\le \frac{|A|}{L_1}.
\end{align*}
\end{definition}

We now show how a split certificate yields a layer satisfying both overlap bounds.

\begin{lemma}[Existence of a splitting layer]
\label{lem:cover_layer}
If $\Psi\le 2L_1m$, each split certificate in Definition~\ref{def:cover_certificate} yields a splitting layer as in Definition~\ref{def:cover_layer}.
\end{lemma}
\begin{proof}
Let $m$ be defined in Definition~\ref{def:cover_edit_counts} and let $a,r,L$ be defined in Definition~\ref{def:cover_parameters}.
In case (a) of Definition~\ref{def:cover_certificate}, the two radius-$L$ balls are disjoint since $d_C(x,y)>2L$.
Choose $x$ with $|B_C(x,L)|\le|C|/2$.
In case (b), take the given $x$.
Then $|U_a|\le |C|/2$ since $L=2ar$.

Define $t:=L_1\ge64$ and $Z_i:=U_{i+1}\setminus U_i$ for $0\le i<a$.
Let $b_w$ count the indices with $w(Z_i)>w(U_i)/t^2$ and let $b_s$ count those with $|Z_i|>|U_i|/t$.
Since the balls are nested, we have
\begin{align*}
    (1+1/t^2)^{b_w}\le\frac{w(U_a)}{w(U_0)}\le 2tm,\qquad
    (1+1/t)^{b_s}\le\frac{|U_a|}{|U_0|}\le m,
\end{align*}
where the first step in each chain follows by multiplying the growth factors over the failed tests.
A failed weight test multiplies the weight by more than $1+1/t^2$, and a failed size test multiplies the size by more than $1+1/t$.
The second step in the weight bound follows from $w(U_0)=w(x)\ge1$ and $w(U_a)\le\Psi\le 2tm$ by Definition~\ref{def:cover_potentials} and the hypothesis.
The second step in the size bound follows from $|U_0|=1$ and $|U_a|\le m$.
Consequently,
\begin{align*}
    b_w+b_s \le (t^2+1)\ln(2tm)+(t+1)\ln m
            \le (t^2+t+2)(t\ln 2+\ln(2t))<t^3=a,
\end{align*}
where the first step follows by taking natural logarithms of the two growth bounds and applying $\ln(1+u)\ge u/(1+u)$ at $u=1/t^2$ and $u=1/t$, respectively.
The second step follows from $m\le 2^t$, which bounds both logarithms by $t\ln 2+\ln(2t)$.
The third step follows by dividing by $t^3$. The resulting ratio $(1+1/t+2/t^2)(\ln 2+\ln(2t)/t)$ is decreasing for $t\ge64$ and is less than one at $t=64$.
The last step follows from $a=L_1^3$ in Definition~\ref{def:cover_parameters} and $t=L_1$.
Hence some $i$ passes both tests. Since $U_{i+1}\subseteq U_a$, we also have $|U_{i+1}|\le |C|/2$, so $(x,i)$ is a splitting layer.
\end{proof}

Given such a layer, we describe how to split the cluster and decide which vertices to reassign to the new cluster.

\begin{definition}[Cluster splitting]
\label{def:cover_split}
Initially assign all regular vertices to one cluster and set all weights to one.
For a layer $(x,i)$ in Definition~\ref{def:cover_layer}, retain $C\setminus A$ under the old identifier, create $A\cup Z$ and double $w(v)$ once for each $v\in Z$.
Of the vertices assigned to $C$, move exactly those with $d_C(x,v)\le(2i+1)r$ to the new cluster (Figure~\ref{fig:cover_split}).
\end{definition}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[mf diagram]
  \path[use as bounding box] (0,-3.38) rectangle (16.15,.87);
  \node[mf tag,anchor=west] at (.04,.52) {Distance from $x$};
  \draw[mf axis] (3.46,.12) -- (16.02,.12);
  \foreach \pos/\formula in {6.51/{2ir},9.68/{(2i+1)r},12.85/{(2i+2)r}} {
    \draw[draw=DarkSlateGray,line width=.8pt] (\pos,.02) -- (\pos,.22);
    \node at (\pos,.54) {$\formula$};
  }
  \draw[mf guide] (6.51,.01) -- (6.51,-.24) (6.51,-1.02) -- (6.51,-1.32)
    (6.51,-2.10) -- (6.51,-2.40);
  \draw[mf guide] (12.85,.01) -- (12.85,-.24) (12.85,-1.02) -- (12.85,-1.32);
  \node[mf tag,anchor=west] at (.04,-.63) {Cluster $C$};
  \path[draw=SlateGray,fill=Silver,line width=.8pt] (3.46,-1.02) rectangle (6.51,-.24);
  \path[draw=Teal,fill=Teal,line width=.9pt] (6.51,-1.02) rectangle (12.85,-.24);
  \path[draw=SlateGray,fill=Silver,line width=.8pt] (12.85,-1.02) rectangle (15.90,-.24);
  \node at (4.985,-.63) {$A$};
  \node[text=DarkSlateGray] at (9.68,-.63) {Overlap $Z$};
  \node at (14.375,-.63) {$C\setminus(A\cup Z)$};
  \node[mf tag,anchor=west] at (.04,-1.71) {New $A\cup Z$};
  \node[mf tag,anchor=west] at (.04,-2.79) {Old $C\setminus A$};
  \path[draw=RoyalBlue,fill=RoyalBlue,line width=.95pt] (3.46,-2.10) rectangle (12.85,-1.32);
  \path[draw=Crimson,fill=Crimson,line width=.95pt] (6.51,-3.18) rectangle (15.90,-2.40);
  \draw[draw=DarkSlateGray,dash pattern=on 3pt off 2.3pt,line width=.9pt] (9.68,.01) -- (9.68,-.24) (9.68,-1.02) -- (9.68,-3.35);
  \node[mf blue] at (6.57,-1.71) {Assigned to the new cluster};
  \node[mf red] at (12.79,-2.79) {Assigned to the old cluster};
  \draw[draw=Navy,line width=1pt,-{Stealth[length=2.2mm,width=1.7mm]}] (9.68,-1.71) -- (10.99,-1.71) (11.54,-1.71) -- (12.81,-1.71);
  \node[mf blue] at (11.265,-1.71) {$r$};
  \draw[draw=Maroon,line width=1pt,-{Stealth[length=2.2mm,width=1.7mm]}] (9.68,-2.79) -- (8.37,-2.79) (7.82,-2.79) -- (6.55,-2.79);
  \node[mf red] at (8.095,-2.79) {$r$};
\end{tikzpicture}
\caption{Splitting a cluster.
Reassign $v$ from $C$ to $A\cup Z$ exactly when $d_C(x,v)\le(2i+1)r$.
The overlap $Z$ extends a distance $r$ on either side of this threshold. Thus the cluster assigned to $v$ contains every regular vertex on any walk of length at most $r$ from $v$.}
\label{fig:cover_split}
\end{figure}

We next show that the split preserves the required walks and that neither of the two potentials increases.

\begin{lemma}[Correctness of splitting]
\label{lem:cover_split}
If $\Psi\le 2L_1m$, a split in Definition~\ref{def:cover_split} preserves the walk condition in Definition~\ref{def:cover_state}, does not increase $\Psi$ and satisfies $\Phi_{A\cup Z}+\Phi_{C\setminus A}\le\Phi_C$.
\end{lemma}
\begin{proof}
Let $v$ be assigned to $C$.
By Definition~\ref{def:cover_state}, every required walk from $v$ lies in the restriction to $C$.
If $d_C(x,v)\le(2i+1)r$, each regular vertex on the walk lies within $(2i+2)r$ of $x$, hence in $A\cup Z$.
Otherwise each such distance exceeds $2ir$, so the whole walk stays in the restriction to $C\setminus A$.

Define $t:=L_1\ge64$ and use the weights just before the split.
By Definition~\ref{def:cover_potentials}, we have
\begin{align*}
    c(C\setminus A)\le c(C),\qquad c(A\cup Z)\le c(C)-1\le t,
\end{align*}
where the first step follows from $C\setminus A\subseteq C$ and the monotonicity of $c$ in the cluster size.
The second step follows from $|A\cup Z|\le |C|/2$ in Definition~\ref{def:cover_layer} and $\lceil\log(|C|/2)\rceil=\lceil\log |C|\rceil-1$.
The last step follows from $|C|\le m\le 2^t$ and the integrality of $t$.
Thus the contribution of $A$ to $\Psi$ decreases by at least $w(A)$, and no coefficient of an old copy increases.

For $v\in Z$, let $s_v$ count its prior duplications. We have
\begin{align*}
    2^{s_v}=w(v)\le w(Z)\le\frac{w(A)}{t^2}
    \le\frac{2m}{t}\le 2^{t-5},
\end{align*}
where the first step follows from the initial weight of one and the doubling rule in Definition~\ref{def:cover_split}, and the second step follows from $v\in Z$ and the nonnegativity of the weights.
The third step follows from the weight test in Definition~\ref{def:cover_layer}.
The fourth step follows from $w(A)\le w(C)\le\Psi$ by Definition~\ref{def:cover_potentials} and the hypothesis $\Psi\le 2tm$.
The last step follows from $m\le 2^t$ and $2/t\le 2^{-5}$ for $t\ge64$.
Each duplication adds one copy, so $v$ has at most $s_v+1\le t-4$ old copies.

Let $\Delta_Z$ be the increase in $\Psi$ due to doubling the weights on $Z$ and creating one new copy of each $v\in Z$.
Each old copy gains at most $(t+1)w(v)$ since its coefficient is at most $t+1$. The new copy contributes at most $2t w(v)$ since $c(A\cup Z)\le t$.
We have
\begin{align*}
    \Delta_Z \le ((t-4)(t+1)+2t)w(Z)
             =(t^2-t-4)w(Z)\le t^2 w(Z)\le w(A),
\end{align*}
where the first step follows from summing the bounds on the contributions of at most $t-4$ old copies and one new copy of each $v\in Z$, and the second step follows from expanding $(t-4)(t+1)+2t$.
The third step follows from $(t+4)w(Z)\ge0$, and the last step follows from $w(Z)\le w(A)/t^2$ in Definition~\ref{def:cover_layer}.
The decrease on $A$ therefore covers $\Delta_Z$, so $\Psi$ does not increase.

For the unweighted potential, we have
\begin{align*}
    \Phi_{A\cup Z}+\Phi_{C\setminus A}
    \le (c(C)-1)|A|+t|Z|+c(C)(|C|-|A|)
    =\Phi_C-|A|+t|Z|\le\Phi_C,
\end{align*}
where the first step follows from applying $c(A\cup Z)\le c(C)-1$ on $A$, $c(A\cup Z)\le t$ on $Z$ and $c(C\setminus A)\le c(C)$ on the retained cluster.
The second step follows from collecting terms and using $\Phi_C=c(C)|C|$ from Definition~\ref{def:cover_potentials}, and the last step follows from $|Z|\le |A|/t$ in Definition~\ref{def:cover_layer}.
\end{proof}

We now bound the number of clusters a vertex can enter over its lifetime.

\begin{lemma}[Cumulative membership]
\label{lem:cover_membership}
In Definition~\ref{def:cover_split}, each vertex enters at most $P$ clusters.
If each cluster answers queries or gives a certificate, all answer queries after at most $mP$ splits.
\end{lemma}
\begin{proof}
Let $P$ be defined in Definition~\ref{def:cover_parameters}.
Initially all $m$ regular vertices have weight one in a single cluster, so $\Psi\le 2L_1m$ and the walk condition holds.
Updates in Definition~\ref{def:cover_incidence_updates} cannot increase either potential and preserve the walk condition by Lemma~\ref{lem:cover_model}.
Thus Lemmas~\ref{lem:cover_layer} and~\ref{lem:cover_split} apply inductively at every split.

Each duplication doubles the shared weight of a vertex $v$, which never exceeds $2L_1m\le2^{2L_1}$ while $v$ is present.
Thus $v$ is duplicated at most $2L_1$ times.
Trace its copies, branching at duplications and retaining terminated histories as leaves.
Each duplication adds one leaf.
Along each history, entry into a new cluster at least halves the size by Definition~\ref{def:cover_layer}.
Since $m\le 2^{L_1}$, each history has at most $L_1+1$ entries including the initial one.

Let $p_v$ count all entries of $v$, including entries into clusters later deleted.
We have
\begin{equation*}
    p_v\le(2L_1+1)(L_1+1)=P,
\end{equation*}
where the first step follows from counting at most $L_1+1$ entries along each of at most $2L_1+1$ histories. Every entry occurs on at least one such history.
The second step follows from the definition of $P$ in Definition~\ref{def:cover_parameters}.
Each split creates at least one entry, so there are at most $mP$ splits.
Under the stated hypothesis, Lemma~\ref{lem:cover_layer} allows another split until every cluster supports queries.
\end{proof}

We next bound the total work needed to find splitting layers and report the changes in cluster membership and assignment.

\begin{lemma}[Running time]
\label{lem:cover_reporting}
Given the certificates, computing the splits in Definition~\ref{def:cover_split} and reporting all membership and assignment changes take $mP(\mu+r+L_1)^{O(1)}$ total additional time.
\end{lemma}
\begin{proof}
Let $m,\mu$ be defined in Definition~\ref{def:cover_edit_counts} and $r,L,P$ in Definition~\ref{def:cover_parameters}.
In Definition~\ref{def:cover_certificate}(a), alternate single operations of the searches from $x$ and $y$. In (b), search from $x$.
Test each layer after processing all events through its outer radius.
Accept the first layer meeting all three bounds in Definition~\ref{def:cover_layer}, including $|A\cup Z|\le |C|/2$.
Lemma~\ref{lem:cover_layer} guarantees success by radius $L$.

Run Dijkstra's algorithm with a priority queue.
Store each special vertex's incidences in a balanced tree ordered by length.
A settled regular vertex relaxes all its incidences.
When a special vertex settles at distance $b$, schedule its first incidence at key $b+c$, where $c$ is its length.
This event offers its regular endpoint that key and schedules the next incidence at its corresponding key.
Since each list is sorted, no relaxation needed to settle a vertex is delayed past its distance.

Every processed incidence from a special vertex ends in the ball reached.
Each special vertex reached has a settled regular neighbor and at most one pending event.
Thus the successful search takes $O((\mu+1)|A\cup Z|+L)$ operations apart from dictionary and heap costs.
The other uses at most one more operation.
Clear only touched records.
Compute $\Phi_C$ from $|C|$. Update shared weights only after the searches.
By Lemma~\ref{lem:cover_split}, $\Psi\le 2L_1m$, so weights and layer tests use $O(L_1)$ bits.

Forward edits to all copies of each regular endpoint. Group copies by restriction using a dictionary of special vertices.
Process copies before deletions and queue only changed restrictions.
Initialize the child from its members' incidence lists, retaining their special endpoints.
Remove $A$ from the old restriction using only its lists.
Track copies, assignments and incidence identifiers. Report reassignments from the search distances.
Each assignment change uses a new entry or deletes the assigned vertex.

Lemma~\ref{lem:cover_membership} bounds the entries by $mP$, each with at most $\mu$ incidences.
Thus $O(mP(\mu+1))$ records are created, forwarded or deleted.
Charge searches to child entries.
Each dictionary or heap operation costs $L_1^{O(1)}$.
Since $a=L_1^3$ and $L=2ar=2L_1^3r$, this gives $mP(\mu+r+L_1)^{O(1)}$ total additional time.
\end{proof}

To answer distance queries after deletions, we first specify what to report as the sets of sources and targets shrink.

\begin{definition}[Bounded distance queries]
\label{def:cover_bfs}
Fix an integer $D\ge0$ and shrinking sets of regular sources and targets.
Maintain distances and shortest paths to the sources up to distance $D$.
A query finds a regular vertex beyond distance $D$ or a target within distance $D$, as requested, or reports that none exists.
\end{definition}

We now show how to maintain these distances and recover shortest paths under incidence updates.

\begin{lemma}
\label{lem:cover_bfs}
Under the updates in Definition~\ref{def:cover_incidence_updates}, we can maintain the distances and shortest paths of Definition~\ref{def:cover_bfs} in $m(\mu+1)(D+1)L_1^{O(1)}$ total time.
Each query takes $O(1)$ time. Reading a path of $k$ edges takes $O(k+1)$ additional time.
\end{lemma}
\begin{proof}
Let $m,\mu$ be defined in Definition~\ref{def:cover_edit_counts}.
Keep integer labels $d$ truncated at $D+1$. At a vertex $v$ with $1\le d(v)\le D$ keep the list of tight incidences to predecessors $u$ satisfying $d(v)=d(u)+c_{uv}$, where $c_{uv}$ is the incidence length.
Initialize by a multisource shortest path search. Start a copied special vertex at its parent's label. Both directed inequalities $d(v)\le d(u)+c_{uv}$ hold on every new incidence since its length did not decrease.
Insert the new tight incidences in the lists and add the copy to the queue if it lacks a required predecessor. Delete the requested old incidences.
A nonsource of label zero, or a vertex of label between one and $D$ with no predecessor, raises its label by one.
Update both endpoints' lists on incident edges and continue until no such vertex remains.
Every raise preserves the inequalities since the relevant inequalities had integer slack at least one.
The inequalities give lower bounds on distance, and following predecessors gives the reverse inequalities at every untruncated label.
Keep the out-of-range regular vertices and the in-range regular targets on two lists, updating them on label changes and losses of vertices or targets.
When a vertex loses its source status, add it to the queue for raises. Each such loss and each removal from the target list occurs at most once per regular vertex.
An incidence is examined when it is inserted or removed and at most $2(D+1)$ times for changes of its endpoints' labels.
Each of the $m$ regular vertices has at most $\mu$ incidences over its lifetime.
Dropping empty special vertices immediately gives $m(\mu+1)(D+1)L_1^{O(1)}$ total maintenance time.
To answer a query, return the first vertex on the corresponding list or report that the list is empty. This takes $O(1)$ time.
Following one tight incidence at each step reads a path of $k$ edges in $O(k+1)$ additional time.
\end{proof}

\subsection{Short paths for a large set of vertices}
\label{sec:cover_paths}

To connect a large set of terminals, we first specify the links needed between groups at each level.

\begin{definition}[Link hierarchy]
\label{def:cover_hierarchy}
Let $S$ contain $q$ vertices, with $q\le2^{L_1}$ a power of two.
Starting with $S$, for each nonsingleton group $U$, define $b:=\min\{B',|U|\}$ and divide $U$ into $b$ equal children.
For distinct children $A,D$ of $U$, each $x\in A$ requires $\nu$ links to $D$, with at most $2\nu$ arriving at any vertex of $D$ from $A$.
Links are walks counted with multiplicity.
\end{definition}

We next bound the depth of the hierarchy and count the links needed to connect all its groups of terminals.

\begin{lemma}[Link count]
\label{lem:cover_links}
In Definition~\ref{def:cover_hierarchy}, each branch has at most $g$ divisions and the hierarchy requires at most $qg(B'-1)\nu$ links.
\end{lemma}
\begin{proof}
Let $h',B',g,\nu$ be defined in Definition~\ref{def:cover_links}.
The group sizes are powers of two.
Every division either makes singletons or divides the size by $2^{h'}$.
A branch has at most $\lceil(\log q)/h'\rceil$ divisions, since each nonfinal division reduces the base-two logarithm of its group size by $h'$.
This is at most $g$ by $q\le 2^{L_1}$.
Each vertex needs $\nu$ outgoing links to each of at most $B'-1$ other children per division.
Summing over the $q$ vertices and at most $g$ levels gives at most $qg(B'-1)\nu$ links.
\end{proof}

To construct these links, we first define a random walk that considers the matchings in reverse order.

\begin{definition}[Matching walk]
\label{def:cover_matching_walk}
Let $J_q$ be the uniform $q$ by $q$ matrix and $\|\cdot\|_2$ the Euclidean operator norm.
On $q$ vertices, $2\le q\le2^{L_1}$ even, each requested bisection receives a perfect matching across the cut, possibly depending on the history and cut.
Let $Q$ be the endpoint matrix of the walk crossing each matching in reverse order with independent probability $1/2$.
\end{definition}

We now describe how to choose the next bisection using the current endpoint distributions.

\begin{definition}[Median cut]
\label{def:cover_median}
Let $v_i$ be row $i$ of $Q-J_q$ in Definition~\ref{def:cover_matching_walk}, with $Q$ initially the identity.
Define $\Psi:=\sum_i\|v_i\|_2^2$.
For a fresh vector $\xi$ of independent uniform signs, define $z_i:=v_i^\top\xi$. Bisect by the median of the $z_i$, breaking ties by index.
Replace each matched pair of rows of $Q$ by two copies of their average.
\end{definition}

We next show that a median cut decreases the potential in expectation for any matching across the cut.

\begin{lemma}[One cut]
\label{lem:cover_contraction}
In Definition~\ref{def:cover_median}, the potential $\Psi'$ after a cut satisfies
\begin{equation*}
    \E[\Psi'\mid Q]\le (1-c_0/L_1)\Psi
\end{equation*}
for every choice of the crossing matching, where $c_0:=1/3$ and $L_1\ge128$.
\end{lemma}
\begin{proof}
Condition on $Q$ before the cut and let $v_i,z_i,\xi$ be as in Definition~\ref{def:cover_median}.
Averaging preserves the column sums of $Q$, so $\sum_i v_i=0$ and $\sum_i z_i=0$.
Set $Z:=\sum_i z_i^2$. Then $\E[Z\mid Q]=\sum_i\|v_i\|_2^2=\Psi$, where the first step follows from independence of the uniform signs and the second step follows from the definition of $\Psi$.
For any median $z$ and crossing matching $M$, we have
\begin{equation*}
    \sum_{ij\in M}(z_i-z_j)^2\ge\sum_i(z_i-z)^2=Z+qz^2\ge Z,
\end{equation*}
where the first step follows from $(z_i-z)(z_j-z)\le0$ for each matched pair, since the endpoints lie on opposite sides of the median, allowing equality.
The second step follows from expanding the squares and using $\sum_i z_i=0$, and the last step follows from $qz^2\ge0$.

Define $d_{ij}:=\|v_i-v_j\|_2^2$ and $T:=2\ln(4qL_1)$. With $x_+:=\max\{x,0\}$, define
\begin{equation*}
    H:=\sum_{i<j}((z_i-z_j)^2-Td_{ij})_+.
\end{equation*}
For every crossing matching, even one chosen after seeing the cut, we have
\begin{equation*}
    Z\le\sum_{ij\in M}(z_i-z_j)^2\le T\sum_{ij\in M}d_{ij}+H=2T(\Psi-\Psi')+H,
\end{equation*}
where the first step follows from the median bound above.
The second step follows by bounding each squared difference by $Td_{ij}$ plus its positive excess. The sum of these excesses over $M$ is at most $H$ because $H$ includes all pairs.
The last step follows from expanding the squared norms before and after averaging each pair, which decreases $\Psi$ by $d_{ij}/2$.

For any fixed vector $w$ and real $\theta$, we have
\begin{equation*}
    \E[\exp(\theta w^\top\xi)\mid Q]
    =\prod_k\cosh(\theta w_k)\le\exp(\theta^2\|w\|_2^2/2),
\end{equation*}
where the first step follows from independence and $\E[\exp(\theta w_k\xi_k)]=\cosh(\theta w_k)$, and the second step follows from $\cosh x\le\exp(x^2/2)$ applied to each factor.

For $d_{ij}>0$ and $u\ge0$ we obtain
\begin{equation*}
    \Pr[(z_i-z_j)^2>u d_{ij}\mid Q]\le 2\exp(-u/2),
\end{equation*}
where the bound follows by applying Markov's inequality to the two exponentials with $w=\pm(v_i-v_j)$ and $\theta=\sqrt{u/d_{ij}}$. Each tail contributes at most $\exp(-u/2)$.

Pairs with $d_{ij}=0$ contribute zero to $H$. Thus
\begin{align*}
    \E[H\mid Q]&\le\sum_{i<j}d_{ij}\int_T^\infty 2\exp(-u/2)\,du
    =4\exp(-T/2)\sum_{i<j}d_{ij}
    =\Psi/L_1,
\end{align*}
where the first step follows by integrating the tail of each positive excess, using $u d_{ij}$ as the threshold for the squared difference.
The second step follows from evaluating the integral.
For the last step, expanding the squared distances gives $\sum_{i<j}d_{ij}=q\Psi-\|\sum_i v_i\|_2^2=q\Psi$, and the choice of $T$ gives $4\exp(-T/2)=1/(qL_1)$.
We conclude that
\begin{equation*}
    \E[\Psi-\Psi'\mid Q]\ge\frac{1-1/L_1}{4\ln(4qL_1)}\Psi\ge\frac{c_0}{L_1}\Psi,
\end{equation*}
where the first step follows by taking conditional expectations in $Z\le2T(\Psi-\Psi')+H$ and substituting $\E[Z\mid Q]=\Psi$, $\E[H\mid Q]\le\Psi/L_1$ and $T=2\ln(4qL_1)$.
The second step follows from $4\ln(4qL_1)\le (L_1-1)/c_0$.
Indeed, $q\le2^{L_1}$ gives $4\ln(4qL_1)\le4L_1\ln 2+4\ln(4L_1)$.
This upper bound is at most $3(L_1-1)$ at $L_1=128$ and has derivative $4\ln 2+4/L_1<3$ thereafter.
\end{proof}

We now iterate this estimate to bound the distance between the endpoint matrix and the uniform matrix.

\begin{lemma}[Matching walk]
\label{lem:cover_matchings}
For $L_1\ge128$, take $t:=19L_1^2$ cuts in Definition~\ref{def:cover_median}.
The resulting matrix $Q$ is doubly stochastic and satisfies $\|Q-J_q\|_2\le 2^{-L_1/16}$ except with probability at most $2^{-8L_1-1}$.
The cuts take $qL_1^{O(1)}$ work.
\end{lemma}
\begin{proof}
Each averaging matrix is doubly stochastic, so their product $Q$ is doubly stochastic.
The last averaging acts first in the walk of Definition~\ref{def:cover_matching_walk}, so its endpoint matrix is $Q$.
Write $\Psi_t:=\|Q-J_q\|_F^2$ for the potential after $t$ cuts. Initially $\Psi_0=q-1\le2^{L_1}$.
We have
\begin{align*}
    \Pr[\Psi_t>2^{-L_1/8}]
    &\le 2^{L_1/8}\E[\Psi_t]\\
    &\le 2^{L_1/8}(q-1)(1-1/(3L_1))^t\\
    &\le 2^{9L_1/8}\exp(-19L_1/3)\le 2^{-8L_1-1},
\end{align*}
where the first step follows from Markov's inequality and the second step follows by iterating Lemma~\ref{lem:cover_contraction} from $\Psi_0=q-1$.
The third step follows from $q\le2^{L_1}$ and $1-x\le\exp(-x)$ with $t=19L_1^2$.
For the last step, $\ln 2<0.6932$ gives $19/3-(73/8)\ln 2>1/128$. Hence $(19/3-(73/8)\ln 2)L_1>1>\ln 2$ for $L_1\ge128$.
On the complementary event, $\|Q-J_q\|_2\le\|Q-J_q\|_F=\sqrt{\Psi_t}\le2^{-L_1/16}$, where the first step follows from the comparison of the operator and Frobenius norms, the second step follows from the definition of $\Psi_t$, and the last step follows by taking square roots.

To choose each cut, apply all earlier averaging operations to a fresh sign vector and sort the entries.
The uniform offset is common to all entries.
Each dyadic entry has $O(t+L_1)$ bits, so these operations and exact comparisons take $qL_1^{O(1)}$ work over all cuts.
\end{proof}

To count the walks ending at a vertex, we first bound an exponential moment for independent indicators.

\begin{lemma}[Exponential moment]
\label{lem:cover_scalar}
Let $X$ be a sum of independent indicators and define $\lambda:=\E[X]$.
For $|t|\le1$, we have $\E[\exp(t(X-\lambda))]\le\exp(\lambda t^2)$.
\end{lemma}
\begin{proof}
Let $p_i$ be the mean of the $i$-th indicator.
For $|t|\le1$ we have
\begin{equation*}
    \E[\exp(t(X-\lambda))] =e^{-t\lambda}\prod_i(1+p_i(e^t-1)) \le\exp(\lambda(e^t-1-t)) \le\exp(\lambda t^2),
\end{equation*}
where the first step follows from independence, the second step follows from $1+x\le e^x$, and the last step follows from $e^t-1-t\le t^2$ by the exponential series.
\end{proof}

We next define the matrix that records the observed endpoint frequencies for each starting vertex.

\begin{definition}[Empirical endpoint matrix]
\label{def:cover_empirical}
Let $\nu$ be defined in Definition~\ref{def:cover_links}.
For a nonnegative $z$ by $z$ matrix $D$ with $z\le2^{L_1}$, row sums one and column sums at most two, draw $\nu$ samples from each row, all independently.
Let $R_{xy}$ be the fraction of samples from row $x$ ending at $y$.
\end{definition}

We now bound the sampling error in both the operator norm and the column sums.

\begin{lemma}[Endpoint counts]
\label{lem:cover_concentration}
Let $\alpha$ be defined in Definition~\ref{def:cover_links}.
In Definition~\ref{def:cover_empirical}, both $\|R-D\|_2$ and $\max_y|\sum_x(R_{xy}-D_{xy})|$ are at most $\alpha$ except with probability at most $2^{-20L_1}$ for sufficiently large $N$.
\end{lemma}
\begin{proof}
Let $\nu,L_\star$ be defined in Definition~\ref{def:cover_links}.
For a fixed column let $X$ count the samples ending there and define $\lambda:=\E[X]$.
Then $\lambda\le2\nu$ by the column sum assumption. We have
\begin{equation*}
    \Pr[|X-\lambda|>\nu\alpha]\le 2\exp(-\nu\alpha^2/4+\lambda\alpha^2/16)\le 2\exp(-\nu\alpha^2/8),
\end{equation*}
where the first step follows from Lemma~\ref{lem:cover_scalar} at $t=\pm\alpha/4$ and Markov's inequality, and the last step follows from $\lambda\le2\nu$.
Summing over columns gives failure probability at most $2z\exp(-\nu\alpha^2/8)\le 2^{-25L_1}$ for sufficiently large $L_1$.
Indeed, $z\le 2^{L_1}$ and $\nu\alpha^2=L_\star^2/64\ge L_1^2/64$, where the equality follows from Definition~\ref{def:cover_links} and the inequality follows from $L_\star=2^{\lceil\log L_1\rceil}$.
By Lemma~\ref{lem:cover_scalar} at $t=1/2$, a count larger than $4\nu$ has probability at most $\exp(-\nu/2)$ since the deviation exceeds $2\nu$.
Summing over columns gives at most $z\exp(-\nu/2)$.

Let $\widetilde R$ be an independent copy and let $Y$ be the count matrix of the original samples, each sample now given an independent uniform sign.
Let $\widetilde Y$ use the independent copy of the samples and the same signs.
Define $p:=2L_1$. We have
\begin{equation*}
    \E[\|R-D\|_2^p]
    \le \E[\|R-\widetilde R\|_2^p]
    =\nu^{-p}\E[\|Y-\widetilde Y\|_2^p],
\end{equation*}
where the first step follows from conditional Jensen's inequality since $\E[\widetilde R\mid R]=D$.
The second step follows from swapping each sample with its copy independently with probability $1/2$.
Each swap negates the corresponding difference and preserves the joint law. Passing from counts to frequencies divides the difference by $\nu$, giving the factor $\nu^{-p}$.

We have
\begin{equation*}
    \E[\|Y-\widetilde Y\|_2^p] \le\E[(\|Y\|_2+\|\widetilde Y\|_2)^p] \le 2^{p-1}\E[\|Y\|_2^p+\|\widetilde Y\|_2^p] =2^p\E[\|Y\|_2^p],
\end{equation*}
where the first step follows from the triangle inequality, the second step follows from convexity of $x^p$ on $[0,\infty)$, and the last step follows since $Y$ and $\widetilde Y$ have the same law.

Condition on all unsigned samples.
Form a bipartite multigraph on two copies of the index set, with one edge for each sample, distinguishing parallel edges.
Its signed adjacency matrix has off-diagonal blocks $Y,Y^\top$ and norm $\|Y\|_2$.
The trace of its $2L_1$-th power bounds $\|Y\|_2^{2L_1}$ from above.
After averaging over signs, only closed walks in which each individual edge occurs evenly remain.
Pair the $2L_1$ positions of such a walk so that the two positions in each pair use the same edge.
There are at most $(2L_1-1)(2L_1-3)\cdots 1\le(2L_1)^{L_1}$ pairings, since we can successively pair the first unpaired position with any remaining position.
Fix a pairing and a starting vertex. If all degrees are at most $4\nu$, there are at most $4\nu$ choices at the first position of each pair.
At the other position the edge is forced or the walk is impossible.
On the exceptional degree event use $\|Y\|_2\le z\nu$, since there are $z\nu$ signed samples. Thus
\begin{equation*}
    \E[\|Y\|_2^p]\le 2z(2L_1)^{L_1}(4\nu)^{L_1}+z\exp(-\nu/2)(z\nu)^p,
\end{equation*}
where the first term follows from the $2z$ choices of a starting vertex, at most $(2L_1)^{L_1}$ pairings and at most $4\nu$ choices per pair.
The second term follows from multiplying the probability bound $z\exp(-\nu/2)$ for the exceptional event by the bound $(z\nu)^p$ on that event.
The second term is at most one for sufficiently large $N$, since $p=2L_1$, $\log(z\nu)=O(L_1)$ and $\nu\ge L_1^4$.
For an absolute constant $C$ we have
\begin{equation*}
    (\E[\|R-D\|_2^p])^{1/p}\le \frac{2}{\nu}(\E[\|Y\|_2^p])^{1/p}\le \frac{2}{\nu}(4z)^{1/p}\sqrt{8L_1\nu}\le C\sqrt{L_1/\nu},
\end{equation*}
where the first step follows from combining the two comparisons with the signed counts above and taking $p$-th roots.
The second step follows from the moment bound for $Y$. Its first term is $2z(8L_1\nu)^{L_1}$ and dominates the second, so doubling the first term and using $p=2L_1$ gives the stated bound.
The last step follows from $(4z)^{1/p}=O(1)$ since $z\le2^{L_1}$.
For the operator norm we have
\begin{equation*}
    \Pr[\|R-D\|_2>\alpha]\le (\frac{C\sqrt{L_1}}{\alpha\sqrt{\nu}})^p=(\frac{8C\sqrt{L_1}}{L_\star})^{2L_1}\le 2^{-25L_1},
\end{equation*}
where the first step follows from Markov's inequality applied to $\|R-D\|_2^p$ and the preceding moment bound.
The second step follows from $\alpha\sqrt{\nu}=L_\star/8$ and $p=2L_1$.
The last step follows from $L_\star\ge L_1$, since $8C/\sqrt{L_1}\le2^{-25/2}$ for sufficiently large $L_1$.
Adding the two failure probabilities gives at most $2^{-20L_1}$.
\end{proof}

To build links, we first sample walks conditioned on ending in a prescribed child.

\begin{definition}[Sampling in a group]
\label{def:cover_sampling}
Let $U$ be a nonsingleton group of size $z$ in Definition~\ref{def:cover_hierarchy}.
For a doubly stochastic step $Q$ on $U$ with $\|Q-J_z\|_2\le\epsilon$, divide $U$ uniformly into $b$ equal children.
For each $x\in U$ and child $D$, independently sample $\nu$ two-step walks from $x$ conditioned on ending in $D$.
A zero conditioning probability gives failure.
\end{definition}

We next specify how evenly the transition probabilities must be distributed among the children.

\begin{definition}[Balanced division]
\label{def:cover_balance}
Let $Q,b$ be defined in Definition~\ref{def:cover_sampling} and let $\alpha$ be defined in Definition~\ref{def:cover_links}.
A division is balanced if the mass of each row and each column on each child is at most $2/b$ for $Q$ and lies in $[(1-\alpha)/b,(1+\alpha)/b]$ for $Q^2$.
\end{definition}

We now show that a random division into equal parts is balanced with high probability.

\begin{lemma}[Balanced division]
\label{lem:cover_balance}
The division in Definition~\ref{def:cover_sampling} is balanced in the sense of Definition~\ref{def:cover_balance} except with probability at most $2^{-25L_1}$.
\end{lemma}
\begin{proof}
The rows and columns of $Q-J_z$ have Euclidean norm at most $\epsilon$.
Those of $Q^2-J_z=(Q-J_z)^2$ have norm at most $\epsilon^2$.
Let $v$ be a nonzero vector of sum zero and let $I_i$ be independent indicators of mean $1/b$.
Define $S:=\sum_i v_i I_i$ and let $S'$ be an independent copy.
We have
\begin{equation*}
    \E[e^{uS}]\le \E[e^{u(S-S')}]\le\exp(u^2\|v\|_2^2/2),
\end{equation*}
where the first step follows from conditional Jensen's inequality since $\E[S']=0$.
The second step follows by multiplying the bounds $\cosh(uv_i)\le\exp(u^2v_i^2/2)$, since the differences of indicators are independent symmetric variables of magnitude at most one.

For $t>0$ and $u>0$ we have
\begin{equation*}
    \Pr[|S|\ge t]\le e^{-ut}\E[e^{uS}+e^{-uS}]
    \le 2\exp(-ut+u^2\|v\|_2^2/2),
\end{equation*}
where the first step follows from Markov's inequality on the two tails and the second step follows from the exponential moment bound.
Choosing $u=t/\|v\|_2^2$ gives $2\exp(-t^2/(2\|v\|_2^2))$.

Conditioning on $\sum_i I_i=z/b$ gives a uniform child and increases the tail bound by at most $z+1$, since $z/b$ is a mode of the binomial count by the ratio of successive probabilities.
For $Q$ take $t=1/b$ and use $\|v\|_2\le\epsilon$.
For $Q^2$ take $t=\alpha/b$ and use $\|v\|_2\le\epsilon^2$.
In either case we have
\begin{equation*}
    \frac{t^2}{2\|v\|_2^2}\ge\frac{\alpha^2}{2b^2\epsilon^4}=\frac{1}{128b^2\epsilon^2}\ge\frac{L_\star^2}{128},
\end{equation*}
where the first step follows from the choices of $t$ and the two norm bounds. For $Q^2$ they give the stated lower bound directly, and for $Q$ they give $1/(2b^2\epsilon^2)$, which is larger since $\alpha<\epsilon$.
The second step follows from $\alpha=\epsilon/8$, and the last step follows from $b\epsilon\le B'\epsilon=1/L_\star$ by Definition~\ref{def:cover_links}.
Zero vectors need no estimate. Summing over the rows, columns and children of both matrices gives failure probability at most $8zb(z+1)\exp(-L_\star^2/128)\le 2^{-25L_1}$ since $b\le z\le 2^{L_1}$ and $L_\star\ge L_1$ for sufficiently large $L_1$.
\end{proof}

We next specify the accuracy needed for each ordered pair of children.

\begin{definition}[Child samples]
\label{def:cover_child_samples}
For each ordered pair of children $A,D$ in Definition~\ref{def:cover_sampling}, including $A=D$, let $F$ and $R$ be the conditional and empirical endpoint matrices from $A$ to $D$.
The samples are accurate if $\|R-F\|_2\le\alpha$ and each vertex of $D$ receives between $(1-4\alpha)\nu$ and $(1+4\alpha)\nu$ samples from $A$ for every pair, where $\alpha$ is defined in Definition~\ref{def:cover_links}.
\end{definition}

We now show that a balanced division gives accurate samples for all pairs of children with high probability.

\begin{lemma}[Incoming counts]
\label{lem:cover_counts}
For each balanced division in Definition~\ref{def:cover_balance}, the samples in Definition~\ref{def:cover_child_samples} are accurate except with probability at most $2^{-18L_1}$.
\end{lemma}
\begin{proof}
Let $\alpha$ be defined in Definition~\ref{def:cover_links}. For an ordered pair $A,D$, define $M:=b(Q^2)_{A,D}$ and let $d_x$ be its row sums.
By Definition~\ref{def:cover_balance}, all row and column sums of $M$ lie in $[1-\alpha,1+\alpha]$.
In particular, every conditioning probability is positive and $F=\operatorname{diag}(1/d_x)M$.
Each column sum of $F$ lies between $(1-\alpha)/(1+\alpha)$ and $(1+\alpha)/(1-\alpha)$, since each row is divided by its sum.
Thus the column sums are at most two and Lemma~\ref{lem:cover_concentration} applies to $F$.

On the event of that lemma, $\|R-F\|_2\le\alpha$ and for every $y\in D$ we have
\begin{equation*}
    |\sum_x R_{xy}-1|\le|\sum_x(R_{xy}-F_{xy})|+|\sum_x F_{xy}-1|\le\alpha+\frac{2\alpha}{1-\alpha}\le4\alpha,
\end{equation*}
where the first step follows from adding and subtracting the column sum of $F$ and applying the triangle inequality.
The second step follows from Lemma~\ref{lem:cover_concentration} for $R-F$ and the bounds above on the column sums of $F$.
The last step follows from $\alpha\le1/3$, which gives $2/(1-\alpha)\le3$.
Multiplying by $\nu$ gives the claimed counts. A union bound over at most $2^{2L_1}$ ordered pairs gives failure probability at most $2^{2L_1}2^{-20L_1}=2^{-18L_1}$.
\end{proof}

To continue the construction within a child, we define a step using the samples with both endpoints in that child.

\begin{definition}[Child step]
\label{def:cover_child_step}
At each vertex of $A$, list incident samples within $A$ from Definition~\ref{def:cover_child_samples}, counting each loop twice.
Pad to $(2+4\alpha)\nu$ entries with empty walks, failing if the list is too long.
A step takes a uniform entry from its current vertex, giving each oriented occurrence probability $1/((2+4\alpha)\nu)$.
Let $Q_A$ be its endpoint matrix.
\end{definition}

We now show that, with high probability, each child inherits the mixing bound needed for the next division.

\begin{lemma}[Child steps]
\label{lem:cover_mixing}
With probability at least $1-2^{-15L_1}$, the division is balanced, the samples are accurate and each $Q_A$ in Definition~\ref{def:cover_child_step} is doubly stochastic with $\|Q_A-J_{z/b}\|_2\le\epsilon$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:cover_balance} and~\ref{lem:cover_counts}, the probability of an unbalanced division or inaccurate samples is at most $2^{-25L_1}+2^{-18L_1}\le 2^{-15L_1}$.
Assume neither failure occurs.
Fix a child $A$.
Define $M:=b(Q^2)_{A,A}$ and let $d_x$ be its row sums. Define $D_0:=\operatorname{diag}(d_x)$.
Define $J:=J_{z/b}$ and let $F,R$ be as in Definition~\ref{def:cover_child_samples} for $D=A$.
We have
\begin{equation*}
    \|M-J\|_2=b\|(Q^2-J_z)_{A,A}\|_2\le b\|Q^2-J_z\|_2\le b\epsilon^2,
\end{equation*}
where the first step follows from $(bJ_z)_{A,A}=J$, and the second step follows because restricting the rows and columns to $A$ cannot increase the operator norm.
The last step follows from $Q^2-J_z=(Q-J_z)^2$ and $\|Q-J_z\|_2\le\epsilon$.
Since $MJ=D_0J$ and $F=D_0^{-1}M$, we have $F-J=D_0^{-1}(M-J)(I-J)$. Thus
\begin{equation*}
    \|F-J\|_2\le\|D_0^{-1}\|_2\|M-J\|_2\|I-J\|_2\le\frac{b\epsilon^2}{1-\alpha}\le\alpha,
\end{equation*}
where the first step follows from submultiplicativity of the operator norm applied to this factorization.
The second step follows from $d_x\ge1-\alpha$, the bound on $\|M-J\|_2$ and $\|I-J\|_2\le1$ since $I-J$ is an orthogonal projection.
The last step follows from $b\epsilon\le1/L_\star$ and $L_\star(1-\alpha)\ge8$ for sufficiently large $L_\star$, since $\alpha=\epsilon/8$.
Thus $\|R-J\|_2\le\|R-F\|_2+\|F-J\|_2\le2\alpha$, where the first step follows from the triangle inequality and the second step follows from Definition~\ref{def:cover_child_samples} and the bound just proved.

Let $\mathbf{1}$ be the all-ones vector. Each vertex has $\nu$ outgoing samples and at most $(1+4\alpha)\nu$ incoming samples, counting a loop once in each direction.
Thus the list can be padded to $(2+4\alpha)\nu$ entries, an integer since $4\alpha\nu=B'L_\star^3/2$.
Define $D_1:=\operatorname{diag}((1+4\alpha)\mathbf{1}-R^\top\mathbf{1})$. By the incoming counts, every diagonal entry lies in $[0,8\alpha]$.
The matrix $Q_A=(R+R^\top+D_1)/(2+4\alpha)$ is nonnegative and symmetric with row sums one, so it is doubly stochastic. We have
\begin{equation*}
    \|Q_A-J\|_2\le\frac{2\|R-J\|_2+\|D_1\|_2+4\alpha}{2+4\alpha}\le\frac{4\alpha+8\alpha+4\alpha}{2+4\alpha}<8\alpha=\epsilon,
\end{equation*}
where the first step follows from the triangle inequality applied to $R-J$, its transpose, $D_1$ and $-4\alpha J$, using $\|J\|_2=1$.
The second step follows from $\|R-J\|_2\le2\alpha$ and $\|D_1\|_2\le8\alpha$.
The third step follows because the numerator is $16\alpha$ and the denominator exceeds two. The last step follows from $\alpha=\epsilon/8$ in Definition~\ref{def:cover_links}.
A uniform choice from the padded list gives each oriented occurrence probability $1/((2+4\alpha)\nu)\le1/\nu$.
\end{proof}

We next describe how samples at successive levels combine to form links between distinct children.

\begin{definition}[Recursive sampling]
\label{def:cover_expansion}
In the hierarchy of Definition~\ref{def:cover_hierarchy}, a root step is a walk of Definition~\ref{def:cover_matching_walk}.
At each division in Definition~\ref{def:cover_sampling}, samples joining distinct children are links.
Samples within one child are internal.
Store both steps of each internal sample for expansion in either direction.
\end{definition}

To bound the multiplicity of matching edges, we limit how often a division can reuse each edge or internal sample.

\begin{definition}[Use counts]
\label{def:cover_uses}
At a division into $b$ children, count uses of a fixed matching edge at the root or of a fixed internal sample of the parent elsewhere.
For a sufficiently large constant $C$, the limits are $CbL_1\nu$ at the root and $CbL_1$ elsewhere.
Outside the root, at most $CL_1$ uses may be in new internal samples.
\end{definition}

We now bound the probability of exceeding a use limit at a single balanced division.

\begin{lemma}[Uses at one division]
\label{lem:cover_usage}
For a balanced division in Definition~\ref{def:cover_expansion}, each limit in Definition~\ref{def:cover_uses} fails with probability at most $\exp(-\Omega(CL_1))$.
\end{lemma}
\begin{proof}
Condition on the previous divisions and on a division satisfying Definition~\ref{def:cover_balance}.
Draw the samples of Definition~\ref{def:cover_sampling} without limiting the number of attempts.
At a nonroot group, consider a fixed oriented occurrence from $a$ to $y$ of an internal sample of its parent.
Let $D_x$ be the child of $x$.
For $i=1,2$ let $N_i$ count the internal samples using the occurrence at step $i$.
Each required child has conditioning probability at least $1/(2b)$ by Definition~\ref{def:cover_balance}.
Each oriented occurrence has probability at most $1/\nu$ by Definition~\ref{def:cover_child_step}.

For the first step we have
\begin{equation*}
    \E[N_1]\le \nu\frac{1}{\nu}\frac{\sum_{v\in D_a} Q_{yv}}{1/(2b)}
    \le \nu\frac{1}{\nu}\frac{2/b}{1/(2b)}=4,
\end{equation*}
where the first step follows from conditioning the $\nu$ walks from $a$ to end in $D_a$. The occurrence has probability at most $1/\nu$, the remaining step must go from $y$ to $D_a$, and the conditioning probability is at least $1/(2b)$.
The second step follows from the row bound in Definition~\ref{def:cover_balance}, and the last step follows from $(2/b)/(1/(2b))=4$.

For the second step of the walk, we have
\begin{equation*}
    \E[N_2]\le \nu\frac{1}{\nu}\frac{\sum_{x\in D_y} Q_{xa}}{1/(2b)}
    \le \nu\frac{1}{\nu}\frac{2/b}{1/(2b)}=4,
\end{equation*}
where the first step follows from summing over starts $x\in D_y$. Each walk must first reach $a$ and then use the specified occurrence, and conditioning on ending in $D_y$ increases its probability by a factor of at most $2b$.
The second step follows from the column bound in Definition~\ref{def:cover_balance}, and the last step follows from $(2/b)/(1/(2b))=4$.

For all samples together, at either step the expectation is at most $2b$.
Indeed, sum the disjoint destination events before bounding the total unconditioned count by $\nu/\nu=1$, using the column sums of $Q$ for the second step.
Conditioning increases the bound by at most $2b$.
At the root, fix a particular matching edge at its time in one of the two walks.
The preceding transitions are doubly stochastic, so the sum over starts of the probabilities of being at either endpoint is two.
Thus the expectation among all samples is at most $4b\nu$ for that walk.

Each count at a fixed position is a sum of independent indicators over the conditioned samples.
For a count $X$ of mean $\lambda$ before testing the samples, we have
\begin{equation*}
    \Pr[X\ge u]\le e^{-u/2}\E[e^{X/2}]\le \exp(-u/2+3\lambda/4),
\end{equation*}
where the first step follows from Markov's inequality and the second step follows from the exponential moment estimate in Lemma~\ref{lem:cover_scalar} at $t=1/2$.

For internal uses at a nonroot group, take $u=CL_1$ since $\lambda\le4$.
For all uses there, take $u=CbL_1$ since $\lambda\le2b$.
For all root uses, take $u=CbL_1\nu$ since $\lambda\le4b\nu$.
Each failure probability is $\exp(-\Omega(CL_1))$ by substitution.
Increasing $C$ absorbs the sum over the two positions and orientations.
\end{proof}

We next bound the length of a link and the number of links using a matching edge.

\begin{lemma}[Link bounds]
\label{lem:cover_multiplicity}
Under the limits in Definition~\ref{def:cover_uses}, each link uses at most $\gamma$ matching edges and each matching edge occurs at most $\Gamma$ times over all links.
\end{lemma}
\begin{proof}
Let $B',g,\nu,\gamma,\Gamma$ be defined in Definition~\ref{def:cover_links}.
The hierarchy has at most $g$ divisions on each branch by Lemma~\ref{lem:cover_links}.
Each internal occurrence can be used at most $CL_1$ times in the next generation of internal paths.
Only the last division in the construction of a link uses the bound for all samples at a nonroot group.
Let $M_e$ count the occurrences of a root edge $e$ over all links.
We have
\begin{equation*}
    M_e\le C B'L_1\nu(1+C B'L_1\sum_{l=0}^{g-2}(CL_1)^l) \le (B')^2\nu(C'L_1)^{g+2}\le\Gamma,
\end{equation*}
where the first step follows from the use limits in Definition~\ref{def:cover_uses} and $b\le B'$. Each root use either gives a link directly or contributes through $l$ internal divisions and one final link division.
The second step follows by summing the geometric series and increasing the absolute constant $C'$ to absorb the fixed factors.
The last step follows from $(B')^2\nu=2^{4h'+4L_2}$ and $(C'L_1)^{g+2}=2^{O(gL_2)}$ in the bound for $\Gamma$ in Definition~\ref{def:cover_links}.

Each division at most doubles the length, so a link uses at most $2^gt$ matching edges.
Since $t=19L_1^2$ by Lemma~\ref{lem:cover_matchings} and $L_1\le 2^{L_2}$, we have $2^gt\le 19\cdot 2^{g+2L_2}\le\gamma$ for a suitable absolute constant in Definition~\ref{def:cover_links}.
\end{proof}

Finally, we bound the work and failure probability of the entire construction.

\begin{lemma}[Link construction]
\label{lem:cover_link_build}
Constructing and verifying the links of Definition~\ref{def:cover_hierarchy} takes $q\Gamma$ work.
Conditional on the endpoint bound in Lemma~\ref{lem:cover_matchings}, the failure probability is at most $1/8$ for sufficiently large $N$.
\end{lemma}
\begin{proof}
At the root use the entire walk of Lemma~\ref{lem:cover_matchings} for one step as in Definition~\ref{def:cover_expansion}.
For sufficiently large $N$, the root error on the indicated event is at most $2^{-L_1/16}\le 2^{-h'-L_2}=\epsilon$.
The inequality follows from $h'+L_2=L_3+L_2=o(L_1)$, and the equality follows from $B'=2^{h'}$ and $L_\star=2^{L_2}$ in Definition~\ref{def:cover_links}.
At each division, draw the samples in Definition~\ref{def:cover_sampling} and check the incoming counts of Lemma~\ref{lem:cover_counts} before using a child for another division.
Reject on failure.
Otherwise the internal samples give the padded lists of Definition~\ref{def:cover_child_step}.
On the success event of Lemma~\ref{lem:cover_mixing}, the operator bound needed at each subsequent division is the same as at the first.

Let $C$ be defined in Definition~\ref{def:cover_uses}.
Use independent $100L_1$-bit keys to order a group uniformly, rejecting ties.
Sample each conditioned path by rejection with at most $CbL_1$ attempts.
A uniform list index can be sampled by taking the least sufficient number of random bits and rejecting excess values, with at most $CL_1$ tries.
Reject the construction on reaching any cap without success.
Comparing to unlimited sampling, the probability of a cap failure per draw is at most $\exp(-\Omega(CL_1))$ while the divisions satisfy Definition~\ref{def:cover_balance}.
There are at most $2q$ groups and at most $qB'\nu$ samples per level. Since $q\le2^{L_1}$, $g\le L_1$ and $(B')^2\nu=2^{4h'+4L_2}=2^{o(L_1)}$, the number of draws and tests including the caps is at most $2^{4L_1}$ for sufficiently large $L_1$.
Expose one group at a time, counting only the first failure.
Apply Lemma~\ref{lem:cover_mixing} conditionally at each group and Lemma~\ref{lem:cover_usage} for each use count.
The union bound over groups, counts, key collisions and caps gives failure probability at most $1/8$ for sufficiently large $C,L_1$.
On success Lemma~\ref{lem:cover_multiplicity} gives the required length and multiplicity bounds.

Verify the equal subdivisions, all internal list sizes and incoming counts, and the endpoints, matching steps, lengths and multiplicities of all expanded links.
Reject if any required check fails.
The norm estimates are used only to bound the probability of success.
Generation including the caps costs at most $qg(B')^2\nu L_1^{O(1)}$.
Expansion and checks take at most $qgB'\nu 2^g L_1^{O(1)}$ by traversing the stored paths, including empty steps.
Let $T$ be the total work.
We have
\begin{equation*}
    T\le qg(B')^2\nu\,2^g L_1^{O(1)}\le q2^{4h'+4L_2+O(g+L_2)}\le q\Gamma,
\end{equation*}
where the first step follows by adding generation and verification costs, the second step follows from $(B')^2\nu=2^{4h'+4L_2}$ and $g=O(L_1)$, and the last step follows from the choice of $\Gamma$ in Definition~\ref{def:cover_links}.
Every accepted family satisfies Definition~\ref{def:cover_hierarchy} and the bounds of Lemma~\ref{lem:cover_multiplicity}.
\end{proof}

\subsection{Maintaining paths after deletions}
\label{sec:cover_deletions}

We first specify how deletions affect the matching edges, terminals and links available for routing.

\begin{definition}[Disabled edges and terminals]
\label{def:cover_disabled}
Let $e$ count disabled matching edges, including those unavailable initially, and let $f$ count disabled terminals of $S$.
Disabling a terminal removes it as an endpoint.
If its removal destroys paths, disable their matching edges as well.
A link breaks when any matching edge on it is disabled.
\end{definition}

We next show how to retain many active terminals after a small number of deletions.

\begin{lemma}[Active terminals]
\label{lem:cover_survive}
For the verified links of Lemma~\ref{lem:cover_link_build}, one can maintain a decreasing active set missing at most $\Gamma(e+f)$ terminals under Definition~\ref{def:cover_disabled}.
\end{lemma}
\begin{proof}
Let $\Gamma_0$ be the multiplicity bound verified in Lemma~\ref{lem:cover_link_build}.
At most $\Gamma_0e$ links break.
At each singleton keep its terminal active until disabled.
At a larger group start with all children retained. The active vertices of the group are the union of the active sets of its retained children.
Process changes from the bottom up with the following permanent removals.
\begin{enumerate}
    \item Drop a child if it has lost more than $1/16$ of its vertices from its own active set.
    \item If two retained children have no unbroken link in one ordered direction between their active sets, drop the two children.
\end{enumerate}
For a drop of the second type the two child sizes are the same, say $w$.
From the original $\nu w$ links for that ordered pair, at most $\nu w/16+2\nu w/16$ have an inactive endpoint.
Hence at least $\nu w/2$ were broken. Charge the at most $2w$ lost vertices to these links.
An ordered pair used in this charge is never used again.

If $d(U)$ counts vertices missing at $U$ and $e(U)$ is the number of broken links between its children, we have
\begin{equation*}
    d(U)\le 16\sum_{A\text{ child of } U} d(A)+4e(U)/\nu,
\end{equation*}
where the first term accounts for retained children and children dropped by the first rule. A retained child contributes $d(A)$ missing vertices, and a child dropped by that rule has size at most $16d(A)$.
The second term follows from charging at most $2w$ vertices to at least $\nu w/2$ broken links for each pair dropped by the second rule. Each such link is charged at most once.

Every broken link contributes to $e(U)$ at just one group.
We have
\begin{equation*}
    d(S)\le16^g(f+4\sum_U e(U)/\nu)
    \le16^g(f+4\Gamma_0e/\nu)\le\Gamma(e+f),
\end{equation*}
where the first step follows from iterating the recurrence over at most $g$ levels by Lemma~\ref{lem:cover_links}. The singleton losses sum to $f$, and every term is multiplied by at most $16^g$.
The second step follows from $\sum_U e(U)\le\Gamma_0e$, since each disabled edge occurs in at most $\Gamma_0$ links.
The last step follows by absorbing $4\cdot16^g=2^{O(g)}$ into the $O(gL_2)$ term of $\log\Gamma$ in Definition~\ref{def:cover_links}.
\end{proof}

We now show how to maintain this set and connect any two active terminals using surviving links.

\begin{lemma}[Routing]
\label{lem:cover_routing}
The active set in Lemma~\ref{lem:cover_survive} takes $q\Gamma$ total work to maintain.
A walk between any two active terminals uses at most $\gamma$ available matching edges and takes $\gamma$ work.
\end{lemma}
\begin{proof}
If the two terminals lie in the same retained child, recurse there. Between two children take a surviving link and recursively join the requested endpoints to the endpoints of the link inside their respective children.
At a singleton return the empty walk.
At most $2^g$ links suffice by the depth bound of Lemma~\ref{lem:cover_links}.

Maintain lists of links by ordered pair, by endpoint and by occurrences of matching edges. Delete links from a pair list upon breakage or loss of an endpoint in the corresponding child.
When a list first empties, add the pair to a queue. Check retention and apply the first removal rule in Lemma~\ref{lem:cover_survive} before the second.
Propagate a vertex loss to its parent only once per level. On dropping a child enumerate its remaining active vertices for this propagation.
Each level contains $O(q B'\nu)$ link endpoints and $O(q)$ vertex records.
Removal of a link from a list, a first loss of a vertex and a first empty list each take $L_1^{O(1)}$ overhead in addition to the enumerated records.
The lists of matching edge occurrences have at most $qg(B'-1)\nu\gamma$ entries by Lemmas~\ref{lem:cover_links} and~\ref{lem:cover_multiplicity}.
Summing over all levels thus costs at most $q\Gamma$ by Definition~\ref{def:cover_links}.

Store, for each vertex at each level, its child identifier, and index the nonempty lists by the ordered pair of children.
Thus a query uses $L_1^{O(1)}$ work at each of fewer than $2^{g+1}$ visited groups in addition to reading the selected links.
The factor $2^{g+1}L_1^{O(1)}$ times the bound on a link length is absorbed by increasing the constant in $\gamma$.
No query scans the children of a group.
\end{proof}

To support step queries, we next describe the lists of sampled walks at each terminal and the tests they must pass.

\begin{definition}[Walk lists]
\label{def:cover_walk_lists}
For $q\ge2$, draw $\nu$ walks of Definition~\ref{def:cover_matching_walk} per terminal, all independently, ignoring deletions.
Let $R_{xy}$ be the fraction from $x$ ending at $y$.
Require column sums in $[99/100,101/100]$ and at most $C_1L_1\nu$ uses per matching edge for a large constant $C_1$.
Only the ideal experiment tests $\|R-J_q\|_2\le1/100$.
\end{definition}

We now bound the probability that the sampled lists fail any of the tests.

\begin{lemma}[Walk lists]
\label{lem:cover_core}
For the matchings of Lemma~\ref{lem:cover_matchings}, the lists in Definition~\ref{def:cover_walk_lists} pass all checks with probability at least $1-2^{-8L_1}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cover_matchings}, the endpoint bound fails with probability at most $2^{-8L_1-1}$.
Fix a matching sequence satisfying that bound and let $Q$ be its endpoint matrix.
Since $L_1\ge128$, we have $\|Q-J_q\|_2\le 2^{-L_1/16}\le1/256$.
Draw the walks in Definition~\ref{def:cover_walk_lists} independently with fresh bits and let $R$ be their empirical endpoint matrix.
By Lemma~\ref{lem:cover_concentration} with $D=Q$, except with probability at most $2^{-20L_1}$ we have
\begin{equation*}
    \|R-J_q\|_2\le\|R-Q\|_2+\|Q-J_q\|_2\le\alpha+1/256<1/100,
\end{equation*}
where the first step follows from the triangle inequality and the second step follows from $\|R-Q\|_2\le\alpha$ and the endpoint bound $\|Q-J_q\|_2\le1/256$.
The last step follows from $\alpha=1/(8B'L_\star)\le1/(8L_1)$ and $L_1\ge128$.
On the same event the column sums differ from one by at most $\alpha<1/100$, since $Q$ is doubly stochastic.

At a fixed round the sum over the starts of the probabilities of crossing a given edge is one, since the preceding transitions are doubly stochastic and the two endpoints each cross with probability $1/2$.
Thus the independent indicators have total mean $\nu$.
The exponential estimate of Lemma~\ref{lem:cover_scalar} and the union bound over $O(qL_1^2)$ edges give failure probability at most $2^{-18L_1}$ for the multiplicity check with $C_1$ large.
Averaging over the matching sequence and adding the three failure bounds gives
\begin{equation*}
    2^{-8L_1-1}+2^{-20L_1}+2^{-18L_1}\le 2^{-8L_1},
\end{equation*}
where the three terms bound failure of the endpoint estimate, the empirical estimates and the multiplicity check, respectively.
The inequality follows because each of the last two terms is at most $2^{-8L_1}/4$ for $L_1\ge128$.
This estimate includes the random cuts, without conditioning on the selection of a particular alternative.
\end{proof}

We next describe how to remove terminals that have lost too many walks and sample a step among the remaining terminals.

\begin{definition}[Retained terminals]
\label{def:cover_retained}
Treat walks in Definition~\ref{def:cover_walk_lists} as undirected edges, counting loops twice.
Delete walks using disabled edges.
Remove disabled terminals, then repeatedly remove vertices missing at least $\nu/4$ original ends.
On the remaining set $A$, pad each list of surviving ends to $4\nu$ with empty walks.
A step uses a uniform entry.
\end{definition}

We first bound the number of terminals lost through repeated removals after the initial deletions.

\begin{lemma}[Terminal loss]
\label{lem:cover_core_loss}
Suppose all checks in Definition~\ref{def:cover_walk_lists} pass.
For a large constant $C$ and $L_1^C(e+f)=o(q)$, the set $A$ in Definition~\ref{def:cover_retained} omits at most $L_1^C(e+f)$ terminals.
\end{lemma}
\begin{proof}
Let $e,f$ be defined in Definition~\ref{def:cover_disabled}.
An end is missing if its walk breaks or its other endpoint is removed.
Let $U$ be a prefix of the removals of size $u\le q/16$.
The number of original ends with both vertices in $U$ is $2\nu{\bf 1}_U^\top R{\bf 1}_U$, counting both ends of each stored walk.

We have
\begin{equation*}
    2\nu{\bf 1}_U^\top R{\bf 1}_U =2\nu(u^2/q+{\bf 1}_U^\top(R-J_q){\bf 1}_U) \le 2\nu(u^2/q+u/100) \le 2\nu u(1/16+1/100)\le \nu u/6,
\end{equation*}
where the first step follows from writing $R=J_q+(R-J_q)$ and using $\mathbf{1}_U^\top J_q\mathbf{1}_U=u^2/q$.
The second step follows from the operator norm test and $\|{\bf 1}_U\|_2^2=u$.
The third step follows from $u\le q/16$, and the last step follows from $2(1/16+1/100)=29/200\le1/6$.

At least $u-f$ removals each require $\nu/4$ missing ends.
We have
\begin{equation*}
    (\nu/4)(u-f)\le 2C_1L_1\nu e+\nu u/6 ,
\end{equation*}
where the first term bounds the ends lost to broken walks. Each of the $e$ disabled edges occurs in at most $C_1L_1\nu$ walks by Definition~\ref{def:cover_walk_lists}, and each walk has two ends.
The second term follows from the preceding bound on ends internal to $U$, since every previously removed neighbor also lies in $U$.
Rearranging gives $u\le 24 C_1 L_1 e+3f$.
Thus the prefix cannot reach $\lfloor q/16\rfloor$ in the stated range for large $q$.
If $q$ stays bounded, the assumption forces $e=f=0$.
The removal rule only shrinks $A$, and $24C_1L_1 e+3f\le L_1^C(e+f)$ for sufficiently large $C$.
\end{proof}

We next show that the walk on the retained terminals still mixes rapidly.

\begin{lemma}[Mixing after deletions]
\label{lem:cover_core_mixing}
Under the hypotheses of Lemma~\ref{lem:cover_core_loss}, from any $x\in A$ the law after $100L_1$ steps is within $2^{-10L_1}$ in total variation of uniform on $A$.
\end{lemma}
\begin{proof}
Each vertex originally had at most $(2+1/100)\nu$ ends by Definition~\ref{def:cover_walk_lists}, so the padding in Definition~\ref{def:cover_retained} is possible.
The transition matrix $P_A$ is symmetric and stochastic.
Let $B_A$ be the symmetric nonnegative matrix of broken end counts on $A$ divided by $\nu$.
Its row sums are at most $1/4$ by the removal rule. Thus $\|B_A\|_2\le1/4$ by Cauchy--Schwarz with the row weights.
Let $D$ be the diagonal padding matrix divided by $\nu$.
We have
\begin{equation*}
    \|D\|_2\le 4-(2-1/100-1/4)=2+1/100+1/4,
\end{equation*}
where the first step follows from padding the surviving lists to $4\nu$ entries. Each retained vertex started with at least $(2-1/100)\nu$ ends and lost at most $\nu/4$, so the displayed difference bounds every diagonal entry of $D$.
The second step follows by collecting the constant terms.

For a unit vector $v$ of sum zero on $A$, use its zero extension on the full set.
We have
\begin{equation*}
    \begin{aligned}
        |v^\top P_Av|&\le\frac{2\|R-J_q\|_2+\|B_A\|_2+\|D\|_2}{4}
        \le\frac{2/100+\|B_A\|_2+\|D\|_2}{4}\\
        &\le\frac{2/100+1/4+\|D\|_2}{4}
        \le\frac{2/100+1/4+2+1/100+1/4}{4}<\frac34,
    \end{aligned}
\end{equation*}
where the first step follows by applying the triangle inequality to $4P_A=(R+R^\top)_{A,A}-B_A+D$, since the uniform term vanishes on the extension.
The second step follows from $\|R-J_q\|_2\le1/100$ in Definition~\ref{def:cover_walk_lists}.
The third step follows from $\|B_A\|_2\le1/4$, and the fourth step follows from the padding bound for $D$.
The last step follows from $2/100+1/4+2+1/100+1/4=253/100<3$.

Let $\pi_A$ be uniform on $A$ and let $p_x$ be the law after $100L_1$ steps from $x$.
We have
\begin{equation*}
    \|p_x-\pi_A\|_{\rm TV}\le \sqrt q\|p_x-\pi_A\|_2/2
    \le \sqrt q(3/4)^{100L_1}/2<2^{-10L_1},
\end{equation*}
where the first step follows from Cauchy--Schwarz on $|A|\le q$ coordinates and the definition of total variation.
The second step follows by iterating the contraction of $P_A$ on zero-sum vectors. The initial point mass differs from $\pi_A$ by a vector of Euclidean norm at most one.
The last step follows from $q\le2^{L_1}$ and $(3/4)^4<1/2$, so $(3/4)^{100L_1}<2^{-25L_1}$.
\end{proof}

We now bound the work needed to maintain the lists and sample a walk after deletions.

\begin{lemma}[Walk maintenance]
\label{lem:cover_core_work}
The lists in Definition~\ref{def:cover_walk_lists} take $q\Gamma$ work to build and maintain.
Each walk of Lemma~\ref{lem:cover_core_mixing} uses $L_1^{O(1)}$ work and at most $100L_1t$ available matching edges.
\end{lemma}
\begin{proof}
For the lists in Definition~\ref{def:cover_retained}, use arrays of ends and store pointers in both directions and lists of occurrences for each matching edge.
Replace lost ends by empty entries and maintain a queue for the removal rule.
Each end is processed a constant number of times.
The $q\nu$ walks have $O(L_1^2)$ steps each, so list construction and maintenance take $q\nu L_1^{O(1)}$ work.
This is at most $q\Gamma$ by Definition~\ref{def:cover_links} after adjusting the absolute constant.
The length $4\nu$ is a power of two. Reading a selected entry in either direction costs $L_1^{O(1)}$ work.
Thus $100L_1$ steps take $L_1^{O(1)}$ work and traverse at most $100L_1t$ available matching edges.
\end{proof}

To sample a step of a connecting walk, we first consider two walks starting at the query vertices.

\begin{definition}[Walks from two endpoints]
\label{def:cover_arms}
For each of two regular vertices, a procedure draws a walk from that vertex to a regular vertex.
Both walks have length at most $b$, a power of two.
Let $\delta<1$ bound the total variation distance between their endpoint distributions.
\end{definition}

We next show how to approximate the required draw by sampling just one of the two walks.

\begin{lemma}
\label{lem:cover_draw}
In Definition~\ref{def:cover_arms}, there is a law of connecting walks of length at most $2b$ whose indexed draw with bound $2b$ can be simulated within total variation $\delta$ by running one procedure.
\end{lemma}
\begin{proof}
Couple the endpoints by placing the minimum of the two probabilities at every vertex on the diagonal.
The remaining masses have disjoint supports and can be coupled by a product after normalization if they are positive.
Conditional on the endpoints use the given conditional walk distributions.
With probability at least $1-\delta$ the endpoints agree. On this event concatenate the first walk and the reverse of the second.
On the complementary event substitute a fixed successful pair, which exists since $\delta<1$.
Use a fixed order for distinct vertices and reverse the law for the reverse query. For equal vertices simply take the empty walk.

For the draw in Definition~\ref{def:cover_indexed_step}, give each arm probability $1/2$.
On the chosen arm use one uniform integer in $\{1,\ldots,b\}$ to select an indexed occurrence in order along the arm, returning $\bot$ for the unused integers.
On the second arm reverse the step and its index.
Since the joint is regular, each indexed occurrence in the concatenation has probability $1/(2b)$ conditional on the pair.
Before the substitution this draw needs only the marginal law of the selected arm and is implemented directly.
The substitution changes its law by at most $\delta$.
No conditional endpoint distribution has to be evaluated.
In particular the short law can be used for a linear expectation involving every step of the walk, even when no entire connecting walk has been sampled by the implementation.
\end{proof}

Before analyzing a cluster, we compare link lengths and edge multiplicities with $K$.

\begin{lemma}
\label{lem:cover_scales}
Under Definition~\ref{def:cover_scales}, the parameters $L_1,P,\mu,L,\gamma$ are $K^{o(1)}$, $\log\gamma=O(\Lambda)$ and $\Gamma\le K^{1/4}$.
\end{lemma}
\begin{proof}
Let $L_1,L_2,L_3$ be defined in Definition~\ref{def:flow_scales} and let $r,a,P,L$ be defined in Definition~\ref{def:cover_parameters}.
By Definition~\ref{def:cover_links}, $h'=L_3$ and $g=\lceil L_1/L_3\rceil=\Lambda$.
Since $L_2=O(\Lambda)$, we have $\log\gamma=O(g+L_2)=O(\Lambda)$.
Choose an absolute constant $C$ after all fixed enlargements of $\Gamma$ in the preceding lemmas. We have
\begin{equation*}
    \log\Gamma\le4L_3+4L_2+C\Lambda L_2\le(4+C)(L_3+L_2)\le C_zL_3/4=z/4,
\end{equation*}
where the first step follows from $h'=L_3$ and $g=\Lambda$ in Definition~\ref{def:cover_links}.
The second step follows from $\Lambda L_2\le L_1L_2/L_3+L_2\le L_3+L_2$, using $\Lambda=\lceil L_1/L_3\rceil$ and $L_3^2\ge L_1L_2$.
The third step follows for sufficiently large $N$ by choosing $C_z>4(4+C)$, since $L_2=o(L_3)$.
The last step follows from $z=C_zL_3$ in Definition~\ref{def:cover_scales}.
Exponentiating gives $\Gamma\le K^{1/4}$.

By Definition~\ref{def:cover_parameters}, $L=2L_1^3r$ and $r\le R+2$. Thus $\log L\le\log(R+2)+1+3\log L_1=\log(R+2)+O(L_2)$, where the first step follows by taking logarithms and the second step follows from $L_2=\lceil\log L_1\rceil$.
Thus $\log L=O(\Lambda)$ by the radius bound.
Since $L_2+\Lambda=o(L_3)$, both $L$ and $\gamma$ are $K^{o(1)}$.
The same holds for $L_1,P,\mu$ by their polynomial bounds in $L_1$.
\end{proof}

To find a separator, we first modify the graph by replacing each vertex in a designated set by one leaf per incidence.

\begin{definition}[Modified restriction]
\label{def:cover_modified}
Let $K$ be defined in Definition~\ref{def:cover_scales}.
In a restriction with $m>K^{14}$ regular vertices, replace each vertex in a set $F$ of regular vertices by one regular leaf per incidence, retaining its special endpoint and length.
Define $D:=4C_2L_1L$ for a sufficiently large absolute integer $C_2$.
\end{definition}

We next specify how a family of partitions into small parts can certify that the selected vertices form a separator.

\begin{definition}[Padded partitions]
\label{def:cover_padded}
A family of partitions of the regular vertices in Definition~\ref{def:cover_modified} is padded if every regular ball of radius $2L$ lies in a part of some partition.
A separator consists of $F$ with $|F|\le m/K^2$ and $O(L_1)$ such partitions, padded and with at most $2m/K$ regular vertices per part.
\end{definition}

We now show how to construct padded partitions of bounded diameter.

\begin{lemma}[Padded partitions]
\label{lem:cover_partitions}
In Definition~\ref{def:cover_modified}, one can construct $O(L_1)$ padded partitions with parts of diameter at most $D$ in expected $m(\mu+1)L_1^{O(1)}$ work.
\end{lemma}
\begin{proof}
Let $D$ be defined in Definition~\ref{def:cover_modified}.
Construct $C_1L_1$ partitions by the geometric shifts of Lemma~\ref{lem:flow_covers} at scale $2L$, applied to the whole graph with its incidence lengths and then restricted to regular vertices.
The score of a center $y$ at $v$ is $2L j_y-\operatorname{dist}(y,v)$ with $\Pr[j_y=i]=2^{-i-1}$ for $i\ge 0$.
Increasing just the winning integer by three preserves the winner at $v$ and forces a margin greater than $4L$.
The winner is recoverable from the modified scores, so this event has probability at least $1/8$.
Thus the entire closed radius-$2L$ ball is together with probability at least $1/8$ per partition.
Before restricting to regular vertices, check that for every vertex there is at least one partition in which its distance to the complement of its part exceeds $2L$.
Reject the batch on failure of this test or if any integer exceeds $C_2L_1$.
There are $O(m(\mu+1))=2^{O(L_1)}$ vertices, so choosing $C_1,C_2$ sufficiently large gives success probability at least $1/2$ by the union bound.
One can stop generating an integer when it exceeds the cap. The shortest path searches of Lemma~\ref{lem:flow_covers} take $m(\mu+1)L_1^{O(1)}$ work.
The diameter of each accepted part in the modified graph is at most $D$, since the winning score is nonnegative.
Thus the accepted family is padded as in Definition~\ref{def:cover_padded}, and at most two batches are needed in expectation.
\end{proof}

We next describe a greedy matching procedure for terminals in a large part.

\begin{definition}[Greedy matching]
\label{def:cover_greedy}
Let $D$ be defined in Definition~\ref{def:cover_modified}.
Choose $q$ original vertices outside $F$ from one part of diameter at most $D$, with $q$ a power of two in $[m/(2K),m/K]$.
For a bisection, greedily pair unused opposite vertices by paths of length at most $D$ outside $F$.
Define $\kappa:=K^8$. Remove a regular vertex upon its $\kappa$-th path, counting endpoints.
\end{definition}

We now bound how often failed matchings enlarge $F$ and how large $F$ can become.

\begin{lemma}[Progress]
\label{lem:cover_progress}
Start with $F=\emptyset$.
Add the saturated set if Definition~\ref{def:cover_greedy} leaves more than $q/K$ unmatched per side.
At most $16K^4$ additions occur and $|F|\le m/K^2$.
\end{lemma}
\begin{proof}
Let $D$ and $\kappa$ be defined in Definitions~\ref{def:cover_modified} and~\ref{def:cover_greedy}, respectively.
Before the round every pair of the chosen terminals has distance at most $D$ outside $F$, since a path between original vertices need not visit a pendant leaf.
Matched terminals remain available for transit until saturated.
Let $Z$ be the saturated regular vertices removed in this round.
We have
\begin{equation*}
    |Z|\le q(D+1)/\kappa,
\end{equation*}
where the bound follows by counting vertex occurrences on the paths. Each saturated vertex accounts for $\kappa$ occurrences, and the at most $q$ paths have at most $D+1$ vertices each.
Suppose the round leaves more than $q/K$ terminals unmatched per side and add $Z$ to $F$.
Since $(D+1)/\kappa\le 1/(2K)$ by Lemma~\ref{lem:cover_scales}, at least $q/(2K)$ unmatched vertices on each side survive outside $Z$.
Every such opposite pair was at distance at most $D$ before this round and now has distance greater than $D$ after deleting $F$.
The number of original pairs at distance at most $D$ after deleting $F$ can only decrease.
Each such round eliminates at least $(q/(2K))^2$ pairs by multiplying the two surviving counts.
This is at least $m^2/(16K^4)$ since $q\ge m/(2K)$.
There are initially at most $m^2$ pairs, so there are at most $16K^4$ additions to $F$.
We have
\begin{equation*}
    |F|\le 16K^4 m(D+1)/\kappa
    =16K^4 m(D+1)/K^8\le m/K^2,
\end{equation*}
where the first step follows by summing the bound on $|Z|$ with $q\le m$, the second step follows from $\kappa=K^8$, and the last step follows from $16(D+1)\le K^2$ for large $N$ by Lemma~\ref{lem:cover_scales}.
This argument includes the case $Z=\emptyset$, in which the indicated failure is impossible.
\end{proof}

We next specify which paths, links and walk lists to keep after a successful matching.

\begin{definition}[Terminal output]
\label{def:cover_terminal_output}
For the $q$ terminals in Definition~\ref{def:cover_greedy}, complete each matching by at most $q/K$ unavailable edges.
Keep the paths of length at most $D$ for the other edges.
The output consists of these terminals and matchings, links satisfying Definitions~\ref{def:cover_links} and~\ref{def:cover_hierarchy} and the walk lists in Definition~\ref{def:cover_walk_lists} passing all checks.
\end{definition}

We now show how to obtain either these terminal structures or a separator in a large cluster.

\begin{lemma}[Local alternatives]
\label{lem:cover_alternative}
For $m>K^{14}$ in Definition~\ref{def:cover_scales}, expected work $mK^{4+o(1)}$ suffices to construct either the output of Definition~\ref{def:cover_terminal_output} or a separator as in Definition~\ref{def:cover_padded}.
\end{lemma}
\begin{proof}
In the ideal experiment of Definition~\ref{def:cover_experiment}, start with $F=\emptyset$ and construct the partitions of Lemma~\ref{lem:cover_partitions}.
If each part contains at most $m/K$ original vertices outside $F$, return the partitions and $F$.
At every such test $|F|\le m/K^2$ by Lemma~\ref{lem:cover_progress}.
Each part has at most $\mu|F|$ new leaves.
For its size we have
\begin{equation*}
    m/K+\mu|F|\le m/K+\mu m/K^2\le 2m/K,
\end{equation*}
where the first step follows from the bound on $|F|$ and the second step follows from $\mu\le K$ by Lemma~\ref{lem:cover_scales}.
Thus the output is a separator as in Definition~\ref{def:cover_padded}.

Otherwise choose a terminal set $S$ of size $q$ from a larger part as in Definition~\ref{def:cover_greedy}.
Run Lemma~\ref{lem:cover_matchings} on $S$ and use the greedy matching for each bisection.
Lemma~\ref{lem:cover_bfs} implements each round with the unmatched vertices on one side as sources and those on the other as targets, deleting saturated vertices.
If more than $q/K$ terminals per side remain unmatched, add the saturated vertices to $F$ by Lemma~\ref{lem:cover_progress}, discard the attempt and recompute the partitions.
In every other round complete the matching arbitrarily on the unmatched vertices and mark these added edges unavailable.
Remove the saturation restrictions before the next round.
After the $t$ rounds of Lemma~\ref{lem:cover_matchings}, try Lemmas~\ref{lem:cover_link_build} and~\ref{lem:cover_core} with independent samples given the matching sequence.
If any required check fails, redo the matching construction with fresh random choices.
Otherwise return $S$, the matching paths and the two verified structures of Definition~\ref{def:cover_terminal_output}.
Each available edge has a path of length at most $D$ by Definition~\ref{def:cover_greedy}.

For the probability calculation complete a hypothetical failed round by any matching and continue the cut process even if it would have added to $F$.
Let $E$ be the event that we neither add to $F$ nor accept both structures.
We have
\begin{equation*}
    \Pr[E]\le 2^{-8L_1-1}+1/8+2^{-8L_1}<1/4,
\end{equation*}
where the first step follows from a union bound on the completed process. The three terms bound the matching failure in Lemma~\ref{lem:cover_matchings}, the failure in Lemma~\ref{lem:cover_link_build} given good matchings, and the failure of the checks in Lemma~\ref{lem:cover_core}, respectively.
The second step follows from $L_1\ge128$, which gives $2^{-8L_1-1}+2^{-8L_1}<1/8$.
In particular we never condition the matching estimate on the greedy search having succeeded.
At a fixed $F$ we therefore need a constant expected number of trials before acceptance or a strict increase of $F$.
By Lemma~\ref{lem:cover_partitions}, the partitions cost $m(\mu+1)L_1^{O(1)}$ expected work, including rejections.
Each successful query matches two previously unmatched terminals, so a round makes at most $q$ successful queries and at most one unsuccessful query.
A matching round takes $m(\mu+1)(D+1)L_1^{O(1)}$ work by Lemma~\ref{lem:cover_bfs}, including reading at most $q$ paths, each with at most $D$ incidences.
Saturation counters require only the vertices visited by these paths and comparisons with $\kappa$.
Let $\Gamma$ be defined in Definition~\ref{def:cover_links}.
There are $O(L_1^2)$ rounds and the links and walk lists each cost at most $q\Gamma$ by Lemmas~\ref{lem:cover_link_build} and~\ref{lem:cover_core_work}.
For verification we have
\begin{equation*}
    q\Gamma\le (m/K)\Gamma\le (m/K)K^{1/4}=mK^{-3/4},
\end{equation*}
where the first step follows from $q\le m/K$, the second step follows from $\Gamma\le K^{1/4}$ in Lemma~\ref{lem:cover_scales}, and the last step follows from $K^{1/4}/K=K^{-3/4}$.
By Lemma~\ref{lem:cover_scales} the costs total $mK^{o(1)}$ per trial.
By Lemma~\ref{lem:cover_progress}, at most $16K^4$ increases of $F$ are possible, giving expected work $mK^{4+o(1)}$.
\end{proof}

To analyze queries in the terminal case, we first specify the required walk lengths, running times and sampling accuracy.

\begin{definition}[Local query bounds]
\label{def:cover_query_bounds}
Let $\gamma$ be defined in Definition~\ref{def:cover_links}.
An explicit walk takes $L\gamma L_1^{O(1)}$ time and length.
For a law of walks of length at most $LL_1^{O(1)}$, the indexed draw of Definition~\ref{def:cover_indexed_step} takes $LL_1^{O(1)}$ work with total variation error at most $2^{-9L_1}$.
\end{definition}

We next show how to support both queries on at least half the terminals for a bounded number of edits.

\begin{lemma}[Terminal queries]
\label{lem:cover_terminal_queries}
The terminal case of Lemma~\ref{lem:cover_alternative} keeps at least $q/2$ terminals active for $\lfloor m/K^{12}\rfloor$ edits with $mK^{o(1)}$ maintenance work and queries as in Definition~\ref{def:cover_query_bounds}.
\end{lemma}
\begin{proof}
Let $q,\kappa$ be defined in Definition~\ref{def:cover_greedy} and let $t$ be the number of matchings in Lemma~\ref{lem:cover_matchings}.
Use the intersection of the two decreasing sets of Lemmas~\ref{lem:cover_survive} and~\ref{lem:cover_core_loss} as active terminals.
Store each physical path of length at most $D$ with lists at its incidences.
Disable a matching edge when an incidence of its path disappears. A copied incidence does not invalidate an old one that is retained.
A regular vertex deletion disables its terminal if present and all paths using the vertex.
Each regular vertex occurs at most $t\kappa$ times in the paths.
Let $e,f$ be defined in Definition~\ref{def:cover_disabled} after $v\le m/K^{12}$ edits.
We have
\begin{equation*}
    e+f\le tq/K+(t\kappa+1)v,
\end{equation*}
where the first term counts at most $q/K$ initially unavailable edges in each of the $t$ matchings by Definition~\ref{def:cover_terminal_output}.
The second term follows because each edit disables at most $t\kappa$ additional edges and at most one terminal.

For the edit fraction we have
\begin{equation*}
    v/q\le (m/K^{12})/q\le (m/K^{12})/(m/(2K))=2/K^{11},
\end{equation*}
where the first step follows from the edit limit $v\le m/K^{12}$ and the second step follows from $q\ge m/(2K)$ in Definition~\ref{def:cover_greedy}.
The last step follows by canceling $m$ and using $K/K^{12}=K^{-11}$.

For the number of losses per terminal we have
\begin{equation*}
    (e+f)/q\le t/K+(t\kappa+1)v/q\le t/K+2(t\kappa+1)/K^{11},
\end{equation*}
where the first step follows from the bound on $e+f$ and the second step follows from the bound on $v/q$.
Since $\kappa=K^8$ and $t=O(L_1^2)=K^{o(1)}$ by Lemmas~\ref{lem:cover_matchings} and~\ref{lem:cover_scales}, the right hand side is $K^{-1+o(1)}$.

Thus $L_1^C(e+f)=o(q)$ for every fixed $C$, as required by Lemma~\ref{lem:cover_core_loss}.
Let $\rho$ be the fraction missing from the intersection.
With $\Gamma$ defined in Definition~\ref{def:cover_links}, we have
\begin{equation*}
    \rho\le(\Gamma+L_1^C)(e+f)/q
    \le(K^{1/4}+L_1^C)(e+f)/q=o(1),
\end{equation*}
where the first step follows from bounding the number missing from the intersection by the sum of the losses in Lemmas~\ref{lem:cover_survive} and~\ref{lem:cover_core_loss}.
The second step follows from $\Gamma\le K^{1/4}$ in Lemma~\ref{lem:cover_scales}.
The last step follows from $(e+f)/q\le K^{-1+o(1)}$ and $L_1^C=K^{o(1)}$, which bound the product by $K^{-3/4+o(1)}$.

Thus fewer than $q/2$ terminals are missing for all sufficiently large $N$.
Store the incidence occurrences on the matching paths explicitly, using at most $tq(D+1)$ records. Upon a deletion scan its list once.
By Lemmas~\ref{lem:cover_routing} and~\ref{lem:cover_core_work}, updating both sets and their lists costs $O(q\Gamma)$ in total.
Including the restriction's edits, this is $mK^{o(1)}$ by Lemma~\ref{lem:cover_scales}.
By Lemma~\ref{lem:cover_routing}, an explicit connection uses at most $\gamma$ matching edges, so expanding the paths takes $O(D\gamma)=L\gamma L_1^{O(1)}$ time and length.
For the short law apply Lemma~\ref{lem:cover_draw} to the two walks of Lemma~\ref{lem:cover_core_mixing}, expanding each available edge by its stored physical path of length at most $D$.
Both walks mix on the same retained set of that lemma even if the other structure has dropped some of its vertices as endpoints.
Their endpoint distributions differ by at most $2\cdot 2^{-10L_1}$ in total variation.
The intersection is used only to choose the two starting terminals.
Take the bound $b$ in Lemma~\ref{lem:cover_draw} to be a power of two at least $100L_1tD$, which can be chosen of order $LL_1^{O(1)}$.
By Lemma~\ref{lem:cover_draw}, a single arm suffices with error at most $2^{-9L_1}$.
Lemma~\ref{lem:cover_core_work} and expansion of the selected arm give the $LL_1^{O(1)}$ work bound.
\end{proof}

\subsection{Removing a separator}
\label{sec:cover_boundary}

We first show how one separator can certify splits throughout a size interval.

\begin{lemma}[Persistent certificate]
\label{lem:cover_persist}
After deleting the set $F$ in Lemma~\ref{lem:cover_alternative}, each surviving regular vertex gives certificate (b) of Definition~\ref{def:cover_certificate} for the rest of the size interval.
\end{lemma}
\begin{proof}
Let the size intervals be defined in Definition~\ref{def:cover_intervals}.
Keep the old identifier for the retained side of a split as in Definition~\ref{def:cover_split}.
When Lemma~\ref{lem:cover_alternative} returns a separator at size $m$, mark the identifier for the rest of its interval and request deletion of $F$ from the entire cover.
Record the current $F$ even if it is empty.
After these removals every radius-$L$ ball in the restriction has at most $2m/K$ regular vertices.
Indeed such a ball avoids $F$, so its walks at the partition time are present in the modified graph without using the new leaves.
The padding in Definition~\ref{def:cover_padded} puts the ball inside a single part.
By Lemma~\ref{lem:cover_model}, all future walks in this restriction map to walks of no greater length on the same regular vertices at that time.
Thus the bound persists under further losses, also on the retained side of an annulus split.

Throughout the remaining interval the current size exceeds $m/2$.
Hence any surviving regular vertex gives certificate (b) of Definition~\ref{def:cover_certificate} since $2m/K<m/4$.
Use it repeatedly on the marked identifier until it ends its interval.
Each new child starts a separate interval with no mark.
This does not require maintaining the partitions or building covers on them.
An empty $F$ uses the same rule without a request.
If additional deletions already ended the interval, discard the mark and start from the new size.
Finish pending deletions before testing a restriction, with no queries during this processing.
\end{proof}

We now combine terminal queries with local searches to decide when a cluster needs repair.

\begin{lemma}[Local queries]
\label{lem:cover_local_queries}
Under Definition~\ref{def:cover_scales}, a nonempty cluster supplies a split certificate, returns a separator or supports both queries with the bounds in Definition~\ref{def:cover_query_bounds}.
\end{lemma}
\begin{proof}
For a marked identifier use Lemma~\ref{lem:cover_persist}.
At the first initialization of an identifier with $m\le K^{14}$ current regular vertices, use a separate structure of Lemma~\ref{lem:cover_bfs} from every regular vertex to distance $2L$.
Keep a list of sources having some regular vertex out of range.
Drop a source upon its deletion and keep the other structures through subsequent intervals of this identifier.
If the list is nonempty supply an out-of-range pair. Otherwise return a shortest path on request.
By Lemma~\ref{lem:cover_bfs}, the $m$ structures, including their lists, have total maintenance cost at most
\begin{equation*}
    m^2(\mu+1)(2L+1)L_1^{O(1)} \le mK^{14}(\mu+1)(2L+1)L_1^{O(1)} =mK^{14+o(1)},
\end{equation*}
where the first step follows from applying $m\le K^{14}$ to one factor of $m$.
The second step follows from Lemma~\ref{lem:cover_scales}, since $\mu+1$, $2L+1$ and every fixed power of $L_1$ are all $K^{o(1)}$.

At a larger size use Lemma~\ref{lem:cover_alternative}.
Return the separator if obtained.
In the terminal case maintain distances up to $2L$ from the shrinking set of active terminals by Lemma~\ref{lem:cover_bfs}.
If a vertex is beyond the range, supply it and any active terminal.
Otherwise use the two paths to active terminals of total length at most $4L$ and use Lemma~\ref{lem:cover_terminal_queries} between these terminals.
For a short draw, split the budget among these three portions in proportion to their length bounds, choosing one portion.
Within a portion give each indexed occurrence probability equal to the reciprocal of that portion's bound, with unused probability assigned to $\bot$.
Thus every occurrence has the required unconditional probability and only one approximate draw is needed.
Choose integral powers of two as upper bounds and enlarge by padding as necessary.
A direct shortest path in the small case has an exact draw by reading it.
In the terminal case the distances cost $mK^{o(1)}$ to maintain by Lemmas~\ref{lem:cover_bfs} and~\ref{lem:cover_scales}.
The additional $4L$ length and work preserve the bounds of Definition~\ref{def:cover_query_bounds}.
\end{proof}

We next bound the cost of repairs and rebuilds over all size intervals.

\begin{lemma}[Local maintenance]
\label{lem:cover_local_work}
Under Definitions~\ref{def:cover_scales} and~\ref{def:cover_intervals}, the local cost is $m_0K^{16+o(1)}$ on every history when each search is charged its conditional expected work at the start.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:cover_local_queries} under the hypotheses of Definition~\ref{def:cover_scales}, allowing additional deletions and special splits as in Theorem~\ref{thm:decremental_cover}.
In the terminal case of Lemma~\ref{lem:cover_alternative} use the edit budget of Lemma~\ref{lem:cover_terminal_queries}.
Restart upon exhaustion of the edit budget.
If a batch reaches or exceeds the remaining budget, apply it to the restriction and rebuild on the resulting graph before using a certificate or a walk.
Charge the full budget to the batch and the preceding edits since initialization.
If a batch ends an interval, start directly with the next interval, unless the restriction is empty.
A split copying a list from one special vertex is processed as a whole.
By Lemma~\ref{lem:cover_persist}, a marked interval needs no further searches of Lemma~\ref{lem:cover_alternative}.

For one identifier of initial size $m_1$, the sizes at the beginnings of its intervals sum to at most $2m_1$ by geometric decay.
Consider a terminal construction at size $m_I$ that exhausts its budget and causes another initialization in the same interval.
For the number $v_I$ of edits charged to this construction, we have
\begin{equation*}
    v_I\ge\lfloor m_I/K^{12}\rfloor\ge m_I/(2K^{12}),
\end{equation*}
where the first step follows from exhaustion of the edit budget in Lemma~\ref{lem:cover_terminal_queries}.
The second step follows from $\lfloor x\rfloor\ge x/2$ for $x\ge2$, since a terminal construction starts at size $m_I>K^{14}$ and hence $x=m_I/K^{12}>K^2$.

The charged edits are disjoint, and the restriction has $O(m_1(\mu+1))$ edits over its lifetime.
Let $M$ be the sum of the sizes at all initializations of this identifier.
We have
\begin{equation*}
    M\le 2m_1+\sum_I m_I \le 2m_1+2K^{12}\sum_I v_I =O(m_1K^{12}(\mu+1)),
\end{equation*}
where the first step follows from the geometric bound $2m_1$ on the sum of the initial sizes of the intervals. Each restart within an interval has size at most the preceding construction size $m_I$.
The second step follows from $m_I\le2K^{12}v_I$.
The last step follows from $\sum_I v_I=O(m_1(\mu+1))$, since the charged sets of edits are disjoint.

By Lemmas~\ref{lem:cover_alternative} and~\ref{lem:cover_terminal_queries}, charge $mK^{4+o(1)}$ for a large initialization at size $m$ before knowing its outcome, including local maintenance and disposal.
Charge the direct case just once at size at most $m_1$.
The large initializations cost at most $MK^{4+o(1)}$ in total.
Substituting the bound on $M$ and using $\mu=K^{o(1)}$ gives an allowance of $m_1K^{16+o(1)}$ per identifier, including the direct case.

Summing over identifiers gives
\begin{equation*}
    \sum_{\rm identifiers} m_1K^{16+o(1)}
    \le m_0P K^{16+o(1)}=m_0K^{16+o(1)},
\end{equation*}
where the first step follows from Lemma~\ref{lem:cover_membership}. Each vertex in the initial cluster of an identifier accounts for one of the at most $m_0P$ cumulative entries.
The second step follows from $P=K^{o(1)}$ in Lemma~\ref{lem:cover_scales}.
The additional work in Lemma~\ref{lem:cover_reporting} is $m_0K^{o(1)}$ by Lemma~\ref{lem:cover_scales}.
\end{proof}

It remains to bound the total number of vertex deletions requested when separators are returned.

\begin{lemma}[Separator requests]
\label{lem:cover_requests}
For the process in Lemma~\ref{lem:cover_local_work}, cluster sizes at separator returns sum to at most $2m_0P$.
At most $2m_0P/K^2$ vertex deletions are requested in total.
\end{lemma}
\begin{proof}
Let $P$ be defined in Definition~\ref{def:cover_parameters} and let $K$ be defined in Definition~\ref{def:cover_scales}.
Let $m_1$ denote the initial size of each identifier.
By Lemma~\ref{lem:cover_persist}, each identifier returns at most one separator in each size interval, even if $F$ is empty.
Let $\mathcal I$ index the separator returns of Lemma~\ref{lem:cover_alternative}, with size $m_i$ and requested set $F_i$ at use $i$.
We have
\begin{equation*}
    \sum_{i\in\mathcal I}m_i\le \sum_{\rm identifiers}2m_1\le 2m_0P,
\end{equation*}
where the first step follows from Lemma~\ref{lem:cover_persist} and Definition~\ref{def:cover_intervals}. Each interval contributes at most one separator, and successive interval sizes for an identifier decrease by at least a factor of two.
The second step follows from $\sum_{\rm identifiers}m_1\le m_0P$ by Lemma~\ref{lem:cover_membership}.

For the total number of requested vertices, we have
\begin{equation*}
    \sum_{i\in\mathcal I}|F_i|\le \frac{1}{K^2}\sum_{i\in\mathcal I}m_i
    \le \frac{2m_0P}{K^2},
\end{equation*}
where the first step follows from $|F_i|\le m_i/K^2$ for every separator in Definition~\ref{def:cover_padded}, and the second step follows from the preceding bound on $\sum_{i\in\mathcal I}m_i$.
The factor $K^{12}$ for exhausted budgets does not enter this sum.
\end{proof}

\subsection{Total work, space and coupling}
\label{sec:cover_guarantees}

We now combine the local bounds to obtain the expected maintenance time and space usage of the entire cover.

\begin{lemma}
\label{lem:cover_total}
In the ideal experiment of Definition~\ref{def:cover_experiment}, initialization and adaptive updates in Theorem~\ref{thm:decremental_cover} take $s'2^{O(L_3)}$ expected time and use $s'2^{O(L_3)}$ words of $O(\log N)$ bits each.
\end{lemma}
\begin{proof}
Let $T$ be the maintenance work of Algorithm~\ref{alg:decremental_cover}, including reading the input.
The search charges in Lemma~\ref{lem:cover_local_work} are conditional on the history at each start and include rejected attempts.
Their sum is bounded on every history.
We have
\begin{equation*}
    \E[T]\le O(s')+m_0K_{\rm c}^{16+o(1)}
    \le O(s')+s'K_{\rm c}^{16+o(1)}\le s'2^{O(L_3)},
\end{equation*}
where the first step follows from adding the input cost to the conditional charges of Lemma~\ref{lem:cover_local_work}. On each finite prefix, the law of total expectation gives the expected cost from these charges. Monotone convergence then gives the bound for the full execution without conditioning on future requests.
The second step follows from $m_0\le s'$, and the last step follows from $K_{\rm c}=2^{C_zL_3}$ in Definition~\ref{def:cover_scales}.

All graph identifiers have $O(L_1)$ bits, reusing storage for rejected trials. The dyadic calculations of Lemma~\ref{lem:cover_matchings} use $L_1^{O(1)}$ word operations per arithmetic operation.

For a cover with $m_0$ initial regular vertices, the sum of the initial cluster sizes is at most $m_0(2L_1+1)(L_1+1)$ by Lemma~\ref{lem:cover_membership}.

Let $K_{\rm c}$ be defined in Definition~\ref{def:cover_scales}, $L$ in Definition~\ref{def:cover_parameters} and $\Gamma$ in Definition~\ref{def:cover_links}.
A cluster of initial size $m$ uses $mK_{\rm c}^{O(1)}$ words.
At size at most $K_{\rm c}^{14}$, Lemma~\ref{lem:cover_local_queries} maintains at most $K_{\rm c}^{14}$ bounded searches.
At larger sizes, each attempt in Lemma~\ref{lem:cover_alternative} stores $O(L_1)$ partitions, $O(L_1^2)$ matchings on $q\le m$ terminals with paths of length $O(L_1L)$ and $O(q\Gamma)$ entries for links and walks.
We apply the matchings to vectors and reuse storage after rejected attempts.
Dyadic entries and sampling remainders use $L_1^{O(1)}$ bits each by Lemmas~\ref{lem:cover_matchings} and~\ref{lem:flow_bits}.
Since $L_1,L,\Gamma\le K_{\rm c}=2^{O(L_3)}$ and $m_0\le s'$, the clusters and input together use $s'2^{O(L_3)}$ words.
The multiplicity bound $\Gamma$ enters only the local construction and the bound on lost terminals in Lemma~\ref{lem:cover_terminal_queries}.
\end{proof}

Finally, we couple the implementation to the ideal experiment and bound the probability that their answers or states differ.

\begin{lemma}
\label{lem:flow_coupling}
Conditional on the history before initialization, the two executions in Definition~\ref{def:cover_experiment} can be coupled to disagree with probability at most $N^{-10}$ in the first $N^3$ elementary operations.
\end{lemma}
\begin{proof}
Use the same adaptive choices for the covers of Theorem~\ref{thm:decremental_cover} while the two states agree.
The implementation omits the norm test in Definition~\ref{def:cover_walk_lists} and samples one arm as in Lemma~\ref{lem:cover_draw}.
At the start of each matching attempt, use the same random choices of cuts, greedy paths and subsequent lists.
A search that stops at a new boundary skips the test.
For the analysis, complete failed rounds as in Lemma~\ref{lem:cover_alternative}.
By Lemma~\ref{lem:cover_core}, conditional on the history before the attempt, the probability of both reaching and failing the test is at most $2^{-8L_1}$.

At a request for a short step, couple the ideal and implemented returns to agree with probability at least $1-2^{-8L_1}$ by Lemma~\ref{lem:cover_query}.
Such a coupling is obtained by putting the common probability at each outcome on the diagonal as in Lemma~\ref{lem:cover_draw}.
Only the return is used, with no change to the cover state.
Use common random bits for all other choices.
One may charge the ideal draw the same implementation work, sampling the ideal return conditionally in the coupling for the analysis alone.
The two marginals at each common state are the prescribed laws.
In particular, the ordered endpoints and the direction of traversal are fixed before sampling the arm and index.
Fresh bits at the next operation suffice regardless of the lengths of the preceding random strings.

Let $\mathcal D$ be the event of a discrepancy before the cutoff.
At most $N^3$ attempts and draws start by then, each costing at least one operation.
We have
\begin{equation*}
    \Pr[\mathcal D]\le 2N^3\cdot 2^{-8L_1}\le 2N^{-13}\le N^{-10},
\end{equation*}
where the first step follows from a union bound over the conditional probabilities of a first discrepancy. There are at most $N^3$ matching attempts and at most $N^3$ short draws, each contributing at most $2^{-8L_1}$.
The second step follows from $L_1=2\lceil\log N\rceil\ge2\log N$ in Definition~\ref{def:flow_scales}, which gives $2^{-8L_1}\le N^{-16}$.
The last step follows from $2\le N^3$ for $N\ge2$.
\end{proof}

\section{Dynamic terminal graph data structure}
\label{sec:flow_parameters}

Section~\ref{sec:terminal_main} states the guarantees of \textsc{DynamicTerminalGraph} and describes how Algorithm~\ref{alg:dynamic_terminal_graph} represents each edge of the terminal graph by walks in the current graph.
In Section~\ref{sec:terminal_init} we start a block with no terminals and group the route pairs by budget, and in Section~\ref{sec:terminal_update} we update the terminal graph after edge insertions, edge deletions and terminal additions.
Section~\ref{sec:terminal_query} explains how to sample one traversal of a walk representing a given oriented edge.
To bound distances between terminals as the route classes split, Section~\ref{sec:flow_terminal_distances} couples the routes from the two endpoints of each original edge.
In Section~\ref{sec:flow_shared_trees} we store the exceptional pairs separately and use representative trees to replace the remaining class edges.
Finally, Section~\ref{sec:flow_blocks} bounds the size of each child, the number of edits passed to it and the total work over all levels of the recursion.

\subsection{Main result}
\label{sec:terminal_main}

We first state the distance guarantees for the terminal graph and describe how its edges represent walks in the current graph.

\begin{theorem}[\textsc{DynamicTerminalGraph}]
\label{thm:dynamic_terminal_graph}
Let $N$ be sufficiently large and define $k:=2^{L_3}$.
Let $G$ be a graph with lengths $l$ as in Lemma~\ref{lem:flow_scales} at depth $0\le i<\overline d$.
We assume that $G$ has at most $s\le N$ vertex slots and live edges in total throughout the block.
The vertex slots are fixed and unused vertices are isolated.
There is a randomized data structure (\textnormal{\textsc{DynamicTerminalGraph}} in Algorithm~\ref{alg:dynamic_terminal_graph}) that maintains a terminal set $Q$ and a graph $J$ containing $Q$ for one block.
For some $H=N^{o(1)}$ and every connected pair $x,y\in Q$, we have
\begin{align*}
    \operatorname{dist}_J(x,y)\le H\operatorname{dist}_G(x,y).
\end{align*}
A current vertex map from $J$ to $G$ fixes $Q$.
Let $\overrightarrow{E}(J)$ consist of both orientations of each current edge of $J$.
An edge given by its identifier alone is taken in its reference orientation.
Each $a\in\overrightarrow{E}(J)$ represents a distribution on current walks of length at most $l_a$ from the image of its tail to the image of its head.
The declared lengths of $J$ satisfy Lemma~\ref{lem:flow_scales} at depth $i+1$.
In the ideal experiment of Definition~\ref{def:cover_experiment} the data structure supports the following procedures.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l,N,s,i)$.
    It starts a block with $Q=\emptyset$ and reports the initial vertex slots and edges of $J$ in $Hk^{O(1)}s$ expected time.
    \item \textnormal{\textsc{Update}}$(\Delta\in\mathcal B_T)$.
    This procedure applies $\Delta$ to $G,l,Q$ and reports the changes to $J$.
    Here $\mathcal B_T$ denotes the set of admissible batches of edge insertions and deletions in $G$ and terminal additions to $Q$.
    Each batch must preserve the size and length bounds.
    Only edge insertions and deletions count toward the limit of $\lceil s/k\rceil$ graph edits per block.
    A change of endpoints or length counts as a deletion and an insertion.
    Let $u$ count graph edits and terminal additions together.
    Including initialization, the size and total number of edits of $J$ are at most $H(s/k+u+1)$ and the expected local work is at most $Hk^{O(1)}(s+u)$.
    The number of output edits is at most $(1+s/k+u)L_1^{O(1)}$ for the actual number of updates.
    A change of the vertex map or of a representing walk alone requires no edit of $J$.
    \item \textnormal{\textsc{Query}}$(a\in\overrightarrow{E}(J))$.
    It draws a walk representing $a$ and, conditional on the walk, returns each traversal of an edge $e$ with probability $l_e/l_a$.
    Only the oriented traversal or $\bot$ for unused length is returned.
    The law is fixed before the draw and reverses with $a$.
    A query takes $Hk^{O(1)}$ expected time.
\end{enumerate}
The bounds hold for adaptive operations.
\end{theorem}
\begin{proof}
Algorithm~\ref{alg:dynamic_terminal_graph} groups the route pairs $p$ of Lemma~\ref{lem:flow_pair} by budget $b_p\in(D/2,D]$ for powers of two $D$.
For each bucket $D$, let $I_D$ be its incidence graph and let $X_D\le H_1$ be the step bound of its radius-four cover, as in Theorem~\ref{thm:decremental_cover}(c) and Lemma~\ref{lem:flow_cover_sizes}.
During \textsc{Init} and \textsc{Update}, whenever the cover requests either incidence of a pair, we mark the pair exceptional, remove both incidences from the cover and store the pair separately before resuming, as in Lemma~\ref{lem:flow_exceptions}.

Lemma~\ref{lem:terminal_init} gives Part (a).
Lemmas~\ref{lem:terminal_update} and~\ref{lem:terminal_work} give Part (b) and the distance and length bounds.
Lemma~\ref{lem:terminal_query} gives Part (c).
\end{proof}

\begin{algorithm}[H]
    \caption{\textsc{DynamicTerminalGraph} data structure}
    \label{alg:dynamic_terminal_graph}
    \label{alg:terminal_init}
    \label{alg:terminal_update}
    \label{alg:terminal_query}
    \begin{algorithmic}[1]
        \DataStructure{DynamicTerminalGraph} \Comment{Theorem~\ref{thm:dynamic_terminal_graph}}
            \Members
                \State $G=(V,E),\ |V|+|E|\le s$ \Comment{Undirected graph with reference orientations}
                \State $N\in\mathbb N_{\ge2},\ s\in[N],\ i\in\{0,\ldots,\overline d-1\}$ \Comment{Size, budget, depth}
                \State $J=(V_J,E_J),\ Q\subseteq V\cap V_J,\ \phi:V_J\to V,\ \phi|_Q=\mathrm{id}_Q$ \Comment{Terminal graph}
                \State $\mathcal L_t=[R_0,U_t]\cap R_0\mathbb Z\ (t=i,i+1),\ l\in\mathcal L_i^E,\ l_a\in\mathcal L_{i+1}\ (a\in E_J)$ \Comment{Lengths}
                \State $\mathcal F$: suffix forest, $M\subseteq V(\mathcal F)$: marked nodes \Comment{Definitions~\ref{def:flow_marks} and~\ref{def:flow_suffix_forest}}
                \State $\mathcal P$: coupled route pairs, $(b_p)_{p\in\mathcal P}\in\mathcal L_{i+1}^{\mathcal P}$ \Comment{Pair budgets}
                \State $\mathcal P_D=\{p\in\mathcal P:D/2<b_p\le D\},\ D\in\{2^j:j\in\mathbb Z\}$ \Comment{Buckets}
                \State $\mathcal A_D$: partition of $\mathcal P_D\times\{1,2\}$ by root in $\mathcal F$ \Comment{Incidence lists}
                \State $\mathcal E_D\subseteq\mathcal P_D$, $I_D$: incidence graph of $\mathcal P_D\setminus\mathcal E_D$ \Comment{Exceptional pairs $\mathcal E_D$}
                \State $\mathcal H_D$: radius-four \textsc{DecrementalCover} on $I_D$ for $\mathcal P_D\ne\emptyset$ \Comment{Algorithm~\ref{alg:decremental_cover}}
                \State $X_D,H_1\in\{2^j:j\in\mathbb Z_{\ge0}\},\ X_D\le H_1\le\sqrt N$ \Comment{Step bounds}
                \State $T_{D,C}$: balanced search tree of representatives in $C\in\mathcal H_D.\mathcal C$ \Comment{Definition~\ref{def:flow_represent}}
                \State $S_a$: sampler on $\overrightarrow E(G)\cup\{\bot\}$ for exceptional $a\in\overrightarrow E(J)$ \Comment{Lemma~\ref{lem:flow_ports}}
            \EndMembers
            \Procedure{Init}{$G=(V,E), l\in\mathcal L_i^E, N\in\mathbb N_{\ge2}, s\in[N], i\in\{0,\ldots,\overline d-1\}$} \Comment{Lemma~\ref{lem:terminal_init}}
                \State $Q\gets\emptyset$, $M\gets\emptyset$, $\mathcal R\gets\Call{RoutingMap}{G,l}$ \Comment{Lemma~\ref{lem:flow_circuit}}
                \State $(\mathcal P,(b_p)_{p\in\mathcal P})\gets\Call{RoutePairs}{G,\mathcal R}$, $\mathcal F\gets\Call{SuffixForest}{\mathcal R}$ \Comment{Lemma~\ref{lem:flow_pair}}
                \For{$D$ with $\mathcal P_D\ne\emptyset$}
                    \State $\mathcal E_D\gets\emptyset$, $\mathcal A_D\gets\{\mathcal P_D\times\{1,2\}\}$, $I_D\gets\Call{IncidenceGraph}{\mathcal A_D}$
                    \State $\mathcal H_D.\Call{Init}{I_D,4,N}$ \Comment{Algorithm~\ref{alg:cover_init}, Lemma~\ref{lem:flow_exceptions}}
                \EndFor
                \State Build $T_{D,C}$ and $J$. Report $(V_J,E_J)$. \Comment{Definitions~\ref{def:flow_ports} and~\ref{def:flow_represent}}
            \EndProcedure
            \Procedure{Update}{$\Delta\in\mathcal B_T$} \Comment{Theorem~\ref{thm:dynamic_terminal_graph}(b), Lemma~\ref{lem:terminal_update}}
                \State $(G,l,Q)\gets\Call{Apply}{G,l,Q,\Delta}$, $M\gets\operatorname{Reach}(M\cup\operatorname{Marks}(\Delta))$ \Comment{Definition~\ref{def:flow_marks}}
                \State Cut $\mathcal F$ at new marks and deleted tree edges. Refine $\mathcal A_D$. \Comment{Lemma~\ref{lem:flow_classes}}
                \State $\Delta_D\gets$ $(\text{class splits in } I_D,\ \text{middle-vertex splits for deletions in }G)$
                \For{$D$ with $\Delta_D\ne\emptyset$}
                    \State $\mathcal H_D.\Call{Update}{\Delta_D}$ \Comment{Algorithm~\ref{alg:cover_update}}
                \EndFor
                \State Process cover requests. Update affected $T_{D,C}$ and $J$. \Comment{Lemmas~\ref{lem:flow_exceptions}, \ref{lem:flow_port_edits} and~\ref{lem:flow_tree_edits}}
                \State Keep surviving insertions and terminal slots. Report $(\Delta V_J^+,\Delta E_J^-,\Delta E_J^+)$ in order.
            \EndProcedure
            \Procedure{Query}{$a\in\overrightarrow{E}(J)$} \Comment{Lemma~\ref{lem:terminal_query}}
                \State \textbf{if} $a$ is direct \textbf{then} \Return its traversal \textbf{else if} $a$ is an attachment \textbf{then} \Return $\bot$
                \State \textbf{if} $a$ is exceptional \textbf{then} \Return $S_a()$ \Comment{Lemma~\ref{lem:flow_ports}}
                \State $(D,C,v,w)\gets\Call{Representatives}{a}$, $\sigma\gets\mathcal H_D.\Call{Query}{C,v,w,\mathsf{step}}$ \Comment{Algorithm~\ref{alg:cover_query}}
                \State \textbf{if} $\sigma=\bot$ \textbf{or} $\Call{Bernoulli}{X_D/H_1}=0$ \textbf{then} \Return $\bot$
                \State $(p,\varepsilon)\gets\Call{Crossing}{\sigma}$ \quad \textbf{if} $p=\bot$ \textbf{then} \Return $\bot$ \Comment{Lemma~\ref{lem:flow_tree_sample}}
                \State \textbf{if} $\Call{Bernoulli}{b_p/D}=0$ \textbf{then} \Return $\bot$
                \State \Return $\Call{SampleLift}{p,\varepsilon}$ \Comment{Lemma~\ref{lem:flow_class_lift}}
            \EndProcedure
        \EndDataStructure
    \end{algorithmic}
\end{algorithm}

\subsection{Initialization}
\label{sec:terminal_init}

We begin by constructing the terminal graph before any terminals have been added.

\begin{lemma}
\label{lem:terminal_init}
Procedure \textnormal{\textsc{Init}} in Algorithm~\ref{alg:terminal_init} constructs the initial graph $J$ of Theorem~\ref{thm:dynamic_terminal_graph} in $Hk^{O(1)}s$ expected time.
\end{lemma}
\begin{proof}
Set $Q=\emptyset$ and construct the linear map of Lemma~\ref{lem:flow_circuit} on the initial graph.
List the route pairs by Lemma~\ref{lem:flow_pair} and place each pair in its bucket.
By Lemma~\ref{lem:flow_precision} there are only $L_1^{O(1)}$ buckets.
Build the suffix forest of Definition~\ref{def:flow_suffix_forest} with no marks or cuts.
Initially all routes reach the artificial root, so in each nonempty bucket there is just one inactive class.

In each bucket make one special vertex for each nonempty class and one special middle vertex for each pair $p$.
Make two regular vertices for $p$, one for each incidence.
Join each to the special vertex of its class and to the middle vertex of $p$.
Initialize \textsc{DecrementalCover} at radius four on this graph.
If the cover requests either regular vertex of a pair, mark the pair exceptional and delete both vertices from the cover before resuming initialization.
Keep the pair in the full incidence lists as in Lemma~\ref{lem:flow_exceptions}.

Build the representative trees of Definition~\ref{def:flow_represent} and the auxiliary class vertices and exceptional edges of Definition~\ref{def:flow_ports}.
At this point there are no active classes.
Tree edges at the inactive class are suppressed and any exceptional edge is a loop represented by the empty walk.
Its length satisfies Lemma~\ref{lem:flow_precision}.
Report the initial slots and edges, including these loops.
The distance condition is vacuous since $Q=\emptyset$.
The work bound follows from Lemma~\ref{lem:terminal_work} with $u=0$.
\end{proof}

\subsection{Updates}
\label{sec:terminal_update}

We next show how to preserve the distance and length bounds as the graph and the terminal set change.

\begin{lemma}
\label{lem:terminal_update}
After each completed update of Algorithm~\ref{alg:terminal_update}, the graph $J$ contains $Q$ and satisfies the distance, vertex map and length guarantees of Theorem~\ref{thm:dynamic_terminal_graph}.
\end{lemma}
\begin{proof}
Mark the new terminals and both endpoints of each edited edge.
On deleting a tree edge, mark the destination of its tree.
Close all marks under reachability.
Cut the suffix forest as in Lemma~\ref{lem:flow_classes}.
For a class split, split its special vertex in each affected bucket.
For a deleted original edge, split the middle vertex of each of its remaining pairs, separating the two incidences.
Complete the edits in all affected covers before processing their requests by Lemma~\ref{lem:flow_exceptions}.

Update the representative trees for the remaining pairs by Lemma~\ref{lem:flow_tree_edits} and the attachments and exceptional edges by Lemma~\ref{lem:flow_port_edits}.
Take the union, identifying the physical labels while using separate slots for auxiliary class vertices.
Report each new slot of $J$ upon first use and retain it to the end of the block.
Keep each inserted edge explicitly until it is removed or the block ends.
Every terminal belongs to the output even if it is isolated.
All class identities inside the incidence graphs are kept separate.

Let the vertex map be defined in Definition~\ref{def:flow_ports}.
When lifting, the auxiliary coordinates have zero demand and the terminal slots retain their given demands.
Thus identification at the mapped vertices preserves divergence.
Each retained edge has a distribution of representing walks by Lemmas~\ref{lem:flow_class_lift}, \ref{lem:flow_represent} and~\ref{lem:flow_ports}.
A direct edge represents itself.
The other lengths are $R_0$ for an attachment, $b_p$ for an exceptional pair $p$ and $H_1D$ for a representative tree edge in the bucket $(D/2,D]$.
Lemma~\ref{lem:flow_precision} gives the length bounds at depth $i+1$ in all cases.

Fix connected terminals $x,y$ and let $j,H_1$ be defined in Definition~\ref{def:flow_cover_radii}.
Before replacing the class edges, the distance between $x$ and $y$ is at most $N^{o(1)}\operatorname{dist}_G(x,y)$ by Lemma~\ref{lem:flow_metric}.
By Lemmas~\ref{lem:flow_represent} and~\ref{lem:flow_ports}, the stretch is at most $2jH_1$ for a nonexceptional pair and at most three for an exceptional pair.
We take $j\ge2$, so the combined distance factor is at most $2jH_1$ times the factor of Lemma~\ref{lem:flow_metric}.
Thus $\operatorname{dist}_J(x,y)\le H\operatorname{dist}_G(x,y)$ for some $H=N^{o(1)}$.
\end{proof}

We now count the changes to the terminal graph and bound the work needed to maintain it throughout a block.

\begin{lemma}
\label{lem:terminal_work}
Including initialization, the size of $J$, the number of output edits and the expected local work under adaptive updates satisfy the bounds in Theorem~\ref{thm:dynamic_terminal_graph}(b).
\end{lemma}
\begin{proof}
Use a dictionary from physical labels to vertex slots, assigning a slot the first time a label is needed and retaining it to the end of the block.
Charge each new physical slot to a terminal addition or to the first emitted edge using it.
Lemma~\ref{lem:flow_port_edits} counts the auxiliary slots separately.
Give parallel edges distinct identifiers. An edge whose endpoints or declared length change is deleted and reinserted.
A change of the vertex map or of a representing walk alone leaves $J$ unchanged.
Report deletions before insertions.
By Lemma~\ref{lem:flow_exception_count}, at most $s/k$ pairs become exceptional, including during initialization.
Each edge inserted into $G$ during the block contributes at most one direct insertion and one direct deletion in $J$.
By Lemmas~\ref{lem:flow_exception_count}, \ref{lem:flow_port_edits} and~\ref{lem:flow_tree_edits}, at most $(1+s/k+u)L_1^{O(1)}$ changes reach the output graph.
This uses the cumulative membership bound in Theorem~\ref{thm:decremental_cover}, including memberships in clusters that are subsequently deleted.
A bound on the number of clusters containing a vertex at a single time would be insufficient for this count.
The deterministic edit bound also bounds all slots and live edges, whether or not the block is completed.
Hence the size and the number of edits are both at most $H(s/k+u+1)$.

By Lemmas~\ref{lem:flow_circuit} and~\ref{lem:flow_pair}, constructing the map and listing the pairs takes $sL_1^{O(1)}$ expected work.
Each pair contributes only a constant number of incidences to one bucket.
By Lemmas~\ref{lem:flow_classes}, \ref{lem:flow_tree_edits} and~\ref{lem:flow_exception_count}, maintaining the incidence lists and covers takes $(s+u)2^{O(L_3)}$ expected work under adaptive updates.
Since $k=2^{L_3}$, the total expected work is at most $Hk^{O(1)}(s+u)$.
\end{proof}

\subsection{Queries}
\label{sec:terminal_query}

We next show how to sample a traversal of the walk represented by an oriented edge of the terminal graph.

\begin{lemma}
\label{lem:terminal_query}
Procedure \textnormal{\textsc{Query}} in Algorithm~\ref{alg:terminal_query} satisfies Theorem~\ref{thm:dynamic_terminal_graph}(c).
\end{lemma}
\begin{proof}
Fix an oriented edge $a$ of $J$.
A direct edge returns its own traversal.
An attachment has the empty walk and returns $\bot$.
For an exceptional pair use the draw of Lemma~\ref{lem:flow_ports}, with the empty walk when the two classes coincide.

It remains to consider a representative tree edge in a bucket $(D/2,D]$.
Let $H_1$ be defined in Definition~\ref{def:flow_cover_radii}, so $l_a=H_1D$.
Let $v,w$ be its representatives in a common cluster $C$.
By Theorem~\ref{thm:decremental_cover}(c), thinning the step draw to bound $H_1$ gives each step occurrence probability $1/H_1$.
Only a crossing of a pair $p$ between distinct classes contributes a physical traversal.
At such a crossing use the sampler of Lemma~\ref{lem:flow_class_lift} with probability $b_p/D$.
Conditional on the chosen walk, each occurrence of an edge $e$ is returned with probability $l_e/(H_1D)=l_e/l_a$, where the first expression follows from Lemma~\ref{lem:flow_tree_sample} and the equality follows from $l_a=H_1D$.
In each case the law is fixed before the draw and reverses with the orientation.
Return $\bot$ for unused length.
A query uses at most one cover draw and one traversal sample from Lemma~\ref{lem:flow_class_lift}, for $Hk^{O(1)}$ expected work.
\end{proof}

\subsection{Terminal distances under vertex splits}
\label{sec:flow_terminal_distances}

We first describe how the routing map chooses a route from each vertex.

\begin{definition}[Route distribution]
\label{def:flow_routes}
At the start of a block, a route from an input chooses its first transfer according to the fractions of Lemma~\ref{lem:flow_circuit} and then follows the unique parents.
Let $b_a$ and $C_3$ be defined in Lemma~\ref{lem:flow_precision} and define $F_*:=L_1^{C_3}$.
\end{definition}

We next couple the routes from the endpoints of each edge to bound the expected budget of the pair.

\begin{lemma}[Route coupling]
\label{lem:flow_pair}
Each original edge of length $d$ admits a coupling of its endpoint routes with $\E[b_a]\le F_*d$.
Listing all positive pairs takes $sL_1^{O(1)}$ total work.
\end{lemma}
\begin{proof}
The distribution in Definition~\ref{def:flow_routes} has at most $L_1^{O(1)}$ routes per input by Lemma~\ref{lem:flow_precision}.
For an edge $(v,x)$, consider the common rooted tree of positions in its component.
Attach a separate leaf to each possible starting position for each of the two inputs, with its starting probability as mass.
Give the leaves of $v$ positive sign and the leaves of $x$ negative sign.
At a position, pair opposite amounts by repeatedly subtracting the smaller absolute amount from both lists, recording the pair and the amount.
Pass only the unmatched masses up to its parent.
This processes the tree from its leaves toward its root, skipping positions not used by either input.
At the final root the unmatched total is zero.
The recorded amounts have the prescribed marginals.
A pair is recorded exactly where its two routes first meet, since all previously unmatched leaves in one child have the same sign.
Thereafter both routes follow the unique parents.
For a loop couple identical routes at the input.

For distinct inputs each initial transfer contributes its starting mass times its budget.
Let $w_\sigma(y)$ be the probability that a route from $y$ visits position $\sigma$.
The unmatched mass sent to its parent is $|w_\sigma(v)-w_\sigma(x)|$, the absolute amount on that transfer for a unit demand from $v$ to $x$.
Thus the expected transfer budget up to the meeting equals the total charge in Lemma~\ref{lem:flow_circuit}.
Adding the edge length gives
\begin{equation*}
    \E[b_a]\le d+Fd\le F_*d,
\end{equation*}
where the first step follows from adding the edge length $d$ to the expected transfer budget, which is at most $Fd$ by Lemma~\ref{lem:flow_circuit}.
The second step follows from $1+F\le L_1^{C_3}=F_*$ by Lemma~\ref{lem:flow_precision} and Definition~\ref{def:flow_routes}.

By the reachability bound in Lemma~\ref{lem:flow_circuit}, the lists of leaves and their ancestors have $L_1^{O(1)}$ entries.
Each initial mass has $L_1^{O(1)}$ bits by the same lemma, so the product of the denominators has $L_1^{O(1)}$ bits.
All pairing operations use differences of sums of these masses.
Enumeration therefore takes $L_1^{O(1)}$ work per edge and $sL_1^{O(1)}$ work in total.
\end{proof}

We now mark the positions where an edit or a terminal can interrupt a route.

\begin{definition}[Marks]
\label{def:flow_marks}
Mark the inputs of all terminals and both endpoints of each inserted or deleted edge.
For each transfer tree containing a deleted edge, mark its destination position.
Retain marks throughout the block and close them under reachability in the transfer graph.
\end{definition}

We next specify where a route stops when it encounters a mark or a deleted tree edge.

\begin{definition}[Stopping rule]
\label{def:flow_stops}
A route of Definition~\ref{def:flow_routes} stops at its first mark of Definition~\ref{def:flow_marks} or just before its first deleted tree edge, whichever comes first.
If neither occurs, it reaches the final position.
\end{definition}

To maintain these stopping points, we first represent the common suffixes of routes by a forest.

\begin{definition}[Suffix forest]
\label{def:flow_suffix_forest}
Make one node per position and full continuation.
Root a copy of each incoming transfer tree at its destination node.
Link each predecessor node to its starting vertex in that copy and all final nodes to one artificial root.
These links have length zero.
\end{definition}

We now use cuts in the forest to group routes according to the roots they reach.

\begin{definition}[Route classes]
\label{def:flow_classes}
In Definition~\ref{def:flow_suffix_forest}, cut the outgoing links at marks and all copies of deleted tree edges.
Group route incidences by the root of their remaining piece.
The artificial root gives one inactive class.
Each other root gives a distinct class labeled by its physical vertex.
\end{definition}

We next count the class splits caused by a single edit and bound the work of maintaining the lists throughout a block.

\begin{lemma}[Class updates]
\label{lem:flow_classes}
Each edit or terminal addition causes $L_1^{O(1)}$ class splits or label changes.
Building and maintaining the lists takes $(s+u)N^{o(1)}$ work per block.
\end{lemma}
\begin{proof}
Each node of the suffix forest in Definition~\ref{def:flow_suffix_forest} has a unique next step toward the artificial root, except for the root itself.
By Lemmas~\ref{lem:flow_circuit} and~\ref{lem:flow_precision}, each transfer tree has $L_1^{O(1)}$ copies, so the forest has size $sN^{o(1)}$.
Store each route incidence at its starting suffix node.
After the cuts of Definition~\ref{def:flow_classes}, the root reached by an active route is its stopping vertex in Definition~\ref{def:flow_stops}.

By Lemma~\ref{lem:flow_circuit}, a physical edge occurs in at most $F=L_1^{O(1)}$ transfer trees.
After a transfer the remaining route is fixed by its destination, so each of these trees has a unique continuation.
Each new mark reaches at most $F$ later positions, each with $L_1^{O(1)}$ suffixes.
Thus each edit or terminal addition requires at most $L_1^{O(1)}$ cuts.
Each cut splits at most one class or changes its root, giving at most $L_1^{O(1)}$ class splits or label changes.
Within any original component containing a mark or tree cut, the final position is marked by Definition~\ref{def:flow_marks}.
Thus the inactive class never occurs at just one end of a pair.

An Euler tour tree stores incidence counts and lists for the pieces.
For each bucket one may keep a separate copy of this index with only
the appropriate incidences counted. Compare classes by roots in this forest before identifying physical labels in the output graph.
On splitting an incidence class, move the smaller incidence list, retaining the data structure identifier
on the other side. Each incidence moves logarithmically many times. A balanced sequence
of the nonempty incidence lists in Euler order allows enumeration of
only the smaller list, even for a piece with many empty nodes.
In these full lists keep even the incidences of an exceptional pair and of a deleted pair. For the latter split its middle vertex in the remaining graph, if present, separating its two incidences.
This way no incidence enters a growing list.
If all incidences of a piece stay together but their root changes, end the current representative interval even when the physical label is unchanged.
There is at most one such event per cut per bucket.
All tests involving two routes are made after completing the marks, cuts and splits of the update.
With $O(\log N)$ time per cut and per moved incidence up to dictionary costs, construction and maintenance take $(s+u)N^{o(1)}$ work in total.
\end{proof}

We now turn each surviving route pair into an edge between its two current classes.

\begin{definition}[Class graph]
\label{def:flow_class_graph}
For each pair $a$ of Lemma~\ref{lem:flow_pair} whose original edge survives, join its current classes by an edge of fixed length $b_a$.
For distances only, form $G_Q$ by identifying equal physical labels, discarding inactive loops and adding all terminals and surviving inserted edges with their current lengths.
\end{definition}

We first show how to lift an edge between classes to a walk in the current graph and sample a traversal of that walk.

\begin{lemma}[Class edge lifting]
\label{lem:flow_class_lift}
Each class edge $a$ lifts to a current walk of length at most $b_a$.
Sampling each traversal of $e$ with probability $l_e/b_a$ takes $N^{o(1)}$ expected time.
\end{lemma}
\begin{proof}
Consider an oriented class edge of Definition~\ref{def:flow_class_graph} before identifying labels.
When the two classes differ, the routes must stop at or before their meeting.
Indeed, if one route stops before the meeting, its stopping position or the destination of its interrupted transfer is marked.
By Definition~\ref{def:flow_marks}, the meeting is then marked as well.
If neither route stops before the meeting, the common suffix gives the same class.
The first surviving prefix in reverse, the original edge and the second surviving prefix therefore connect the labels within budget $b_a$ by Lemma~\ref{lem:flow_precision}.
Use this walk even for distinct classes with equal labels.
For a pair within one class use the empty walk and return $\bot$.
Reversing the orientation reverses the walk.

All executed prefixes are ancestor paths in the static suffix forest of Definition~\ref{def:flow_suffix_forest} to current piece roots.
Omit the zero-length classification links from the physical walk.
Precompute length sums on ancestor segments of power-of-two edge counts.
Split each prefix into $O(\log N)$ such segments.
Select a segment or the central edge with probability equal to its length divided by $b_a$ and descend by the two half sums using Lemma~\ref{lem:flow_bits}.
Return $\bot$ for unused budget.
Each occurrence of $e$ thus has probability $l_e/b_a$, and the logarithmic descent takes $N^{o(1)}$ expected time.
\end{proof}

We next use a shortest path to bound terminal distances in the class graph.

\begin{lemma}[Terminal distances]
\label{lem:flow_metric}
For any terminals $x,y$ connected in $G$, the graph of Definition~\ref{def:flow_class_graph} satisfies $\operatorname{dist}_{G_Q}(x,y)\le F_*\operatorname{dist}_G(x,y)$.
\end{lemma}
\begin{proof}
For $x=y$ both distances are zero. Otherwise fix a current shortest path from $x$ to $y$.
Every original component along this path contains a terminal or an endpoint of an inserted edge.
By Definition~\ref{def:flow_marks}, each such component has a marked final position, so all routes along the path are active.
Assign to each vertex the distribution of the physical label of its stopped class under Definition~\ref{def:flow_routes}.
For every surviving original edge of length $d$, Lemma~\ref{lem:flow_pair} transports these marginals in $G_Q$ at expected cost at most $F_*d$.
The terminals and both endpoints of each new edge are marked inputs, so their distributions are point masses.
Transport across a new edge of length $d$ costs $d\le F_*d$.

Summing the transports cancels all interior marginals and gives a unit signed routing from $x$ to $y$ of cost at most $F_*\operatorname{dist}_G(x,y)$.
Decomposing it into paths and cycles gives $\operatorname{dist}_{G_Q}(x,y)\le F_*\operatorname{dist}_G(x,y)$, where $F_*=N^{o(1)}$ by Definition~\ref{def:flow_routes}.
\end{proof}

\subsection{Exceptional pairs and representative trees}
\label{sec:flow_shared_trees}

We first fix the cover radii and the corresponding bounds on walk lengths.

\begin{definition}[Cover radii]
\label{def:flow_cover_radii}
Let $L_1$ be defined in Definition~\ref{def:flow_scales} and set $j:=C_1L_1$ for a sufficiently large fixed integer $C_1$.
For $X,Y$ in Theorem~\ref{thm:decremental_cover}(c), take power-of-two bounds $H_1,Y_1$ at radius four, $H_0\ge B_0$ for $X$ at radius $B_0:=(j+2)H_1+8$ and $Y_2\ge B_2$ for $Y$ at radius $B_2:=2(Y_1+H_0)$.
\end{definition}

We next bound the lengths of the walks used in the two query modes.

\begin{lemma}[Walk bounds]
\label{lem:flow_cover_sizes}
One can choose the bounds in Definition~\ref{def:flow_cover_radii} so that $H_1\le\sqrt N$, $\log(H_1H_0)=O(L_2)$ and $\log(Y_1Y_2)=O(\Lambda)=o(L_3)$.
\end{lemma}
\begin{proof}
Let $L_2,L_3$ be defined in Definition~\ref{def:flow_scales} and let $\Lambda$ be defined in Lemma~\ref{lem:flow_scales}.
Choose uniform bounds for inputs satisfying the size and degree hypotheses of Theorem~\ref{thm:decremental_cover}.
First round the bounds in Part (c) at radius four up to powers of two.
This gives $\log H_1=O(L_2)$ and $\log Y_1=O(\Lambda)$ since $L_2=O(\Lambda)$.
A sufficiently large $C_1$ bounds the diameter of a balanced tree on at most $2^{L_1}$ keys by $j$.
For the second radius $B_0=(j+2)H_1+8$ we have $\log(B_0+2)=O(L_2)$.
Theorem~\ref{thm:decremental_cover} allows $H_0\ge B_0$ with $\log H_0=O(L_2)$.
Finally, $B_2=2(Y_1+H_0)$ satisfies $\log(B_2+2)=O(\Lambda)$.
Theorem~\ref{thm:decremental_cover} at radius $B_2$ therefore allows $\log Y_2=O(\Lambda)$.
For the short walks, we have
\begin{equation*}
    \log(H_1H_0)=\log H_1+\log H_0=O(L_2),
\end{equation*}
where the first step follows from the product rule for logarithms and the second step follows from the bounds at radii four and $B_0$.

For the explicit walks, we have
\begin{equation*}
    \log(Y_1Y_2)=\log Y_1+\log Y_2=O(\Lambda)=o(L_3),
\end{equation*}
where the first step follows from the product rule for logarithms.
The second step follows from $\log Y_1=O(\Lambda)$ at radius four and $\log Y_2=O(\Lambda)$ at radius $B_2$.
The last step follows from $\Lambda=o(L_3)$ in Lemma~\ref{lem:flow_scales}.
The two short bounds $H_1,H_0$ are polynomial in $L_1$ even though the explicit walks may be longer.
All three radii satisfy the hypothesis $\log(R+2)=O(\Lambda)$ in Theorem~\ref{thm:decremental_cover}.

For sufficiently large $N$, all four bounds are at most $N$. In particular, $\log H_1=O(L_2)=o(\log N)$, where the first step follows from the radius-four bound and the second step follows from $L_2=\lceil\log L_1\rceil$ and $L_1=2\lceil\log N\rceil$.
Thus $H_1\le\sqrt N$ for sufficiently large $N$.
\end{proof}

To track integer shifts along walks, we now introduce copies of each vertex at different heights.

\begin{definition}[Height copies]
\label{def:flow_height_covers}
Set $q_*:=64H_0Y_2$ using Definition~\ref{def:flow_cover_radii}.
In each bucket use the radius-four cover and up to $L_1^{O(1)}$ further covers with $\log(R+2)=O(\Lambda)$.
Each cover uses $q\le q_*$ copies per vertex, indexed modulo $q$.
Each incidence joins regular height $h$ to special height $h+d$ for every $h$, with a fixed integer shift $d$.
Splits act at all heights.
\end{definition}

We next check that the graph with height copies satisfies the size and degree requirements of the cover data structure.

\begin{lemma}[Cover size]
\label{lem:flow_heights}
In Definition~\ref{def:flow_height_covers}, $q_*=2^{O(\Lambda)}$, $m_0\le 2^{L_1}$ and each regular vertex enters at most $P$ clusters.
Each cover takes $s'2^{O(L_3)}$ expected work.
\end{lemma}
\begin{proof}
Let $m_0,s',P$ be the initial regular vertex count, input size and cumulative entry bound of Theorem~\ref{thm:decremental_cover}.
We verify the input hypotheses for the height copies using the bounds chosen in Lemma~\ref{lem:flow_cover_sizes}.
In particular, $\log q_*=6+\log H_0+\log Y_2=O(\Lambda)$ and $H_1\le\sqrt N$.
Thus Lemma~\ref{lem:flow_precision} applies at every allowed depth.
There are at most $2^{O(L_2)}$ pairs per old edge, independently of the covers.
Each gives two regular incidences in one bucket.
Counting both incidences at every height, the number of regular vertices is at most
\begin{equation*}
    2q_*N2^{O(L_2)}=N^{1+o(1)}\le 2^{L_1},
\end{equation*}
where the first step follows from $\log q_*=O(\Lambda)$ and $L_2+\Lambda=o(\log N)$. Thus the number of pairs per edge and the number of copies per incidence together contribute a factor of $N^{o(1)}$.
The second step follows from $L_1=2\lceil\log N\rceil$ in Definition~\ref{def:flow_scales}, since $2^{L_1}\ge N^2$ and $1+o(1)\le2$ for sufficiently large $N$.
By Lemma~\ref{lem:flow_classes}, a class incidence moves only to the smaller side. Its middle vertex splits at most once when the pair is deleted.
Thus the lifetime degree at each height is $O(L_1)$.
Theorem~\ref{thm:decremental_cover}(b) now gives at most $P=(2L_1+1)(L_1+1)$ cumulative entries per regular vertex and $s'2^{O(L_3)}$ expected work per cover.
\end{proof}

We now show how to process a deletion request from one cover while keeping all covers of the bucket consistent.

\begin{lemma}[Common deletions]
\label{lem:flow_exceptions}
An increasing set of exceptional pairs leaves all covers of each bucket valid on the same pairs, with both incidences at every height, before each query.
\end{lemma}
\begin{proof}
The terminal graph uses only the radius-four cover of each bucket from Lemma~\ref{lem:terminal_init}.
Definition~\ref{def:flow_height_covers} also allows covers on height copies of the same incidence graph.
We count each exceptional pair once across all these covers.

Keep the full incidence lists of Lemma~\ref{lem:flow_classes} for classification.
A deleted original pair loses its middle crossing by a split into the two halves, with both regular vertices still present unless exceptional.
Whenever any cover requests a nonempty set of regular vertices, mark the original pair of each requested incidence at any height as exceptional, whether or not the pair still survives.
Delete both regular vertices of each newly marked pair at every height of every cover of this bucket, including the unweighted graph without heights.
Isolated special vertices may be dropped.
These are permitted regular deletions. The full classification lists are unchanged.
Later splits of special vertices restrict to the surviving lists with the same shifts in each cover.

Fix the moduli and shifts of all covers at block initialization.
Initialize covers successively, omitting all previously marked pairs.
On each request suspend the search, carry out all the deletions, then resume processing restrictions.
Store a flag on each removed pair, so that covers started later omit all its copies.
An external edit affecting several covers is fully applied to their incidences before processing the resulting queue.
Use a queue for the affected covers and restrictions, completing a batch of deletions before making another request.
Theorem~\ref{thm:decremental_cover} permits these additional removals before the cover resumes.
Previously completed covers process these losses also.
Each nonempty request permanently marks at least one more pair, and for a fixed family of surviving vertices the procedure terminates by Theorem~\ref{thm:decremental_cover}.
The same procedure applies after every external change.
Only after the queue is empty do we use the covers for queries or take a certificate.
No surviving nonexceptional pair is represented by a partial set of heights.
If one regular vertex is shared by several restrictions we process the deletion in all of them before resuming a search.
There is no need to reserve an additional request for the same vertex.
\end{proof}

To bound the cost of storing exceptional pairs separately, we next count how many can arise in one block.

\begin{lemma}[Exceptional pairs]
\label{lem:flow_exception_count}
In Lemma~\ref{lem:flow_exceptions}, at most $s/k$ pairs become exceptional per block, including initialization.
Removals and cover maintenance take $s2^{O(L_3)}$ expected local work.
\end{lemma}
\begin{proof}
Let $k:=2^{L_3}$ as in Theorem~\ref{thm:dynamic_terminal_graph} and let $P,K_{\rm c}$ be defined in Theorem~\ref{thm:decremental_cover}.
By Lemmas~\ref{lem:flow_precision} and~\ref{lem:flow_pair}, there are at most $sL_1^{O(1)}$ listed pairs in $L_1^{O(1)}$ buckets.
Each bucket uses $L_1^{O(1)}$ covers with at most $64H_0Y_2=2^{O(\Lambda)}$ heights per vertex by Lemma~\ref{lem:flow_heights}.
Let $v$ count the exceptional pairs and let $m_{\rm tot}$ be the sum of the initial regular vertex counts over all covers.
Counting both incidences at every height, even for pairs already exceptional when a cover starts, gives $m_{\rm tot}\le sL_1^{O(1)}2^{O(\Lambda)}$.
We have
\begin{equation*}
    v\le m_{\rm tot}\frac{2P}{K_{\rm c}^2}
      \le sL_1^{O(1)}2^{O(\Lambda)}\frac{2P}{K_{\rm c}^2},
\end{equation*}
where the first step follows by charging each new exceptional pair to a distinct requested vertex and summing the request bound in Theorem~\ref{thm:decremental_cover} over all covers.
The second step follows from the bound on $m_{\rm tot}$. Thus
\begin{equation}
    \label{eq:flow_exception_count}
    v\le s2^{o(L_3)}/K_{\rm c}^2
      =s2^{o(L_3)-2C_zL_3}\le s2^{-L_3}=s/k,
\end{equation}
where the first step follows from $P=L_1^{O(1)}$ and $\log L_1+\Lambda\le L_2+\Lambda=o(L_3)$.
The second step follows from $K_{\rm c}=2^{C_zL_3}$ in Theorem~\ref{thm:decremental_cover}.
The third step follows from $C_z\ge1$, since $o(L_3)-2C_zL_3\le -L_3$ for sufficiently large $N$.
The last step follows from $k=2^{L_3}$.
Eq.~\eqref{eq:flow_exception_count} counts requests over whole lifetimes, including the searches caused by the removals themselves.
Maintain a list of copies by pair. Each copy is deleted at most once.
The lifetime degree is $O(L_1)$ since the full lists use the smaller side rule and each middle splits at most once.
Summing the work of Lemma~\ref{lem:flow_heights} over all covers and adding the incidence list removals gives $s2^{O(L_3)}$ expected local work.
The size and scale estimates used here require only the full initial lists, prior to any requests.
\end{proof}

To represent exceptional pairs as class labels change, we introduce an auxiliary vertex for each class.

\begin{definition}[Auxiliary vertices]
\label{def:flow_ports}
In each bucket give every nonempty class of the full lists an auxiliary vertex.
The vertex map fixes physical vertices, sends active classes to their labels and the inactive class to any fixed physical vertex.
Attach each active class to its label at length $R_0$.
Each surviving exceptional pair $a$ joins its classes at length $b_a$.
\end{definition}

We now bound the length of the replacement path for an exceptional pair between active classes.

\begin{lemma}[Exceptional routes]
\label{lem:flow_ports}
In Definition~\ref{def:flow_ports}, each exceptional pair $a$ between active classes has a route of length at most $3b_a$.
The edges admit the walks and samples of Theorem~\ref{thm:dynamic_terminal_graph}.
\end{lemma}
\begin{proof}
Consider a surviving exceptional pair between active classes in Lemma~\ref{lem:flow_exceptions}.
Connect the labels by the two attachment edges and the exceptional edge.
The length is $2R_0+b_a\le3b_a$ since $R_0\le b_a$ by Lemma~\ref{lem:flow_precision}.
An attachment has the empty representing walk.
Between distinct classes use the two prefixes and the original edge of Lemma~\ref{lem:flow_class_lift}, with the sampler at budget $b_a$.
For one class use the empty walk, including when two incidences have the same root.
The inactive class has only loops by Lemma~\ref{lem:flow_classes}.
Use empty walks for its loops in routing.
If there are no physical vertices there are no pairs.
Thus each attachment contributes only a null sample, and all representing walks have the asserted endpoints under the map.
Terminal vertices themselves keep their physical labels.
\end{proof}

We next assign costs to the attachments and exceptional edges using a potential for each class.

\begin{definition}[Exceptional costs]
\label{def:flow_port_cost}
In Definition~\ref{def:flow_ports}, assign each class $P$ a potential $S_P$ determined by its root, zero if inactive.
The attachment into $P$ costs $S_P$.
An exceptional edge $a$ from $P$ to $Q$ has fixed cost $c_a$ and lift $T_a$ with sample mass $b_a$ and divergence equal to the difference of the unit vectors at its labels, zero for an inactive loop.
\end{definition}

We now show when the potential differences cancel and the replacement preserves the cost of a circulation.

\begin{lemma}[Cost preservation]
\label{lem:flow_port_cost}
If $g^\top T_a=c_a+S_P-S_Q$ for each $a$ in Definition~\ref{def:flow_port_cost}, each replacement preserves cost.
On child circulations the total cost error from these edges vanishes.
\end{lemma}
\begin{proof}
Let $g$ be the original cost vector.
Orient an exceptional pair from $P$ to $Q$.
Its replacement from the first physical label to the second has cost
\begin{equation*}
    S_P+c_a-S_Q=g^\top T_a,
\end{equation*}
where the first attachment contributes $S_P$, the exceptional edge contributes $c_a$ and the last attachment contributes $-S_Q$ because it is traversed in reverse.
The equality follows from the hypothesis $g^\top T_a=c_a+S_P-S_Q$.
An inactive pair becomes a loop of cost $c_a$ at its inactive vertex, with both potentials zero.
Retain such loops for circulation since each has zero divergence.
For the lift use $T_a$ even for a loop and use zero on the attachments.
The lift minus the stored cost on each edge is the tail potential minus the head potential for potential $S_P$ on each auxiliary vertex $P$ and zero on the physical vertices.
In particular the difference is $-S_P$ on an attachment directed from the physical label to $P$.
The differences cancel on a circulation since all other edges of the child are between physical vertices.
The divergences agree under the vertex map of Definition~\ref{def:flow_ports}, with the isolated inactive coordinate dropped.
Use the sample of $T_a$ with mass $b_a$ for an exceptional edge and return $\bot$ on each attachment.
\end{proof}

It remains to count the changes to auxiliary vertices, attachments and exceptional edges as the classes split.

\begin{lemma}[Auxiliary edits]
\label{lem:flow_port_edits}
For $g_0$ graph edits and terminal additions and $v$ exceptional pairs per block, auxiliary vertices, edge edits and cost changes total at most $(1+g_0+v)L_1^{O(1)}$.
\end{lemma}
\begin{proof}
Use the full incidence lists separately in each bucket of Definition~\ref{def:flow_ports}.
Keep the auxiliary vertex of the larger side at a split, making a new vertex for the smaller nonempty side.
Retarget the exceptional edges only at moved incidences.
Once a pair is exceptional, each of its two incidences moves at most $O(L_1)$ more times by the halving of the full lists.
On a change of root replace just the attachment of that class, including its cost when appropriate.
This covers a change between active and inactive status and a change of suffix preserving the physical label.
Even if many exceptional edges share that class, their costs $c_a$ and lengths $b_a$ stay fixed.
A change of their lifting vectors alone causes no edit.
For the representing walks in Lemma~\ref{lem:flow_ports}, sample the current prefixes using the class roots and the ancestor segments of Lemma~\ref{lem:flow_class_lift}.
Deleting the original edge removes its surviving exceptional pairs.
Charge the first insertion and final deletion once per such pair.
By Lemmas~\ref{lem:flow_classes} and~\ref{lem:flow_precision}, there are $L_1^{O(1)}(1+g_0)$ classes, splits and root changes in all since each bucket starts with at most one class.
Thus the total over all buckets is at most $(1+g_0+v)L_1^{O(1)}$, including changes during initialization.
\end{proof}

For the remaining pairs, we now construct a tree in each cluster using representatives of the classes.

\begin{definition}[Representative trees]
\label{def:flow_represent}
In a bucket with fixed budgets in $(D/2,D]$, use the radius-four cover after the removals of Lemma~\ref{lem:flow_exceptions}.
Choose one remaining regular incidence per nonempty class in the cover.
In each cluster store its representatives in a balanced binary search tree keyed by identifier.
Project tree edges to the physical labels at length $H_1D$, suppressing inactive edges.
\end{definition}

We next show that both representatives of a nonexceptional pair lie in a common cluster and bound the resulting stretch.

\begin{lemma}[Tree stretch]
\label{lem:flow_represent}
The trees in Definition~\ref{def:flow_represent} replace nonexceptional pairs with stretch at most $2jH_1$.
Each tree edge admits a connecting walk of at most $H_1$ incidences.
\end{lemma}
\begin{proof}
Consider the incidence graph constructed in the proof of Lemma~\ref{lem:terminal_init}.
At a class split move the remaining incidences on the smaller side of the full lists to a new special vertex, omitting empty moves.
Each moved incidence enters a list of at most half the previous size.
Deleting a pair edge splits its middle vertex once, leaving each regular vertex attached to its class.
Thus each regular vertex has logarithmic lifetime degree.
We retain a pair forming a loop since a later split can separate its ends.

Let $j,H_1$ be defined in Definition~\ref{def:flow_cover_radii}.
Each representative tree stores at most one key per regular vertex, so its diameter is at most $j=O(\log N)$ by Lemmas~\ref{lem:flow_cover_sizes} and~\ref{lem:flow_heights}.
Representatives of classes adjacent by a nonexceptional pair are at distance at most six in the incidence graph,
via the two classes and the middle vertex. To use radius four, take the
ball centered at either of the two regular incidences of that pair.
It contains both representatives, at distances at most two and four.
By Theorem~\ref{thm:decremental_cover}(a), a common cluster therefore contains both representatives.

For each tree edge use the short walk distribution in Theorem~\ref{thm:decremental_cover}(c) with the two representatives in canonical order.
Fix any walk in its support. Group consecutive incidences in twos, from a regular vertex through a special vertex to a regular vertex.
For a passage through a middle vertex whose two incidences currently belong to the same class, use instead two incidences through their common class vertex.
Call this the chosen connecting walk.
It still has at most $H_1$ incidences.
Each remaining passage between distinct incidences through a middle vertex crosses between different classes.
It lifts by the two surviving prefixes and the original edge in Lemma~\ref{lem:flow_class_lift}, also when the labels happen to agree.
A return to the same incidence or a passage through a class vertex uses no physical edge.
The resulting walks concatenate at the physical labels.
Each lifted crossing has length at most $b_a\le D$, so the lift of the chosen connecting walk has length at most $H_1D$.
At a completed update no active representative shares a cluster with an inactive one, since no incidence walk joins them.
A tree path of at most $j$ edges replaces a pair of budget $b_a>D/2$ at length at most $jH_1D\le 2jH_1b_a$, giving stretch at most $2jH_1$.
\end{proof}

We now show how to convert a step sampled by the cover into a traversal of the lifted walk.

\begin{lemma}[Tree sampling]
\label{lem:flow_tree_sample}
Conditional on the chosen connecting walk of Lemma~\ref{lem:flow_represent}, each traversal of $e$ in its lift is returned with probability $l_e/(H_1D)$.
\end{lemma}
\begin{proof}
Use the step draw of Theorem~\ref{thm:decremental_cover} thinned to budget $H_1$.
Apply the same-class replacement of Lemma~\ref{lem:flow_represent}.
For a middle crossing of pair budget $b_a$, use its traversal sampler with probability $b_a/D$ and otherwise return $\bot$.
All other outcomes give $\bot$.
Let $p$ be the conditional probability of selecting a particular traversal of $e$ given the chosen walk.
We have
\begin{equation*}
    p=\frac{1}{H_1}\frac{b_a}{D}\frac{l_e}{b_a}=\frac{l_e}{H_1D},
\end{equation*}
where the first step follows from the multiplication rule for conditional probabilities.
The step draw selects the specified crossing with probability $1/H_1$. Given that crossing, we invoke the sampler with probability $b_a/D$, and the sampler selects the specified traversal with probability $l_e/b_a$ by Lemma~\ref{lem:flow_class_lift}.
The second step follows by canceling $b_a$.
Lemma~\ref{lem:flow_bits} implements the choices exactly.
Averaging over the walk gives the signed law for the expected traversal vector.
The walk distribution does not depend on the sampled sign. Reverse the signs on reversal.
\end{proof}

It remains to bound how often the representative trees change as classes split and representatives enter or leave clusters.

\begin{lemma}[Tree edits]
\label{lem:flow_tree_edits}
For $v$ exceptional pairs in a bucket, the trees in Definition~\ref{def:flow_represent} incur at most $(1+u+v)L_1^{O(1)}$ output edits, including initialization.
\end{lemma}
\begin{proof}
Let $u$ count graph edits and terminal additions as in Theorem~\ref{thm:dynamic_terminal_graph}(b).
At a split retire the old representative and choose one on each side with remaining incidences.
Retire it also upon a change of suffix root or upon removal of the representative from the cover.
Use a list of remaining incidences in each class to choose replacements.
Between retirements the representative stays fixed even if its pair loses the middle crossing.
There are at most $(1+u+v)L_1^{O(1)}$ such intervals of representation by Lemmas~\ref{lem:flow_classes} and~\ref{lem:flow_precision}, since initially only the artificial class exists and each exceptional pair removes just two incidences.
Let the cumulative entry bound $P$ be defined in Theorem~\ref{thm:decremental_cover}(b).
In each interval, initial insertion, membership changes and final removal use at most $O(P)$ tree operations.
Indeed, keep the current cluster list of every regular vertex, count its entries throughout the interval, and charge exits to entries.
In a balanced binary tree of degree at most three a single insertion or removal changes $O(\log N)$ edges, including rotations.
We may remove the representative before a split and reinsert after completing it.
Since $P=L_1^{O(1)}$, the total is at most $(1+u+v)L_1^{O(1)}$ output edits.
These are all changes of the representative trees. Exceptional pairs use the separate construction of Lemma~\ref{lem:flow_port_edits}.
The remaining membership reports and the movement of the incidence lists cost $(s+u)N^{o(1)}$ locally in expectation by Lemmas~\ref{lem:flow_classes} and~\ref{lem:cover_total}.
\end{proof}

\subsection{Size and work of recursive blocks}
\label{sec:flow_blocks}

We first fix the size budget of each child and reserve slots for vertices that appear during the block.

\begin{definition}[Block parameters]
\label{def:flow_block_parameters}
Let $N$ be sufficiently large.
Let $F_*$ and $j,H_1$ be defined in Definitions~\ref{def:flow_routes} and~\ref{def:flow_cover_radii}, respectively.
Let $S$ be the least power of two at least $2F_*(1+j)H_1$.
For a sufficiently large fixed integer $C_W$, define $W:=2^{C_WL_2}$, $W_{\rm loc}:=2^{C_W L_3}$, $k:=2^{L_3}$ and $d_f:=\lceil L_1/L_3\rceil$.
In a block of size $s>k^2$, the child has budget $\lfloor Ws/k\rfloor$ for vertex slots and live edges together.
At the start of the block reserve $\lfloor Ws/(2k)\rfloor$ vertex slots in the child, initially all isolated.
Assign each vertex of $J$ a distinct slot when it first appears and retain the assignment until the block ends.
\end{definition}

We next specify how a block uses two copies of each transfer tree.

\begin{definition}[Recursive block]
\label{def:flow_block_model}
Let $k$ be defined in Definition~\ref{def:flow_block_parameters}.
A block of size $k^2<s\le N$ uses two copies of the transfer trees of Lemma~\ref{lem:flow_circuit}, one for demands and one for Theorem~\ref{thm:dynamic_terminal_graph}.
Of the $e$ incoming edits, at most $\lceil s/k\rceil$ are graph edits and the rest are point changes of demands.
\end{definition}

We now describe how to choose terminals and which edits to send to the child.

\begin{definition}[Child updates]
\label{def:flow_child_updates}
In the first copy of Definition~\ref{def:flow_block_model}, mark edited edge endpoints and cut tree destinations and close the marks under reachability.
In the second, expose the physical vertices of marked positions and the cut endpoints as terminals.
Send terminal graph edits and changes in the amounts stopped there to the child.
\end{definition}

We first check that the reserved slots suffice and count the edits sent to the child.

\begin{lemma}[Child size and edits]
\label{lem:flow_parameters}
The child in Definition~\ref{def:flow_child_updates} has size at most $Ws/k$ and receives at most $W(s/k+1+e)$ edits, including the initial load.
\end{lemma}
\begin{proof}
Let $W$ be defined in Definition~\ref{def:flow_block_parameters}.
Lemma~\ref{lem:flow_precision} bounds the routing and suffix factors by $L_1^{O(1)}$.
By Theorem~\ref{thm:decremental_cover} and Lemma~\ref{lem:flow_cover_sizes}, $P=L_1^{O(1)}$ and $H_1,H_0\le 2^{O(L_2)}$.
Here $P$ bounds entries per regular vertex in a single cover.
Memberships at different heights are internal to that cover.
Only the exceptional pairs of Lemma~\ref{lem:flow_exceptions} are forwarded in addition to the representative trees, direct edges and the attachments of Lemma~\ref{lem:flow_ports}.

Let $g$ count the graph edits of a block.
By Lemma~\ref{lem:flow_circuit}, each edge occurs in at most $F$ trees and each marked position reaches at most $F$ later positions, counting their outgoing transfers.
Each graph edit therefore produces $O(1+F)$ initial marks, each with at most $1+F$ reachable positions including itself.
This gives $O((1+F)^2g)$ terminal additions, which is at most $L_1^{O(1)}g$ by Lemma~\ref{lem:flow_precision}.
Keep a credit equal to the sum of incoming amounts in each component of a cut tree, assigned to its vertex nearest the root.
Activate the credits at newly marked positions before cutting the trees. A newly marked destination has an uncut tree since an earlier cut would already have marked it.
Thus a mark activates at most one component sum, a cut splits one sum into two and each changed transfer affects one sum.
A point demand change reaches at most $F$ transfers and creates no terminals.
Hence $e$ edits change at most $L_1^{O(1)}e$ terminal credits.
By Lemmas~\ref{lem:flow_classes}, \ref{lem:flow_exception_count}, \ref{lem:flow_port_edits} and~\ref{lem:flow_tree_edits}, the number of different slot assignments and the number of output graph edits are each at most $L_1^{O(1)}(1+s/k+g)$.
Indeed each original edge is in $O(L_1h)$ trees over the partitions of Lemma~\ref{lem:flow_intervals} before copying, for $h=O(L_1\Lambda/L_2)$ layers, and in at most one additional final tree.
Each tree has at most $L_1^{O(1)}$ suffix copies and a mark has at most $L_1^{O(1)}$ continuations.
Each cut in a suffix forest creates at most two new representative intervals per bucket.
Thus there is at most one representative interval per bucket initially, and cuts produce at most $L_1^{O(1)}$ more per graph edit over all buckets.
A removal of a representative ends its interval and may start another.
By Lemma~\ref{lem:flow_exception_count}, at most $s/k$ pairs become exceptional, causing at most $2s/k$ such removals.
Each interval pays for $O(P)$ membership operations with $O(L_1)$ tree edge changes each.
Each of at most $s/k$ exceptional pairs pays for at most one first insertion, one final deletion and $O(L_1)$ changes of endpoints.
Allow a deletion and two new attachments per cut per bucket in addition to their initial construction.
In particular neither $H_1$ nor $H_0$ multiplies the number of changes.
Since $g\le\lceil s/k\rceil$ and $s>k^2$, we have $1+s/k+g\le 4s/k$.
The number of live edges is at most the initial load plus the number of subsequent insertions.
Thus for $C_W$ sufficiently large, the number of distinct vertices of $J$ over the block and the number of live edges at any time are each at most $\lfloor Ws/(2k)\rfloor$.
The slots in Definition~\ref{def:flow_block_parameters} therefore suffice, and the child size is at most $2\lfloor Ws/(2k)\rfloor\le\lfloor Ws/k\rfloor$.
Adding the changes of credits gives at most $W(s/k+1+e)$ edits, including the initial load.
\end{proof}

We next bound the expected work performed within one block, excluding the work of its child.

\begin{lemma}[Local work]
\label{lem:flow_local_work}
In Definition~\ref{def:flow_child_updates}, the conditional expected charges are at most $W_{\rm loc}k^{O(1)}(s+e)$ for initialization and edits and $2^{O(L_3)}$ per traversal sample.
\end{lemma}
\begin{proof}
Charge each cover at its start for its entire lifetime and each other operation when reached.
Let $W_{\rm loc}$ be defined in Definition~\ref{def:flow_block_parameters} and let $r_*$ count the listed pairs over all buckets.
The suffix forests and enumeration take $sL_1^{O(1)}$ work after the fixed maps are built, with $r_*\le sL_1^{O(1)}$.
The incidence lists move at most $O(L_1 r_*)$ entries over all splits.
By Lemma~\ref{lem:flow_heights}, the radius-four covers cost $s2^{O(L_3)}$ in expectation.
Each cut, transfer change or credit change takes $L_1^{O(1)}$ additional work using balanced trees for component sums.
The initial maps and all local changes therefore cost at most $(s+e)2^{O(L_3)}$ in expectation.
A single traversal sample uses at most one cover draw followed by sampling on ancestor segments, at expected cost $2^{O(L_3)}$ by Lemmas~\ref{lem:cover_query}, \ref{lem:flow_class_lift} and~\ref{lem:flow_bits}.
A sufficiently large $C_W$ covers all these one-level charges independently of $k$ and the realized depth.
Since $W_{\rm loc}=k^{C_W}$, the charges for initialization and edits total at most $W_{\rm loc}k^{O(1)}(s+e)$ and fit the local allowance in Theorem~\ref{thm:dynamic_terminal_graph} for any $H\ge1$.
\end{proof}

We now use the decrease in the size budget to bound the number of recursive reductions.

\begin{lemma}[Recursion depth]
\label{lem:flow_depth}
We have $W\le\sqrt{k}$.
Starting at size at most $N$ and stopping at size at most $k^2$, the reductions of Lemma~\ref{lem:flow_parameters} have depth at most $d_f=\Lambda=\overline d$.
\end{lemma}
\begin{proof}
Let $W,k,d_f$ be defined in Definition~\ref{def:flow_block_parameters} and let $\Lambda,\overline d$ be defined in Lemma~\ref{lem:flow_scales}.
We have
\begin{equation*}
    \frac{\log W}{\log k}=\frac{C_WL_2}{L_3}
      \le C_W\sqrt{L_2/L_1}=o(1),
\end{equation*}
where the first step follows from the choices of $W$ and $k$, the second step follows from $L_3\ge\sqrt{L_1L_2}$, and the last step follows from $L_2=o(L_1)$.

Thus $W\le\sqrt{k}$ and $W/k\le k^{-1/2}$ for sufficiently large $N$.
By Lemma~\ref{lem:flow_parameters}, each reduction decreases the size by a factor of at least $k^{1/2}$.
Starting at size at most $N$, the size at depth $i$ is at most $Nk^{-i/2}$.
At depth $d_f$ we have
\begin{equation*}
    k^{d_f/2}=2^{L_3d_f/2}\ge 2^{L_1/2}=2^{\lceil\log N\rceil}\ge N,
\end{equation*}
where the first step follows from $k=2^{L_3}$ and the second step follows from $d_f\ge L_1/L_3$, which gives $L_3d_f/2\ge L_1/2$.
The third step follows from $L_1=2\lceil\log N\rceil$ in Definition~\ref{def:flow_scales}.
The last step follows from $\lceil\log N\rceil\ge\log N$ and $2^{\log N}=N$.
Thus the size is at most one if the recursion reaches depth $d_f$.
In fact, at depth $d_f-1$ the size is already at most $Nk^{-(d_f-1)/2}\le\sqrt{k}\le k^2$, since $Nk^{-d_f/2}\le1$ and $k\ge1$.
By Definition~\ref{def:flow_block_parameters} and Lemma~\ref{lem:flow_scales}, $d_f=\lceil L_1/L_3\rceil=\Lambda=\overline d$.
Hence every reduction starts at a depth $i<\overline d$ and uses only the length grids at depths $i$ and $i+1\le\overline d$.
\end{proof}

Given the depth bound, we now define two factors that account for losses over the entire recursion.

\begin{definition}[Loss factors]
\label{def:flow_loss_factors}
Let $S,W,d_f$ be defined in Definition~\ref{def:flow_block_parameters} and let $H_1,H_0$ be defined in Definition~\ref{def:flow_cover_radii}.
Define $A:=(4WH_1)^{d_f+1}$ and $K:=(32(S/H_1)H_0)^{d_f}$.
\end{definition}

We next express the routing loss at one level in terms of the loss at the next level.

\begin{definition}[Loss recurrence]
\label{def:flow_loss_recurrence}
Let $F$ be defined in Lemma~\ref{lem:flow_circuit}.
Choose $H$ in Theorem~\ref{thm:dynamic_terminal_graph} as the maximum of one, the distance loss and the output edit factor.
For a base instance at depth $D\le d_f$, let $A_D\le F$ and $A_i\le F+H(1+F)A_{i+1}$ for $0\le i<D$.
\end{definition}

We now solve this recurrence and bound both loss factors in terms of the scale parameters.

\begin{lemma}[Loss bounds]
\label{lem:flow_losses}
We have $S/H_1\le W$, $1\le A,K\le 2N$ and $A+K\le 2^{O(L_3)}$.
In Definition~\ref{def:flow_loss_recurrence}, $A_0\le A/8$.
\end{lemma}
\begin{proof}
Let $A,K$ be defined in Definition~\ref{def:flow_loss_factors}.
Both are at least one since $S\ge H_1$ and $W,H_1,H_0\ge1$.
Let $\Lambda$ be defined in Lemma~\ref{lem:flow_scales}.
By Lemmas~\ref{lem:flow_metric}, \ref{lem:flow_ports} and~\ref{lem:flow_represent}, the distance loss is at most $H_1L_1^{O(1)}$.
For the projection factor, we have
\begin{equation*}
    S/H_1\le 4F_*(1+j)=L_1^{O(1)},
\end{equation*}
where the first step follows from the choice of $S$. Rounding $2F_*(1+j)H_1$ up to a power of two increases it by a factor of at most two, and dividing by $H_1$ gives the bound.
The second step follows from $F_*=L_1^{C_3}$ and $j=C_1L_1$, with $C_3$ and $C_1$ fixed.
The output edit factor in Theorem~\ref{thm:dynamic_terminal_graph} is $L_1^{O(1)}$.
By Lemma~\ref{lem:flow_local_work} the local work fits the allowance for any $H\ge1$.
Thus $H\le H_1 L_1^{O(1)}$ suffices for both the distance loss and the output edit bound.
Since $F=L_1^{O(1)}$ by Lemma~\ref{lem:flow_circuit}, choosing $C_W$ sufficiently large gives $F,S/H_1\le W$ and $H(1+F)\le WH_1$.

By Lemma~\ref{lem:flow_depth} the base depth satisfies $D\le d_f$.
Define $R_A:=WH_1\ge2$.
Since $A_D\le F\le W$ and $A_i\le W+R_A A_{i+1}$ for $i<D$, we have
\begin{equation*}
    A_0\le W\sum_{j=0}^{D} R_A^j\le 2WR_A^{d_f}\le 2R_A^{d_f+1}\le (4R_A)^{d_f+1}/8=A/8,
\end{equation*}
where the first step follows by iterating the recurrence down to level $D$ and substituting $A_D\le W$.
The second step follows by factoring out $R_A^D$. The remaining sum is at most $1/(1-1/R_A)\le2$ since $R_A\ge2$, and $R_A^D\le R_A^{d_f}$ since $D\le d_f$.
The third step follows from $W\le R_A$.
The fourth step follows from $4^{d_f+1}\ge16$ since $d_f\ge1$.
The last step follows from $R_A=WH_1$ and the definition of $A$.

For the second loss factor, we have
\begin{equation*}
    K=(32(S/H_1)H_0)^{d_f}\le (32WH_0)^{d_f},
\end{equation*}
where the first step follows from the definition of $K$ and the second step follows from $S/H_1\le W$.

Both $\log(WH_1)$ and $\log(WH_0)$ are $O(L_2)$ by Lemma~\ref{lem:flow_cover_sizes} and the choice of $W$.
For the sum of the loss factors, we have
\begin{equation*}
    \log(A+K)\le 1+\max\{\log A,\log K\} =O((d_f+1)L_2) =O(L_3),
\end{equation*}
where the first step follows from $A+K\le 2\max\{A,K\}$ by taking logarithms.
The second step follows from the definition of $A$ and the preceding bound on $K$. The logarithms of the bases $4WH_1$ and $32WH_0$ are both $O(L_2)$, and the exponents are at most $d_f+1$.
The last step follows from $d_f\le\Lambda$ and $\Lambda L_2=O(L_3)$ in Lemma~\ref{lem:flow_scales}.
In particular $A+K\le 2^{O(L_3)}$.
Since $L_3=o(\log N)$, the bound on $A+K$ gives $A,K\le 2N$ for sufficiently large $N$.
\end{proof}

To bound the total work, we next estimate the geometric sum that accounts for the growth in the number of edits across levels.

\begin{lemma}[Work over all levels]
\label{lem:flow_work_sum}
For fixed $C,c\ge1$, we have $W_{\rm loc} k^c\sum_{j=0}^{d_f}(CW)^j\le 2^{O(L_3)}$.
\end{lemma}
\begin{proof}
Let $W,W_{\rm loc},k,d_f$ be defined in Definition~\ref{def:flow_block_parameters}.
By Lemmas~\ref{lem:flow_depth} and~\ref{lem:flow_scales}, $d_f\le\Lambda$ and $\Lambda L_2=O(L_3)$.
For the work over all levels, we have
\begin{equation*}
    \begin{aligned}
        \log(W_{\rm loc}k^c\sum_{j=0}^{d_f}(CW)^j) &\le \log(W_{\rm loc}k^c(d_f+1)(CW)^{d_f})\\
        &=\log W_{\rm loc}+c\log k+\log(d_f+1)+d_f\log(CW) =O(L_3),
    \end{aligned}
\end{equation*}
where the first step follows from bounding each of the $d_f+1$ summands by $(CW)^{d_f}$, since $CW\ge1$.
The second step follows from the product and power rules for logarithms.
The last step follows by bounding the four terms separately. The first two are $C_WL_3$ and $cL_3$ by definition.
Since $d_f+1\le2^{d_f}$, the third is at most $d_f$. The fourth is $O(d_f L_2)$ since $C$ is fixed and $\log W=C_WL_2$. Both are $O(L_3)$ since $d_f L_2\le\Lambda L_2=O(L_3)$.
Exponentiating gives the asserted work bound.
\end{proof}

We now specify how many graph edits trigger a new block and how small an instance must be for the recursion to stop.

\begin{definition}[Block recursion]
\label{def:flow_recursion}
Let $k,d_f$ be defined in Definition~\ref{def:flow_block_parameters}.
Start at size at most $N$ with at most $d_f$ reductions.
An instance of size $s\le k^2$ has no child.
For $s>k^2$ restart after every $\lceil s/k\rceil$ graph edits.
Count a replacement as a deletion and an insertion and omit read-only queries.
\end{definition}

For each block, we now specify the local work allowance and bound the size of the child and the number of edits it receives.

\begin{definition}[Block allowances]
\label{def:flow_block_allowances}
In Definition~\ref{def:flow_recursion}, each nonbase block $I$ with $e_I$ edits, including demand changes, starts one child of size at most $Ws/k$ with at most $W(s/k+1+e_I)$ edits including the initial load.
The local allowance of Lemma~\ref{lem:flow_local_work} is $W_{\rm loc}k^{O(1)}(s+e_I)$ per block or base lifetime.
\end{definition}

We next sum the bounds on child sizes, edit counts and local work over all blocks of an instance, including the last unfinished block.

\begin{lemma}[Totals per instance]
\label{lem:flow_instance}
For $v$ edits at size $s$ in Definition~\ref{def:flow_block_allowances}, the total child size and edit count are $O(W(s/k+v))$ and the local work allowance is $W_{\rm loc}k^{O(1)}(s+v)$.
\end{lemma}
\begin{proof}
Fix an instance of budget $s$ receiving $v$ edits over its lifetime.
At $s\le k^2$ there is no child and the claimed local allowance applies.
Otherwise charge the edit triggering a rebuild to the old block, start the new block on the edited graph and charge the disposal of each record to its creation.

For the number $b_s$ of blocks, including the last unfinished one, we have
\begin{equation*}
    b_s\le 1+\frac{v}{\lceil s/k\rceil}\le 1+\frac{kv}{s},
\end{equation*}
where the first step follows from charging each block after the first to the $\lceil s/k\rceil$ graph edits that ended its predecessor. These sets of edits are disjoint and contain at most $v$ edits in total.
The second step follows from $\lceil s/k\rceil\ge s/k$.

Each edit belongs to exactly one block, so $\sum_I e_I=v$.
For the sum of the local build sizes, we have
\begin{equation*}
    \sum_I s=b_s s\le s+kv,
\end{equation*}
where the first step follows from the common budget $s$ and the second step follows from the bound on $b_s$.

For the total child initialization budget, we have
\begin{equation*}
    \sum_I Ws/k=\frac{W}{k}\sum_I s\le W(s/k+v),
\end{equation*}
where the first step follows from factoring out $W/k$, which is the same for all blocks.
The second step follows from substituting $\sum_I s\le s+kv$ and distributing $W/k$ over the two terms.

For the total number of child events, we have
\begin{equation*}
    \begin{aligned}
        \sum_I W(\frac{s}{k}+1+e_I) &= W(b_s(\frac{s}{k}+1)+\sum_I e_I)=W(b_s(\frac{s}{k}+1)+v)\\
        &\le W((1+\frac{kv}{s})(\frac{s}{k}+1)+v)=W(\frac{s}{k}+1+\frac{kv}{s}+2v)\le W(\frac{s}{k}+1+3v),
    \end{aligned}
\end{equation*}
where the first step follows from summing the common charge $s/k+1$ over the $b_s$ blocks.
The second step follows from $\sum_I e_I=v$, since each edit belongs to exactly one block.
The third step follows from $b_s\le1+kv/s$.
The fourth step follows by expanding the product and using $(kv/s)(s/k)=v$, which gives a second copy of $v$.
The last step follows from $kv/s\le v$ since $s>k^2$ and $k\ge1$.

Since $s>k^2$ and $k\ge1$, the child sizes and events total at most $CW(s/k+v)\le CW(s+v)$ for an absolute constant $C$.
Local builds, updates and disposal of the old data have work allowance $W_{\rm loc}k^{O(1)}(s+v)$, since the sum of the local build sizes may include $kv$.
\end{proof}

Finally, we combine the bounds for individual instances to control the total expected work under adaptive updates.

\begin{lemma}[Adaptive updates]
\label{lem:flow_blocks}
In Definition~\ref{def:flow_block_allowances}, initialization and at most $u_*$ adaptive elementary edits take $(N+u_*)2^{O(L_3)}$ expected time in total for deterministic $u_*$.
\end{lemma}
\begin{proof}
The size and event bounds of Lemma~\ref{lem:flow_instance} hold for every history.
Let $C\ge1$ be the absolute constant in the bound $CW(s+v)$.
At depth $j$ let $M_j$ be the sum of the initialization sizes and event counts over all instances.
Then $M_0\le N+u_*$ and $M_{j+1}\le CW M_j$.
Charge a randomized build at its start using its conditional expected work bound, including the entire maintenance allowance of each cover.
For the other work charge each operation when reached.
Summing these conditional bounds uses only the deterministic bounds on the sums of the charges, without conditioning any construction on its future lifetime.
Let $T$ denote the total work of initialization and updates.
By induction on $j$, the recurrence for $M_j$ gives $M_j\le (CW)^j(N+u_*)$.
We have
\begin{equation*}
    \E[T]\le W_{\rm loc}k^{O(1)}\sum_{j=0}^{d_f}\E[M_j] \le (N+u_*)W_{\rm loc}k^{O(1)}\sum_{j=0}^{d_f}(CW)^j \le (N+u_*)2^{O(L_3)},
\end{equation*}
where the first step follows from summing the conditional work allowances over the instances at each depth and applying the law of total expectation.
The second step follows from $M_j\le (CW)^j(N+u_*)$ on every history, so the same bound holds for $\E[M_j]$.
The last step follows from Lemma~\ref{lem:flow_work_sum}, taking the fixed exponent $c$ large enough to bound the factor $k^{O(1)}$ by $k^c$.
Only $CW$ multiplies the number of events passed to the next level.
The costs of constructing and maintaining the covers enter only the local work allowance in Theorem~\ref{thm:decremental_cover}.
The request bound of Lemma~\ref{lem:flow_exception_count} enters the event recurrence through the summable $s/k$ allowance per block.
Compute the rounded logarithms and roots by comparisons with powers of two and integer squares, clearing denominators first.
Compute $z$ of Definition~\ref{def:cover_scales} by integer arithmetic. The $L_1^{O(1)}$ work of these preliminary computations fits the total bound $(N+u_*)2^{O(L_3)}$.
\end{proof}

\section{Dynamic circulation data structure}
\label{sec:flow_circulation}

Section~\ref{sec:circulation_main} states the guarantees of \textsc{DynamicCirculation} and describes the state invariant maintained by Algorithm~\ref{alg:dynamic_circulation}.
In Section~\ref{sec:circulation_init} we build two height tests in each bucket, and in Section~\ref{sec:circulation_update} we maintain both tests and decide when to pass the pending edits to the child.
Section~\ref{sec:circulation_query} explains how to certify a cost bound for every circulation or return a signed sample of a circulation of negative cost.
In Section~\ref{sec:flow_costs} we assign fixed costs to the route pairs and use the height tests to detect such a circulation or bound the fixed costs of short closed walks.
If all buckets certify this bound, Section~\ref{sec:flow_cycle} shows how to project a circulation to the smaller graph and lift a sample from it with bounded cost error.
Section~\ref{sec:circulation_space} bounds the space used over all levels of the recursion.
Finally, Section~\ref{sec:circulation_thresholds} chooses the thresholds at each level and bounds the local work per block and per query.

\subsection{Main result}
\label{sec:circulation_main}

We first state the guarantees for certifying a cost bound on all circulations or sampling a circulation of negative cost.

\begin{theorem}[\textsc{DynamicCirculation}]
\label{thm:flow_circulation}
Let $N$ be sufficiently large.
There is a randomized data structure (\textnormal{\textsc{DynamicCirculation}} in Algorithm~\ref{alg:dynamic_circulation}) that uses $N2^{O(L_3)}$ words of $O(\log N)$ bits each and maintains a graph $G$, an edge length vector $l$ and a cost vector $g\in\R^E$.
We assume that $G$ has at most $N$ vertex slots and live edges in total.
Let $R_0,U_i$ be defined in Lemma~\ref{lem:flow_scales}. For each $e\in E$, we require
\begin{align*}
    l_e,g_e\in R_0\mathbb Z,\qquad R_0\le l_e\le U_0,\qquad |g_e|\le 2U_0.
\end{align*}
The threshold $\tau$ is fixed throughout all updates and queries, and $1/\tau$ is a power of two in $[1,16N]$.
For some fixed power of two $1\le K\le 2^{O(L_3)}$, the data structure supports the following procedures in the ideal experiment of Definition~\ref{def:cover_experiment}.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l,g,N,\tau)$.
    It takes $G,l,g,N$ and $\tau$ as inputs, initializes the data structure and runs in $N2^{O(L_3)}$ expected time.
    \item \textnormal{\textsc{Update}}$(\Delta\in\mathcal B_C)$.
    This procedure takes $\Delta$ as input and updates $G,l$ and $g$, where $\mathcal B_C$ denotes the set of batches of edge insertions and deletions that preserve the size, length and cost bounds.
    A change of endpoints, length or cost counts as a deletion and an insertion.
    For any deterministic upper bound $u_*$ on the number of adaptive elementary edits, initialization and updates together take $(N+u_*)2^{O(L_3)}$ expected time.
    \item \textnormal{\textsc{Query}}$()$.
    This procedure takes no input and runs in $2^{O(L_3)}$ expected time between batches.
    It either certifies that
    \begin{align*}
        |g^\top f|\le\tau L(f)\qquad\text{for every circulation }f,
    \end{align*}
    or outputs a sample $X\in(E\times\{-1,+1\})\cup\{\bot\}$ of a circulation $h$ with mass $D>0$ satisfying
    \begin{gather*}
        Bh=0,\quad g^\top h\le-\frac{\tau D}{K},\quad \Pr[X=(e,+1)]-\Pr[X=(e,-1)]=\frac{l_e h_e}{D},\quad \forall e\in E.
    \end{gather*}
    The circulation $h$, mass $D$ and distribution of $X$ are fixed before the draw.
    The null sample $\bot$ is distinct from a certificate.
\end{enumerate}
For the first $N^3$ elementary operations, the implementation can be coupled to this experiment with probability of a discrepancy at most $N^{-10}$.
\end{theorem}
\begin{proof}
\textbf{Proof of Part (a).}
Lemmas~\ref{lem:circulation_init} and~\ref{lem:circulation_space} give the initialization time and space bounds.

\textbf{Proof of Part (b).}
Lemma~\ref{lem:circulation_update_correct} gives the total expected time for initialization and updates.

\textbf{Proof of Part (c).}
Lemmas~\ref{lem:flow_cycle_cost} and~\ref{lem:flow_coupling} give the query and coupling guarantees, respectively.
\end{proof}

We next specify when a node can retain pending edits and when its child must be current.

\begin{definition}[State invariant]
\label{def:circulation_state}
Each node stores $G,l,g$. For $s>k^2$, cover $\nu$ in Definition~\ref{def:flow_height_tests} has graph $I_\nu$ and radius $R_\nu$.
Both tests are current after the common removals of Lemma~\ref{lem:flow_exceptions}.
If a bucket has a witness, retain it and all pending edits.
Otherwise the list is empty and the child satisfies Lemmas~\ref{lem:flow_quiet} and~\ref{lem:circulation_lift}.
\end{definition}

\begin{algorithm}[H]
    \caption{\textsc{DynamicCirculation} data structure}
    \label{alg:dynamic_circulation}
    \label{alg:circulation_init}
    \label{alg:circulation_update}
    \label{alg:circulation_query}
    \fontsize{9}{9.6}\selectfont
    \begin{algorithmic}[1]
        \DataStructure{DynamicCirculation} \Comment{Theorem~\ref{thm:flow_circulation}}
            \Members
                \State $G=(V,E)$, $N,k,W\in\mathbb N_{>0}$ and budget $s\in[N]$ with $|V|+|E|\le s$.
                \State Depth $i\in\{0,\ldots,d_f\}$ and edit count $u\in\{0,\ldots,\lceil s/k\rceil\}$.
                \State $l,g\in(R_0\mathbb Z)^E$ with $R_0\le l_e\le U_i$ and $|g_e|\le 2U_i$ for $e\in E$.
                \State $1/\tau$ a power of two in $[1,16N]$, $t_i\in(0,\tau]$ and, if $s>k^2$, $\lambda_i\in(0,1]$.
                \State Route pairs, classes, representative trees and two height tests per bucket.
                \State \textsc{DecrementalCover} $\mathcal H_\nu$ for each incidence graph $I_\nu$ \Comment{Algorithm~\ref{alg:decremental_cover}}
                \State Cost records and a list of pending edits.
                \State If $s>k^2$, \textsc{DynamicCirculation} $\mathcal C_{\rm child}$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
            \EndMembers
            \Procedure{Init}{$G=(V,E),l,g,N,\tau$} \Comment{Lemma~\ref{lem:circulation_init}}
                \State Store $G,l,g,N,\tau$ with $l,g\in(R_0\mathbb Z)^E$. Set $s\gets N$, $i\gets0$ and $u\gets0$. If $s\le k^2$, \textbf{return}.
                \State Build the pairs, classes and incidence graphs $I_\nu$ at precision $\lambda_i$.
                \For{each cover $\nu$}
                    \State $\mathcal H_\nu.\Call{Init}{I_\nu,R_\nu,N}$ \Comment{Algorithm~\ref{alg:cover_init}}
                \EndFor
                \State Build the representative trees and both height tests.
                \State Initialize $\mathcal C_{\rm child}$ at depth $i+1$ with budget $\lfloor Ws/k\rfloor$ and $\lfloor Ws/(2k)\rfloor$ isolated vertices.
                \State List all exposed edges, including exceptional pairs.
                \State If all buckets certify, $\Call{SendEdits}{ }$. \Comment{Lemma~\ref{lem:flow_send}}
            \EndProcedure
            \Procedure{Update}{$\Delta\in\mathcal B_C$} \Comment{Lemma~\ref{lem:circulation_update_correct}}
                \For{each elementary edit in $\Delta$}
                    \State Apply the edit. If $s\le k^2$, \textbf{continue}. Otherwise set $u\gets u+1$.
                    \State If $u=\lceil s/k\rceil$, rebuild at depth $i$, set $u\gets0$ and \textbf{continue}.
                    \State Update the classes and form the induced splits and deletions $\Delta_\nu$ in each $I_\nu$.
                    \For{each $\nu$ with $\Delta_\nu\ne\emptyset$}
                        \State $\mathcal H_\nu.\Call{Update}{\Delta_\nu}$ \Comment{Algorithm~\ref{alg:cover_update}}
                    \EndFor
                    \State Refresh the trees, exceptional pairs and both tests. List all affected edges.
                    \State If all buckets certify, $\Call{SendEdits}{ }$. \Comment{Lemma~\ref{lem:flow_send}}
                \EndFor
            \EndProcedure
            \Procedure{SendEdits}{$ $} \Comment{Lemma~\ref{lem:flow_send}}
                \For{each new cost record for representatives $v,w$ in cluster $C$ of reference cover $\nu$}
                    \State $P\gets\mathcal H_\nu.\Call{Query}{C,v,w,\mathsf{walk}}$ \Comment{Algorithm~\ref{alg:cover_query}}
                    \State Compute the cost from $P$ by Lemmas~\ref{lem:flow_estimate} and~\ref{lem:flow_fixed}.
                \EndFor
                \State Form $\Delta_C$ from the pending edits, with deletions before insertions.
                \State $\mathcal C_{\rm child}.\Call{Update}{\Delta_C}$ \Comment{Algorithm~\ref{alg:circulation_update}}
                \State Clear the list of pending edits.
            \EndProcedure
            \Procedure{Query}{$ $} \Comment{Lemma~\ref{lem:flow_cycle_cost}}
                \If{$s\le k^2$}
                    \State Search for a negative closed walk with weights $t_i l_e\pm g_e$.
                    \State If none exists, \Return a certificate. Else \Return a length-weighted signed traversal.
                \ElsIf{a bucket has a witness}
                    \State Use the first qualifying test. Let $v,w$ be its copies in cluster $C$ of cover $\nu$.
                    \State Set $m\gets\mathsf{walk}$ for the first test and $m\gets\mathsf{step}$ for the second.
                    \State $z\gets\mathcal H_\nu.\Call{Query}{C,v,w,m}$ \Comment{Algorithm~\ref{alg:cover_query}}
                    \State \Return the witness sample from $z$ by Lemma~\ref{lem:flow_detect}.
                \EndIf
                \State $X\gets\mathcal C_{\rm child}.\Call{Query}{ }$ \Comment{Algorithm~\ref{alg:circulation_query}}
                \State If $X$ is a certificate or $X=\bot$, \Return $X$.
                \State Write $X=(a,\sigma)$ with $a$ in its reference orientation.
                \State If $a$ is not a representative tree edge, \Return the signed lift of $(a,\sigma)$ by Lemma~\ref{lem:circulation_lift}.
                \State Let $v,w$ be the representatives of $a$ in cluster $C$ of reference cover $\nu$.
                \State $z\gets\mathcal H_\nu.\Call{Query}{C,v,w,\mathsf{step}}$ \Comment{Algorithm~\ref{alg:cover_query}}
                \State \Return the signed lift of $(a,\sigma)$ using $z$ by Lemmas~\ref{lem:flow_tree_sample} and~\ref{lem:circulation_lift}.
            \EndProcedure
        \EndDataStructure
    \end{algorithmic}
\end{algorithm}

\subsection{Initialization}
\label{sec:circulation_init}

We first show how to establish the invariant by building both height tests and initializing the child when needed.

\begin{lemma}[Initialization]
\label{lem:circulation_init}
\textnormal{\textsc{Init}}$(G,l,g,N,\tau)$ in Algorithm~\ref{alg:circulation_init} sets $s=N$, $i=u=0$ and establishes the invariant in Definition~\ref{def:circulation_state} in $N2^{O(L_3)}$ expected time and $N2^{O(L_3)}$ words.
\end{lemma}
\begin{proof}
Store $G,l,g,N,\tau$ and set $s=N$ and $i=u=0$.
We prove correctness of \textsc{Init} and \textsc{Update} together by induction on the remaining depth, starting with \textsc{Init} at each depth.
For $s\le k^2$, storing the graph explicitly takes $k^{O(1)}$ work at initialization and per edit.
Otherwise group the route pairs of Lemma~\ref{lem:flow_pair} by budget in $(D/2,D]$ for powers of two $D$.
Store the classes and fixed costs by Lemmas~\ref{lem:flow_classes} and~\ref{lem:flow_fixed}.
In each bucket, Lemmas~\ref{lem:flow_exceptions}, \ref{lem:flow_ports} and~\ref{lem:flow_represent} give the exceptional pairs, attachments and representative trees.
Let $\lambda_i$ be defined in Definition~\ref{def:circulation_thresholds}.
Build both height tests of Lemma~\ref{lem:flow_detect} at precision $\lambda_i$.
In both initialization and updates, each deletion request makes the affected pairs exceptional throughout the bucket.
By Lemma~\ref{lem:flow_exceptions}, we remove both incidences of each such pair from the reference cover and at every height of all other covers before inspecting either test.

Initialize the child at depth $i+1$ with the budget and isolated vertices of Definition~\ref{def:flow_block_parameters}.
Assign slots to the vertices of $J$ and list all exposed edges, including exceptional loops.
If a bucket has a witness, retain it and the list.
Otherwise load the listed edges by \textsc{Update} and clear the list.
The induction hypothesis applies to the smaller child, even during rebuilds, and Lemma~\ref{lem:flow_send} gives the invariant.
Lemmas~\ref{lem:flow_precision} and~\ref{lem:circulation_precision} give the length and cost bounds.
By Lemmas~\ref{lem:flow_child_budget} and~\ref{lem:circulation_parameters}, the local allowance is $sW_{\rm loc}k^{O(1)}$ with at most $W(s/k+1)$ initial child edits.
Lemma~\ref{lem:flow_blocks} with no external edits gives the time bound, and Lemma~\ref{lem:circulation_space} gives the space bound.
\end{proof}

\subsection{Edge updates}
\label{sec:circulation_update}

We now show how to restore the invariant after each edit and bound the total time for adaptive updates.

\begin{lemma}[Update]
\label{lem:circulation_update_correct}
\textnormal{\textsc{Update}}$(\Delta)$ in Algorithm~\ref{alg:circulation_update} preserves the invariant in Definition~\ref{def:circulation_state} after each edit.
For $u_*$ as in Theorem~\ref{thm:flow_circulation}(b), \textnormal{\textsc{Init}} and all updates take $(N+u_*)2^{O(L_3)}$ expected time.
\end{lemma}
\begin{proof}
Assume the invariant holds before the batch. Apply each edit to $G,l,g$ and induct on the edits in the block. At a base node this suffices. At a rebuild discard the old child and list and apply Lemma~\ref{lem:circulation_init} to the edited graph.
Otherwise mark the changed endpoints, cut the affected suffixes and represent new edges directly.
Complete the splits and removals of Lemmas~\ref{lem:flow_classes} and~\ref{lem:flow_exceptions}, listing affected edges before retiring their identifiers.
Maintain both height tests even while a witness is present.
If the first test is empty, the coarse bound needed for the second test holds by Lemma~\ref{lem:flow_detect}.
If either test supplies a witness, retain it and the list.

If all buckets certify, unlisted records remain valid by Lemma~\ref{lem:flow_record}.
Compare each listed record with its final state, including both suffix roots.
Send deletions before insertions, using current cost estimates.
Induction on the remaining depth gives the updated child, so clearing the list restores the invariant.

Charge each listed identifier to its most recent change. No change is charged twice, and discarded lists send no edits.
Count each replacement as two edits. By Lemma~\ref{lem:flow_child_budget}, a block with $e$ edits sends at most $W(s/k+1+e)$ edits to the child, including the initial load.
Each edit requires only an inspection of the $L_1^{O(1)}$ lists in Lemma~\ref{lem:flow_test_work} to check for a witness.
By Lemma~\ref{lem:circulation_parameters}, the local allowance $W_{\rm loc}k^{O(1)}(s+e)$ covers both tests, cover maintenance and estimates for new records.
Applying Lemma~\ref{lem:flow_blocks} to all blocks, including unfinished ones, gives $(N+u_*)2^{O(L_3)}$ total expected time.
\end{proof}

\subsection{Circulation query}
\label{sec:circulation_query}

We next show how to answer a query using either a local witness or the answer returned by the child.

\begin{lemma}[Query]
\label{lem:flow_cycle_cost}
Under the invariant in Definition~\ref{def:circulation_state}, \textnormal{\textsc{Query}}$()$ in Algorithm~\ref{alg:circulation_query} satisfies Theorem~\ref{thm:flow_circulation}(c) in $2^{O(L_3)}$ expected time and leaves the state unchanged.
\end{lemma}
\begin{proof}
Let the thresholds $t_i,\beta_i,\lambda_i$ be defined in Definition~\ref{def:circulation_thresholds}.
Let the signed sampling law be defined in Lemma~\ref{lem:flow_sampling}.
We prove by induction on the remaining depth that at depth $i$ the procedure either certifies $|g^\top f|\le t_iL(f)$ for every circulation $f$ or samples a circulation of mass $D'>0$ and cost at most $-\beta_iD'$.

At size at most $k^2$ give the two orientations of each edge weights $t_i l_e+g_e$ and $t_i l_e-g_e$, including loops.
Starting at each vertex, compute minimum weights of walks of each edge count up to the number of vertices by extending by one edge at a time, storing predecessors.
A negative closed walk of length $D'>0$ with multiplicities gives a signed traversal vector $h$ with $Bh=0$ and $g^\top h+t_iD'<0$.
Sample one occurrence proportionally to its length, with its traversal sign.
Since $\beta_i\le t_i$ by Lemma~\ref{lem:circulation_thresholds}, this gives the desired bound even if the base case is reached early.
If there is no negative closed walk, decompose a circulation $f$ according to its signs into positive multiples of oriented simple cycles.
Every such cycle has at most as many edges as there are vertices, including the case of a loop. Their total weighted length equals $L(f)$ since all terms agree in sign on each edge.
Nonnegativity of the cycle weights applied to $f$ and $-f$ proves the certificate.

For $s>k^2$, use Lemma~\ref{lem:flow_detect} at precision $\lambda_i$.
Let $X_\nu$ be the step bound of cover $\nu$ from Theorem~\ref{thm:decremental_cover}(c).
Conditional on the sampled walk, each step occurrence has probability $1/X_\nu$ before thinning.
For the second height test, retain a returned step with probability $X_\nu/H_0$. For a representative tree edge, retain it with probability $X_\nu/H_1$.
The resulting probabilities per occurrence are $1/H_0$ and $1/H_1$, respectively. A discarded step or a null draw gives $\bot$.

If a bucket supplies a witness, \textsc{Query} samples it locally. The required cost bound follows from Lemma~\ref{lem:flow_detect} and Definition~\ref{def:circulation_thresholds}.
If all buckets certify, the child is current by Definition~\ref{def:circulation_state}.
Suppose $|g^\top f|>t_iL(f)$ and let $f'$ be the projection of $f$.
The cost error per unit length satisfies
\begin{equation*}
    \frac{S}{H_1}\lambda_i
    =\frac{S}{2}\beta_{i+1}
    \le\frac{S}{2}t_{i+1}=\frac{t_i}{4},
\end{equation*}
where the first step follows from substituting $\lambda_i=H_1\beta_{i+1}/2$ from Definition~\ref{def:circulation_thresholds} and canceling $H_1$.
The second step follows from $\beta_{i+1}\le t_{i+1}$ by Lemma~\ref{lem:circulation_thresholds}, and the last step follows from $t_{i+1}=t_i/(2S)$.

For the projected cost we have
\begin{equation*}
    |g_J^\top f'| \ge |g^\top f|-(S/H_1)\lambda_iL(f) > (t_i-(S/H_1)\lambda_i)L(f)\ge (3t_i/4)L(f),
\end{equation*}
where the first step follows from the reverse triangle inequality and the projection error bound in Lemma~\ref{lem:flow_quiet}.
The second step follows from $|g^\top f|>t_iL(f)$, and the last step follows from $(S/H_1)\lambda_i\le t_i/4$.

For the child threshold we have
\begin{equation*}
    t_{i+1}L_J(f')\le t_{i+1}SL(f)=(t_i/2)L(f)<(3t_i/4)L(f),
\end{equation*}
where the first step follows from $L_J(f')\le SL(f)$ by Lemma~\ref{lem:flow_quiet}, and the second step follows from $St_{i+1}=t_i/2$.
The last step follows from $t_i>0$ and $L(f)>0$, since the violation rules out $f=0$ and every edge has positive length.
Thus a violation projects to a violation, so a child certificate suffices.

Conversely, lift a child witness of mass $D'>0$ to a circulation $h$ of the same mass.
We have
\begin{equation*}
    g^\top h
    \le -\beta_{i+1}D'+\frac{\lambda_i}{H_1}D'
    =-\frac{\lambda_i}{H_1}D'\le -\beta_iD',
\end{equation*}
where the first step follows from adding the lift error of at most $\lambda_iD'/H_1$ in Lemma~\ref{lem:circulation_lift} to the child cost bound $-\beta_{i+1}D'$.
The second step follows from $\beta_{i+1}=2\lambda_i/H_1$.
The last step follows from multiplying $\lambda_i/H_1\ge\lambda_i/(8H_0)=\beta_i$ by $-D'<0$, using $H_0\ge H_1$.

Its signed law lifts by sampling one traversal, so no expansion of the entire circulation is needed.
A null child sample remains null.
At the root $t_0=\tau$ and $\beta_0=\tau/K$ by Definition~\ref{def:circulation_thresholds} and Lemma~\ref{lem:circulation_thresholds}.
Lemma~\ref{lem:flow_losses} gives the required bound on $K$.

At a base state the walk search for all starting vertices takes $O(s^3)$ operations, followed by at most $s$ predecessor steps and one draw by Lemma~\ref{lem:flow_bits}.
At every other node the tests are current and a descent requires no pending edits.
Read the tests and use either one witness draw or one recursive call followed by at most one traversal draw.
By Lemmas~\ref{lem:flow_test_work}, \ref{lem:flow_tree_sample} and~\ref{lem:circulation_parameters}, the conditional expected local time is $2^{O(L_3)}$.
There are at most $d_f+1$ visited states and $k=2^{L_3}$.
Summing over these states gives $2^{O(L_3)}$ expected time.
The searches use temporary storage and the draws only read the stored records. Thus the state is unchanged.
\end{proof}

\subsection{Fixed costs and detection of a circulation}
\label{sec:flow_costs}

To account for changes in stopping points, we first separate the fixed cost of a route pair from its suffix costs.

\begin{definition}[Fixed costs]
\label{def:flow_pair_cost}
For a surviving pair $a$ of $e=(v,w)$, let $T_v^{\rm full},T_w^{\rm full}$ be the original full route costs and set $c_a:=g_e-T_v^{\rm full}+T_w^{\rm full}$.
Let $S_P$ be the original suffix cost from the root of class $P$, zero at the artificial root.
Reverse traversals negate costs.
\end{definition}

We next show how to recover the current traversal cost of a pair from its fixed cost and two suffix costs.

\begin{lemma}[Pair traversals]
\label{lem:flow_fixed}
Each pair $a$ from $P$ to $Q$ in Definition~\ref{def:flow_pair_cost} has a traversal vector $T_a$ of length at most $b_a$ with the divergence of the edge between its physical labels and $g^\top T_a=c_a+S_P-S_Q$.
\end{lemma}
\begin{proof}
Let $a$ arise from $e=(v,w)$ with classes $P,Q$.
The suffix in Definition~\ref{def:flow_pair_cost} is unique by Lemma~\ref{lem:flow_classes}, even if it now uses missing edges.
The artificial links have zero cost.
Take the first stopped prefix in reverse, $e$ forward and the second stopped prefix forward.
If the routes meet before either stops, cancel the common portion from that meeting to the stop.
Let $T_a$ be the signed traversal vector of the resulting list.
Canceling opposite traversals preserves cost.
We have
\begin{align*}
    g^\top T_a
    =-(T_v^{\rm full}-S_P)+g_e+(T_w^{\rm full}-S_Q)
    =c_a+S_P-S_Q,
\end{align*}
where the first step follows from subtracting each unused suffix cost from its full route cost. Reversing the prefix from $v$ negates its cost, while $e$ and the prefix from $w$ are traversed forward.
The second step follows from collecting $g_e-T_v^{\rm full}+T_w^{\rm full}=c_a$, leaving $S_P-S_Q$.
These are potentials on classes before identification. Classes with a common physical label need not have the same potential.

When the common portion is canceled, the remaining list is a closed walk based at the meeting vertex.
It can be far from the label of the class but has zero divergence, as required also for an inactive loop.
Otherwise both prefixes end by the first meeting by the marking argument of Lemma~\ref{lem:flow_class_lift}. The two stopped prefixes and $e$ then give the divergence of the two physical labels.
In either case only surviving edges are used, and the sum of their lengths with multiplicity is at most $b_a$.
Ancestor tables in the suffix forest give length and signed cost sums for the indicated prefixes and permit sampling by length.
Split each prefix into at most $O(\log N)$ ancestor segments of power-of-two edge counts.
Use Lemma~\ref{lem:flow_bits} to select a segment or the central edge by length, reserving unused budget for $\bot$, and descend within a segment by its two half sums.
We store the first meeting for each listed pair at initialization.
\end{proof}

We now use the coupling of endpoint routes to distribute the flow on each original edge among its route pairs.

\begin{definition}[Projection map]
\label{def:flow_class_projection}
In Definition~\ref{def:flow_class_graph}, identify equal physical labels, retaining all loops, including those at the artificial class.
Let column $e$ of $Z$ distribute one unit over its pairs by Lemma~\ref{lem:flow_pair}.
Use the identity on inserted edges with their own costs and lengths.
Set $g_{{\rm act},a}:=g^\top T_a$ using Lemma~\ref{lem:flow_fixed}.
\end{definition}

We next bound the increase in length and show that the projection preserves circulations and their costs.

\begin{lemma}[Class projection]
\label{lem:flow_class_projection}
For every circulation $f$, $Zf$ in Definition~\ref{def:flow_class_projection} is a circulation with $g_{\rm act}^\top Zf=g^\top f$ and $\sum_a b_a|(Zf)_a|\le F_*L(f)$.
\end{lemma}
\begin{proof}
For each vertex $v$, let column $v$ of $M$ be the distribution of its stopped label, treating the artificial class as one additional label.
Let $\alpha_v$ be the expected cost of its full stopped prefix before pairwise cancellation.
Both depend only on $v$, by the route distribution in Definition~\ref{def:flow_routes} and the coupling in Lemma~\ref{lem:flow_pair}.
For an inserted edge use its own traversal vector. A cost change deletes the old edge and inserts the new one.
Let $B_{\rm lab}$ be the incidence matrix after physical identification.
For a direct edge the endpoint distributions are point masses with zero prefix costs.
We have
\begin{align*}
    B_{\rm lab} Z=MB,
\end{align*}
where the equality follows by comparing the columns indexed by $e=(v,w)$. On the left, the coupling gives the tail and head marginals $M_{\cdot v}$ and $M_{\cdot w}$, so the divergence is $M_{\cdot v}-M_{\cdot w}$.
On the right, the incidence convention gives the same difference, which vanishes for a loop.
In particular $B_{\rm lab}Zf=0$ for every circulation $f$.

We have
\begin{equation*}
    (g_{\rm act}^\top Z)_e=g_e-\alpha_v+\alpha_w=(g^\top-\alpha^\top B)_e,
\end{equation*}
where the first step follows from averaging the reversed prefix from $v$ and the forward prefix from $w$ over the coupling. Their expected contributions are $-\alpha_v$ and $\alpha_w$, respectively, and the central edge contributes $g_e$.
The second step follows from $(\alpha^\top B)_e=\alpha_v-\alpha_w$ by the incidence convention in Section~\ref{sec:flow_shared}.
Multiplying by $f$ gives $g_{\rm act}^\top Zf=g^\top f$ since $Bf=0$.

Let $F_*$ be defined in Definition~\ref{def:flow_routes}. Lemma~\ref{lem:flow_pair} bounds the expected budget ratio by $F_*$.
We have
\begin{equation*}
    \sum_a b_a |(Zf)_a|
    \le \sum_e |f_e|\sum_a b_a Z_{ae}
    \le F_*\sum_e l_e|f_e|=F_* L(f),
\end{equation*}
where the first step follows from expanding $(Zf)_a$, applying the triangle inequality with $Z_{ae}\ge0$ and interchanging the sums.
The second step follows from $\sum_a b_aZ_{ae}\le F_*l_e$ for each $e$, by Lemma~\ref{lem:flow_pair} for a listed coupling and by $b_a=l_e$ and $F_*\ge1$ for a direct edge.
The last step follows from the definition of $L(f)$.
\end{proof}

To detect closed walks of large absolute cost, we first assign the fixed pair costs to directed incidences.

\begin{definition}[Incidence costs]
\label{def:flow_incidence_cost}
Fix a bucket $(D/2,D]$ of Definition~\ref{def:flow_represent} with fixed costs $c_a\in R_0\mathbb Z$ of Definition~\ref{def:flow_pair_cost} satisfying $|c_a|\le N^{O(1+\Lambda)}$.
For each $a$, the incidence from its first regular vertex to its middle vertex costs $c_a$. The reverse costs $-c_a$ and all other incidences cost zero.
Let $\operatorname{cost}(W)$ be the sum along $W$.
\end{definition}

We now show how a closed incidence walk yields a sample of a circulation with the same cost in the original graph.

\begin{lemma}[Closed walks]
\label{lem:flow_closed_sample}
For $Y\ge 1$, a closed walk $W$ of at most $Y$ incidences in Definition~\ref{def:flow_incidence_cost} yields a sample of a physical circulation $h$ of mass $YD$ with $g^\top h=\operatorname{cost}(W)$.
\end{lemma}
\begin{proof}
Start $W$ at a regular vertex, using the zero circulation and returning $\bot$ for an empty walk.
Each passage through a middle vertex between distinct incidences contributes the signed pair traversals of Lemma~\ref{lem:flow_fixed}.
A return to the same incidence has zero cost and contributes nothing.
A split middle vertex permits only such returns at its two halves.
The sum $h$ of the pair traversals has zero physical divergence, since their divergences telescope at classes before physical identification.
By Lemma~\ref{lem:flow_fixed} the class potentials telescope as well, so $g^\top h=\operatorname{cost}(W)$.
Keep same-class middle crossings in this test even though they are replaced when lifting tree edges.
Give each two-incidence step probability $1/Y$.
For a crossing of pair $a$, invoke its traversal sampler with probability $b_a/D$.
Return $\bot$ for all unused probability.
Let $p$ be the probability of selecting a given occurrence of $e$ at this crossing of $a$.
We have
\begin{equation*}
    p=\frac{1}{Y}\frac{b_a}{D}\frac{l_e}{b_a}=\frac{l_e}{YD},
\end{equation*}
where the first step follows from conditioning on the step, the pair and the traversal in Lemma~\ref{lem:flow_fixed}.
The second step follows by canceling $b_a$.
Retaining the traversal signs gives the sampling law of Lemma~\ref{lem:flow_sampling} with mass $YD$.
\end{proof}

To detect a large absolute cost, we next choose several scales for rounding incidence costs to integer height shifts.

\begin{definition}[Multiscale test]
\label{def:flow_multiscale}
For the bucket in Definition~\ref{def:flow_incidence_cost}, let $Y\ge B$ be a power of two bounding the explicit walk length at radius $B$ in Theorem~\ref{thm:decremental_cover}(c).
Fix a power of two $\alpha>0$ with $|\log\alpha|\le L_1^{O(1)}$.
Use $16Y$ heights at scales $2^i\alpha D/(8Y)$ from $i=0$ through the first scale above $B(1+\max_a|c_a|)$ at initialization.
\end{definition}

We now show how a large height difference between two copies of a vertex reveals a closed walk of large absolute cost.

\begin{lemma}[Height test]
\label{lem:flow_height}
The test of Definition~\ref{def:flow_multiscale} certifies $|\operatorname{cost}(W)|\le\alpha D$ for all closed walks of at most $B$ incidences or samples a circulation of mass $YD$ and cost at most $-3\alpha D/16$.
\end{lemma}
\begin{proof}
Use the common remaining pairs of Lemma~\ref{lem:flow_exceptions} after completing all pending removals.
If no pair remains, the certificate is vacuous.
For a positive scale $\zeta$ and integer $q$ round each directed incidence cost divided by $\zeta$ to an integer $d$ within $1/2$, negating on reversal.
Make $q$ copies of each vertex with heights modulo $q$.
An incidence $u\to v$ gives undirected edges between $(u,h)$ and $(v,h+d)$ at every height $h$.
A special split induces a split at each height and the regular lifetime degree is unchanged.
A walk of $l$ incidences projects to a walk whose cost divided by $\zeta$ differs from its signed integer sum by at most $l/2$.
That sum is congruent to the final height minus the initial height.

At each scale of Definition~\ref{def:flow_multiscale} take $q:=16Y$ and build a cover of radius $B$.
If two copies of the same regular vertex in a cluster differ in circular height distance by at least $2Y$, read their explicit walk.
Let $W$ be the projected closed walk and $d_W$ its signed integer sum.
The height separation gives $|d_W|\ge 2Y$.
We have
\begin{equation*}
    |\operatorname{cost}(W)|
    \ge (|d_W|-Y/2)\zeta
    \ge (2Y-Y/2)\zeta
    \ge 3\alpha D/16,
\end{equation*}
where the first step follows from the reverse triangle inequality, since rounding at most $Y$ incidences gives $|\operatorname{cost}(W)-\zeta d_W|\le Y\zeta/2$.
The second step follows from $|d_W|\ge 2Y$ by the circular height separation, and the last step follows from $2Y-Y/2=3Y/2$ and $\zeta\ge\alpha D/(8Y)$.
Compute the cost before sampling and orient the walk for negative cost.
Lemma~\ref{lem:flow_closed_sample} then gives the required sample of mass $YD$.

Conversely, start a violating closed walk at a regular vertex.
For its absolute cost $a>\alpha D$ choose the first scale with $a/\zeta\le 8Y$.
The initial ratio exceeds $8Y$ and halves at each scale, so $a/\zeta>4Y$.
The absolute rounded sum differs from $a/\zeta$ by at most $B/2$.
Since $B\le Y$, it lies between $7Y/2$ and $17Y/2$.
Its circular distance from zero modulo $16Y$ is at least $7Y/2$, since both endpoints of this interval are at least $7Y/2$ from $16Y\mathbb Z$.
Its lift has length at most $B$, so the cluster assigned to its starting copy includes both endpoints.
This pair qualifies since $7Y/2>2Y$, so the absence of a qualifying pair certifies the bound.

For each membership report check the other $q-1$ copies by dictionaries and maintain the qualifying pairs on a list.
The tests cost at most $q L_1^{O(1)}$ per entry or exit.
By Theorem~\ref{thm:decremental_cover}(b), each copy enters at most $P$ clusters and exits at most that many.
The number of scales is $L_1^{O(1)}$ by the precision, length and cost bounds, and all tests are made after completing the whole update.
\end{proof}

We next combine the multiscale test with a second test at a finer scale to improve the cost bound for short walks.

\begin{definition}[Height tests]
\label{def:flow_height_tests}
Fix a power of two $\lambda\in(0,1]$ with $\log(1/\lambda)\le L_1^{O(1)}$.
Each bucket uses the radii of Definition~\ref{def:flow_cover_radii}, with a reference cover of radius four, a cover of radius $B_2$ per scale of Definition~\ref{def:flow_multiscale} for $Y=Y_2$, $\alpha=Y_2\lambda$, and a cover of radius $B_0$ at $\zeta:=\lambda D/(8H_0)$ with $q:=q_*$ of Definition~\ref{def:flow_height_covers}.
\end{definition}

We now show how a certificate from the first test resolves the ambiguity in the height differences of the second test.

\begin{lemma}[Detection]
\label{lem:flow_detect}
The tests in Definition~\ref{def:flow_height_tests} give a circulation sample of mass $D'>0$ and cost at most $-\lambda D'/(8H_0)$ or certify $|\operatorname{cost}(W)|\le\lambda D$ for closed walks of at most $B_0$ incidences.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_exceptions}, the reference cover and all height covers have the same remaining pairs.
First use Lemma~\ref{lem:flow_height} with $B=B_2$, $Y=Y_2$ and $\alpha=Y_2\lambda$.
Both $Y_2$ and $\lambda$ are powers of two by Definitions~\ref{def:flow_cover_radii} and~\ref{def:flow_height_tests}.
Thus $\alpha$ is a power of two and $|\log\alpha|\le\log Y_2+\log(1/\lambda)\le L_1^{O(1)}$ by Lemma~\ref{lem:flow_cover_sizes} and Definition~\ref{def:flow_height_tests}.
If the first test gives a sample, it has mass $D'=Y_2D$ and cost at most $-3\lambda D'/16\le-\lambda D'/(8H_0)$, since $3/16\ge 1/(8H_0)$ for $H_0\ge 1$.
Otherwise every closed walk of at most $B_2$ incidences has absolute cost at most $Y_2\lambda D$.

For the second test use the same height construction with $\zeta$ and $q=64H_0Y_2$ from Definition~\ref{def:flow_height_tests}.
Test the cluster lists for two copies of the same regular vertex at circular height distance at least $2H_0$.
Suppose the test finds such a pair.
Every walk in the support of its short law has at most $H_0$ incidences.
Its projection $W$ is closed and hence has $|\operatorname{cost}(W)|\le Y_2\lambda D$ by the first test.
For its signed rounded sum $d$ we have
\begin{equation*}
    |d|\le |\operatorname{cost}(W)|/\zeta+H_0/2
       \le Y_2\lambda D/\zeta+H_0/2
       =8H_0Y_2+H_0/2<q/2,
\end{equation*}
where the first step follows from summing the rounding errors of at most $1/2$ over at most $H_0$ incidences.
The second step follows from the first test, since $W$ is closed and $H_0\le B_2$.
The third step follows from $\zeta=\lambda D/(8H_0)$, and the last step follows from $H_0/2\le H_0Y_2/2$ and $q/2=32H_0Y_2$.

Thus $d$ is the unique representative of the height difference in $(-q/2,q/2)$ for every walk in the support.
Choose the orientation making $d$ negative.
We have
\begin{equation*}
    \operatorname{cost}(W)\le (d+H_0/2)\zeta
    \le -(2H_0-H_0/2)\zeta=-3\lambda D/16,
\end{equation*}
where the first step follows from $|\operatorname{cost}(W)/\zeta-d|\le H_0/2$.
The second step follows from $d\le-2H_0$, since $|d|<q/2$ makes $|d|$ the circular height distance and we chose the negative orientation.
The last step follows from $2H_0-H_0/2=3H_0/2$ and $\zeta=\lambda D/(8H_0)$.
The expected signed traversal vector is a circulation and satisfies the same inequality by linearity.
Use the short step draw, thinned to $H_0$, and sample a pair traversal as in Lemma~\ref{lem:flow_closed_sample}.
Define $D':=H_0D$. This gives the sampling law with mass $D'$ and the required cost.
The outcome $\bot$ remains a sample.

If the second test finds no such pair, lift any closed walk of at most $B_0$ incidences starting at a regular vertex.
The preceding upper bound on $|d|$ still applies.
The endpoints belong to a common cluster, so $|d|<2H_0$.
For the projected walk $W$ we have
\begin{equation*}
    |\operatorname{cost}(W)|\le (2H_0+H_0/2)\zeta=5\lambda D/16\le\lambda D,
\end{equation*}
where the first step follows from $|d|<2H_0$ and a total rounding error of at most $B_0/2\le H_0/2$ in the scaled cost.
The second step follows from substituting $\zeta=\lambda D/(8H_0)$ and canceling $H_0$, and the last step follows from $5/16\le1$.
\end{proof}

We next derive a common cost estimate for short walks between two representatives.

\begin{lemma}[Cost estimate]
\label{lem:flow_estimate}
If both tests certify, representatives $v,w$ in a reference cluster admit $\widehat b\in R_0\mathbb Z$ with $|\widehat b-\operatorname{cost}(W)|\le\lambda D$ for every walk $W$ from $v$ to $w$ of at most $H_1$ incidences.
\end{lemma}
\begin{proof}
Assume that neither test of Definition~\ref{def:flow_height_tests} found a qualifying pair.
For the ordered pair $v,w$ of regular representatives in Definition~\ref{def:flow_represent}, read an explicit walk from $v$ to $w$ of at most $Y_1$ incidences in their radius-four cluster, of fixed cost $c$.
Read the cluster assigned to $(v,0)$ in the last height graph.
Some copy $(w,r)$ lies in it, since a walk of at most $H_1$ incidences exists and $H_1\le B_0$.
Find one by checking all $q$ heights.
Let $b$ be the number nearest to $c$ among $\zeta(r+q\mathbb Z)$.
For any walk of at most $H_1$ incidences from $v$ to $w$, let $f$ be its fixed cost and $d$ its rounded sum.
The lift also ends in this cluster. Since the second test found no qualifying pair, $d$ differs from some $r+qz$ by less than $2H_0$.
Define the corresponding lattice point $b_z:=\zeta(r+qz)$.
We have
\begin{equation*}
    |f-b_z|\le |f-\zeta d|+2H_0\zeta
       \le (H_1/2+2H_0)\zeta\le (5H_0/2)\zeta=5\lambda D/16,
\end{equation*}
where the first step follows from the triangle inequality through $\zeta d$ and $|d-r-qz|<2H_0$.
The second step follows from summing the rounding errors of at most $\zeta/2$ over at most $H_1$ incidences.
The third step follows from $H_1\le H_0$, and the last step follows from $\zeta=\lambda D/(8H_0)$.

To compare $f$ with the explicit walk cost $c$, we have
\begin{equation*}
    |f-c|\le Y_2\lambda D,
\end{equation*}
where the bound follows from the first test in Lemma~\ref{lem:flow_detect}. Appending the reversed explicit walk gives a closed walk of cost $f-c$ with at most $H_1+Y_1\le B_2$ incidences.

To identify $b$, we have
\begin{equation*}
    |b_z-c|\le 5\lambda D/16+Y_2\lambda D
       <4Y_2\lambda D=q\zeta/2,
\end{equation*}
where the first step follows from the triangle inequality $|b_z-c|\le |b_z-f|+|f-c|$ and the two preceding bounds.
The second step follows from $5/16+Y_2<4Y_2$ for $Y_2\ge1$, and the last step follows from substituting $q=64H_0Y_2$ and $\zeta=\lambda D/(8H_0)$.
Thus $b_z$ is the unique nearest point $b$ for every such walk.

Round $b$ to the nearest point $\widehat b$ of $R_0\mathbb Z$.
We have
\begin{equation*}
    |\widehat b-f|\le|\widehat b-b|+|b-f|\le2|b-f|\le5\lambda D/8,
\end{equation*}
where the first step follows from the triangle inequality through $b$.
The second step follows from $|\widehat b-b|\le |f-b|$, since $f$ is a sum of costs in $R_0\mathbb Z$ and $\widehat b$ is a nearest grid point to $b$.
The last step follows from $b=b_z$ and $|b_z-f|\le 5\lambda D/16$.
Thus $|\widehat b-f|\le\lambda D$ for every such walk. Use the negative of the record for the reverse orientation.
\end{proof}

It remains to bound the cost of maintaining the tests and computing estimates.

\begin{lemma}[Test costs]
\label{lem:flow_test_work}
The tests of Definition~\ref{def:flow_height_tests} take $(s+u)2^{O(L_3)}$ expected work per block and $2^{O(L_3)}$ expected work per test or estimate.
\end{lemma}
\begin{proof}
Maintain the tests of both constructions even when only one is inspected.
By Lemmas~\ref{lem:flow_cover_sizes} and~\ref{lem:flow_heights}, the numbers of heights, explicit walk lengths and query costs fit $2^{O(L_3)}$.
Each membership change needs at most $q L_1^{O(1)}$ work for its modulus $q$, and each height copy has the same lifetime degree as its original.
There are $L_1^{O(1)}$ scales by Lemma~\ref{lem:flow_height}.
By Lemmas~\ref{lem:flow_precision} and~\ref{lem:flow_exception_count}, there are at most $sL_1^{O(1)}$ pairs and their covers cost $s2^{O(L_3)}$ in expectation.
Each copy has $L_1^{O(1)}$ membership changes by Theorem~\ref{thm:decremental_cover}.
Summing the list costs over the copies gives the same local bound.
A test reads the lists, and an estimate in Lemma~\ref{lem:flow_estimate} uses one explicit walk and at most $q$ height lookups.
The nearest lattice point is obtained by integer comparisons with the two adjacent multiples on the scaled grid.
Thus the expected work is at most $(s+u)2^{O(L_3)}$ per block and $2^{O(L_3)}$ per test or estimate.
\end{proof}

\subsection{Projection and lifting at a certified state}
\label{sec:flow_cycle}

We first specify when all buckets certify and describe the smaller graph to which we pass the circulation problem.

\begin{definition}[Certified state]
\label{def:flow_certified}
An inspection at precision $\lambda$ is certified if neither test in Lemma~\ref{lem:flow_detect} finds a witness in any bucket.
Let $J$ consist of the direct edges, the representative trees of Definition~\ref{def:flow_represent} and the auxiliary vertices and edges of Definition~\ref{def:flow_ports}.
Retain loops and denote the costs by $g_J$.
\end{definition}

We next define the cost stored for each representative tree edge and specify when the corresponding record expires.

\begin{definition}[Tree costs]
\label{def:flow_record}
At the first certified use of a tree edge from class $P$ to class $Q$, store the estimate of Lemma~\ref{lem:flow_estimate} plus $S_P-S_Q$ from Lemma~\ref{lem:flow_fixed}.
Negate the cost on reversal.
The record expires on edge deletion, a change of representative or suffix root, or a split of either class.
\end{definition}

We now show why the stored estimate remains accurate even when the connecting walk changes.

\begin{lemma}[Tree cost error]
\label{lem:flow_record}
Until expiration, each record in Definition~\ref{def:flow_record} differs by at most $\lambda D$ from the actual cost of every current connecting walk for its edge.
\end{lemma}
\begin{proof}
The record expires even if a change of suffix root preserves the physical label.
For every connecting walk of Lemma~\ref{lem:flow_represent}, the same-class replacements use the common class vertex and the remaining middle crossings lift to physical walks.
By Lemma~\ref{lem:flow_fixed} the corrections telescope to $S_P-S_Q$.

Undo splits and restore removed incidences to map the current walk into the incidence graph at the time the record was created.
The resulting walk has the same fixed cost and at most $H_1$ incidences.
Lemma~\ref{lem:flow_estimate} bounds the error in this fixed cost by $\lambda D$ for every such walk.
Since both suffix roots are unchanged, the same bound holds for the actual cost throughout the support of the current law.
Creating the record requires no draw from this law.
\end{proof}

We next bound the changes in length and cost when we project a circulation onto the smaller graph.

\begin{lemma}[Projection]
\label{lem:flow_quiet}
At a certified inspection, every circulation $f$ projects to a circulation $f'$ on $J$ with $L_J(f')\le SL(f)$ and $|g_J^\top f'-g^\top f|\le (S/H_1)\lambda L(f)$.
\end{lemma}
\begin{proof}
Let $J$ be defined in Definition~\ref{def:flow_certified}, with exceptional costs as in Definition~\ref{def:flow_port_cost} and tree costs as in Definition~\ref{def:flow_record}.
Keep edges whose physical endpoints coincide, including loops in recursive calls.
The inactive class has at most one ordinary representative per bucket and no representative tree edge.
Let $j,H_1,B_0$ be defined in Definition~\ref{def:flow_cover_radii} and let $S$ be defined in Definition~\ref{def:flow_block_parameters}.
This choice of $S$ is independent of $\lambda$ and satisfies $S=N^{o(1)}$ by Lemmas~\ref{lem:flow_cover_sizes} and~\ref{lem:flow_losses}.

For each nonexceptional pair of Lemma~\ref{lem:flow_fixed}, take the tree path between its class representatives in a common cluster.
Take any current connecting walk from the support for each tree edge.
The reverse of the original pair crossing uses two incidences.
At either end at most two incidences through the class vertex join its incidence to the representative.
Thus we obtain a closed incidence walk of at most $jH_1+6\le B_0$ incidences.
Within one class take the empty replacement and the same test, keeping the reverse crossing.
The endpoint terms of Lemma~\ref{lem:flow_fixed} telescope before physical identification.
Let $P_a$ be the replacement of a pair of budget $b_a>D/2$.
For its length we have
\begin{equation*}
    L_J(P_a)\le jH_1D\le 2jH_1 b_a,
\end{equation*}
where the first step follows from counting at most $j$ tree edges of length $H_1D$ by Lemma~\ref{lem:flow_represent}, and the second step follows from $b_a>D/2$.

For its cost error we have
\begin{equation*}
    |g_J^\top P_a-g_{{\rm act},a}|
    \le \lambda D+j\lambda D=(1+j)\lambda D\le 2(1+j)\lambda b_a,
\end{equation*}
where the first step follows from the triangle inequality after the endpoint potentials cancel. Lemma~\ref{lem:flow_detect} gives an error of at most $\lambda D$ for the closed walk since $jH_1+6\le B_0$, and each of at most $j$ records adds at most $\lambda D$ by Lemma~\ref{lem:flow_record}.
The second step follows from factoring out $\lambda D$, and the last step follows from $D<2b_a$.

A direct edge passes through unchanged.
For each exceptional pair, apply Lemma~\ref{lem:flow_port_cost} with the traversal vector and costs of Lemma~\ref{lem:flow_fixed}.
Its cost error is zero and its length ratio is at most three by Lemma~\ref{lem:flow_ports}, which suffices since $j\ge 2$.
In particular an exceptional inactive loop becomes a loop on its auxiliary class vertex.
The other inactive loops use the empty replacement with the ordinary closed walk test above.

Let $Z$ be defined in Definition~\ref{def:flow_class_projection}. By Lemma~\ref{lem:flow_class_projection}, $Zf$ is a circulation on the class graph after identification.
Define $f':=\sum_a (Zf)_aP_a$.
Every active replacement has the prescribed divergence at the physical labels and zero net divergence at the auxiliary vertices.
Each replacement of an inactive loop has zero divergence throughout.
Thus $f'$ is a circulation.
For its length we have
\begin{equation*}
    L_J(f')\le 2jH_1\sum_a b_a|(Zf)_a|\le 2jH_1F_* L(f)\le S L(f),
\end{equation*}
where the first step follows from the triangle inequality and $L_J(P_a)\le 2jH_1b_a$ for every replacement.
The second step follows from the budget bound in Lemma~\ref{lem:flow_class_projection}, and the last step follows from $2jH_1F_*\le 2(1+j)H_1F_*\le S$.

For the cost error we have
\begin{equation*}
    |g_J^\top f'-g^\top f| \le 2(1+j)\lambda\sum_a b_a|(Zf)_a| \le 2(1+j)\lambda F_*L(f)\le (S/H_1)\lambda L(f),
\end{equation*}
where the first step follows from $g^\top f=g_{\rm act}^\top Zf$ by Lemma~\ref{lem:flow_class_projection} and applying the triangle inequality to the replacement errors with coefficients $(Zf)_a$. Direct and exceptional edges contribute zero error.
The second step follows from the same budget bound in Lemma~\ref{lem:flow_class_projection}, and the last step follows from dividing $S\ge 2F_*(1+j)H_1$ by $H_1$.
\end{proof}

We now show how to lift a circulation sample back to the original graph while preserving its mass.

\begin{lemma}[Lifting]
\label{lem:circulation_lift}
At a certified inspection, a circulation sample of mass $D'$ on $J$ lifts to a circulation sample of the same mass on $G$ with cost error at most $\lambda D'/H_1$.
\end{lemma}
\begin{proof}
For $D'=0$, Lemma~\ref{lem:flow_sampling} gives the zero circulation and the null sample, which lift unchanged.
Assume $D'>0$.
Let $T$ have one column equal to the expected signed traversal vector of each current edge of $J$.
Let $M$ denote the matrix of the vertex map in Definition~\ref{def:flow_ports}, dropping the inactive coordinate which has only loops.
Let $B_J$ be the incidence matrix of $J$.
For a child circulation $h$ of mass $D'$ we have
\begin{equation*}
    BTh=MB_Jh=0,
\end{equation*}
where the first step follows from $BT=MB_J$. Indeed, each lifted traversal has the divergence of its mapped endpoints, and taking expectations preserves this identity column by column.
The second step follows from $B_Jh=0$ since $h$ is a child circulation.

By Lemma~\ref{lem:flow_record}, on a tree edge $a$ the stored cost error is at most $\lambda D=\lambda l_a/H_1$ since $l_a=H_1D$.
A direct edge contributes no error.
For the exceptional pairs and attachments, the potential differences cancel by Lemma~\ref{lem:flow_port_cost}.
We have
\begin{equation*}
    |g^\top Th-g_J^\top h|
    \le \frac{\lambda}{H_1}\sum_a l_a |h_a|\le \frac{\lambda D'}{H_1},
\end{equation*}
where the first step follows from the triangle inequality after the potential differences cancel. Each tree edge contributes at most $(\lambda l_a/H_1)|h_a|$, and extending the sum to all edges only increases the bound.
The second step follows from $\sum_a l_a|h_a|=L_J(h)\le D'$ by Lemma~\ref{lem:flow_sampling}.

Sample $Th$ by lifting the returned traversal, using Lemma~\ref{lem:flow_tree_sample} for tree edges and Lemma~\ref{lem:flow_port_cost} for the additional edges.
Propagate $\bot$ unchanged and multiply the lifted sign by the returned sign.
For each $e$, let $p_e$ denote the probability of returning $(e,+1)$ minus that of returning $(e,-1)$.
We have
\begin{equation*}
    p_e=\sum_a \frac{l_a h_a}{D'}\frac{l_e T_{ea}}{l_a}
       =\frac{l_e}{D'}\sum_a T_{ea}h_a
       =\frac{l_e(Th)_e}{D'},
\end{equation*}
where the first step follows from conditioning on the signed child sample. By Eq.~\eqref{eq:flow_sampling}, the probability of $(a,+1)$ minus that of $(a,-1)$ is $l_a h_a/D'$.
For $(a,+1)$ the corresponding difference on $e$ is $l_e T_{ea}/l_a$ by the lift sampling law. For $(a,-1)$ the signs reverse, and $\bot$ contributes zero.
The second step follows from canceling $l_a$ and factoring out $l_e/D'$, and the last step follows from $(Th)_e=\sum_a T_{ea}h_a$.
This preserves the mass and handles cancellation of opposite signs.
\end{proof}

We next show how to apply the pending edits to the child once all buckets certify.

\begin{lemma}[Child edits]
\label{lem:flow_send}
In a block with $s>k^2$ and $u$ edits, \textnormal{\textsc{SendEdits}} restores $J$ at certified inspections using at most $(1+s/k+u)L_1^{O(1)}$ graph and cost edits in total.
\end{lemma}
\begin{proof}
Inspect the lists at initialization and after each edit.
Maintain a list of the edge identifiers touched since the last certified inspection, initially including all newly exposed edges.
For a retirement, mark its incident tree edges before removal.
Record insertions, deletions, rotations, exceptional edges, attachments and changes of explicit edges as they occur, including the initial exceptional pairs.
When some bucket supplies a witness, retain it without drawing a sample and leave the child unchanged.
At the next certified inspection process only the list, deleting expired records and inserting the final live replacements with their current costs.
Delete old copies before inserting new ones. A repeated edit can be consolidated by identifier.
Use the slots reserved in Definition~\ref{def:flow_block_parameters}. Assigning a new vertex of $J$ to an unused slot requires no edit to the child graph.
Every list entry is charged to an event in Lemma~\ref{lem:flow_tree_edits} or~\ref{lem:flow_port_edits} or a direct edge change.
Each new tree value uses Lemma~\ref{lem:flow_estimate} and the prefix tables of Lemma~\ref{lem:flow_fixed}.
By Lemma~\ref{lem:flow_record}, a change in the connecting walk distribution alone incurs no output edit.
Thus processing the list restores $J$ at every certified inspection.
Lemma~\ref{lem:flow_exception_count} bounds the number of exceptional pairs per block by $s/k$.
Summing the edit bounds of Lemmas~\ref{lem:flow_tree_edits} and~\ref{lem:flow_port_edits} over the $L_1^{O(1)}$ buckets and adding the direct edits gives at most $(1+s/k+u)L_1^{O(1)}$ edits including initialization, even across arbitrarily many consecutive uncertified inspections.
\end{proof}

To control the precision of the costs passed to the child, we first define a grid at each depth.

\begin{definition}[Cost grid]
\label{def:circulation_grid}
Let $\widehat N,\Lambda,R_0,U_i$ be defined in Lemma~\ref{lem:flow_scales}.
For $0\le i\le\Lambda$, define $G_i:=2U_i$ and $\mathcal G_i:=[-G_i,G_i]\cap R_0\mathbb Z$.
\end{definition}

We now check that the fixed pair costs and all costs sent to the child lie on the next grid.

\begin{lemma}[Cost precision]
\label{lem:circulation_precision}
Let $\mathcal G_i$ be defined in Definition~\ref{def:circulation_grid}.
If $i<\Lambda$, $g\in\mathcal G_i^E$, $1\le H_1\le\sqrt N$ and $\lambda_i\le1$, then all fixed costs and costs sent to depth $i+1$ lie in $\mathcal G_{i+1}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_precision}, a full route has $O(L_1\Lambda/L_2)$ transfers of at most $N$ edges each.
The actual cost of a pair, its fixed cost and each suffix cost are signed sums of at most $1+O(NL_1\Lambda/L_2)$ input costs.
Thus they lie on the grid $R_0\mathbb Z$. For any walk of at most $H_1$ pairs, its actual cost $c'$ satisfies
\begin{equation*}
    |c'|\le H_1(1+O(NL_1\Lambda/L_2))G_i
    \le \sqrt N(1+O(NL_1\Lambda/L_2))G_i=o(G_{i+1}),
\end{equation*}
where the first step follows from the triangle inequality, since each of at most $H_1$ pairs contributes at most $1+O(NL_1\Lambda/L_2)$ terms of magnitude at most $G_i$.
The second step follows from $H_1\le\sqrt N$.
The last step follows from $G_{i+1}=\widehat N^2G_i$ and $\widehat N\ge N$, since the ratio of the preceding bound to $G_{i+1}$ is $O((\log N)^{O(1)}/\sqrt N)=o(1)$.
The same bound holds for each fixed cost and suffix cost. In particular the fixed costs meet the input range of Lemma~\ref{lem:flow_height} before any test.

A stored tree cost $c$ lies on the grid by the rounding in Lemma~\ref{lem:flow_estimate} and the integral signed sums in Lemma~\ref{lem:flow_fixed}.
For the corresponding walk cost $c'$, we have
\begin{equation*}
    |c-c'|\le\lambda_i D\le H_1D\le U_{i+1}=G_{i+1}/2,
\end{equation*}
where the first step follows from Lemma~\ref{lem:flow_record}, since the same endpoint corrections in Lemma~\ref{lem:flow_fixed} are added to the estimate and to the fixed walk cost.
The second step follows from $\lambda_i\le1\le H_1$.
The third step follows from the bound on the tree edge length $H_1D$ in Lemma~\ref{lem:flow_precision}, and the last step follows from $G_{i+1}=2U_{i+1}$.
For sufficiently large $N$, we have $|c'|\le G_{i+1}/2$. Adding the two bounds gives $|c|\le G_{i+1}$.
The expected costs of the traversal vectors are used only in the proof.
\end{proof}

\subsection{Space and implementation}
\label{sec:circulation_space}

We next sum the space bounds over the active levels of the recursion.

\begin{lemma}
\label{lem:circulation_space}
The data structure \textnormal{\textsc{DynamicCirculation}} in Algorithm~\ref{alg:dynamic_circulation} uses $N2^{O(L_3)}$ words of $O(\log N)$ bits each.
\end{lemma}
\begin{proof}
Process each batch one edit at a time.
By the counts in the proofs of Lemmas~\ref{lem:flow_scales_count} and~\ref{lem:circulation_parameters}, the route pairs, trees, cost records, pending edits and cover inputs at budget $s$ occupy $s2^{O(L_3)}$ words.
Summing the space bound of Theorem~\ref{thm:decremental_cover} over these inputs gives $s2^{O(L_3)}$ words for the covers.
Lengths, costs and sampling remainders use $L_1^{O(1)}$ bits each by Lemmas~\ref{lem:flow_precision}, \ref{lem:circulation_precision} and~\ref{lem:flow_bits}.

At each rebuild we discard the old child.
For the budget $s'$ of the new child we have
\begin{equation*}
    s'\le Ws/k\le s/\sqrt{k},
\end{equation*}
where the first step follows from the child size bound in Lemma~\ref{lem:flow_child_budget}, and the second step follows from substituting $W\le\sqrt{k}$ from Lemma~\ref{lem:flow_depth} and simplifying $\sqrt{k}/k=1/\sqrt{k}$.

A query lifts at most one traversal per level and uses $k^{O(1)}$ words at the base.
Let $s_i$ be the budget at live depth $i$.
We have
\begin{equation*}
    \sum_i s_i\le N\sum_{i\ge0}k^{-i/2}=\frac{N}{1-k^{-1/2}}\le 2N,
\end{equation*}
where the first step follows from iterating $s_{i+1}\le s_i/\sqrt{k}$ from $s_0=N$ and extending the sum of the resulting bounds $Nk^{-i/2}$ to all $i\ge0$.
The second step follows from summing the geometric series with ratio $k^{-1/2}$, and the last step follows from $1-k^{-1/2}\ge1/2$ for $k\ge4$.
The local space bounds therefore sum to $N2^{O(L_3)}$ words.
The implementation stops before exceeding this bound. The counts above preclude such a stop while the coupled executions agree.
\end{proof}

\subsection{Thresholds and local work}
\label{sec:circulation_thresholds}

We first set the thresholds and the precision of each height test.

\begin{definition}[Circulation thresholds]
\label{def:circulation_thresholds}
Let $H_0,H_1$ and $S,d_f$ be defined in Definitions~\ref{def:flow_cover_radii} and~\ref{def:flow_block_parameters}, respectively.
Fix $\tau$ with $1/\tau$ a power of two in $[1,16N]$.
Set $t_i:=\tau/(2S)^i$ for $0\le i\le d_f$ and $\beta_{d_f}:=t_{d_f}$.
For $i=d_f-1,\ldots,0$, set $\lambda_i:=H_1\beta_{i+1}/2$ and $\beta_i:=\lambda_i/(8H_0)$.
\end{definition}

We next compare the thresholds and bound the loss at the root.

\begin{lemma}[Threshold bounds]
\label{lem:circulation_thresholds}
In Definition~\ref{def:circulation_thresholds}, $\beta_i\le t_i$ at every depth and $\lambda_i\le t_i/4$ for $i<d_f$.
Also, $\tau/\beta_0=K$ for $K$ in Definition~\ref{def:flow_loss_factors}.
\end{lemma}
\begin{proof}
All thresholds are powers of two by Definitions~\ref{def:flow_cover_radii}, \ref{def:flow_block_parameters} and~\ref{def:circulation_thresholds}.
Starting from $\beta_{d_f}=t_{d_f}$, suppose $\beta_{i+1}\le t_{i+1}$.
For $\lambda_i$ we have
\begin{equation*}
    \lambda_i=\frac{H_1}{2}\beta_{i+1}\le\frac{H_1}{2}t_{i+1}
       =\frac{H_1t_i}{4S}\le\frac{t_i}{4},
\end{equation*}
where the first step follows from the definition of $\lambda_i$ in Definition~\ref{def:circulation_thresholds}, and the second step follows from the induction hypothesis $\beta_{i+1}\le t_{i+1}$.
The third step follows from substituting $t_{i+1}=t_i/(2S)$, and the last step follows from $H_1\le S$ by Definition~\ref{def:flow_block_parameters}.
Since $t_i\le \tau\le1$, this proves $\lambda_i\le1$.

For $\beta_i$ we have
\begin{equation*}
    \beta_i=\frac{\lambda_i}{8H_0}\le\frac{t_i}{32H_0}\le t_i,
\end{equation*}
where the first step follows from the definition of $\beta_i$ in Definition~\ref{def:circulation_thresholds}.
The second step follows from dividing $\lambda_i\le t_i/4$ by $8H_0>0$, and the last step follows from $32H_0\ge1$.

Substituting $\lambda_i$ into the formula for $\beta_i$ in Definition~\ref{def:circulation_thresholds} gives $\beta_i=H_1\beta_{i+1}/(16H_0)$.
We have
\begin{equation*}
    \frac{\tau}{\beta_0}
       =\frac{\tau}{\beta_{d_f}}(16H_0/H_1)^{d_f}
       =(2S)^{d_f}(16H_0/H_1)^{d_f}
       =(32(S/H_1)H_0)^{d_f},
\end{equation*}
where the first step follows from applying $1/\beta_i=(16H_0/H_1)/\beta_{i+1}$ at each of the $d_f$ depths from $0$ to $d_f-1$.
The second step follows from $\beta_{d_f}=t_{d_f}=\tau/(2S)^{d_f}$, and the last step follows from multiplying the bases $2S$ and $16H_0/H_1$ raised to the same power $d_f$.
By Definition~\ref{def:flow_loss_factors}, this gives $\tau/\beta_0=K$.
\end{proof}

To bound the local work, we now specify how to charge cover maintenance and other operations within one block.

\begin{definition}[Circulation block]
\label{def:circulation_block}
Let $k,W,W_{\rm loc},d_f$ be defined in Definition~\ref{def:flow_block_parameters}.
Consider a block of Algorithm~\ref{alg:dynamic_circulation} at depth $i<d_f$ with budget $s>k^2$ and $e\le\lceil s/k\rceil$ edits.
Charge each cover at its start for its entire lifetime and each other operation when reached.
\end{definition}

We first bound the precision required by the height tests and count the buckets and scales used in a block.

\begin{lemma}[Precision and scales]
\label{lem:flow_scales_count}
In Definition~\ref{def:circulation_block}, $\log(1/\lambda_i)=O(L_1)$.
The number of buckets and the number of scales per bucket are each $O(L_1(1+\Lambda))$.
\end{lemma}
\begin{proof}
Let $\lambda_i$ be defined in Definition~\ref{def:circulation_thresholds} and let $G_i$ be defined in Definition~\ref{def:circulation_grid}.
Let $S$ be defined in Definition~\ref{def:flow_block_parameters}. It is independent of $\tau$.
For each nonempty bucket at depth $i$, we have
\begin{equation*}
    |\log D|+\log(1+\max_a|c_a|)=O(L_1(1+\Lambda)),
\end{equation*}
where the bound on the first term follows from $R_0\le b_a\le D<2b_a\le 2U_{i+1}$ by the bucket definition and Lemma~\ref{lem:flow_precision}.
The bound on the second term follows from $|c_a|\le G_{i+1}=2U_{i+1}$ by Lemma~\ref{lem:circulation_precision}.
For both terms, use $R_0=\widehat N^{-3}$, $U_{i+1}=\widehat N^{6+2(i+1)}$, $i+1\le\Lambda$ and $\log\widehat N=O(L_1)$ from Lemma~\ref{lem:flow_scales}.

These estimates apply inductively, starting with the given outer costs and lengths.

For the precision at depth $i<d_f$, we have
\begin{equation*}
    \frac{1}{\lambda_i} =\frac{2}{H_1\beta_{i+1}} =\frac{2}{H_1\beta_{d_f}}(16H_0/H_1)^{d_f-i-1} =\frac{2(2S)^{d_f}}{H_1\tau}(16H_0/H_1)^{d_f-i-1},
\end{equation*}
where the first step follows from taking reciprocals in Definition~\ref{def:circulation_thresholds}.
The second step follows from iterating $1/\beta_r=(16H_0/H_1)/\beta_{r+1}$ exactly $d_f-i-1$ times, starting at $r=i+1$.
The last step follows from $\beta_{d_f}=\tau/(2S)^{d_f}$ by Definition~\ref{def:circulation_thresholds}.

Lemma~\ref{lem:flow_cover_sizes} bounds $\log(H_1H_0)$ by $O(L_2)$.
Since $S/H_1\le W$ by Lemma~\ref{lem:flow_losses}, we also have $\log S=O(L_2)$.
Taking binary logarithms gives
\begin{equation*}
    \begin{aligned}
        \log(1/\lambda_i) &=\log(2/(H_1\tau))+d_f\log(2S)+(d_f-i-1)\log(16H_0/H_1)\\
        &=O(\log(1/\tau)+(1+d_f)L_2) =O(L_1+(1+\Lambda)L_2)=O(L_1),
    \end{aligned}
\end{equation*}
where the first step follows from the product and power rules for logarithms, and the second step follows from $\log H_1,\log H_0,\log S=O(L_2)$ and $0\le d_f-i-1\le d_f$.
The third step follows from $1/\tau\le16N$ and $d_f\le\Lambda$ by Lemma~\ref{lem:flow_depth}.
The last step follows from $\Lambda L_2=O(L_3)$ and $L_3=O(L_1)$ by Lemma~\ref{lem:flow_scales}.

In Definition~\ref{def:flow_multiscale} the initial scale is $\lambda_iD/8$ after substituting $\alpha=Y_2\lambda_i$ and $Y=Y_2$.
Lemma~\ref{lem:flow_cover_sizes} gives $\log B_2=O(\Lambda)$.
Doubling the initial scale until it exceeds $B_2(1+\max_a|c_a|)$ takes $O(L_1(1+\Lambda))$ scales per bucket. The single finer scale in Definition~\ref{def:flow_height_tests} preserves this bound.
The dyadic bucket tops satisfy $R_0\le D<2U_{i+1}$, giving $O(L_1(1+\Lambda))$ buckets.
Let $q_*$ be defined in Definition~\ref{def:flow_height_covers}. The two tests use $16Y_2$ and $q_*$ heights, respectively.
In each cover the shifts are fixed at initialization, so Lemma~\ref{lem:flow_exceptions} applies.
Obtain integer shifts by binary search before modular reduction. All scaled distance, cost and rounding operations use $L_1^{O(1)}$ bits and can be performed in $L_1^{O(1)}$ word operations.
\end{proof}

We next verify that the child can accommodate the terminal graph and bound the number of edits it receives.

\begin{lemma}[Child size and edits]
\label{lem:flow_child_budget}
The child in Definition~\ref{def:circulation_block} has size at most $Ws/k$ and receives at most $W(s/k+1+e)$ edits, including the initial load.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_send}, there are at most $L_1^{O(1)}(1+s/k+e)$ changes of edges and costs, including changes awaiting a certificate.
The argument of Lemma~\ref{lem:terminal_work} gives the same bound on the number of distinct vertices of $J$ over the block.
The number of live edges is bounded by the initial load plus the number of subsequent insertions.
We have
\begin{equation*}
    1+s/k+e\le 2+2s/k\le 4s/k,
\end{equation*}
where the first step follows from $e\le\lceil s/k\rceil\le s/k+1$ and the second from $s/k\ge1$.
Since $W=2^{C_WL_2}$ by Definition~\ref{def:flow_block_parameters}, we can choose $C_W$ sufficiently large that the number of distinct vertices and the number of live edges are each at most $\lfloor Ws/(2k)\rfloor$.
Thus the reserved slots suffice and the child size is at most $2\lfloor Ws/(2k)\rfloor\le\lfloor Ws/k\rfloor$.
The same choice of $C_W$ bounds the number of transmitted edits by $W(s/k+1+e)$.
\end{proof}

Finally, we combine the costs of maintaining the covers, updating the records and sampling traversals to bound the local work.

\begin{lemma}[Local work]
\label{lem:circulation_parameters}
In Definition~\ref{def:circulation_block}, the conditional expected charges are at most $W_{\rm loc}k^{O(1)}(s+e)$ for initialization and updates and $2^{O(L_3)}$ per query.
\end{lemma}
\begin{proof}
Let $q_*$ be defined in Definition~\ref{def:flow_height_covers}.
By Lemma~\ref{lem:flow_scales_count}, the number of buckets and scales is $L_1^{O(1)}$.
Let $r_*\le sL_1^{O(1)}$ count the listed pairs.
Let $P$ be the membership bound in Theorem~\ref{thm:decremental_cover}(b).
At any scale the sum of initial sizes of the graphs with height copies is $O(q_* r_*)$.
Each copy enters at most $P$ clusters and each membership requires at most $q_*$ comparisons.
Including the factors for scales, dictionaries and the ordinary radius-four covers, the expected charge $T_{\rm cov}$ satisfies
\begin{equation*}
    T_{\rm cov} \le L_1^{O(1)}(s+r_*)q_*(2^{O(L_3)}+P q_*) \le s L_1^{O(1)} q_*(2^{O(L_3)}+q_*)\le s2^{O(L_3)},
\end{equation*}
where the first step follows from Theorem~\ref{thm:decremental_cover} for maintenance and at most $Pq_*$ comparisons per copy. There are at most $q_*$ copies per vertex, and the scales and dictionaries cost a factor of $L_1^{O(1)}$.
The second step follows from $r_*\le sL_1^{O(1)}$ and $P=L_1^{O(1)}$.
The last step follows from $q_*=2^{O(\Lambda)}$ by Lemma~\ref{lem:flow_heights}, since $\Lambda,\log L_1=O(L_3)$.

By Lemma~\ref{lem:flow_send}, there are at most $L_1^{O(1)}(1+s/k+e)$ new cost records.
Each estimate in Lemma~\ref{lem:flow_estimate} uses at most one explicit walk and an inspection of at most $q_*$ heights.
The endpoint corrections use the prefix sums of Lemma~\ref{lem:flow_fixed}.
For the attachment records and exceptional pairs only the sums are needed.
A circulation test reads the lists, using at most one explicit walk or one step draw for its witness.
A returned traversal needs just one additional step draw at this level.
By Lemmas~\ref{lem:flow_test_work}, \ref{lem:flow_tree_sample} and~\ref{lem:flow_bits}, these operations each take $2^{O(L_3)}$ expected local work, giving the query bound.
Together with the local tree maintenance in Lemma~\ref{lem:flow_local_work}, the conditional expected charges for initialization and updates total at most $W_{\rm loc}k^{O(1)}(s+e)$, since $k=2^{L_3}$ and $W_{\rm loc}=2^{C_WL_3}$.
\end{proof}

\section{Dynamic routing data structure}
\label{sec:flow_dynamic_routing}

Section~\ref{sec:routing_main} states the guarantees of \textsc{DynamicRouting} and describes how Algorithm~\ref{alg:dynamic_routing} routes part of the demand locally and passes the residual demand to the child.
In Section~\ref{sec:routing_init} we construct the linear routing map and initialize the terminal graph, and in Section~\ref{sec:routing_update} we maintain the transfer amounts and terminal credits under edge and demand updates.
Section~\ref{sec:routing_query} explains how to choose between the local and recursive samplers in proportion to their masses and bounds the total sampling mass.
In Section~\ref{sec:routing_terminal_credits} we show that stopping transfers at marked positions leaves residual demand only at terminals and that the credits give precisely this demand.
Finally, Section~\ref{sec:routing_lift} shows how to lift a sample from the terminal graph and bounds the encoding length of the intermediate numbers on rational inputs.

\subsection{Main result}
\label{sec:routing_main}

We now state the guarantees for sampling a feasible flow as the graph and the demand vector change.

\begin{theorem}[\textsc{DynamicRouting}]
\label{thm:flow_dynamic_routing}
Let $N$ be sufficiently large.
There is a randomized data structure (\textnormal{\textsc{DynamicRouting}} in Algorithm~\ref{alg:dynamic_routing}) that maintains a graph $G$, an edge length vector $l$ and a demand vector $b\in\R^V$.
We assume that $G$ has at most $N$ vertex slots and live edges in total.
Let $R_0,U_i$ be defined in Lemma~\ref{lem:flow_scales}. For each $e\in E$, we require $l_e\in R_0\mathbb Z$ and $R_0\le l_e\le U_0$.
We require $b$ to sum to zero on every connected component of the underlying undirected graph at initialization and after each completed batch.
For some power of two $A\le 2^{O(L_3)}$, it supports the following procedures in the ideal experiment of Definition~\ref{def:cover_experiment}.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l,b,N)$.
    It takes $G,l,b$ and $N$ as inputs, initializes the data structure and runs in $N2^{O(L_3)}$ expected time.
    \item \textnormal{\textsc{Update}}$(\Delta\in\mathcal B_D)$.
    This procedure takes $\Delta$ as input and updates $G,l$ and $b$, where $\mathcal B_D$ denotes the set of admissible batches of edge insertions, edge deletions and point changes to $b$.
    A change of endpoints or length counts as a deletion and an insertion.
    For any deterministic upper bound $u_*$ on the number of adaptive edits, initialization and updates together take $(N+u_*)2^{O(L_3)}$ expected time.
    \item \textnormal{\textsc{Query}}$()$.
    This procedure takes no input and outputs a sample $X\in(E\times\{-1,+1\})\cup\{\bot\}$ in $2^{O(L_3)}$ expected time between batches.
    For $b\ne0$, it samples $f$ with
    \begin{gather*}
        Bf=b,\quad 0<D\le A\min_{Bx=b}L(x),\quad \Pr[X=(e,+1)]-\Pr[X=(e,-1)]=\frac{l_e f_e}{D},\quad \forall e\in E.
    \end{gather*}
    The minimum allows both signs on every edge.
    The signed flow $f$, mass $D$ and distribution of $X$ are fixed before the draw.
    For $b=0$, it uses mass zero and returns $\bot$.
\end{enumerate}
For the first $N^3$ elementary operations, the implementation can be coupled to this experiment with probability of a discrepancy at most $N^{-10}$.
For polynomially many operations on rational inputs, the intermediate encoding lengths are polynomial.
\end{theorem}
\begin{proof}
Algorithm~\ref{alg:dynamic_routing} assigns each enabled transfer a weight equal to the absolute value of its amount times its full budget.
When $s>k^2$, the child at depth $i+1$ has budget $\lfloor Ws/k\rfloor$ and receives the terminal credits $\widehat b$.

Lemma~\ref{lem:routing_init} gives Part (a).
Lemmas~\ref{lem:routing_update_correct} and~\ref{lem:routing_update_time} give Part (b).
Lemmas~\ref{lem:flow_routing} and~\ref{lem:routing_query_time} give Part (c).
Lemmas~\ref{lem:flow_coupling} and~\ref{lem:flow_cost} give the implementation and encoding guarantees.
\end{proof}

\begin{algorithm}[H]
    \caption{\textsc{DynamicRouting} data structure}
    \label{alg:dynamic_routing}
    \label{alg:routing_init}
    \label{alg:routing_update}
    \label{alg:routing_query}
    \begin{algorithmic}[1]
        \DataStructure{DynamicRouting} \Comment{Theorem~\ref{thm:flow_dynamic_routing}}
            \Members
                \State $G=(V,E)$, $N,k,W\in\mathbb N_{>0}$ and budget $s\in[N]$ with $|V|+|E|\le s$.
                \State Depth $i\in\{0,\ldots,d_f\}$ and graph edit count $u\in\{0,\ldots,\lceil s/k\rceil\}$.
                \State $l\in([R_0,U_i]\cap R_0\mathbb Z)^E$, demands $b\in\R^V$ and terminal credits $\widehat b\in\R^V$.
                \State Transfer trees, marks and a sum tree. Masses $D_0,D_1,D\in\R_{\ge0}$ with $D=D_0+D_1$.
                \State If $s>k^2$, \textsc{DynamicTerminalGraph} $\mathcal T$ \Comment{Algorithm~\ref{alg:dynamic_terminal_graph}}
                \State If $s>k^2$, \textsc{DynamicRouting} $\mathcal D_{\rm child}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
                \State If $s>k^2$, terminals $Q\subseteq V$ and a graph $J$ containing $Q$.
            \EndMembers
            \Procedure{Init}{$G=(V,E),l,b,N$} \Comment{Lemma~\ref{lem:routing_init}}
                \State Store $G,l,b,N$ with $l\in(R_0\mathbb Z_{>0})^E$. Set $s\gets N$, $i\gets0$, $u\gets0$ and $\widehat b\gets0$.
                \State Build the transfer trees. Propagate $b$ with no marks.
                \State Build the sum tree with total $D_0$. Set $D_1\gets0$ and $D\gets D_0$.
                \If{$s>k^2$}
                    \State $\mathcal T.\Call{Init}{G,l,N,s,i}$ \Comment{Algorithm~\ref{alg:terminal_init}}
                    \State Initialize $\mathcal D_{\rm child}$ at depth $i+1$ with budget $\lfloor Ws/k\rfloor$ and zero demand.
                    \State Start with $\lfloor Ws/(2k)\rfloor$ isolated vertices. Let $\Delta_D$ insert all edges of $J$.
                    \State $\mathcal D_{\rm child}.\Call{Update}{\Delta_D}$ \Comment{Algorithm~\ref{alg:routing_update}}
                \EndIf
            \EndProcedure
            \Procedure{Update}{$\Delta$} \Comment{$\Delta\in\mathcal B_D$ at the root, Lemmas~\ref{lem:routing_update_correct} and~\ref{lem:routing_update_time}}
                \For{each elementary edit in $\Delta$}
                    \State Apply the edit. For an edge insertion or deletion set $u\gets u+1$.
                    \State If $s\le k^2$ or $u=\lceil s/k\rceil$, rebuild with the current $b$, set $u\gets0$ and \textbf{continue}.
                    \State Update the marks, cuts, credits $\widehat b$ and sum tree.
                    \State Form $\Delta_T$ from the edge edit, if any, and newly exposed terminals.
                    \State \textbf{if} $\Delta_T\ne\emptyset$ \textbf{then} $\mathcal T.\Call{Update}{\Delta_T}$ \Comment{Algorithm~\ref{alg:terminal_update}}
                    \State Form $\Delta_D$ from any reported edits of $J$ and point changes to $\widehat b$.
                    \State $\mathcal D_{\rm child}.\Call{Update}{\Delta_D}$ \Comment{Continue the current batch}
                    \State Read $D_0$ from the sum tree and $D_1$ from the child. Set $D\gets D_0+D_1$.
                \EndFor
            \EndProcedure
            \Procedure{Query}{$ $} \Comment{Lemmas~\ref{lem:flow_routing} and~\ref{lem:routing_query_time}}
                \State If $D=0$, \Return $\bot$.
                \If{a draw with probability $D_0/D$ succeeds}
                    \State Choose a transfer by weight and draw its sample $X$.
                \Else
                    \State $X\gets\mathcal D_{\rm child}.\Call{Query}{ }$ \Comment{Algorithm~\ref{alg:routing_query}}
                    \State If $X=\bot$, \Return $\bot$. Otherwise let $X=(a,\sigma)$ with $a$ in its reference orientation.
                    \State $Y\gets\mathcal T.\Call{Query}{a}$ \Comment{Algorithm~\ref{alg:terminal_query}}
                    \State If $Y=\bot$, \Return $\bot$. Otherwise let $Y=(e,\eta)$ and set $X\gets(e,\sigma\eta)$.
                \EndIf
                \State \Return $X$.
            \EndProcedure
        \EndDataStructure
    \end{algorithmic}
\end{algorithm}

\subsection{Initialization}
\label{sec:routing_init}

We first show how to initialize the local transfers and start the child with zero demand.

\begin{lemma}
\label{lem:routing_init}
Procedure \textnormal{\textsc{Init}} in Algorithm~\ref{alg:routing_init} constructs the initial state of Theorem~\ref{thm:flow_dynamic_routing} in $N2^{O(L_3)}$ expected time.
\end{lemma}
\begin{proof}
Let $k,W,W_{\rm loc},d_f$ be defined in Definition~\ref{def:flow_block_parameters}.
In particular, $k=2^{L_3}$, $W=2^{C_WL_2}$, $W_{\rm loc}=2^{C_W L_3}$ and $d_f=\lceil L_1/L_3\rceil$.
The root has budget $s=N$ and depth $i=0$. Each procedure acts on its stored state in place.
At a block start we need the following two constructions.
\begin{enumerate}[label=(\alph*)]
    \item Lemma~\ref{lem:flow_circuit} supplies a linear map with tree transfers and one final position per component.
    Each edge occurs in at most $F$ trees, each input reaches at most $F$ transfers, and a unit pair on edge $e$ incurs total absolute transfer amount times budget at most $Fl_e$, where $F=L_1^{O(1)}$.
    Process the layers in order and store each absolute amount times its budget.
    The sum $D_0$ of these weights is the local mass.
    \item At $s>k^2$ use a separate copy for terminal distances.
    Theorem~\ref{thm:dynamic_terminal_graph} gives a graph $J$ in which distances between terminals grow by at most $H$.
    Each edge $a$ represents walks between the current images of its endpoints, of length at most $l_a$.
    A draw selects each traversal of $e$ with probability $l_e/l_a$ and returns $\bot$ for unused length.
    The vertex map fixes the terminals.
    Lemma~\ref{lem:flow_precision} gives the length bounds at depth $i+1$ and preserves the grid $R_0\mathbb Z$.
\end{enumerate}
For $s\le k^2$ only the first construction is needed. Otherwise start the child at depth $i+1$ with the budget and isolated vertices of Definition~\ref{def:flow_block_parameters}.
Assign slots to the vertices of $J$ and insert all its edges, including exceptional pairs.
By Lemma~\ref{lem:flow_stop}, the unmarked final positions retain the component totals locally, even at a rebuild within a batch. Thus the child starts with zero demand.
Unused slots remain isolated with demand zero.

The pass and sum tree take $sL_1^{O(1)}$ expected time by Lemmas~\ref{lem:flow_circuit} and~\ref{lem:flow_credit_updates}.
The local allowance is $sW_{\rm loc}k^{O(1)}$ and the initial load is at most $W(s/k+1)$ edits, where the first bound follows from Lemma~\ref{lem:flow_local_work} and the second from Lemma~\ref{lem:flow_parameters}, both with zero incoming edits.
Applying Lemma~\ref{lem:flow_blocks} with $u_*=0$ counts the internal blocks opened by the initial load and gives the stated initialization time.
\end{proof}

\subsection{Updates}
\label{sec:routing_update}

To analyze updates, we first relate the local routing and its sampling mass to the quantities maintained by the child.

\begin{definition}[Routing invariant]
\label{def:routing_invariant}
Let $q$ be the flow of the enabled transfers and $b':=b-Bq$.
For balanced $b$, let $U:=\min_{Bx=b}L(x)$.
We require the following invariant at every level after initialization at the root and after each completed batch.
The mass satisfies $D=D_0+D_1$, where $D_0$ is the total transfer charge and $D_1$ is the child mass, zero at the base.
At a nonbase state, $\widehat b=b'$ is supported on $Q$ and its zero extension to $J$ is the child demand, balanced on each component.
\end{definition}

We next show how to restore the invariant even when the demands become unbalanced within a batch.

\begin{lemma}
\label{lem:routing_update_correct}
In Algorithm~\ref{alg:routing_update}, \textnormal{\textsc{Update}} restores the invariant of Definition~\ref{def:routing_invariant} at every level after each completed batch.
\end{lemma}
\begin{proof}
The invariant holds initially by Lemma~\ref{lem:routing_init}.
The recursive calls to \textsc{Update} process successive parts of the same batch. We make no query until the batch is complete.
By Lemmas~\ref{lem:flow_stop} and~\ref{lem:flow_credit_updates}, we maintain the transfer amounts and terminal credits after each edit even if the current demands are unbalanced.
A point change to $b$ creates no marks.
For a graph edit expose the new terminals of the partial routing and update $J$ by Theorem~\ref{thm:dynamic_terminal_graph}.
Assign slots by Definition~\ref{def:flow_block_parameters}, send deletions before insertions and pass the changes in $\widehat b$ to the child. Auxiliary and unused slots have demand zero.
At a rebuild discard the old child and apply Lemma~\ref{lem:routing_init} to the current demands.

At the end of the batch the root is balanced.
At any balanced state the unmarked final sums vanish by Lemma~\ref{lem:flow_stop}, so $\widehat b=b'$.
Lemma~\ref{lem:flow_terminal_demand} gives balance on each component of $J$.
Induction down the levels proves the demand assertion even for a block begun inside the batch.
At a base state the unmarked map routes the entire balanced demand.
The base stores $D=D_0$. Each parent refreshes $D$ after its child finishes.
Induction up the levels gives $D=D_0+D_1$ at every state, as required by Definition~\ref{def:routing_invariant}.
\end{proof}

We now bound the total update time by counting the graph and demand edits passed to each child.

\begin{lemma}
\label{lem:routing_update_time}
For at most $u_*$ adaptive edge and demand edits, the total expected time of procedures \textnormal{\textsc{Init}} and \textnormal{\textsc{Update}} in Algorithm~\ref{alg:dynamic_routing} is $(N+u_*)2^{O(L_3)}$.
\end{lemma}
\begin{proof}
Let a block receive $g$ graph edits and $a$ point demand edits. Define $e:=g+a$.
Only the $g$ graph edits count toward a nonbase rebuild.
Lemma~\ref{lem:flow_credit_changes} gives $L_1^{O(1)}g$ terminal additions and $L_1^{O(1)}e$ point changes of credits.
Theorem~\ref{thm:dynamic_terminal_graph} gives at most $(1+s/k+g)L_1^{O(1)}$ graph edits, including the initial load, since the terminal additions increase the input count by at most a polynomial factor in $L_1$.
By Lemma~\ref{lem:flow_parameters} the child receives at most $W(s/k+1+e)$ edits and has budget at most $Ws/k$.
The first bound follows by adding the credit changes to the graph edits, using $g\le e$ and absorbing the polynomial factors in $L_1$ into $W$. The second follows from the slot and edge bound, since only graph edits create terminals and $g\le\lceil s/k\rceil$.

Update the two masses on returning from a child using constant extra work per visited state.
No scan is needed at a batch boundary.
At $s\le k^2$ the direct rebuild costs $k^{O(1)}L_1^{O(1)}$ in expectation per edit.
Thus Lemmas~\ref{lem:flow_credit_updates} and~\ref{lem:flow_local_work} give a local allowance of $W_{\rm loc}k^{O(1)}(s+e)$, including all demand edits.
Lemma~\ref{lem:flow_blocks} gives the total bound.
\end{proof}

\subsection{Queries}
\label{sec:routing_query}

We first show how to combine the local and child samplers to obtain the required signed probabilities and mass bound.

\begin{lemma}
\label{lem:flow_routing}
Let $A$ be defined in Definition~\ref{def:flow_loss_factors}.
In Algorithm~\ref{alg:routing_query}, \textnormal{\textsc{Query}} has the signed law of Theorem~\ref{thm:flow_dynamic_routing} with $0<D\le (A/8)U$ for $b\ne0$.
\end{lemma}
\begin{proof}
Let $U$ be defined in Definition~\ref{def:routing_invariant}.
Lemmas~\ref{lem:routing_init} and~\ref{lem:routing_update_correct} give balance at every level.
We induct on the remaining depth.
At the base, $Bq=b$ by Lemma~\ref{lem:flow_stop} since there are no marks or cuts.
Lemma~\ref{lem:flow_local_mass} gives $L(q)\le D_0\le FU$.
If $D_0>0$, Lemma~\ref{lem:flow_local_sample} gives the signed law with $D=D_0$.
Otherwise $q=0$ and the procedure returns $\bot$.

At a nonbase state, the child demand is the zero extension of $b'$ to $J$ by Definition~\ref{def:routing_invariant}.
Apply the induction hypothesis to the child at depth $i+1$ with factor $A_{i+1}$.
Lemma~\ref{lem:flow_lift} gives the signed law of a routing of $b$ with mass $D=D_0+D_1$.
By Lemma~\ref{lem:flow_combined_mass}, its approximation factor satisfies $A_i\le F+H(1+F)A_{i+1}$.
With base factor $F$, this is the recurrence of Definition~\ref{def:flow_loss_recurrence}, so $A_0\le A/8$ by Lemma~\ref{lem:flow_losses}.

For $b=0$ all transfer amounts vanish by linearity at each level, so $D=0$ and the procedure returns $\bot$.
Conversely, mass zero requires the routed vector to vanish by Lemma~\ref{lem:flow_sampling}, so its divergence $b$ is zero.
Hence $0<D\le(A/8)U$ for $b\ne0$.
All amounts and walk laws are fixed before the first draw, and a null outcome at any level is retained.
\end{proof}

To bound the query time, we next count the work along a single path of the recursion.

\begin{lemma}
\label{lem:routing_query_time}
Procedure \textnormal{\textsc{Query}} in Algorithm~\ref{alg:routing_query} takes $2^{O(L_3)}$ expected time per query.
\end{lemma}
\begin{proof}
The two masses are stored.
Use Lemma~\ref{lem:flow_bits} for the choice of the sampler.
A local choice takes $L_1^{O(1)}$ expected time by Lemma~\ref{lem:flow_local_sample}.
A child choice makes one recursive call and uses at most one traversal sample of Theorem~\ref{thm:dynamic_terminal_graph}.
Lemmas~\ref{lem:flow_precision} and~\ref{lem:flow_local_work} bound the conditional expected local time by $2^{O(L_3)}$.
The query changes no state and visits at most $d_f+1$ levels by Lemma~\ref{lem:flow_depth}. Summing the conditional bounds over these levels gives the claimed expected time, since $\log(d_f+1)=O(L_3)$ by Definition~\ref{def:flow_block_parameters}.
\end{proof}

\subsection{Partial routing and terminal credits}
\label{sec:routing_terminal_credits}

We first specify where a transfer stops when it encounters a marked position or a missing tree edge.

\begin{definition}[Stopped transfers]
\label{def:flow_stopped_transfers}
Let the marks and cuts be defined in Definition~\ref{def:flow_child_updates}.
At the base both sets are empty.
Stop transfers at marks or just before the first missing tree edge.
Let $\widehat b$ collect the stopped amounts by vertex, each counted once.
Let $\mathcal R$ be the set of unmarked final positions, with total $z(a)$ at vertex $v(a)$ for $a\in\mathcal R$.
\end{definition}

We next show that the terminal credits account for all residual demand when the demands are balanced.

\begin{lemma}[Terminal credits]
\label{lem:flow_stop}
At initialization and after each edit, $b-Bq=\widehat b+\sum_{a\in\mathcal R}z(a)\mathbf e_{v(a)}$.
For balanced $b$, the residual $b'$ equals $\widehat b$ and is supported on the terminals.
\end{lemma}
\begin{proof}
Let $q,b'$ be defined in Definition~\ref{def:routing_invariant} and let $\widehat b,\mathcal R,z,v$ be defined in Definition~\ref{def:flow_stopped_transfers}.
A mark at a position disables its outgoing transfers.
By Definition~\ref{def:flow_child_updates}, the marks include all reachable later positions.
Mark the two inputs of each inserted or deleted edge, counting a length change as a deletion and an insertion.
When an original tree edge disappears, cut it from every tree using it and mark each affected destination.
Expose the physical vertices of marked positions and both endpoints of each cut as terminals.
An enabled transfer goes to the intended root unless it encounters a missing edge, in which case it stops at the nearer endpoint.
The affected destination is already marked, so shortening the path changes no unmarked outgoing transfer.

By the incidence convention in Section~\ref{sec:flow_shared}, subtracting $Bq$ removes each signed amount at its starting vertex and adds it at its stopping vertex.
A zero-length transfer passes its amount at the same vertex and has zero divergence.
We have
\begin{equation*}
    b-Bq=\widehat b+\sum_{a\in\mathcal R}z(a)\mathbf e_{v(a)},
\end{equation*}
where the equality follows by cancellation at every unmarked nonfinal position, since its outgoing amounts sum to the amount received.
The first term counts the amounts stopped at marked inputs, marked destinations and cut endpoints.
The sum counts the remaining amounts at unmarked final positions.
The identity holds even within an unbalanced batch.

No graph edit has touched the original component of $a\in\mathcal R$ in this block, since an endpoint mark would reach $a$ by Lemma~\ref{lem:flow_circuit}.
Thus $z(a)$ is the current demand sum on that component.
For balanced $b$ each such sum vanishes, so $b'=b-Bq=\widehat b$.
Every stopped amount is credited to a terminal.
\end{proof}

We now compare the local sampling mass and the cost of routing the residual demand with the original optimum.

\begin{lemma}[Local mass]
\label{lem:flow_local_mass}
For balanced $b$, the transfers of Definition~\ref{def:flow_stopped_transfers} satisfy $L(q)\le D_0\le FU$ and $\min_{Bf=b'}L(f)\le (1+F)U$.
\end{lemma}
\begin{proof}
Let $F$ be defined in Lemma~\ref{lem:flow_circuit} and let $q,b',U,D_0$ be defined in Definition~\ref{def:routing_invariant}.
For a fixed history of graph changes the construction is linear in $b$.
Every unmarked position has all predecessors unmarked. No transfer into
it could have been shortened. Induction therefore gives the original
static signed amounts at every unmarked position.
For a current edge $e$, let $c_e$ be the local charge for the unit pair $B_{\cdot e}$.
For an edge surviving from the start, the enabled transfers are a subset of the static transfers, possibly shortened, with their full budgets.
Thus $c_e\le Fl_e$ by Lemma~\ref{lem:flow_circuit}.
For a new edge both inputs stop immediately, so $c_e=0$.

Let $x$ be an optimal signed routing of $b$, so $Bx=b$ and $L(x)=U$.
We have
\begin{equation*}
    D_0\le\sum_{e\in E}|x_e|c_e\le\sum_{e\in E}|x_e|Fl_e=F L(x)=FU,
\end{equation*}
where the first step follows from the triangle inequality for the transfer amounts in the linear decomposition $b=\sum_e x_eB_{\cdot e}$.
The second step follows from $c_e\le Fl_e$.
The third step follows from the definition of $L(x)$, and the last step follows from the optimality of $x$.

Each enabled path has length at most its full budget, so the triangle inequality gives $L(q)\le D_0$.
Since $B(x-q)=b-Bq=b'$, the flow $x-q$ routes the residual demand.
We have
\begin{equation*}
    \min_{Bf=b'}L(f)\le L(x-q)\le L(x)+L(q)\le L(x)+D_0=U+D_0\le U+FU=(1+F)U,
\end{equation*}
where the first step follows from feasibility of $x-q$ and the second step follows from the triangle inequality.
The third step follows from $L(q)\le D_0$ and the fourth step follows from $L(x)=U$.
The fifth step follows from $D_0\le FU$ and the last step follows from simple algebra.
\end{proof}

To bound the work passed to the child, we next count new terminals and changes to their credits.

\begin{lemma}[Credit changes]
\label{lem:flow_credit_changes}
In a block of Definition~\ref{def:flow_block_model}, $e$ edits including $g$ graph edits cause at most $gL_1^{O(1)}$ terminal additions and $eL_1^{O(1)}$ credit changes.
\end{lemma}
\begin{proof}
Let $F$ be defined in Lemma~\ref{lem:flow_circuit} and let the marks and cuts be defined in Definition~\ref{def:flow_child_updates}.
A terminal exposed by the partial routing is a marked input in the distance construction.
Marks in the distance construction create no new inputs to the partial routing.
By Lemma~\ref{lem:flow_circuit}, each edge occurs in at most $F$ trees, so a graph edit creates $O(1+F)$ initial marks and cuts.
Each initial mark reaches at most $F$ later positions, counting their outgoing transfers.
Exposing the marked vertices and cut endpoints therefore adds $O((1+F)^2)$ terminals per graph edit.
A point demand edit reaches at most $F$ transfers and adds no terminal.
Thus the number of terminal additions is $O((1+F)^2g)=gL_1^{O(1)}$ since $F=L_1^{O(1)}$.

For the stopped transfers of Definition~\ref{def:flow_stopped_transfers}, a marked input at $v$ credits its current demand $b_v$.
For a marked destination, credit the sum of enabled incoming amounts in each component of its cut tree to the vertex nearest the original root.
For each edit first close the marks, including the destinations of all pending cuts.
Activate the credits of each newly marked destination before making the cuts.
Its tree is still uncut since every earlier cut would have marked it.
Disable the outgoing transfers of newly marked positions and then perform the cuts, updating the affected sums at each step.
Thus activation needs only one component sum per new destination even if several cuts are pending.
In particular, marking a final position activates its current credit even if the previous sum was nonzero.
Each cut replaces one component sum by two sums, and each changed or disabled transfer affects one sum.
Thus each edit changes at most $L_1^{O(1)}$ credits, giving at most $eL_1^{O(1)}$ credit changes in the block.
\end{proof}

We now show how to update the transfer amounts, terminal credits and sampling tables after each edit.

\begin{lemma}[Maintenance]
\label{lem:flow_credit_updates}
For a fixed map, $q,\widehat b,D_0$ and the sampling tables take $sL_1^{O(1)}$ work to initialize and $L_1^{O(1)}$ work per edit.
\end{lemma}
\begin{proof}
Fix the map of Lemma~\ref{lem:flow_circuit}.
Maintain the stopped transfers of Definition~\ref{def:flow_stopped_transfers} separately from the distances in Definition~\ref{def:flow_child_updates}.
In each tree store the enabled incoming amounts as weights at their starting vertices.
For an unmarked nonfinal destination the tree is uncut and its sum is passed on.
At an unmarked final destination retain the sum locally as in Lemma~\ref{lem:flow_stop}.
For a marked destination assign the component sums to terminals as in Lemma~\ref{lem:flow_credit_changes}.

Store each rooted tree as a balanced sequence of opening and closing visits in depth-first order.
Give each opening occurrence its point weight and original depth.
A cut extracts the interval from the opening to the closing visit of the lower endpoint by two splits and one concatenation.
Storing sums and minimum depths in each subtree gives both aggregates in $O(\log N)$ work per operation.

Initialize the sums in layer order.
Store the charge of each enabled transfer in a sum tree with total $D_0$.
At each tree vertex store the ancestor $2^j$ edges above it, when present, and the segment length, combining two halves for $j>0$.
By Lemma~\ref{lem:flow_circuit} the trees have total size $sL_1^{O(1)}$.
With $O(\log N)$ entries per vertex the pass, sum tree and ancestor tables take $sL_1^{O(1)}$ work.
At the base each edit rebuilds the map, so only initialization is needed.

In a nonbase block retain all static position sums under input changes, propagating each change only to reachable positions in layer order.
Activate credits, disable transfers and perform cuts in the order of Lemma~\ref{lem:flow_credit_changes}.
For every changed or disabled transfer, update its weight in the sum tree, using zero for a disabled transfer.
Send point changes of the terminal totals after each edit.
No scan of the unmarked final positions is needed at a batch boundary.
By the count in the proof of Lemma~\ref{lem:flow_credit_changes}, each edit affects at most $L_1^{O(1)}$ positions, transfers and credits.
Since each tree operation takes $O(\log N)$ work, the total work per edit is $L_1^{O(1)}$.
\end{proof}

We next show how to draw a signed edge or a null outcome from the local sampler.

\begin{lemma}[Local sampling]
\label{lem:flow_local_sample}
For $D_0>0$, the local sampler in Algorithm~\ref{alg:routing_query} samples $q$ with mass $D_0$ in $L_1^{O(1)}$ expected time.
\end{lemma}
\begin{proof}
Let $q,D_0$ be defined in Definition~\ref{def:routing_invariant}.
Use the sum tree of Lemma~\ref{lem:flow_credit_updates} to choose an enabled transfer in proportion to its absolute amount times its full budget.
The path goes from its starting vertex to the vertex of minimum original depth in its current tree component.
Select each traversal with probability equal to its length divided by the full budget, returning $\bot$ for unused budget.
Multiply the traversal sign by the sign of the transfer amount.

For a transfer of nonzero amount $t$ and positive budget $C$, let $\varepsilon$ denote the sign of a particular traversal of $e$.
Its contribution to the signed probability is
\begin{equation*}
    \varepsilon\operatorname{sgn}(t)\frac{|t|C}{D_0}\frac{l_e}{C}
    =\frac{\varepsilon l_e t}{D_0},
\end{equation*}
where the factors $|t|C/D_0$ and $l_e/C$ are the transfer probability and the conditional traversal probability, respectively.
The equality follows from simple algebra.
Summing over the traversals gives $l_e q_e/D_0$, the signed law of Lemma~\ref{lem:flow_sampling}.

Split the path into $O(\log N)$ ancestor segments using the tables of Lemma~\ref{lem:flow_credit_updates}.
Choose a segment by length, allowing unused budget, then descend through its halves by length.
The sum tree and the path search together require $O(\log N)$ binary choices.
Lemma~\ref{lem:flow_bits} gives $L_1^{O(1)}$ expected time.
\end{proof}

\subsection{Lifting a sample and bounding the encoding length}
\label{sec:routing_lift}

We first define how to transfer demands to the terminal graph and lift flows back.

\begin{definition}[Terminal demand and lift]
\label{def:flow_terminal_lift}
At a nonbase state with balanced $b$, let $\widetilde b'$ extend $b'|_Q$ by zero to $J$.
Let $B_J,L_J$ denote incidence and length on $J$, and set $U_J:=\min_{B_Jp=\widetilde b'}L_J(p)$.
For $a\in E(J)$, let $T_{ea}$ be the expected signed count of traversals of $e$ in the walk for the reference orientation of $a$ in Theorem~\ref{thm:dynamic_terminal_graph}.
\end{definition}

We next bound the cost of routing the residual demand on the terminal graph.

\begin{lemma}[Terminal demand]
\label{lem:flow_terminal_demand}
For balanced $b$ at a nonbase state, $\widetilde b'$ is balanced on each component of $J$ and $U_J\le H(1+F)U$.
\end{lemma}
\begin{proof}
Let $b',U$ be defined in Definition~\ref{def:routing_invariant} and let $\widetilde b',B_J,L_J,U_J$ be defined in Definition~\ref{def:flow_terminal_lift}.
If $b'=0$, the zero flow gives $U_J=0$ and each component is balanced.
Suppose $b'\ne0$.
By Lemma~\ref{lem:flow_local_mass}, there is a routing $r$ of $b'$ with $L(r)\le(1+F)U$.
Orient each edge according to the sign of its flow, remove cycles and decompose the remaining flow into paths.
Lemma~\ref{lem:flow_stop} gives $\operatorname{supp}(b')\subseteq Q$, so the paths have terminal endpoints.
Replace each path by a shortest path in $J$ with the same endpoints and amount.
Such a path exists by Theorem~\ref{thm:dynamic_terminal_graph}.
The resulting flow $p$ satisfies $B_Jp=\widetilde b'$ because each replacement preserves the endpoint demands.
Summing the divergence on each component of $J$ gives zero, proving balance.

For each original path $P$, let $w_P$ be its nonnegative amount and $l(P)$ its length.
Let $x,y$ be its endpoints.
Theorem~\ref{thm:dynamic_terminal_graph} bounds the replacement length by $H\operatorname{dist}_G(x,y)$, which is at most $H l(P)$ since $P$ joins $x$ and $y$ in $G$.
We have
\begin{equation*}
    U_J\le L_J(p)\le\sum_P w_P H l(P)\le H L(r)\le H(1+F)U,
\end{equation*}
where the first step follows from feasibility of $p$.
The second step follows by adding the length bounds for the replacement paths, since cancellation can only reduce length.
The third step follows from the path decomposition after removing cycles.
The last step follows from $L(r)\le(1+F)U$.
\end{proof}

We now show how to lift a sample and combine the local and child sampling laws.

\begin{lemma}[Lifting a sample]
\label{lem:flow_lift}
In Definition~\ref{def:flow_terminal_lift}, suppose the child samples $p$ of mass $D_1$ with $B_Jp=\widetilde b'$.
Then Algorithm~\ref{alg:routing_query} samples $q+Tp$ with mass $D_0+D_1$ and $B(q+Tp)=b$.
\end{lemma}
\begin{proof}
Let $\pi$ be the vertex map of Theorem~\ref{thm:dynamic_terminal_graph} and let $\pi_*$ sum coordinates with the same image.
Every walk representing an edge of $J$ has divergence equal to the difference of the unit vectors at the images of its endpoints.
Internal visits cancel, and a walk of length zero has identical endpoint images.
Taking expectations gives $BT=\pi_*B_J$ column by column.
We have
\begin{equation*}
    BTp=\pi_*B_Jp=\pi_*\widetilde b'=b',
\end{equation*}
where the first step follows from $BT=\pi_*B_J$ and the second step follows from $B_Jp=\widetilde b'$.
By Lemma~\ref{lem:flow_stop}, $b'$ is supported on $Q$.
The last step follows because $\pi$ fixes $Q$.
Thus $B(q+Tp)=Bq+b'=b$ by Definition~\ref{def:routing_invariant}.

Set $D:=D_0+D_1$.
By Lemma~\ref{lem:flow_local_mass}, $L(q)\le D_0$.
Thus $D_0=0$ implies $q=0$, and $D_1=0$ implies $p=0$ by Lemma~\ref{lem:flow_sampling}.
If $D=0$, the algorithm returns $\bot$.
Otherwise it chooses the local and child samplers with probabilities $D_0/D$ and $D_1/D$, omitting any branch of mass zero.
Null outcomes propagate unchanged.

For $D_0>0$, multiplying $l_e q_e/D_0$ from Lemma~\ref{lem:flow_local_sample} by $D_0/D$ gives the local contribution $l_e q_e/D$.
For $D_1>0$, multiplying $l_a p_a/D_1$ from Lemma~\ref{lem:flow_sampling} by $D_1/D$ gives the signed probability $l_a p_a/D$ of selecting the child edge $a$.
Conditional on the reference walk, Theorem~\ref{thm:dynamic_terminal_graph}(c) gives each traversal of $e$ probability $l_e/l_a$.
Averaging its signed count gives $l_eT_{ea}/l_a$ for a positive child sign.
Multiplication by the child sign reverses this contribution for a negative sign.
Let $\delta_e:=\Pr[X=(e,+1)]-\Pr[X=(e,-1)]$.
We have
\begin{equation*}
    \delta_e=\frac{l_e q_e}{D}+\sum_{a\in E(J)}\frac{l_a p_a}{D}\frac{l_e T_{ea}}{l_a}
    =\frac{l_e q_e}{D}+\frac{l_e}{D}\sum_{a\in E(J)}T_{ea}p_a
    =\frac{l_e(q+Tp)_e}{D},
\end{equation*}
where the first step follows by conditioning on the branch and the signed child edge.
The second step follows from simple algebra and the last step follows from the definition of matrix multiplication.
This is the signed law of Lemma~\ref{lem:flow_sampling} with mass $D_0+D_1$.
\end{proof}

To bound the total sampling mass, we next express the child's contribution in terms of the original optimum.

\begin{lemma}[Combined mass]
\label{lem:flow_combined_mass}
In Definition~\ref{def:flow_terminal_lift}, if $D_1\le C U_J$ for $C\ge0$, then $D_0+D_1\le (F+CH(1+F))U$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:flow_terminal_demand} gives $U_J\le H(1+F)U$.
Since $C\ge0$, the child mass satisfies $D_1\le C U_J\le CH(1+F)U$.
We have
\begin{equation*}
    D_0+D_1\le FU+D_1\le FU+CH(1+F)U=(F+CH(1+F))U,
\end{equation*}
where the first step follows from Lemma~\ref{lem:flow_local_mass}.
The second step follows from the bound on $D_1$, and the last step follows from simple algebra.
For $b=0$ the bound gives $D_0=D_1=0$, in agreement with Lemma~\ref{lem:flow_lift}.
\end{proof}

Finally, we bound the number of bits needed to represent the intermediate quantities when the inputs are rational.

\begin{lemma}
\label{lem:flow_cost}
For polynomially many updates and queries in Theorem~\ref{thm:flow_dynamic_routing}, all intermediate numbers have polynomial encoding length on rational inputs.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_precision} the distances on a fixed layer and the normalized transfer coefficients have polylogarithmic bit length.
Fix the accepted maps and the signs in all absolute values.
Each stored amount is formed from the supplied demand values by additions, subtractions and multiplications by fixed rational coefficients.
There are polynomially many such operations in the retained state computation, since the size and event bounds of Lemma~\ref{lem:flow_instance} hold deterministically and rejected constructions are discarded.
In the directed acyclic graph of these operations, each path uses each gate at most once.
A common denominator is the product of the input denominators and the coefficient denominators over all occurrences of multiplication gates.
Along a path the logarithm of the magnitude grows by at most the sum of the coefficient bit lengths, and each binary addition increases the maximum bit bound for the magnitude by at most one.
Thus the encoding lengths are polynomial, also for sums of absolute amounts times fixed budgets.
Lemma~\ref{lem:flow_bits} uses the weights only for comparisons and temporary remainders. No sampling probability is used as a new transfer coefficient.
\end{proof}

\section{Support recovery for transshipment}
\label{sec:flow_recover_support}

Section~\ref{sec:flow_recovery_result} states the guarantees of \textsc{RecoverSupport} and describes how Algorithm~\ref{alg:flow_recover_support} recovers the positive support of a unique optimum by contracting arcs.
In Section~\ref{sec:flow_definitions} we maintain the circulation and routing data structures on the same graph and use the routing query whenever the circulation query returns a certificate.
Section~\ref{sec:flow_exact_recovery} proves that the positive support is a forest and gives reduced costs that vanish precisely on the support.
We show how to contract arcs of the forest while preserving the reduced costs of the remaining arcs.
In Section~\ref{sec:flow_support} we use these reduced costs to define a potential and show that updating a single sampled coordinate decreases the potential in expectation even after rounding.
Finally, Section~\ref{sec:flow_termination} bounds the probability of failing to recover the support within the allotted number of iterations and proves the expected work bound.

\subsection{Main result}
\label{sec:flow_recovery_result}

We now state our guarantee for recovering the positive support of a unique optimal transshipment by contracting arcs.

\begin{theorem}[\textsc{RecoverSupport}]
\label{thm:flow_recover_support}
Let $B$ be the incidence matrix of a directed graph $G'=(V',E')$. Define $N:=64+|V'|+|E'|$ and assume that $N$ is sufficiently large.
Let $R$ be the least power of two at least $16N$.
For $b\in\R^{V'}$ and $c\in\mathbb Z^{E'}$ with $\|c\|_\infty\le 2NR+R$, consider $\min\{c^\top x:Bx=b,\ x\ge0\}$ with a nonempty bounded feasible set.
Let $A,K$ be defined in Definition~\ref{def:flow_loss_factors}.
In the ideal experiment of Definition~\ref{def:cover_experiment}, Algorithm~\ref{alg:flow_recover_support} returns an undirected forest $T\subseteq E'$ or reports \textnormal{\textsc{Fail}}.
It uses $O(NA^2K^2\log N)$ iterations and $N2^{O(L_3)}$ expected arithmetic operations and comparisons.
If the optimum $x^*$ is unique, it returns $T=\{e\in E':x_e^*>0\}$ with probability at least $3/4$.
\end{theorem}
\begin{proof}
Algorithm~\ref{alg:flow_recover_support} records the original arc $e$ and contracts it when $z_e\ge M$.
Each contraction joins distinct components, so the recorded arcs form a forest.
If the optimum is unique, Lemma~\ref{lem:flow_progress} shows that with probability at least $3/4$ the aggregate demand vanishes after contracting only arcs with $x_e^*>0$.
By Lemma~\ref{lem:flow_leaf_recovery}, the recorded arcs are then exactly the positive support.
Lemmas~\ref{lem:flow_iteration_budget} and~\ref{lem:flow_scalar_work} give the iteration and work bounds.
\end{proof}

\begin{algorithm}[H]
    \caption{Recover the support by coordinate updates}
    \label{alg:flow_recover_support}
    \begin{algorithmic}[1]
        \Procedure{RecoverSupport}{$G'=(V',E'), b, c, A, K$} \Comment{Theorem~\ref{thm:flow_recover_support}}
        \State $N \gets 64+|V'|+|E'|$. Let $\delta,M,z_{\min},\tau,\rho,\eta$ be defined in Definition~\ref{def:flow_recovery_parameters}.
        \State $J \gets \lceil 16N\lceil\log N\rceil/(\eta\rho)\rceil$.
        \State $T \gets \emptyset$, $b' \gets b$, $c' \gets c$ and $z_e \gets \delta$ for every $e\in E'$.
        \State $q \gets |\{v\in V':b'_v\ne 0\}|$. If $q=0$, \Return $T$.
        \State Initialize $l,g$ by Definition~\ref{def:flow_rounded_lengths}.
        \State \textsc{DynamicCirculation} $\mathcal C$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
        \State \textsc{DynamicRouting} $\mathcal D$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
        \State $\mathcal C.\Call{Init}{G',l,g,N,\tau}$ \Comment{Algorithm~\ref{alg:circulation_init}}
        \State $\mathcal D.\Call{Init}{G',l,b',N}$ \Comment{Algorithm~\ref{alg:routing_init}}
        \For{$j=1,\ldots,J$}
            \State $X\gets\mathcal C.\Call{Query}{ }$ \Comment{Algorithm~\ref{alg:circulation_query}}
            \If{$X$ is a certificate}
                \State $X\gets\mathcal D.\Call{Query}{ }$ \Comment{Algorithm~\ref{alg:routing_query}}
            \EndIf
            \State If $X=\bot$, \textbf{continue}.
            \State Let $X=(e,\sigma)$. $z_e \gets z_e+\sigma\eta/l_e$. Round $z_e$ to the nearest multiple of $N^{-80}$.
            \State If $z_e\le z_{\min}$, \Return \textsc{Fail}.
            \If{$z_e\ge M$}
                \State Add the original arc $e$ to $T$. Contract $e$ and delete loops by Definition~\ref{def:flow_contraction}.
                \State Update $b',c'$ and the count $q$ at the merge. If $q=0$, \Return $T$.
            \EndIf
            \State Refresh the affected $l,g$. Form the edits $\Delta_C$ to $(G',l,g)$ and $\Delta_D$ to $(G',l,b')$.
            \State $\mathcal C.\Call{Update}{\Delta_C}$ \Comment{Algorithm~\ref{alg:circulation_update}}
            \State $\mathcal D.\Call{Update}{\Delta_D}$ \Comment{Algorithm~\ref{alg:routing_update}}
        \EndFor
        \State \Return \textsc{Fail}.
        \EndProcedure
    \end{algorithmic}
\end{algorithm}

\subsection{Circulation and routing operations}
\label{sec:flow_definitions}

We first bound the work of maintaining and querying the circulation and routing data structures on the same graph.

\begin{lemma}
\label{lem:flow_queries}
For fixed $v_*$, initialization and at most $v_*$ adaptive edits and queries in Theorems~\ref{thm:flow_circulation} and~\ref{thm:flow_dynamic_routing} together take $(N+v_*)2^{O(L_3)}$ expected work in the ideal experiment.
\end{lemma}
\begin{proof}
Maintain separate states on the same graph under the size, length and cost bounds of Theorem~\ref{thm:flow_circulation}.
Fix $\tau$ with $1/\tau$ a power of two in $[1,16N]$.
As required by Theorem~\ref{thm:flow_dynamic_routing}, the real demands $b$ sum to zero on each component initially and after every batch.
Pass graph and length changes to both states, cost changes only to the circulation structure and demand changes only to the routing structure.
Each replacement requires at most two edits per state.

Between batches, the circulation query either certifies $|g^\top h|\le\tau L(h)$ for every circulation $h$ or samples a circulation $h$ with $g^\top h\le-\tau D/K$.
For $b\ne 0$, Lemma~\ref{lem:flow_routing} gives a signed flow $p$ with $Bp=b$ and mass $D\le (A/8)\min_{Bf=b}L(f)$ for the routing query.
For such demands, either sampler has positive mass $D$ and satisfies the sampling law defined in Lemma~\ref{lem:flow_sampling}.
Conditional on the past, the direction, mass and law are fixed before each draw.
Add the two initialization and update bounds and sum the conditional expected query costs over at most $v_*$ calls.
\end{proof}

\subsection{Reduced costs and contractions}
\label{sec:flow_exact_recovery}

To analyze which arcs can be contracted, we first define the positive support and the reduced costs.

\begin{definition}[Support and reduced costs]
\label{def:flow_reduced_costs}
For an optimum $x^*$ in Theorem~\ref{thm:flow_recover_support}, define $S:=\{e\in E':x_e^*>0\}$.
For vertex potentials $y\in\R^{V'}$, define $r:=c-B^\top y$.
\end{definition}

We next show why uniqueness rules out an undirected cycle in the positive support.

\begin{lemma}[Positive support]
\label{lem:flow_support_forest}
If the optimum in Theorem~\ref{thm:flow_recover_support} is unique, then $S$ in Definition~\ref{def:flow_reduced_costs} is an undirected forest.
\end{lemma}
\begin{proof}
Suppose that $S$ contains an undirected cycle.
Traverse the cycle and let $h_e$ be $1$ or $-1$ according to the orientation of each traversed arc, and zero elsewhere.
Then $Bh=0$. Since every arc of the cycle has positive flow, both $x^*+\epsilon h$ and $x^*-\epsilon h$ are feasible for sufficiently small $\epsilon>0$.
If $c^\top h\ne0$, one of these flows improves the objective. Otherwise both are optimal.
Either case contradicts the uniqueness of $x^*$.
\end{proof}

We now choose vertex potentials so that the reduced costs vanish precisely on the positive support of the unique optimum.

\begin{lemma}[Reduced costs]
\label{lem:flow_margin}
If $x^*$ is unique, some $y$ in Definition~\ref{def:flow_reduced_costs} gives $r_e=0$ on $S$ and $1/N\le r_e\le (2N+1)\|c\|_\infty+2=O(N^3)$ off $S$.
\end{lemma}
\begin{proof}
Include every forward arc with cost $c_e$ and the reverse of each arc in $S$ with cost $-c_e$.
All residual cycles have nonnegative cost by optimality.
A simple cycle using an arc outside $S$ has strictly positive cost, since sending a small amount around a zero-cost cycle of this kind would give a distinct optimum.
The costs are integral, so each such cycle costs at least one.
Subtract $1/N$ on each forward arc outside $S$.
A simple cycle uses at most $N$ arcs and loses at most one in cost.
Thus there is no negative cycle.

Add a source with a zero-cost arc to every vertex and let $y_v$ be the negative of the shortest path distance to $v$.
For $e=(v,w)\in S$, the forward and reverse shortest path inequalities give $y_v-y_w\le c_e$ and $y_v-y_w\ge c_e$, respectively.
Thus $r_e=0$ by Definition~\ref{def:flow_reduced_costs}.
For $e\notin S$, the forward inequality gives $y_v-y_w\le c_e-1/N$, so $r_e\ge1/N$.
A simple shortest path uses at most $N$ arcs of absolute cost at most $\|c\|_\infty+1/N$.
Hence $|y_v|\le N\|c\|_\infty+1$ at every vertex.
We have
\begin{equation*}
    r_e\le \|c\|_\infty+|y_v|+|y_w|
    \le (2N+1)\|c\|_\infty+2=O(N^3),
\end{equation*}
where the first step follows from the triangle inequality applied to $c_e-y_v+y_w$.
The second step follows from the bounds on the two potentials.
The last step follows from $\|c\|_\infty\le 2NR+R$ and $R<32N$ in Theorem~\ref{thm:flow_recover_support}.
\end{proof}

We next specify how to adjust demands and arc costs when contracting a forest.

\begin{definition}[Contraction]
\label{def:flow_contraction}
Contract a forest $T$ by summing demands at each component's representative $a$ and deleting loops.
Set $h_a:=0$ and $h_v-h_w=c_e$ on $e=(v,w)\in T$.
On each surviving arc $e=(v,w)$ define $c'_e:=c_e-h_v+h_w$.
\end{definition}

We now verify that contracting arcs in the positive support preserves the reduced costs on all surviving arcs.

\begin{lemma}[Preservation under contraction]
\label{lem:flow_contract}
For unique $x^*$ and $T\subseteq S$, the projection of $x^*$ is feasible and surviving arcs retain the reduced costs of Lemma~\ref{lem:flow_margin}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_support_forest}, $T$ is a forest, so the offsets in Definition~\ref{def:flow_contraction} are uniquely determined.
Let $a(v)$ denote the representative of $v$ and let $y'$ be the restriction of $y$ to the representatives.
On each contracted arc $e=(v,w)$ we have $y_v-y_w=c_e$ by Lemma~\ref{lem:flow_margin}.
Summing along the forest path to $a(v)$ gives $y_v=h_v+y_{a(v)}$.
Let $B'$ be the incidence matrix after contraction.
For each surviving arc $e=(v,w)$ we have
\begin{equation*}
    c'_e-({B'}^\top y')_e
    =c'_e-y_{a(v)}+y_{a(w)}
    =c_e-(h_v+y_{a(v)})+(h_w+y_{a(w)})
    =c_e-y_v+y_w=r_e,
\end{equation*}
where the first step follows from the incidence convention in Section~\ref{sec:flow_shared}.
The second step follows from Definition~\ref{def:flow_contraction}.
The third step substitutes the two endpoint potentials, and the last step follows from Definition~\ref{def:flow_reduced_costs}.

Summing the balance equations over each component of $T$ cancels every internal arc.
Thus the restriction of $x^*$ to the surviving arcs is nonnegative and satisfies the aggregate demands.
No arc of $S\setminus T$ becomes a loop, since such an arc would close a cycle in $S$.
\end{proof}

We next show why zero aggregate demand suffices for exact recovery once we have contracted only arcs in the support.

\begin{lemma}[Recovery by leaf elimination]
\label{lem:flow_leaf_recovery}
If $x^*$ is unique and contracting $T\subseteq S$ leaves zero aggregate demand, then $T=S$ and leaf elimination recovers $x^*$ in $O(N)$ work.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_contract}, the projected optimum is a circulation.
Its positive support is the image of $S\setminus T$, which is a forest by Lemma~\ref{lem:flow_support_forest} since contracting forest edges preserves acyclicity.
A circulation on a forest is zero, as the balance equation at each leaf forces the flow on its incident arc to vanish.
Hence $T=S$.

Set $x_e:=0$ outside $T$ and solve $Bx=b$ on $T$ with the original real demands.
At each leaf, its demand and the orientation determine the unique value on its incident arc.
Remove the leaf and subtract the contribution of this arc from the neighboring demand.
The solution is $x^*$ since $x^*$ satisfies these equations.
Maintaining the degrees and a list of leaves processes each vertex and arc a constant number of times, giving $O(N)$ work.
\end{proof}

To complete the contraction analysis, we bound the costs of surviving arcs and count the edits over all contractions.

\begin{lemma}[Contraction work]
\label{lem:flow_contraction_work}
Merging distinct components preserves demand sums and keeps costs integral and $O(N^3)$ in magnitude, with $O(N\log N)$ total edits and work.
\end{lemma}
\begin{proof}
Each contraction joins two distinct components, so the recorded arcs form a forest even if some lie outside $S$.
The offsets in Definition~\ref{def:flow_contraction} are integral signed sums of costs on simple forest paths.
Thus $|h_v|\le N\|c\|_\infty$.
For a surviving arc $e=(v,w)$ we have
\begin{equation*}
    |c'_e|\le |c_e|+|h_v|+|h_w|\le (2N+1)\|c\|_\infty\le(2N+1)(2NR+R)=O(N^3),
\end{equation*}
where the first step follows from the triangle inequality.
The second step uses the offset bounds, the third uses the cost bound in Theorem~\ref{thm:flow_recover_support}, and the last follows from $R<32N$.
Summing demands at each merge and deleting loops preserves the demand sum of each connected component.
Unused vertices are isolated with demand zero.

Give each component weight equal to its number of original vertices and incidences, including incidences of discarded arcs.
Keep the representative of the heavier component and shift all offsets on the other side by the same integer.
For a joining arc $e=(v,w)$, add $c_e-h_v+h_w$ if $v$ is on the lighter side and its negative otherwise.
This enforces $h_v-h_w=c_e$ and preserves every earlier offset difference within either component.
Retarget the moved incidences, recompute surviving costs from the original endpoints and discard loops.
Delete each old copy before inserting its replacement and complete the merge before the next query.

Each move at least doubles the weight of the component containing the moved vertex or incidence.
The total weight is at most $2N$, so each vertex and incidence moves at most $\lceil\log(2N)\rceil$ times.
Scanning the lighter side and changing the two demands therefore take $O(N\log N)$ total edits and work.
\end{proof}

\subsection{Coordinate updates and expected progress}
\label{sec:flow_support}

We first set the step size and the thresholds that determine when to contract an arc or report failure.

\begin{definition}[Recovery parameters]
\label{def:flow_recovery_parameters}
Let $N$, $\widehat N$ and $A,K$ be defined in Theorem~\ref{thm:flow_recover_support}, Lemma~\ref{lem:flow_scales} and Definition~\ref{def:flow_loss_factors}, respectively.
Define $L_{\mathrm{stop}}:=2^{L_2+3}$, $\delta:=\widehat N^{-3}$, $M:=\widehat N^2 L_{\mathrm{stop}}$, $z_{\min}:=\delta/(\widehat N L_{\mathrm{stop}})$, $\tau:=2/A$, $\rho:=\tau/(2K)$ and $\eta:=\rho$.
\end{definition}

We next check that the circulation threshold is admissible and bound the step size in terms of the two approximation factors.

\begin{lemma}[Parameter bounds]
\label{lem:flow_recovery_parameters}
In Definition~\ref{def:flow_recovery_parameters}, $8L_1\le L_{\mathrm{stop}}<16L_1$, $A\ge8$, $1/\tau$ is a power of two in $[1,16N]$ and $\eta=\rho=1/(AK)=o(1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:flow_scales}, $2^{L_2}$ is the least power of two at least $L_1$.
Hence $L_{\mathrm{stop}}$ is the least power of two at least $8L_1=16\lceil\log N\rceil$, giving $8L_1\le L_{\mathrm{stop}}<16L_1$.
By Lemma~\ref{lem:flow_losses}, the powers of two $A,K$ lie in $[1,2N]$ and satisfy $A,K\le 2^{O(L_3)}=N^{o(1)}$.
By Definition~\ref{def:flow_loss_factors}, $A=(4WH_1)^{d_f+1}$ with $H_1\ge1$, $d_f\ge1$ and $W\to\infty$.
Thus $A\ge8$ and $A\to\infty$.
It follows that $1/\tau=A/2$ is a power of two in $[1,16N]$.
Substituting $\tau=2/A$ gives $\eta=\rho=1/(AK)=o(1)$ since $K\ge1$.
\end{proof}

To discourage small coordinates, we now introduce a penalty that grows as a coordinate approaches zero.

\begin{definition}[Coordinate penalty]
\label{def:flow_penalty}
Let $\delta$ be defined in Definition~\ref{def:flow_recovery_parameters}. For $0<z<\delta$, define $\psi(z):=\delta/z-1$ and $w(z):=\delta/z^2$.
For $z\ge\delta$, define $\psi(z):=-\ln(z/\delta)$ and $w(z):=1/z$, where $\ln$ is the natural logarithm.
\end{definition}

We next combine the coordinate penalties with the reduced costs to define a potential that measures progress toward support recovery.

\begin{definition}[Potential]
\label{def:flow_potential}
Let $r$ be the restriction of the reduced cost vector of Lemma~\ref{lem:flow_margin} to the surviving arcs. For $z_e>0$ on these arcs, define
\begin{equation}
    \label{eq:flow_potential}
    P(z):=\sum_e(r_ez_e+\psi(z_e)+\ln(2M/\delta)).
\end{equation}
\end{definition}

We now differentiate the penalty and check when each summand of the potential is nonnegative.

\begin{lemma}[Potential derivative]
\label{lem:flow_potential}
For $z>0$, $\psi'(z)=-w(z)$, including at $\delta$. For $0<z\le2M$ and $r\ge0$, we have $rz+\psi(z)+\ln(2M/\delta)\ge0$.
\end{lemma}
\begin{proof}
Differentiating the two branches in Definition~\ref{def:flow_penalty} gives $-\delta/z^2$ below $\delta$ and $-1/z$ above $\delta$.
Both branches have value zero and derivative $-1/\delta$ at $\delta$.
Thus $\psi'=-w$ throughout $(0,\infty)$ and the partial derivative of $P$ in Eq.~\eqref{eq:flow_potential} with respect to $z_e$ is $r_e-w(z_e)$.
Since $w$ is positive, $\psi$ is decreasing.
Finally, $\psi(z)\ge\psi(2M)=-\ln(2M/\delta)$ for $0<z\le2M$, where the first step follows from the monotonicity of $\psi$ and the second from the logarithmic branch at $2M\ge\delta$. Adding $rz\ge0$ proves nonnegativity.
\end{proof}

We next use the derivative of the penalty to define edge lengths for both samplers and costs for the circulation sampler.

\begin{definition}[Rounded lengths and costs]
\label{def:flow_rounded_lengths}
Let $R_0$ be defined in Lemma~\ref{lem:flow_scales} and let $c'$ be defined in Definition~\ref{def:flow_contraction}.
For each surviving arc $e$, round $w(z_e)$ to the nearest $l_e\in R_0\mathbb Z$, breaking ties downward.
Define $g_e:=c'_e-l_e$ and $\xi:=L_{\mathrm{stop}}/(2\widehat N)$.
\end{definition}

We now bound the relative rounding error and verify that the resulting lengths lie in the required range.

\begin{lemma}[Length bounds]
\label{lem:flow_length_bounds}
For $z_{\min}<z_e<M$, we have $w(z_e),l_e\in[1/M,\widehat N^5L_{\mathrm{stop}}^2]\subseteq[R_0,U_0]$ and $|l_e-w(z_e)|/l_e\le\xi=o(\rho)$.
\end{lemma}
\begin{proof}
Let $M,z_{\min},\delta$ be defined in Definition~\ref{def:flow_recovery_parameters} and let $R_0,U_0$ be defined in Lemma~\ref{lem:flow_scales}.
Since $w$ is decreasing, for $z_{\min}<z_e<M$ we have
\begin{align*}
    R_0\le\frac{1}{M}\le w(z_e)\le\frac{\delta}{z_{\min}^2}=\widehat N^5L_{\mathrm{stop}}^2\le U_0,
\end{align*}
where the first step follows from $R_0=\widehat N^{-3}$, $M=\widehat N^2 L_{\mathrm{stop}}$ and $L_{\mathrm{stop}}\le\widehat N$.
The second step follows from $z_e<M$ and $w(M)=1/M$, and the third step follows from $z_e>z_{\min}$ and $w(z_{\min})=\delta/z_{\min}^2$, using monotonicity in both steps.
The fourth step follows from substituting $z_{\min}=\delta/(\widehat N L_{\mathrm{stop}})$ and $\delta=\widehat N^{-3}$.
The last step follows from $U_0=\widehat N^6$ and $L_{\mathrm{stop}}^2\le\widehat N$, which holds for sufficiently large $N$ since $L_{\mathrm{stop}}<16L_1=O(\log N)$.

Both $\widehat N$ and $L_{\mathrm{stop}}$ are powers of two, so $(1/M)/R_0=\widehat N/L_{\mathrm{stop}}$ is an integer. The upper endpoint $\widehat N^5 L_{\mathrm{stop}}^2$ is also an integer. Since both endpoints lie on the grid $R_0\mathbb Z$, rounding preserves the interval.
We have
\begin{equation*}
    \frac{|l_e-w(z_e)|}{l_e}\le\frac{R_0}{2l_e}\le\frac{MR_0}{2}
    =\frac{L_{\mathrm{stop}}}{2\widehat N}=\xi=o(\rho),
\end{equation*}
where the first step follows from rounding to the nearest grid point.
The second step follows from $l_e\ge1/M$.
The third step substitutes $M=\widehat N^2L_{\mathrm{stop}}$ and $R_0=\widehat N^{-3}$.
The fourth step follows from Definition~\ref{def:flow_rounded_lengths}.
The last step uses $1/\rho=AK=N^{o(1)}$ and $L_{\mathrm{stop}}=O(\log N)$.
\end{proof}

We next show how to obtain a descent direction whether the circulation query returns a sample or a certificate.

\begin{lemma}
\label{lem:flow_descent}
If $x^*$ is unique, before any incorrect contraction Algorithm~\ref{alg:flow_recover_support} selects $(f,D)$ with
\begin{equation}
    \label{eq:flow_descent}
    D>0,\qquad (r-l)^\top f\le-2\rho D.
\end{equation}
\end{lemma}
\begin{proof}
Let $f$ be the selected direction and $D$ its sampling mass. Let $B'$ and $b'$ be the current incidence matrix and aggregate demand.
Let $y'$ be the restriction of the potentials of Lemma~\ref{lem:flow_margin} to the representatives.
By Lemma~\ref{lem:flow_contract} and Definition~\ref{def:flow_rounded_lengths}, $g-(r-l)={B'}^\top y'$.
For any circulation $h$ we have $(r-l)^\top h=g^\top h$ since $B'h=0$.

If the circulation query returns a sample, Theorem~\ref{thm:flow_circulation} gives $D>0$ and $g^\top f\le-\tau D/K$.
Since $\tau/K=2\rho$ by Definition~\ref{def:flow_recovery_parameters}, this proves Eq.~\eqref{eq:flow_descent}.

Otherwise let $p$ be the routing direction and $x$ the projection of $x^*$.
By Lemma~\ref{lem:flow_contract}, $B'x=b'$ and $x\ge0$.
Since $B'p=b'\ne0$, we have $L(p)>0$ and $p-x$ is a circulation.
We have $L(p)\le D\le(A/8)L(x)$, where the first step follows from Lemma~\ref{lem:flow_sampling} and the second step follows from Lemma~\ref{lem:flow_routing} since $x$ is feasible.
By Lemma~\ref{lem:flow_margin}, $r^\top x=0$.
Thus $(r-l)^\top x=-L(x)$.
We have
\begin{equation*}
    (r-l)^\top p=-L(x)+g^\top(p-x)
    \le -L(x)+\tau L(p-x)
    \le -L(x)+\tau(L(p)+L(x)),
\end{equation*}
where the first step applies the circulation identity to $p-x$.
The second step follows from the certificate of Theorem~\ref{thm:flow_circulation}.
The last step follows from the triangle inequality.

Since $\tau=2/A$ and $L(p)\le(A/8)L(x)$, we have $\tau L(p)\le L(x)/4$.
We have
\begin{equation*}
    (r-l)^\top p\le-(\frac34-\frac2A)L(x)\le-\frac12 L(x)\le-\frac{4D}{A}\le-2\rho D,
\end{equation*}
where the first step follows by substituting the bound on $\tau L(p)$.
The second step uses $A\ge8$ from Lemma~\ref{lem:flow_recovery_parameters}.
The third step follows from $D\le(A/8)L(x)$.
The last step uses $\rho=1/(AK)$ and $K\ge1$.
This gives Eq.~\eqref{eq:flow_descent} for $f=p$.
\end{proof}

To turn the descent bound into a decrease in the potential, we first bound the error in linearizing a single penalty.

\begin{lemma}[Scalar remainder]
\label{lem:flow_scalar_remainder}
Let $\psi,w$ be defined in Definition~\ref{def:flow_penalty}. If $z>0$ and $s:=w(z)|u|<1$, then
$0\le\psi(z+u)-\psi(z)+w(z)u\le s^2/(1-s)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:flow_penalty}, $w(z)=\max\{1/z,\delta/z^2\}$ is decreasing and convex, and $zw(z)\ge1$.
For $0\le t\le|u|$, the bound $t/z\le w(z)t\le s<1$ gives $z-t>0$.
Replacing $z$ by $z-t$ multiplies the two terms of the maximum by $(1-t/z)^{-1}$ and $(1-t/z)^{-2}$, respectively.
Thus $w(z-t)\le w(z)(1-t/z)^{-2}$. Since $t/z\le w(z)t<1$, this gives $w(z-t)\le w(z)(1-w(z)t)^{-2}$.
We have
\begin{equation*}
    0\le w(z)-w(z+t)\le w(z-t)-w(z)
    \le w(z)((1-w(z)t)^{-2}-1),
\end{equation*}
where the first step follows from monotonicity and the second step follows from the midpoint inequality for $w$.
The last step follows from the bound on $w(z-t)$.

By Lemma~\ref{lem:flow_potential}, $\psi'=-w$ is continuous even at $\delta$.
The remainder is the integral over $0\le t\le |u|$ of $w(z)-w(z+t)$ for $u\ge0$ and of $w(z-t)-w(z)$ for $u<0$.
We have
\begin{equation*}
    0\le\psi(z+u)-\psi(z)+w(z)u
    \le\int_0^s((1-v)^{-2}-1)\,dv
    =\frac{1}{1-s}-1-s=\frac{s^2}{1-s},
\end{equation*}
where the first step follows from the nonnegativity of both integrands.
The second step follows by integrating their common upper bound with $v=w(z)t$.
The third step follows by evaluating the antiderivative $(1-v)^{-1}-v$ at $s$ and $0$.
The last step follows from simple algebra.
\end{proof}

We now specify how a signed edge sample determines the coordinate step and how we round the updated value.

\begin{definition}[Coordinate update]
\label{def:flow_coordinate_update}
Let $z_{\min}<z_e<M$ on each surviving arc and let $l$ be defined in Definition~\ref{def:flow_rounded_lengths}.
For a draw $(e,\sigma)$, define $\Delta_e:=\sigma\eta/l_e$ and $\Delta_a:=0$ for $a\ne e$.
Let $z^+$ be $z+\Delta$ with entry $e$ rounded to the nearest multiple of $N^{-80}$, breaking ties downward.
For $\bot$, define $\Delta:=0$ and $z^+:=z$.
\end{definition}

We next specify the conditions on the sampling law and the direction that suffice for progress in expectation.

\begin{definition}[Sampling law]
\label{def:flow_update_law}
Let $r$ be defined in Definition~\ref{def:flow_potential}.
For the update in Definition~\ref{def:flow_coordinate_update}, let $\mu$ be a law of Lemma~\ref{lem:flow_sampling} for $f$ with mass $D>0$ satisfying $(r-l)^\top f\le-2\rho D$.
Condition on the state before the draw.
\end{definition}

We first bound the expected change in the potential before rounding the updated coordinate.

\begin{lemma}[Unrounded update]
\label{lem:flow_unrounded_update}
For $\mu$ in Definition~\ref{def:flow_update_law} and $P$ in Definition~\ref{def:flow_potential},
$\E_\mu[P(z+\Delta)-P(z)]\le-\eta\rho+o(\eta\rho)$.
\end{lemma}
\begin{proof}
Define $w_e:=w(z_e)$. Multiplying the signed probability $l_e f_e/D$ in Lemma~\ref{lem:flow_sampling} by $\eta/l_e$ gives $\E_\mu[\Delta_e]=\eta f_e/D$ by Definition~\ref{def:flow_coordinate_update}.
We have
\begin{equation*}
    |(l-w)^\top f|\le\sum_e |l_e-w_e||f_e|\le\xi L(f)\le\xi D,
\end{equation*}
where the first step uses the triangle inequality, the second uses Lemma~\ref{lem:flow_length_bounds}, and the last uses $L(f)\le D$ from Lemma~\ref{lem:flow_sampling}.

We have
\begin{align*}
    \E_\mu[(r-w)^\top\Delta]
    &=\frac{\eta}{D}(r-w)^\top f
    =\frac{\eta}{D}((r-l)^\top f+(l-w)^\top f)\\
    &\le-2\eta\rho+\frac{\eta}{D}(l-w)^\top f
    \le-2\eta\rho+\eta\xi,
\end{align*}
where the first step follows by substituting the coordinate expectations and the second step follows from $r-w=(r-l)+(l-w)$.
The third step follows from the descent inequality in Definition~\ref{def:flow_update_law}.
The last step follows from $|(l-w)^\top f|\le\xi D$.

For a nonnull draw, define $s:=w_e|\Delta_e|$.
We have
\begin{equation*}
    |\Delta_e|/z_e\le s=\eta w_e/l_e\le(1+\xi)\eta=o(1),
\end{equation*}
where the first step uses $z_ew_e\ge1$, the second uses Definition~\ref{def:flow_coordinate_update}, the third uses Lemma~\ref{lem:flow_length_bounds}, and the last uses $\xi=o(\rho)$ and $\eta=\rho=o(1)$ by Lemma~\ref{lem:flow_recovery_parameters}.

Lemma~\ref{lem:flow_scalar_remainder} bounds the nonlinear remainder by $s^2/(1-s)\le(1+o(1))\eta^2$ uniformly in $e$.
The remainder is zero for $\bot$.
We have
\begin{align*}
    \E_\mu[P(z+\Delta)-P(z)]
    &\le \E_\mu[(r-w)^\top\Delta]+(1+o(1))\eta^2\\
    &\le-2\eta\rho+\eta\xi+(1+o(1))\eta^2
    =-\eta\rho+o(\eta\rho),
\end{align*}
where the first step uses the remainder bound on the changed summand in Definition~\ref{def:flow_potential}, the second uses the linear estimate and the last uses $\eta=\rho$ and $\xi=o(\rho)$.
\end{proof}

We now show that the expected decrease persists under coordinate rounding and a small error in the sampling law.

\begin{lemma}
\label{lem:flow_sample}
If $\nu$ has total variation distance at most $N^{-70}$ from $\mu$ in Definition~\ref{def:flow_update_law}, then
$0<z_e^+<2M$ for every $e$ and $\E_\nu[P(z^+)-P(z)]\le-7\eta\rho/8$ before contraction.
\end{lemma}
\begin{proof}
For a signed draw, $z_ew(z_e)\ge1$ and Lemma~\ref{lem:flow_length_bounds} give $|\Delta_e|\le(1+\xi)\eta z_e=o(z_e)$.
By Definition~\ref{def:flow_coordinate_update}, rounding changes the coordinate by at most $N^{-80}=o(z_{\min})$, since $z_{\min}=\widehat N^{-4}/L_{\mathrm{stop}}$ by Definition~\ref{def:flow_recovery_parameters}.
Thus $0<z_e^+<2M$ since $z_{\min}<z_e<M$.
All other entries stay fixed, and $\bot$ leaves $z$ unchanged.

For $y$ along either the update or the rounding step, $y/z_e=1+o(1)$.
We have
\begin{equation*}
    w(y)\le(1+o(1))w(z_e)\le 3\widehat N^5 L_{\mathrm{stop}}^2,
\end{equation*}
where the first step follows from $w(y)=\max\{1/y,\delta/y^2\}$ and $y/z_e=1+o(1)$.
The last step follows from Lemma~\ref{lem:flow_length_bounds}.

Lemma~\ref{lem:flow_margin} gives $r_e=O(N^3)$, so the derivative $r_e-w(y)$ of the affected summand has magnitude $O(N^5(\log N)^2)$.
Multiplying by the rounding distance bounds the error in $P$ by $O(N^{-75}(\log N)^2)=o(\eta\rho)$ since $1/(\eta\rho)=A^2K^2=N^{o(1)}$.
The entire displacement has magnitude at most $2M$, so the range of $P(z^+)-P(z)$ over all outcomes is $O(MN^5(\log N)^2)=O(N^7(\log N)^3)$.
Here the equality follows from $M=O(N^2\log N)$.

Let $Z:=P(z^+)-P(z)$ and let $m_Z$ be its minimum over all outcomes.
Subtracting $m_Z$ from $Z$ leaves the difference of expectations unchanged.
Since $Z-m_Z\ge0$, we obtain an upper bound on $\E_\nu[Z]-\E_\mu[Z]$ by retaining only the positive entries of $\nu-\mu$ in the sum against $Z-m_Z$.
These entries sum to the total variation distance, at most $N^{-70}$.
Multiplying by the range of $Z$ gives an error of $O(N^{-63}(\log N)^3)=o(\eta\rho)$.
We have
\begin{align*}
    \E_\nu[P(z^+)-P(z)]
    &\le\E_\mu[P(z^+)-P(z)]+o(\eta\rho)\\
    &\le\E_\mu[P(z+\Delta)-P(z)]+o(\eta\rho)\\
    &\le-\eta\rho+o(\eta\rho)\le-7\eta\rho/8,
\end{align*}
where the first step follows from the total variation estimate and the second step follows from the rounding estimate.
The third step follows from Lemma~\ref{lem:flow_unrounded_update}.
The last step follows since the error is at most $\eta\rho/8$ for sufficiently large $N$.
\end{proof}

\subsection{Termination and total work}
\label{sec:flow_termination}

We first bound the number of iterations and verify that every query satisfies the requirements of both data structures.

\begin{lemma}
\label{lem:flow_iteration_budget}
In the ideal experiment, Algorithm~\ref{alg:flow_recover_support} meets the hypotheses of Theorems~\ref{thm:flow_circulation} and~\ref{thm:flow_dynamic_routing} and uses at most $J=O(NA^2K^2\log N)$ iterations.
\end{lemma}
\begin{proof}
By Definition~\ref{def:flow_recovery_parameters}, $\eta=\rho=1/(AK)$.
Thus the loop in Algorithm~\ref{alg:flow_recover_support} takes at most $J=\lceil16N\lceil\log N\rceil/(\eta\rho)\rceil=O(NA^2K^2\log N)$ iterations, counting null draws.
The fixed threshold $\tau$ satisfies the requirement of Theorem~\ref{thm:flow_circulation} by Lemma~\ref{lem:flow_recovery_parameters}.
Initially $c'=c$ and $z_e=\delta$ for each arc.
The vector $z$ need not satisfy the balance equations.
The algorithm returns the empty forest if the initial demand vanishes.
Otherwise it queries the circulation structure and uses the routing structure only upon a certificate.
The ideal draws are exact, with binary choices given by Lemma~\ref{lem:flow_bits}.

Initially $z_{\min}<\delta<M$.
An update to $z_e^+\le z_{\min}$ ends the run, and an update to $z_e^+\ge M$ contracts $e$ and deletes loops.
All surviving coordinates are unchanged by a contraction.
Thus $z_{\min}<z_e<M$ for every live arc at each query.
By Lemma~\ref{lem:flow_length_bounds}, $l_e\in R_0\mathbb Z$ and $R_0\le l_e\le U_0$.
Lemma~\ref{lem:flow_contraction_work} gives integral $c'_e$ of magnitude $O(N^3)$ even after an incorrect contraction.
By Definition~\ref{def:flow_rounded_lengths}, $g_e=c'_e-l_e\in R_0\mathbb Z$ since $R_0=\widehat N^{-3}$.
We have
\begin{equation*}
    |g_e|\le |c'_e|+l_e\le |c'_e|+U_0\le2U_0,
\end{equation*}
where the first step follows from the triangle inequality and the second step follows from the upper length bound.
The last step follows from $|c'_e|=O(N^3)$ and $U_0=\widehat N^6$ for sufficiently large $N$.

Feasibility in Theorem~\ref{thm:flow_recover_support} implies zero total demand on each component initially.
Lemma~\ref{lem:flow_contraction_work} preserves this property after each merge.
Deleting each old arc before inserting its replacement keeps the number of vertex slots and live arcs within $N$.
The algorithm completes the entire batch before another query.
An ordinary update changes at most one length and one cost.
At a merge, updating the count of nonzero demands at the two representatives gives a constant-time stopping test.
\end{proof}

We next define the stopping time up to which we track the potential.

\begin{definition}[Stopping time]
\label{def:flow_stopping_time}
For unique $x^*$, a boundary event occurs if $z_e^+\le z_{\min}$ or if $z_e^+\ge M$ and $x_e^*=0$.
Let $T_{\rm stop}$ be the first time in Algorithm~\ref{alg:flow_recover_support} that a boundary occurs or aggregate demand vanishes, capped at $J$.
This includes time zero.
At a boundary retain $z^+$ before contraction.
\end{definition}

We now compare the initial potential with the potential required to reach either boundary.

\begin{lemma}[Potential bounds]
\label{lem:flow_boundary_potential}
In Definition~\ref{def:flow_stopping_time}, the initial potential is at most $(5\ln 2+o(1))N\log N$.
At either boundary the potential is at least $\widehat N L_{\mathrm{stop}}-1$.
\end{lemma}
\begin{proof}
Let $P^{(0)}$ be the initial value of $P$ in Definition~\ref{def:flow_potential}.
Lemma~\ref{lem:flow_margin} gives $r_e\delta=O(1)$ since $\delta=\widehat N^{-3}$, and Definition~\ref{def:flow_penalty} gives $\psi(\delta)=0$.
We have
\begin{equation*}
    P^{(0)}\le N(O(1)+\ln(2M/\delta))
    =N(O(1)+\ln(2\widehat N^5 L_{\mathrm{stop}}))
    =(5\ln 2+o(1))N\log N,
\end{equation*}
where the first step follows by summing over at most $N$ arcs.
The second step follows from Definition~\ref{def:flow_recovery_parameters}.
The last step follows by expanding the logarithm, since $\ln\widehat N=(\ln 2)\lceil\log N\rceil$ and $\ln L_{\mathrm{stop}}=o(\log N)$.

Until the first boundary, Lemma~\ref{lem:flow_contract} preserves the reduced costs on the surviving arcs.
Up to this stopping time, Lemma~\ref{lem:flow_iteration_budget} ensures valid inputs and Lemma~\ref{lem:flow_descent} gives the descent condition of Definition~\ref{def:flow_update_law}.
Thus Lemma~\ref{lem:flow_sample} gives $0<z_e^+<2M$ even on the last update.
Each summand is nonnegative by Lemma~\ref{lem:flow_potential}.
If $z_e^+\le z_{\min}$, then
\begin{equation*}
    \psi(z_e^+)=\delta/z_e^+-1\ge\delta/z_{\min}-1=\widehat N L_{\mathrm{stop}}-1,
\end{equation*}
where the first step follows from the lower branch in Definition~\ref{def:flow_penalty}.
The second step follows from $0<z_e^+\le z_{\min}$ and the last step follows from Definition~\ref{def:flow_recovery_parameters}.
Both $r_ez_e^+$ and $\ln(2M/\delta)$ are nonnegative.

If $z_e^+\ge M$ and $x_e^*=0$, then
\begin{equation*}
    r_ez_e^+\ge z_e^+/N\ge M/N\ge\widehat N L_{\mathrm{stop}},
\end{equation*}
where the first step follows from Lemma~\ref{lem:flow_margin}, the second step follows from $z_e^+\ge M$, and the last step follows from $M=\widehat N^2L_{\mathrm{stop}}$ and $\widehat N\ge N$.
Lemma~\ref{lem:flow_potential} with $r=0$ gives $\psi(z_e^+)+\ln(2M/\delta)\ge0$.
Thus $P(z^+)\ge\widehat N L_{\mathrm{stop}}-1$ at either boundary.
\end{proof}

We next combine these boundary estimates with the expected decrease per step to bound the probability of failure.

\begin{lemma}
\label{lem:flow_progress}
If $x^*$ is unique, then with probability at least $3/4$ in the ideal experiment, Algorithm~\ref{alg:flow_recover_support} reaches zero aggregate demand by step $J$ and contracts only arcs in $S$.
\end{lemma}
\begin{proof}
Let $S$ and $T_{\rm stop}$ be defined in Definitions~\ref{def:flow_reduced_costs} and~\ref{def:flow_stopping_time}, respectively.
Only the analysis stops before contracting an arc outside the positive support.
Let $P^{(i)}$ denote the potential after $i$ iterations, kept constant after $T_{\rm stop}$.
Consider $0\le i<J$.
On $\{T_{\rm stop}>i\}$, Lemma~\ref{lem:flow_descent} gives a direction of positive mass satisfying the descent bound.
Lemma~\ref{lem:flow_sample} then bounds the conditional expected change before contraction by $-7\eta\rho/8$.
By Lemma~\ref{lem:flow_contract}, a valid contraction preserves all surviving summands.
Deleting nonnegative summands can only decrease the potential by Lemma~\ref{lem:flow_potential}.
We have
\begin{equation*}
    \E[P^{(i+1)}-P^{(i)}]\le-\frac{7\eta\rho}{8}\Pr[T_{\rm stop}>i],
\end{equation*}
where the inequality follows by conditioning on the history through iteration $i$, since the change is zero on $\{T_{\rm stop}\le i\}$.

Summing these inequalities gives
\begin{equation*}
    \E[P^{(T_{\rm stop})}]+\frac{7\eta\rho}{8}\sum_{i=0}^{J-1}\Pr[T_{\rm stop}>i]\le P^{(0)},
\end{equation*}
where the potential differences telescope and $P^{(J)}=P^{(T_{\rm stop})}$.
Exactly $T_{\rm stop}$ indices $i$ in the sum satisfy $T_{\rm stop}>i$ on each run.
Thus the sum is $\E[T_{\rm stop}]$.
Define $Y:=P^{(T_{\rm stop})}+7\eta\rho T_{\rm stop}/8$.
We obtain $\E[Y]\le P^{(0)}$ by linearity of expectation, and $Y\ge0$ by Lemma~\ref{lem:flow_potential}.

Let $E$ be the event that a boundary occurs or the cap is reached before success.
At either boundary we have
\begin{equation*}
    P^{(T_{\rm stop})}\ge\widehat N L_{\mathrm{stop}}-1\ge16N\lceil\log N\rceil-1\ge14N\lceil\log N\rceil,
\end{equation*}
where the first step follows from Lemma~\ref{lem:flow_boundary_potential}.
The second step follows from $\widehat N\ge N$ and $L_{\mathrm{stop}}\ge16\lceil\log N\rceil$ by Lemma~\ref{lem:flow_recovery_parameters}.
The last step follows from $2N\lceil\log N\rceil\ge1$.
At the cap, $7\eta\rho J/8\ge14N\lceil\log N\rceil$ since Algorithm~\ref{alg:flow_recover_support} sets $J\ge16N\lceil\log N\rceil/(\eta\rho)$ and $7\cdot16/8=14$.
Thus $Y\ge14N\lceil\log N\rceil$ on $E$.
We have
\begin{equation*}
    \Pr[E]\le\frac{\E[Y]}{14N\lceil\log N\rceil}
    \le\frac{P^{(0)}}{14N\lceil\log N\rceil}
    \le\frac{5\ln 2+o(1)}{14}<\frac14,
\end{equation*}
where the first step follows from Markov's inequality and the second step follows from $\E[Y]\le P^{(0)}$.
The third step follows from the initial bound in Lemma~\ref{lem:flow_boundary_potential} since $\lceil\log N\rceil\ge\log N$.
The last step follows since $5\ln 2<7/2$ and the error is smaller than $7/2-5\ln 2$ for sufficiently large $N$.
Outside $E$, the aggregate demand vanishes within $J$ iterations and each contracted arc satisfies $x_e^*>0$.
\end{proof}

Finally, we bound the work of rounding, contracting arcs and maintaining both data structures even when the optimum is not unique.

\begin{lemma}
\label{lem:flow_scalar_work}
In the ideal experiment, Algorithm~\ref{alg:flow_recover_support} uses $N2^{O(L_3)}$ expected arithmetic operations and comparisons, regardless of uniqueness.
\end{lemma}
\begin{proof}
For $z_{\min}<z_e<M$, the grid index of the rounded length is at most $\widehat N^5L_{\mathrm{stop}}^2/R_0=\widehat N^8L_{\mathrm{stop}}^2$, where the bound follows by dividing the upper length bound in Lemma~\ref{lem:flow_length_bounds} by the grid spacing $R_0$, and the equality follows from $R_0=\widehat N^{-3}$.
By Lemma~\ref{lem:flow_length_bounds}, the relative rounding bound $|l_e-w(z_e)|/l_e=o(1)$ gives $w(z_e)/l_e\le2$ for sufficiently large $N$. Since $w(z_e)z_e\ge1$, we obtain $1/l_e\le2z_e$.
Thus the step has magnitude at most $2\eta z_e=o(z_e)$ before rounding, where the bound follows by multiplying by $\eta$ and the last step follows from $\eta=1/(AK)=o(1)$. This holds regardless of uniqueness.
The rounding distance is at most $N^{-80}=o(z_{\min})$, so the next rounded coordinate lies in $(0,2M)$ and has grid index at most $2MN^{80}$ on the grid of spacing $N^{-80}$. Both index bounds are polynomial in $N$.
Binary search with comparisons to the midpoints, breaking ties toward the smaller index, implements each rounding in $O(\log N)$ work.
Projected demands are sums of the original demands. Costs, lengths and gradients require
$O(\log N)$ bits. Rational input therefore gives polynomial encoding
length throughout these calculations.

Lemma~\ref{lem:flow_losses} gives $A,K\le 2^{O(L_3)}$.
Lemma~\ref{lem:flow_iteration_budget} gives the iteration bound $J=O(NA^2K^2\log N)$.
Each iteration makes at most two queries and, apart from contractions, changes at most one length and one cost.
Lemma~\ref{lem:flow_contraction_work} bounds the additional edits by $O(N\log N)$.
For a sufficiently large constant $C$, define $v_*:=C(J+N\lceil\log N\rceil)$. Thus there are at most $v_*\le N2^{O(L_3)}$ edits and queries, where the first bound counts the operations in the $J$ iterations and the additional edits due to contractions. The second bound follows by substituting the estimates for $J$, $A$ and $K$ and using $\log\log N=O(L_3)$.
Lemma~\ref{lem:flow_queries} bounds the expected work including initialization by $(N+v_*)2^{O(L_3)}$, which is $N2^{O(L_3)}$ since the two exponents add.
There are $O(N+J)$ grid searches, one per initial length and at most a constant number per iteration, since a contraction leaves all surviving coordinates unchanged.
They take $O((N+J)\log N)$ additional work by the binary search bound. Simulating each $O(L_1)$-bit word operation by $L_1^{O(1)}$ arithmetic operations and comparisons preserves the bound $N2^{O(L_3)}$ since $\log L_1=O(L_3)$.
\end{proof}

\section{Strongly polynomial maximum flow}
\label{sec:upper_bound}

Section~\ref{sec:flow_main_result} states the guarantees of \textsc{MaxFlow} and gives Algorithm~\ref{alg:flow_maximum_flow} for computing a maximum flow and a minimum cut.
In Section~\ref{sec:flow_reduction} we reduce maximum flow to a transshipment problem in which the capacities enter only through the demand vector.
Section~\ref{sec:flow_ideal_trial} shows that a random perturbation of the costs isolates a unique optimum with constant probability and that every optimum for the perturbed costs is optimal for the original costs.
We use leaf elimination on the forest returned by \textsc{RecoverSupport} to obtain a candidate flow.
After checking feasibility, we search the residual graph from the source to find either an augmenting path or a minimum cut.
Finally, Section~\ref{sec:flow_implementation} couples each trial to the ideal experiment, bounds the expected work over all restarts and proves that the intermediate numbers have polynomial encoding length on rational inputs.

\subsection{Main result}
\label{sec:flow_main_result}

We now state the running time and encoding guarantees for computing an exact maximum flow and a minimum cut.

\begin{theorem}[Formal version of Theorem~\ref{thm:informal_flow_maximum_flow}]
\label{thm:flow_maximum_flow}
Let $G=(V,E)$ be a directed graph with $n$ vertices and $m\ge 1$ arcs.
Let $s,t\in V$ be distinct and let $u\in\R_{\ge 0}^E$ be the arc capacities.
There is a Las Vegas algorithm (procedure \textnormal{\textsc{MaxFlow}} in Algorithm~\ref{alg:flow_maximum_flow}) that computes an exact maximum $s$-$t$ flow and a minimum $s$-$t$ cut using
\begin{align*}
    O(n)+m 2^{O(\sqrt{\log(m+2)\log\log(m+4)})}
\end{align*}
expected arithmetic operations and comparisons.
For arc-list input the $O(n)$ term can be omitted.
For $m\ge4$ the $m^{o(1)}$ factor in the expected running time is
\begin{align*}
    2^{O(\sqrt{\log m\log\log m})}
    =m^{O(\sqrt{(\log\log m)/\log m})}.
\end{align*}
The bound is independent of the magnitudes of the capacities.
For rational inputs, all intermediate numbers have encoding length polynomial in the input length.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:flow_preprocess} gives the reduction, indexing cost and bounded-size case.
For sufficiently large $N$, Lemma~\ref{lem:flow_ideal_trial} combines the isolation step of Lemma~\ref{lem:flow_isolate} with the support recovery guarantee of Theorem~\ref{thm:flow_recover_support}.
Lemma~\ref{lem:flow_implementation} gives the conditional success probability and work for the implemented trial.
When Algorithm~\ref{alg:flow_recover_support} returns a forest, Algorithm~\ref{alg:flow_maximum_flow} reconstructs a candidate flow by leaf elimination.
It checks feasibility and accepts the flow only if $t$ is unreachable from $s$ in the residual graph.
Lemma~\ref{lem:flow_verify} proves correctness of every accepted output.
Lemma~\ref{lem:flow_restarts} gives the claimed running time and encoding bound.
\end{proof}

\begin{algorithm}[!htb]
    \caption{Find and verify a maximum flow}
    \label{alg:flow_maximum_flow}
    \begin{algorithmic}[1]
        \Procedure{MaxFlow}{$G=(V,E), u, s, t$} \Comment{Theorem~\ref{thm:flow_maximum_flow}}
        \State Assign zero flow to self-loops and delete them. Keep only incident vertices and $s,t$.
        \State If no arcs remain, \Return $(0,(\{s\},V\setminus\{s\}))$.
        \State Construct $G'=(V',E')$ and $B,b,c_0$ by Lemma~\ref{lem:flow_encoding}. Set $N \gets 64+|V'|+|E'|$.
        \If{$N$ is below the common threshold for Lemmas~\ref{lem:flow_depth}, \ref{lem:flow_losses} and~\ref{lem:flow_implementation}}
            \State Enumerate the forests of $G'$ to find a feasible $x$ minimizing $c_0^\top x$.
            \State \Return the decoded flow and the cut found by residual search from $s$.
        \EndIf
        \State Let $H_0,H_1$ be defined in Definition~\ref{def:flow_cover_radii} and let $A,K$ be defined in Definition~\ref{def:flow_loss_factors}.
        \State $\tau \gets 2/A$ as in Definition~\ref{def:flow_recovery_parameters}.
        \Repeat
            \State Start an independent trial. Restart on failure or at $N^3$ operations (Lemma~\ref{lem:flow_implementation}).
            \State Perturb $c_0$ to obtain $c$ as in Lemma~\ref{lem:flow_isolate}.
            \State $T \gets \Call{RecoverSupport}{G', b, c, A, K}$ \Comment{Algorithm~\ref{alg:flow_recover_support}}
            \State If $T=\textsc{Fail}$ or $T$ is not a forest in $G'$, restart the trial.
            \State $x_e \gets 0$ for $e\notin T$. Solve $Bx=b$ on $T$ by leaf elimination (Lemma~\ref{lem:flow_leaf_recovery}).
            \State If the system is inconsistent or some $x_e<0$, restart the trial.
            \State Decode $f$ by Lemma~\ref{lem:flow_encoding}. Restart if $f$ violates capacity constraints or flow conservation.
            \State Let $S$ be the vertices reachable from $s$ in the residual graph of $f$.
        \Until{$t\notin S$}
        \State \Return $(f,(S,V\setminus S))$.
        \EndProcedure
    \end{algorithmic}
\end{algorithm}

\subsection{Reduction to transshipment}
\label{sec:flow_reduction}

To apply support recovery, we first encode the capacities as demands in a transshipment instance.

\begin{lemma}
\label{lem:flow_encoding}
Let $G$ and $u$ be defined in Theorem~\ref{thm:flow_maximum_flow}.
After indexing the incident vertices, maximum flow reduces in $O(m)$ time to
\begin{align*}
    \min_{x\ge 0} c_0^\top x \quad\text{subject to } Bx=b.
\end{align*}
The feasible set is nonempty and bounded. The vector $c_0$ has one entry equal to $-1$ and all other entries equal to zero.
\end{lemma}
\begin{proof}
Discard self-loops. For each remaining arc $a=(v,w)$ create a new vertex $q_a$ and define
$b_{q_a}:=-u_a$. Add $v\to q_a$ and $w\to q_a$. Define
$b_v:=\sum_{a\text{ out of }v}u_a$ on original vertices.
Add the arc $s\to t$ of cost $-1$ and call its flow $F$.
The two flows into $q_a$ sum to $u_a$ by the balance equation at $q_a$. Writing them as $u_a-f_a,f_a$, respectively, we obtain $0\le f_a\le u_a$ by nonnegativity.

At each original vertex $v$ we have
\begin{align*}
 \sum_{a\text{ out of }v} f_a-\sum_{a\text{ into }v}f_a
 =F({\mathbf{1}}_{v=s}-{\mathbf{1}}_{v=t}),
\end{align*}
where the equality follows by substituting the two flows into the balance equation at $v$. Each original outgoing arc contributes $u_a-f_a$ to the new net outflow, and each original incoming arc contributes $f_a$. The added arc contributes $F$ at $s$ and $-F$ at $t$.
The capacity terms sum to $b_v$ and cancel the right-hand side of the balance equation. Moving the remaining terms involving $f_a$ to the other side gives the displayed signs.

Thus $f$ is feasible with value $F$. Conversely, every feasible flow of nonnegative value lifts by assigning these same flows to the new arcs. In particular, zero flow lifts, and all variables are bounded by the sum of capacities. Since $c_0^\top x=-F$, minimizing the transshipment cost maximizes the flow value.
\end{proof}

We next bound the cost of indexing the vertices and handle reduced graphs of bounded size.

\begin{lemma}
\label{lem:flow_preprocess}
For the input of Theorem~\ref{thm:flow_maximum_flow}, the reduction to Lemma~\ref{lem:flow_encoding} takes $O(m\log(m+1))$ time on an arc list and an additional $O(n)$ time for an explicit vertex list.
For the resulting transshipment graph $G'=(V',E')$, define $N:=64+|V'|+|E'|$.
Then $N=O(m+1)$ and for bounded $N$ the reduced problem can be solved exactly in constant time.
\end{lemma}
\begin{proof}
We give zero flow to self-loops and omit isolated vertices other than $s,t$.
Index the incident vertices together with $s,t$ by sorting the endpoints in $O(m\log(m+1))$ time.
An explicit vertex list takes an additional $O(n)$ time to scan.
If there are no remaining arcs, the zero flow and the cut $\{s\}$ suffice.
By Lemma~\ref{lem:flow_encoding}, it suffices to solve a bounded transshipment problem with $O(m)$ vertices and arcs. Indeed, there are at most $2m+2$ retained original vertices, at most $m$ new vertices and at most $2m+1$ new arcs, so $N=O(m+1)$.

Choose the common threshold in Algorithm~\ref{alg:flow_maximum_flow} large enough that $L_1=2\lceil\log N\rceil\ge128$ whenever we use the recursive data structures.
For the bounded exceptional sizes, enumerate the forests of the transshipment graph, solve on each by leaf elimination, check feasibility and keep a solution of minimum original cost.
An optimum with minimum support has no undirected cycle, since either one sign of a small cycle change improves the cost or one can eliminate a positive variable without increasing the cost.
Thus this finite procedure suffices.
The number of forests and the work for each are bounded by constants when $N$ is bounded.
\end{proof}

\subsection{Isolation and verification}
\label{sec:flow_ideal_trial}

We first show how a random cost perturbation can isolate a unique optimum while preserving optimality for the original costs.

\begin{lemma}
\label{lem:flow_isolate}
For the transshipment instance in Lemma~\ref{lem:flow_encoding}, let $N$ be defined in Lemma~\ref{lem:flow_preprocess} and let $R$ be defined in Theorem~\ref{thm:flow_recover_support}.
Independently draw the entries of $d$ uniformly from $\{1,\ldots,R\}$ and define
$c:=(2NR)c_0+d$. Every $c$-optimum is a $c_0$-optimum. With probability
at least $15/16$ the $c$-optimum is unique and its positive support is an
undirected forest.
\end{lemma}
\begin{proof}
Let $x$ be feasible. If $x'$ is feasible with $c_0^\top x'<c_0^\top x$, orient each nonzero entry of $x'-x$ according to its sign.
The resulting nonnegative circulation decomposes into positive multiples of simple cycles.
Every reversed arc in these cycles has positive flow in $x$, so a sufficiently small augmentation around any one of them is feasible.
Since the total $c_0$-cost of the difference is negative, some cycle has negative $c_0$-cost, hence cost at most $-1$ by integrality. Its signed perturbation cost is at most $NR$ since the cycle has at most $N$ arcs and each entry of $d$ is at most $R$.
Its $c$-cost is at most $-2NR+NR=-NR<0$, where the bound follows from $c=(2NR)c_0+d$, the equality combines the two multiples of $NR$, and the strict inequality follows from $N,R>0$. Augmenting along this cycle therefore improves the perturbed objective as well.

Let $q$ denote the number of variables. For every perturbation in
$\{1,\ldots,R-1\}^q$ select an optimal extreme point $x$. Its positive
support is a forest, since a signed cycle in the support permits both
small perturbations. Increase by one every perturbation entry outside that support.
This leaves the cost of $x$ unchanged and strictly raises the cost of every feasible point using an arc outside the support. Any competing optimum must therefore use only the forest, whose incidence columns are independent. Thus $x$ is the unique optimum.
The map into $\{1,\ldots,R\}^q$ is injective because the unique optimum identifies the support, and subtracting one from precisely the entries outside it recovers the original perturbation.

We have
\begin{align*}
    \Pr[\text{the optimum is unique}] \ge \frac{(R-1)^q}{R^q} \ge 1-\frac{q}{R} \ge \frac{15}{16},
\end{align*}
where the first step follows from the injection, which gives at least $(R-1)^q$ distinct perturbations with a unique optimum among the $R^q$ equally likely choices.
The second step follows from writing the ratio as $(1-1/R)^q$ and applying Bernoulli's inequality.
The last step follows from $q\le N$ and $R\ge 16N$, which give $q/R\le 1/16$.
\end{proof}

We next show how to verify a candidate flow and recover a minimum cut by searching the residual graph.

\begin{lemma}
\label{lem:flow_verify}
The verification in Algorithm~\ref{alg:flow_maximum_flow} takes $O(N)$ time on the retained graph.
It accepts every maximum flow and any accepted flow and cut are optimal.
\end{lemma}
\begin{proof}
The omitted self-loops are fixed at zero once during preprocessing.
They satisfy their capacity constraints and affect neither balance nor reachability.
On the retained graph we check capacity constraints and flow conservation and search the residual graph from $s$.
If the flow is infeasible or $t$ is reachable, we discard the trial.
Otherwise, let $S$ be the set of reachable vertices.
Every arc leaving $S$ is saturated, since otherwise its forward residual arc would leave~$S$. Every arc entering $S$ carries zero flow, since otherwise its reverse residual arc would leave~$S$.
Summing the balance equations over $S$ cancels the internal arcs. The net flow out of $S$ therefore equals the capacity of the cut $(S,V\setminus S)$. Since every feasible flow value is at most the capacity of every such cut, equality proves optimality of both.
We can assign all omitted isolated vertices to the complement of $S$.
A residual path from $s$ to $t$ would allow a positive augmentation, so a maximum flow passes the test.
Use one scan of the indexed arcs and vertices and one graph search.
Membership of an omitted vertex is determined by the same convention without another scan of the input list.
\end{proof}

We now combine isolation, support recovery and verification to analyze a single trial in the ideal experiment.

\begin{lemma}
\label{lem:flow_ideal_trial}
Let $N$ be defined in Lemma~\ref{lem:flow_preprocess} and assume that $N$ is sufficiently large.
Conditional on the history before a fresh trial of Algorithm~\ref{alg:flow_maximum_flow}, the success probability in the ideal experiment of Definition~\ref{def:cover_experiment} is at least $45/64$.
The conditional expected work is $N2^{O(L_3)}$.
\end{lemma}
\begin{proof}
Let $H_0,H_1$ be defined in Definition~\ref{def:flow_cover_radii} and let $A,K$ be defined in Definition~\ref{def:flow_loss_factors}.
Before the first trial, fix $A,K$ and define $\tau:=2/A$ as in Definition~\ref{def:flow_recovery_parameters}. By Lemma~\ref{lem:flow_recovery_parameters}, the reciprocal $A/2$ is a power of two in $[1,16N]$, as required by Theorem~\ref{thm:flow_circulation}.
The feasible set is nonempty and bounded by Lemma~\ref{lem:flow_encoding}.
In each fresh trial, the perturbation of Lemma~\ref{lem:flow_isolate} gives integral costs with $\|c\|_\infty\le 2NR+R$. This bound follows from the triangle inequality applied to $c=(2NR)c_0+d$, since $\|c_0\|_\infty=1$ and $\|d\|_\infty\le R$.
Let $U$ be the event that the perturbed optimum is unique and let $F$ be the event that $U$ occurs and Algorithm~\ref{alg:flow_recover_support} returns its positive support.
On $F$, leaf elimination on the returned forest recovers the optimum by Lemma~\ref{lem:flow_leaf_recovery}.
It minimizes the original objective by Lemma~\ref{lem:flow_isolate}, so Lemma~\ref{lem:flow_encoding} decodes it to a maximum flow.
This flow passes the check of Lemma~\ref{lem:flow_verify}.

Fix the history $\mathcal H$ before the trial. We have
\begin{align*}
    \Pr[\text{success}\mid\mathcal H] \ge \Pr[F\mid\mathcal H] =\Pr[U\mid\mathcal H]\Pr[F\mid U,\mathcal H] \ge \frac{15}{16}\cdot\frac34=\frac{45}{64},
\end{align*}
where the first step follows from acceptance on $F$, and the second step follows from $F\subseteq U$ and the conditional multiplication rule.
The third step follows from two conditional bounds. The fresh perturbation gives $\Pr[U\mid\mathcal H]\ge15/16$ by Lemma~\ref{lem:flow_isolate}. For every fixed perturbation in $U$, the recovery call uses fresh randomness and succeeds with probability at least $3/4$ by Theorem~\ref{thm:flow_recover_support}. Averaging over those perturbations gives $\Pr[F\mid U,\mathcal H]\ge3/4$.
The last step follows from $15\cdot3=45$ and $16\cdot4=64$.

For every perturbation, Theorem~\ref{thm:flow_recover_support} bounds the expected work of the recovery call by $N2^{O(L_3)}$.
Drawing the perturbation takes $O(N\log N)$ fair bits, since each of at most $N$ entries uses exactly $\log R$ bits and $R$ is a power of two with $16N\le R<32N$.
Leaf elimination, decoding and verification take $O(N)$ additional work. Both costs are absorbed by the recovery bound since $\log\log N=O(L_3)$.
\end{proof}

\subsection{Implementation and restarts}
\label{sec:flow_implementation}

We next bound the loss in success probability due to sampling errors and the limit on the work per trial.

\begin{lemma}
\label{lem:flow_implementation}
For all sufficiently large $N$, a fresh trial of Algorithm~\ref{alg:flow_maximum_flow} can be implemented with success probability at least $1/2$, expected work $N2^{O(L_3)}$ and polynomial intermediate encoding lengths on rational inputs.
These bounds hold conditional on the history before the trial starts.
Every accepted output is correct.
\end{lemma}
\begin{proof}
Use all explicit checks. Omit the additional operator norm test in Definition~\ref{def:cover_walk_lists} and use the implemented draws of Lemma~\ref{lem:cover_draw}.
Limit each trial to $N^3$ elementary operations and discard it at this limit or if a required record, count or range check fails.
The final feasibility and residual cut checks of Lemma~\ref{lem:flow_verify} are mandatory for acceptance.
For the comparison, use an ideal trial without the time limit, with the work charges of Definition~\ref{def:cover_experiment}.

Use Lemma~\ref{lem:flow_coupling} for the joint execution, with one cutoff for the whole trial.
Lemma~\ref{lem:flow_ideal_trial} bounds the ideal expected work by $N2^{O(L_3)}$ and the ideal success probability from below by $45/64$.
The probability that the ideal work reaches $N^3$ is at most $N^{-2+o(1)}$. Indeed, Markov's inequality bounds this probability by $N2^{O(L_3)}/N^3$. The numerator contributes a factor $2^{O(L_3)}=N^{o(1)}$ since $L_3=o(\log N)$ by Definition~\ref{def:flow_scales}.

The implemented success probability is at least $45/64-N^{-10}-N^{-2+o(1)}>1/2$.
The first bound follows from the union bound. An ideal success is preserved unless the executions disagree before the cutoff, an event of probability at most $N^{-10}$ by Lemma~\ref{lem:flow_coupling}, or the ideal work reaches the cutoff.
The strict inequality follows because both error terms tend to zero and $45/64-1/2=13/64$.
The implemented expected work is bounded by the ideal expected work plus $N^3N^{-10}$, since on agreement the cutoff can only reduce the work and on a discrepancy the implementation uses at most $N^3$ operations.
Discarding data is charged to its creation, using a fixed constant enlargement of the cutoff if needed.

We bound the encoding lengths on rational inputs even if the two executions disagree.
Throughout the trial we check the discrete parameters, lengths and costs against their stated ranges by integer comparisons.
Fix the choices made in the trial and the signs in the absolute values.
As in Lemma~\ref{lem:flow_cost}, we obtain the amounts and sampling weights from the demands by additions, subtractions and multiplications by fixed rational coefficients.
The transfer fractions and budgets have $L_1^{O(1)}$ bits by Lemmas~\ref{lem:flow_circuit} and~\ref{lem:flow_precision}.
A common denominator is the product of the input denominators and the denominators of these coefficients, counting one factor per multiplication.
The cutoff bounds the number of multiplications by $N^3$.
Each addition or subtraction at most doubles the largest absolute value so far, and each multiplication increases it by a factor of at most $2^{L_1^{O(1)}}$.
The remainders in Lemma~\ref{lem:flow_bits} stay on the same denominator and lie between zero and the total weight.
Leaf elimination and verification use only signed sums of the original demands and capacities and comparisons.
Thus all intermediate numbers have polynomial encoding length, including in a discarded trial.
The final check uses the original graph and capacities and applies even on a discrepancy.
\end{proof}

Finally, we sum the expected work over all trials and show that restarts preserve the encoding bound.

\begin{lemma}
\label{lem:flow_restarts}
With the trial bounds of Lemma~\ref{lem:flow_implementation}, procedure \textnormal{\textsc{MaxFlow}} in Algorithm~\ref{alg:flow_maximum_flow} terminates almost surely within the expected work and encoding bounds of Theorem~\ref{thm:flow_maximum_flow}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow_implementation}, the conditional probability of success is at least $1/2$ and the conditional expected work is $N2^{O(L_3)}$.
Restart independently after a failure.
Let $T_j$ be the work in trial $j$, zero if it is never started. Reaching trial $j$ requires $j-1$ consecutive failures, each with conditional probability at most $1/2$ given the preceding history. Multiplying these bounds gives a probability of at most $2^{1-j}$, which tends to zero. Thus the algorithm terminates almost surely.

We have
\begin{align*}
    \E[\sum_{j\ge1}T_j]
    &\le N2^{O(L_3)}\sum_{j\ge1}2^{1-j}
      =N2^{O(L_3)},
\end{align*}
where the first step follows from monotone convergence and conditioning on the history before each trial. Since $T_j$ is nonnegative, we may sum the expectations. For each $j$, the conditional work bound $N2^{O(L_3)}$ applies if the trial is reached, and otherwise the work is zero. Multiplying by the probability bound $2^{1-j}$ gives the corresponding summand.
The second step follows from summing the geometric series with first term one and ratio $1/2$. Its sum is two, which is absorbed into $2^{O(L_3)}$.

The conditional work bound includes both successful and failed trials. Lemma~\ref{lem:flow_implementation} bounds the encoding lengths within one trial. Discard failed trials without keeping a trial counter.

For bounded sizes the forest computations of Lemma~\ref{lem:flow_preprocess} use only signed sums of demands and comparisons of costs.
Since $N=O(m+1)$ we have $L_3=O(\sqrt{\log(m+2)\log\log(m+4)})$. This follows from Definition~\ref{def:flow_scales} by substituting $L_1=O(\log(m+2))$ and $L_2=O(\log\log(m+4))$ into $L_3=\lceil\sqrt{L_1L_2}\rceil$.
The indexing factor $\log(m+1)$ is absorbed into the exponential bound because its binary logarithm is $O(\log\log(m+4))$. The additional $O(n)$ scan is needed only for an explicit vertex list.
For $m\ge4$, the equivalent expression in Theorem~\ref{thm:flow_maximum_flow} follows from $2^x=m^{x/\log m}$. Dividing $\sqrt{\log m\log\log m}$ by $\log m$ gives $\sqrt{(\log\log m)/\log m}$, which tends to zero.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\appendix

\section*{AI Usage Disclosure}

The authors began working on this problem with AI assistance in August 2026. After the first author improved the running times for linear programming \cite{s26a,s26b} and semidefinite programming \cite{sz26_sdp_1,sz26_sdp_2} in October, the authors gained some insights from general convex optimization (LP and SDP) that the main result (Theorem~\ref{thm:informal_flow_maximum_flow}) in this paper can be obtained. This paper was completed on November 14, 2026. The AI tools used in this paper were GPT 5.6 and 6.0 Astra and Claude 5.1. The major ideas came from the AI tools. Part of the ideas from linear programming \cite{s26a,s26b} and semidefinite programming papers \cite{sz26_sdp_1,sz26_sdp_2}. To further improve  dependence inside $m^{o(1)}$, the ideas are from the KLS proof \cite{sz26_kls}. The title, abstract, and Section 1 of this paper were written by the authors without using AI. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All of the proofs in this paper have been carefully rewritten by humans. All of the proofs have been carefully verified by humans and different AI models. The authors take full responsibility for the correctness of the entire paper.

\end{document}